\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=27mm,bottom=26mm,headheight=23pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{glyphtounicode}
\DeclareFontFamily{T1}{drafttt}{\hyphenchar\font=-1}
\DeclareFontShape{T1}{drafttt}{m}{n}{<->s*[0.91]ec-lmtt10}{}
\DeclareFontShape{T1}{drafttt}{bx}{n}{<->s*[0.91]ec-lmtk10}{}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx,booktabs,longtable,array,tabularx,enumitem}
\usepackage{xcolor,needspace,titlesec,fancyhdr,microtype}
\definecolor{Navy}{HTML}{142E46}
\definecolor{Teal}{HTML}{126A6D}
\definecolor{Muted}{HTML}{536A7C}
\definecolor{Rule}{HTML}{B7CDD0}
\definecolor{Paper}{HTML}{F1F7F7}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=Navy,citecolor=Teal,urlcolor=Teal,
  hypertexnames=false,bookmarksnumbered=true,unicode=true,pdfdisplaydoctitle=true,
  pdftitle={The binary Goldbach exceptional set}]{hyperref}
\usepackage{bookmark}
\renewcommand{\headrulewidth}{0.45pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{Rule}\leaders\hrule height\headrulewidth\hfill}}

\titleformat{\section}[hang]{\sffamily\bfseries\fontsize{20}{24}\selectfont\color{Navy}\raggedright}
  {\textcolor{Teal}{\thesection}}{0.65em}{}
\titleformat{\subsection}[hang]{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{Navy}\raggedright}
  {\textcolor{Teal}{\thesubsection}}{0.65em}{}
\titleformat{\subsubsection}[hang]{\sffamily\bfseries\fontsize{11.5}{14}\selectfont\color{Teal}\raggedright}
  {\thesubsubsection}{0.65em}{}
\titlespacing*{\section}{0pt}{0pt}{16pt}
\titlespacing*{\subsection}{0pt}{16pt plus 3pt minus 2pt}{6pt}
\titlespacing*{\subsubsection}{0pt}{11pt plus 2pt minus 2pt}{5pt}
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt,parsep=1pt}
\allowdisplaybreaks[2]
\title{A signed-kernel reduction for the binary Goldbach exceptional set}
\author{Michał Wroński}
\date{18 December 2026}
\renewenvironment{abstract}{\par{\sffamily\bfseries\large\color{Navy}Abstract\par}}{\par}

\hypersetup{pdftitle={A signed-kernel reduction for the binary Goldbach exceptional set},
  pdfauthor={Michał Wroński},
  pdfsubject={Conditional reduction, analytic argument and partial Lean 4 verification},
  pdfkeywords={Goldbach, sieve, exceptional set, large spectrum, Lean 4}}
\newtheorem{mainresult}{Theorem}
\hypersetup{bookmarksdepth=2}
\begin{document}
\thispagestyle{empty}
{\sffamily\bfseries\color{Teal}\small ANALYTIC NUMBER THEORY \hfill PREPRINT \enspace / \enspace 18 DECEMBER 2026\par}
{\color{Rule}\rule{\linewidth}{0.75pt}}\par
\vspace{3mm}
{\sffamily\bfseries\fontsize{25}{28}\selectfont\color{Navy}\raggedright
A signed-kernel reduction for the\\binary Goldbach exceptional set\par}
\vspace{3mm}
{\sffamily\fontsize{13}{16}\selectfont\color{Teal}A conditional argument and partial verification in Lean 4\par}
\vspace{3mm}
{\sffamily\setlength{\parskip}{0pt}
{\bfseries\large\color{Navy}Michał Wroński\textsuperscript{1,2}\hfill
 \normalfont\sffamily\small\color{Muted}\par}
\small\color{Muted}
\textsuperscript{1}\,NASK -- National Research Institute, Warsaw, Poland\par
\textsuperscript{2}\,Military University of Technology, Warsaw, Poland\par
\smallskip
\textcolor{Teal}{\textbf{AI-generated mathematics and text.}} See Section~4 for the roles of the contributor and the AI system.\par}
\vspace{3mm}
\begin{abstract}
Let $E(Y)$ count the even integers in $[4,Y]$ that are not sums of two primes. We give a conditional reduction to a uniform Fourier estimate on the large spectrum of any sufficiently large set of target integers. A signed kernel on the logarithmic sizes of prime factors is nonpositive if either argument is composite. Seventeen interval bounds on its column means suffice to make its integral positive. Under the geometric, model and spectral hypotheses of Theorem~1 we obtain
\[
  \boxed{\displaystyle E(Y)\ll Y^{\,24560999/200000000}=Y^{\,0.122804995}.}
\]
The same bound holds for the number of even $n$ with fewer than $10^{-7}n/\log^2 n$ ordered representations by primes both exceeding $n/5$. We give an exact computational check of the geometric bounds and a proposed analytic approach using Dirichlet GRH and estimates for two frequency sums. A Lean~4 proof verifies the transfer from explicit inputs. The analytic inputs remain separate obligations.
\end{abstract}

\vspace{3mm}
\begingroup\setlength{\fboxsep}{10pt}
\colorbox{Paper}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
\small\textsf{\textbf{\color{Teal}Status of the result.}}\enspace
This is a conditional reduction. We do not establish the hypotheses from GRH alone. Even if all inputs hold, a positive exponent allows infinitely many exceptions.}}
\endgroup

\vspace{4mm}
{\sffamily\bfseries\large\color{Navy}Contents\par}
\begingroup
\setlength{\parskip}{0pt}\small
\makeatletter
\renewcommand*\l@section{\vspace{2pt}\@dottedtocline{1}{0em}{1.8em}}
\@starttoc{toc}\makeatother
\endgroup

\section{The conditional estimate}
\label{sec:main}
For real $Y\ge4$ let
\[
 E(Y)=\#\{n\le Y : n\in 2\mathbb N,\ n\ge 4,\ 
  \nexists\,p,q\in\mathbb P\ \text{with }p+q=n\}.
\]
Write $R_*(n)$ for the number of ordered pairs of primes $p+q=n$ with $p,q>n/5$. Repeated primes are allowed. Define
\[
 B(Y)=\#\{4\le n\le Y: 2\mid n,\ (\log n)^2 R_*(n)<10^{-7}n\}.
\]
Thus $E(Y)\le B(Y)$. Goldbach for all sufficiently large even integers is equivalent to $E(Y)=O(1)$.

\subsection{Data and quantifiers}
Set
\[
 s=0.12280499,\qquad a=0.1228049925,\qquad t=0.122804995.
\]
Only the type space uses $s$. In the spectral argument $a$ leaves a small margin on either side. The exponent in the conclusion is $t$.
For integers $X$ tending to infinity write $L=1+\log(2X)$. In each window let $A$ be \emph{any} set of even integers in $[X,5X/4]$ with $m=|A|\ge X^t$.
Use probability Haar measure on $\mathbb T=\mathbb R/\mathbb Z$, write $e(x)=\exp(2\pi i x)$ and put
\[
 \widehat u(\alpha)=\sum_n u(n)e(n\alpha),\qquad
 p_A=\mathbf1_A/m,\qquad
 \mathcal S_A=\{\alpha:|\widehat p_A(\alpha)|\ge L^{-5}\}.
\]
The convolution $u*v$ is additive. All coefficient sequences below have finite support for fixed $X$.

\begin{mainresult}[Conditional reduction]\label{thm:reduction}
Assume the following data exist for the kernel $k=2K$ in Appendix~A.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The seventeen column means lie in the refined intervals of Appendix~A. The finite refinement, support and boundary correction of Appendix~B.1 apply, with total loss at most $3\cdot10^{-7}$ in the mean.
\item For the fixed list $(\lambda_i,W_i,V_i,d_i,m_i)_i$ of Appendix~B.1, the model expansion of Appendix~C.4 holds uniformly for even $n$ in the window,
\[
 (W_i*d_i)(n)=S_R(n)\{Xm_i/4+o(X)\}+o(X),\qquad S_R(n)\ge1.
\]
Both squared Fourier norms in Appendix~B.1 are at most $XL^3$ for all sufficiently large $X$.
\item For every such $A$ and each fixed $i$, writing $F_i=\widehat{V_i-d_i}$ and $G_i=\widehat W_i$, we have
\[
 \int_{\mathcal S_A}\min\bigl(|F_i|^2,|G_i|^2\bigr)\,d\alpha\le XL^{-5}.
 \tag{M$_0$}
\]
All thresholds are uniform in $A$.
\end{enumerate}
Then $E(Y)\le B(Y)=O(Y^t)$.
\end{mainresult}

\clearpage
\subsection{Proof of Theorem~\ref{thm:reduction}}
The signed expansion is used twice, once on the physical side and once in the model. Put
\[
  F_X=\sum_i\lambda_i W_i*V_i,\qquad
  M_X=\sum_i\lambda_i W_i*d_i,\qquad
  m_0=\sum_i\lambda_i m_i .
\]
The refined certificate and the correction give
$m_0\ge3927082872460025458/10^{24}>3.9\cdot10^{-6}$.
The physical convolution $H_X$ uses the multiplier $(\log X)^2$ on the two slots $(X/4,X/2]$ and $(X/2,X]$. Both entries exceed $n/5$ for $n\le5X/4$. The correction and $k\le2P\otimes P$ imply
\[
 F_X(n)\le H_X(n)\le 2(\log n)^2R_*(n).
\]
In the model, collect the signed errors \emph{before} multiplying by the common singular factor. Since the list is fixed independently of $X$, for every even $n$ in the window we obtain
\[
 M_X(n)=S_R(n)\{Xm_0/4+o(X)\}+o(X)\ \ge\ Xm_0/8
\]
for large $X$. Indeed, both errors in this expression can be made smaller in absolute value than $Xm_0/16$. This step needs only the lower bound for $S_R(n)$.

For $u,v\ge0$, completing a square gives
\[
 2L^4uv\le L^8\min(u^2,v^2)+u^2+v^2.
\]
Apply this to $|F_i|,|G_i|$ on $\mathcal S_A$ and use (M$_0$) and the two norm bounds. On the complement, use $|\widehat p_A|<L^{-5}$ and Cauchy--Schwarz. Fourier inversion now gives
\begin{align*}
 \left|\sum_{n\in A}(F_X(n)-M_X(n))\right|
 &\le m\sum_i|\lambda_i|\int_{\mathbb T}|\widehat p_A F_i G_i|\\
 &\le mX\left(\frac{3}{2L}+\frac1{L^2}\right)\sum_i|\lambda_i|
   =o(mX).
\end{align*}
If the block contained at least $X^t$ integers counted by $B$, take these as $A$. For each of them $F_X(n)<(5/2)10^{-7}X$, whereas $M_X(n)\ge4\cdot10^{-7}X$. The sum has absolute value at least $(3/2)10^{-7}mX$, contradicting uniformity.

Finally take $Y$ integral and $x=\lfloor4Y/5\rfloor$. The interval $[x+1,Y]$ is contained in the block starting at $x+1$. Thus $B(Y)\le B(x)+Y^t$ for sufficiently large $Y$. Iteration gives a geometric sum with ratio $(4/5)^t<1$. Passing to $\lfloor Y\rfloor$ handles real $Y$.\hfill$\square$

\textbf{Comparison as of 18 December 2026.}
Following Droll's approach, Wang reports $E(Y)\ll Y^{0.12348}(1+\log(2Y))^C$ in Theorem~1.1 of version~1. The endpoint of his fully formalized result is $29/225$. Our exponent is smaller by $0.000675005$ than $0.12348$, subject to the hypotheses above. Li and Liu obtain $E(Y)=O(1)$ under Dirichlet GRH and their additional spectral Hypothesis~S. These assumptions differ from ours.

\section{Where the saving enters}
\label{sec:saving}
The key feature of (M$_0$) is that the cheaper of two squared transforms may be used separately at each point. We describe two places where estimating the terms separately at an earlier stage would lose information.

\subsection{Two frequencies}
For the part with two complementary factors, put
\[
  \xi=\frac{3(a-s)}{76}=\frac{3}{30\,400\,000\,000},\qquad
  y=\frac14+\frac{3s}{38}+\xi,\qquad
  \sigma=\frac{32a}{57},\qquad\lambda_0=a-\sigma .
\]
Partition $A$ into nonempty subsets $A_j$ in intervals of length $X^{1-\sigma}$. The majorant in Appendix~E.5 is
\[
 W_A(\alpha)=\frac{1}{\eta^2 m}\sum_j
       \frac{|\widehat{\mathbf1}_{A_j}(\alpha)|^2}{|A_j|},
       \qquad \eta=L^{-5}.
\]
Its Fourier coefficients $w_f$ are nonnegative, have total mass $\eta^{-2}$ and satisfy $\max_f w_f\ll\eta^{-2}X^{-\lambda_0}$. Hence $\|w\|_2^2\le\|w\|_1\|w\|_\infty$ saves $X^{-\lambda_0}$ over the trivial squared bound. The two exponents in Appendix~E, equation (7), reduce exactly to
\begin{align*}
 2y-\tfrac12+\tfrac7{64}\sigma-\tfrac12\lambda_0&=-2\xi,\\
 y-\tfrac14-(\tfrac14-\tfrac7{64})\sigma&=-\xi.
\end{align*}
Using only $\|w\|_1$ in the first term would give $-2\xi+\lambda_0/2>0$. This is why the estimate in Appendix~D must carry both frequency vectors. With six derivatives, $r=10^{-15}$ and $\epsilon=\xi/1000$, the explicit losses still leave room for $\delta_S=r/2$ in (S). This internal saving does not change $t$.

\textbf{A second finite bound.}
For a fixed determinant $um-vn=d$, two different solutions with $n>0$ differ in their first coordinates by at least $n/\gcd(n,m)$. There are at most $1+\lfloor 2K\gcd(n,m)/n\rfloor$ solutions in $[-K,K]^2$. Thus, if $|b_{u,v}|\le B$ in that square, then
\[
  \left(\sum_d\left|\sum_{um-vn=d} b_{u,v}\right|^2\right)^{1/2}
  \le (2K+1)B\sqrt{1+2K\gcd(n,m)/n}.
\]
This is the combinatorial part of Appendix~E, equation (6). The estimate follows by Cauchy--Schwarz in each fibre and summation over the disjoint fibres.

\subsection{One distinguished prime}
For a rectangle of side lengths $M,N$ with $MN\le X$, the Fejér row in Appendix~B.6 divides the remaining spectrum into two pieces. A high row forces a concentration of differences of $A$ in short arcs. The moving-window estimate bounds the energy of $F_i$ there. On the other piece, the same operator bounds the relevant part of $G_i$ directly. The diagonal is negligible since $s<t$ and $Z/m\ll X^{s-t}$.

The checked variant centers the Fejér weight at $M$. On $M\le u<2M$ we have $1-|u-M|/(2M)\ge1/2$. Moving the square root of the weight into the column family costs a factor at most two in the squared coefficient norm. This avoids taking a supremum over unrelated rectangles.

\section{Scope of the Lean proof}
\label{sec:lean}
The theorems \texttt{LXIX.many\_pairs} and \texttt{LXIX.via\_tight} in
\path{formal/GoldbachLXIX.lean} bound $B$ and $E$, respectively. Both count actual representations using \texttt{Nat.Prime}. Their common assumptions are specified in Section~3.4. They imply the transfer estimates used in Section~1.

\subsection{The finite certificate}
The data embedded in Lean consist of the $84\,226$ contracted rows of the direct grid. Each row has two integer mass endpoints and seventeen signed numerators. The column order and denominators are those of Appendix~A. For a numerator column $z$ define
\[
 M_z=\sum_i(l_i+h_i)z_i,\qquad
 D_z=\sum_i(h_i-l_i)|z_i|.
\]
If $l_i\le Qw_i\le h_i$, then $2QU_0\sum_i w_i z_i/U_0$ lies between $M_z-D_z$ and $M_z+D_z$. The absolute value in $D_z$ matters because several columns have entries of both signs.

The kernel checks the individual row inequalities, both sums for each column, and the seventeen tests against the endpoints in Appendix~A. To keep the checks small, the data are split into consecutive lists. The summary of a concatenation is the componentwise sum of the two integer summaries together with a conjunction of their Boolean tests. The proof of this identity allows the lists to be checked separately. Neither the Python generator nor the Lean parser supplies a proof of an inequality.

The resulting theorem \texttt{uniform\_margin} proves
\[
 \sum_{i,j}w_iw_j\,k(i,j)>6\cdot10^{-7}
 \qquad\text{for every }w\text{ with }l_i\le Qw_i\le h_i.
\]
In fact, \texttt{doubled\_price} gives $634380022202718180/10^{24}$ as a lower bound. After the allowed boundary loss, \texttt{corrected\_price} still gives $m_0\ge334380022202718180/10^{24}$.

For the refined intervals, \texttt{tight\_mean} gives $4227082872460025458/10^{24}$ before the correction. The implication uses only the seventeen bounds. The identification of the geometric masses with the input data and the integration in Appendix~G are external to Lean.

\textbf{Prime atom.}
The first row has $P=1$ and the remaining $84\,225$ rows have $P=0$. On the squarefree support the number of prime divisors is one precisely for a prime. The rule sends singletons to the first row and all other types to a row selected from the tail. Thus the atom is exactly the prime indicator on the support, independently of the labelling within the tail. The choice of those labels still affects every other column.

\clearpage
\subsection{From the geometric data to the spectrum}
The code constructs two extra terms of coefficient $-M$ from a common refinement and the two orientations of the boundary strip. It takes the constant function on the decomposed side of each term. The mass of a product is computed from its two factors. The formal proof establishes agreement away from flagged cells and convergence of the mass of these cells to zero. This uses a finite measure giving no mass to the finitely many scoring walls.

\textbf{Prime sums.}
For each residue $b$ let $\psi(u;j,b)$ sum $\log p$ over $p^m\le u$, $m\ge1$, with $p^m\equiv b\bmod j$. Write $\theta$ for the part with $m=1$. The unconditional comparison is
\[
 0\le\psi(u;j,b)-\theta(u;j,b)\le\sqrt u\log u\qquad (u\ge1).
\]
Each contributing base is at most $\sqrt u$ and accounts for at most $\log u$. The intermediate estimate \texttt{PsiGap} asserts the existence of a uniform $C\ge0$ such that
\[
 |\psi(u;j,b)-\psi(u;j,c)|\le C\sqrt u\,\log^2(ju)
\]
for integers $u\ge2$, $j\ge3$, $j\log u<\sqrt u$ and reduced residues $b,c$. No principal term occurs in this difference. For larger moduli, spacing bounds either $\theta$ sum by $(u/j+1)\log u$. For $j=1,2$ the two reduced classes coincide. The code thus obtains the corresponding $\theta$ inequality for all $j\ge1$ with constant $C+1+1/\log 2$. Abel summation and averaging over the second residue give the estimate used on prime intervals. The code proves this difference estimate by averaging nonprincipal character sums, using orthogonality on the unit group. Establishing the bound for those sums from Dirichlet GRH remains external.

\textbf{The model and the integral.}
With $R=\lfloor X^{1/30}\rfloor$, the formal model proves $|c_j|\le9(1+\log R)^2$ and $S_R(n)\ge1$ for $R\ge2$ and even $n$. Given the profiles, the proof constructs both error sequences and proves the squared-norm bounds. Put $b_X=X/L^6$. The checked estimates from the covers, window bounds and decomposition are
\begin{center}
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
Part of $\mathcal S_A$ & Integrand & Upper bound\\
\midrule
Low-height cover & $|F_i|^2$ & $b_X$\\
Region excluded by model comparison & $|F_i|^2$ & $b_X$\\
Union of high Fejér rows & $|F_i|^2$ & $b_X$\\
All remaining points & $|G_i|^2$ & $28b_X$\\
\bottomrule
\end{tabularx}
\end{center}
The total $31b_X$ suffices for (M$_0$) when $L\ge31$.

\clearpage
\subsection{A finite identity for the two frequencies}
The formal proof uses a further reduction of the S term. With the notation of Appendix~E, let $g,h\ge1$, $(c,h)=1$ and let $I$ be a finite set of pairs $p=(n_p,k_p)$ with $(n_p,h)=1$. For arbitrary complex $B_p$ put
\[
 Z_h(l)=\sum_{p\in I} B_p\,e(-k_p\overline{lcn_p}/h),
 \qquad d_{pq}=k_p n_q-k_q n_p,\qquad R_{pq}=cn_p n_q .
\]
For the packet $W_A(x)=\sum_f w_f e(fx)$ of Section~2, Lean verifies
\begin{align*}
 &\sum_{\substack{0\le l<gh\\(l,h)=1}}
 W_A\bigl(\beta+l/(gh)\bigr)|Z_h(l)|^2\\
 &\quad=g\sum_{g\mid f}w_f e(f\beta)
 \sum_{p,q\in I} B_p\overline{B_q}\,
 S\bigl(f/g,-d_{pq}\overline{R_{pq}}\,;h\bigr).
\end{align*}
Each unit modulo $h$ has $g$ lifts. Summing their phases forces $g\mid f$. Combining the two inverse phases produces the minus sign on $d_{pq}$. Both zero frequencies and zero determinants are retained. The left side dominates the unweighted square sum over any subset of these numerators whose shifted fractions belong to $\mathcal S_A$. This step applies the packet only to a nonnegative square.

\textbf{What remains open in the code.}
For the packet route, \texttt{Localized} requires an upper comparison of a single S term with an integral of such restricted squares and a remainder of at most $X^{1-3r/4}$. It requires the analytic localization and the two Poisson transformations. For a common shift region of measure at most $X^{-1+r+r/8}$, \texttt{Retained.cancellation} requires an upper bound $X^{2+\omega+12r+r/8}$ on the weighted sum of the displayed right sides at each shift. For these parameters $\omega=\texttt{Joint.worst}$ is the largest exponent in the budget of Appendix~E. The bounds for the zero frequency in \texttt{PacketZero} fit this same maximum. Lean multiplies the bounds, adds the remainder and obtains $X^{1-r/2}$ for sufficiently large $X$. The proposed cancellation across moduli in Appendix~E has yet to be formalized. If the retained contribution vanishes, the comparison already requires a power saving for the whole term.

\clearpage
\subsection{The four inputs to the formal transfer}

Fix finitely many walls $\sum_{i\in I}x_i=c$ in eight coordinates, a row rule depending on the factor count and wall signs, and a finite measure $\nu$ on the count and the padded coordinates off these walls. The prime atom is selected separately. In the intended application use the measure of Appendix~A and the rule in Appendix~H. Only cuts with $0<c<1$ are needed. A proper subset of the factors of a squarefree number cannot give a positive rational share $b/c<1$, since $d^c=n^b$ is impossible for a proper divisor $d$ of $n$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \texttt{TightMoments}. The pushforward of $\nu$ by the rule satisfies the seventeen refined intervals of Appendix~A.
\item \texttt{OneVariable}. For each of the twenty exact decomposed weights $W_j$ in Appendix~B.1, with column integral $u_j$ and slot $I_j$, the prefix sums satisfy
\[
 \max_{0\le h\le X}\left|\sum_{k\le h}
      (W_j(k)-u_j\,\mathbf1_{I_j}(k))\right|\ll X/\log X.
\]
\item \texttt{CharacterBound}. For $u\ge2$, $j\ge3$, $j\log u<\sqrt u$ and nonprincipal characters $\chi\bmod j$ one has uniformly
\[
  \left|\sum_{p^b\le u,\,b\ge1}\chi(p^b)\log p\right|
  \ll\sqrt u\,\log^2(ju).
\]
\item \texttt{BoxAnalysis}. For arbitrarily large mesh indices $J$, all twenty terms admit profiles simultaneously. Each profile is the restriction to its slot of $g_X(k/X)$, with $g_X(1)$ differing from the rounded mass by $O(1/\log X)$ and Lipschitz constant $O(1/\log X)$ on $[0,1]$. Each triple of decomposed weight, rounded weight and profile must satisfy \texttt{PacketRoute}. This includes the covers, moving-window estimates, decomposition, L estimate and the two packet estimates described in Section~3.3. Constants may depend on the fixed mesh.
\end{enumerate}

\textbf{Why the mesh can be fixed.}
For each point away from the walls the strip indicator tends to zero as $J\to\infty$. Dominated convergence gives the required budget for every sufficiently large $J$. Intersecting with the unbounded set in (iv) fixes one mesh before $X$ tends to infinity. With all smaller primes fixed, each threshold on normalized logarithms is monotone in the largest prime. The code partitions its range into finitely many intervals and proves the requisite column regularity. Neither the strip budget nor this interval description is an additional hypothesis.

\clearpage
\section{Provenance and sources}
\label{sec:provenance}
\subsection{Human contribution and use of AI}
\textbf{Human contribution.}
Michał Wroński's role in producing this draft was limited to prompting the AI system. He posed the problem, asked for a single quantitative measure of progress, and proposed tracking the growth of $E(Y)$. He asked whether a finite exceptional set would suffice for the conjecture beyond some threshold. This is the elementary equivalence recorded in Section~1. He explicitly allowed conditional work under RH and GRH and asked for an audit, a Lean formalization and an English manuscript. These prompts determined the objective and scope of the investigation. No specific proof lemma is attributed to the human contributor.

\textbf{AI contribution.}
OpenAI's ChatGPT generated the proposed mathematical argument, the calculations, the verification code, the Lean proofs and the text in response to those prompts, drawing on the works cited below. In particular, the signed-kernel construction builds on Wang's work and the accompanying verification software. The present revision was prepared with OpenAI Codex based on GPT-6. The available record does not identify the exact model snapshot used for every earlier stage. No single snapshot is therefore attributed to the whole investigation.

\textbf{Verification status.}
The AI system ran the programs and the Lean compiler. No independent human verification of the full argument is claimed. The result is presented for scrutiny as a conditional theorem. Neither affiliation implies institutional review or endorsement.

\subsection{Reproducing the formal checks}
The separate verification project contains the Lean sources, build log, certificates and executable checks. The build used Lean 4.33.1 and the Mathlib revision pinned in \path{formal/lakefile.toml}. The log prints the final theorem types and their hypotheses. Each of the 356 axiom checks in the 156-module build uses a subset of \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Explicit assumptions are arguments of the theorems and thus do not appear in these axiom lists.

The external checks reconstruct the geometry, test the interval arithmetic and match the data to the embedded rows. Appendix~H supplies all coefficients of the kernel so that its specification does not depend on access to the project. The verification files are separate from the typesetting sources.

\clearpage
\subsection{Reading guide}
Appendix~A defines the certificate. Appendix~B explains how to combine the estimates. Appendix~C treats prime sums and the local model. Appendices~D and E contain the two-frequency estimate and its application. Appendix~F treats products of two groups of labelled factors. Appendix~G describes the geometric checks. Appendix~H gives the grid and the integer scores. Equation numbers and parameter names are local to the individual appendices.

\subsection{Principal references}
\begin{enumerate}[label={[\arabic*]},itemsep=4pt]
\item Y. Wang. \href{https://hexagonmath.org/pdf/2612.00686v1}{\emph{Exact Endpoint Bounds and Uniform Growing-Order Additive Energy for the Binary Goldbach Exceptional Set}}. Preprint 2612.00686v1, especially Theorems 1.1 and 1.2 and Sections 3--5, 7 and 8. The kernel construction here uses the
\href{https://github.com/wangyafu/goldbach-endpoint-29-225/blob/007273247fef2a136d81eb41de5fb57f10d94e2c/certificates/t12/verify.py}{geometric verification code} at revision \texttt{007273247fef}.
\item \href{https://hexagonmath.org/pdf/2611.01394v1}{A. D. Droll. \emph{Goldbach's conjecture holds for all but $O(X^{0.129})$ even numbers up to $X$}. Preprint 2611.01394v1}. See Proposition 2.6(1) for the corresponding prime sum input.
\item E. Assing, V. Blomer and J. Li. \href{https://arxiv.org/abs/2005.13915}{\emph{Uniform Titchmarsh divisor problems}}. Advances in Mathematics 393 (2021), 108076. See (3.2), (3.7) and (3.8) in the preprint.
\item S. Drappeau. \href{https://arxiv.org/pdf/1504.05549v4}{\emph{Sums of Kloosterman sums in arithmetic progressions, and the error term in the dispersion method}}. See Lemma 4.5, (4.13)--(4.19).
\item J. Li and J. Liu. \href{https://hexagonmath.org/2612.01076v1}{\emph{A conditional proof of the Goldbach conjecture}}. Preprint 2612.01076v1.
\item P. Humphries. \href{https://arxiv.org/abs/1609.06740}{\emph{Density Theorems for Exceptional Eigenvalues for Congruence Subgroups}}. See Theorem 2.3.
\item A. Pascadi. \href{https://www.cambridge.org/core/journals/forum-of-mathematics-pi/article/large-sieve-inequalities-for-exceptional-maass-forms-and-the-greatest-prime-factor-of-n21/DC9B30CB4824955671C7B018C473863A}{\emph{Large sieve inequalities for exceptional Maass forms and the greatest prime factor of $n^2+1$}}. See the spectral bounds used in Appendix~D.
\item H. H. Kim. \href{https://doi.org/10.1090/S0894-0347-02-00410-1}{\emph{Functoriality for the exterior square of $\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$}}. Appendix 2 with P. Sarnak supplies the spectral parameter bounds.
\end{enumerate}

\subsection{Priorities for independent review}
The main questions concern the spectral normalizations in Appendix~D, the treatment of determinant fibres and localization in Appendix~E, and the uniformity in the varying arithmetic parameter in Appendix~F. For the geometric part, the exact checks in Appendix~G still rely on external arithmetic programs. They share the input grid with the original certificate.

\appendix
\section{The signed kernel and its certificate}
\label{app:signed-kernel}

In this appendix the parameter of the type space is \(s=0.12280499\).
The space consists of an atom \(\pi=(1)\) of unit mass and the ordered simplex
sections
\[
  s\le x_1\le\cdots\le x_k,\qquad
  \sum_{i=1}^{k}x_i=1,\qquad
  d\mu_s=\frac{dx_1\cdots dx_{k-1}}{x_1\cdots x_k},
  \qquad 2\le k\le8 .
\]
We retain this measure without normalizing its total mass. Write
\[
  P=1_{\{\pi\}},\qquad (U\otimes V)(x,y)=U(x)V(y),\qquad
  \mathcal S G(x,y)=\frac{G(x,y)+G(y,x)}2 .
\]
Appendix~H specifies the underlying grid.
Locally, \(a\) denotes a fixed coefficient of the kernel and \(A\) a function
on the type space.

\subsection{Construction}

The score table in Appendix~H specifies the eight linear combinations
\(D_1,D_2,D_3,D_4,B,C,F,T\) of the underlying columns, in that order.
All coefficients have common denominator \(10^{10}\). Set \(a=601/1000\) and \(z_+=\max(z,0)\), and
define
\[
\begin{aligned}
 R_1&=(D_1-P)_+,& Q_1&=(P-D_1)_+,\\
 R_2&=(P-D_2)_+,& Q_2&=(D_2-P)_+,\\
 R_3&=(R_1-D_3)_+,& Q_3&=(D_3-R_1)_+.
\end{aligned}
\]
Since \(D_1(\pi)=1\), we have \(Q_3\ge cP\) with
\(c=D_3(\pi)=3706491/5000000\). Put
\[
 H=\min(R_1,cR_2),\qquad J=\min(Q_1,Q_2),\qquad
 A=\min\left(R_3,\frac{Q_1+cR_2-H-J}{a}\right).
\]
In particular, \(0\le A\le R_3\) and \(H+J+aA\le Q_1+cR_2\).
The other side of the convolution involves
\[
 v_0=(R_2-D_4)_+,\qquad
 v_1=(R_2-D_4+B-aP)_+,\qquad v_2=(v_0-v_1)_+.
\]
The finite check below tests three inequalities on every row, including
the atom,
\[
 C\ge R_3,\qquad F\ge R_3-A,\qquad T\le P+R_1-H. \tag{1}
\]
The proposed kernel is
\[
\begin{aligned}
 K=\mathcal S\big[ &D_1\otimes P-R_1\otimes D_2-D_3\otimes R_2
       +H\otimes D_2+J\otimes T\\
 &-R_3\otimes D_4+A\otimes B-C\otimes v_1-F\otimes v_2\big].
\end{aligned}\tag{2}
\]

\begin{proof}[Proof that \(K\le P\otimes P\)]
Before symmetrization the first three terms in (2) sum to
\[
 P\otimes P-Q_1\otimes P-R_1\otimes Q_2
       -Q_3\otimes R_2+R_3\otimes R_2.
\]
Combine the last term with the second line of (2). Before subtracting the
products involving \(C\) and \(F\), we obtain
\[
\begin{aligned}
 &R_3\otimes(R_2-D_4)+A\otimes B\\
 &\quad=(R_3-A)\otimes(R_2-D_4)+A\otimes(R_2-D_4+B)\\
 &\quad\le (R_3-A)\otimes(v_1+v_2)+A\otimes(v_1+aP)\\
 &\quad\le C\otimes v_1+F\otimes v_2+aA\otimes P .
\end{aligned}
\]
The calculation imposes no sign condition on \(B\). Also,
\[
 H\otimes D_2\le H\otimes(P+Q_2),\qquad
 J\otimes T\le J\otimes P+J\otimes(R_1-H).
\]
After symmetrization the negative term involving
\((R_1-H)\otimes Q_2\) absorbs \(J\otimes(R_1-H)\), since \(J\le Q_2\).
The bound \(Q_3\ge cP\) likewise permits us to replace the subtracted
\(Q_3\otimes R_2\) by \(cR_2\otimes P\) only after symmetrization.
Consequently
\[
 K\le P\otimes P+\mathcal S\big[(H+J+aA-Q_1-cR_2)\otimes P\big]
 \le P\otimes P .\qedhere
\]
\end{proof}

\subsection{Row inequalities and the mean of the kernel}

Over the \(84\,226\) rows, the respective minimum margins in (1) are
\(581/10^{10}\), \(3/10^{10}\) and \(2/10^{10}\). The integers stored for a
row represent quantities with denominator \(U_0=601\cdot10^{20}\).
Suppose the mass of row \(i\) belongs to \([l_i,h_i]/Q\), with \(Q=10^{26}\).
For a column with numerators \(z_i\), interval arithmetic gives
\[
 \int \frac{z}{U_0}\,d\mu_s\in
 \frac{\sum_i(l_i+h_i)z_i+[-1,1]\sum_i(h_i-l_i)|z_i|}{2U_0Q}.
\]
The mean of a tensor product is the product of the two means.
Symmetrization preserves this integral. The first pair of bounds comes from the original mass certificate, the second from the tighter integration in Appendix~G. Divide all entries by \(10^{12}\).
Every factor in (2) has positive integral. A lower bound for the signed
sum therefore uses the two lower endpoints in a positive term and the two
upper endpoints in a negative term.

\begin{center}
\footnotesize\setlength{\tabcolsep}{6pt}
\renewcommand{\arraystretch}{1.05}
\begin{tabular}{@{}crrrr@{}}
\toprule
&\multicolumn{2}{c}{Original}&\multicolumn{2}{c}{Refined}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Column & Lower & Upper & Lower & Upper\\
\midrule
\(P\)   & 1000000000000 & 1000000000000 & 1000000000000 & 1000000000000\\
\(D_1\) & 1719569413493 & 1719570551521 & 1719569905347 & 1719570059667\\
\(D_2\) & 1739554988456 & 1739556021687 & 1739555432561 & 1739555577582\\
\(D_3\) & 1737596168090 & 1737597317900 & 1737596664787 & 1737596821204\\
\(D_4\) & 420322322152 & 420322990440 & 420322600842 & 420322711750\\
\(B\)   & 327998798557 & 327999920253 & 327999259863 & 327999458948\\
\(C\)   & 78661210935 & 78661293514 & 78661242508 & 78661261941\\
\(F\)   & 17251132628 & 17251153179 & 17251140532 & 17251145275\\
\(T\)   & 1717840241848 & 1717841380814 & 1717840734076 & 1717840888587\\
\addlinespace[3pt]
\(R_1\) & 859300602947 & 859301515884 & 859301004781 & 859301114050\\
\(R_2\) & 128490985634 & 128491203777 & 128491072648 & 128491116763\\
\(R_3\) & 7994848117 & 7994861971 & 7994853191 & 7994856896\\
\(J\)   & 5240143 & 5240148 & 5240145 & 5240147\\
\(H\)   & 11605901 & 11605913 & 11605905 & 11605909\\
\(A\)   & 6099592456 & 6099604659 & 6099596914 & 6099600202\\
\(v_1\) & 874278098 & 874279840 & 874278727 & 874279211\\
\(v_2\) & 5834519457 & 5834532355 & 5834524203 & 5834527609\\
\bottomrule
\end{tabular}
\end{center}

For the original intervals we combine the two terms in $\overline D_2$ as $-(\overline R_1-\overline H)\overline D_2$. This gives the first lower bound below. For the refined intervals we use separate products throughout. The checked conclusions are
\[
  \iint K\,d\mu_s\,d\mu_s\ge
  \begin{cases}
  317190011101359090/10^{24} & \text{original intervals},\\
  2113541436230012729/10^{24} & \text{refined intervals}.
  \end{cases}
\]
The two bounds are proved in \texttt{price\_factored} and \texttt{tight\_price}, respectively. The transfer uses $k=2K$.

\section{From column estimates to the local bound}

\subsection{Choice of data}

We use the parameters
\[
\begin{gathered}
 s=0.12280499,\qquad a=0.1228049925,\qquad t=0.122804995,\\
 L=1+\log(2X),\qquad \ell=\log X,\qquad
 Z=\lceil(2X)^s\rceil,\qquad R=\lfloor X^{1/30}\rfloor .
\end{gathered}
\]
We refer to the estimates in Appendices C, D, E and F as P, K, S and L,
respectively. The label L refers to the result for two groups of factors.
All integrals on the circle use Haar measure of total mass one.
Choose a measurable rational approximation
\[
 \alpha=l/q+\beta,\qquad (q,l)=1,\qquad q\le\sqrt X,\qquad
 q|\beta|\le X^{-1/2},
 \qquad B=q(1+X|\beta|).
\]
One may take the first admissible approximation in a fixed ordering.
Existence follows by applying the pigeonhole principle to
$\lfloor\sqrt X\rfloor+1$ points on the circle.

Throughout this appendix, $A$ is an arbitrary set of even integers in
$[X,5X/4]$. Write
\[
 m=|A|\ge X^t,\qquad p=\mathbf 1_A/m,\qquad
 \eta=L^{-5},\qquad \mathcal S=\{\alpha:|\widehat p(\alpha)|\ge\eta\}.
\]
The integral estimates make no assumption that the members of $A$ are
exceptions.

Consider the kernel $k=2K$ of Appendix~A at the parameter $s$.
In each of the intervals $I_1=(X/4,X/2]$ and $I_2=(X/2,X]$, take as
support the squarefree integers with no prime factor less than $Z$.
Assign each such integer the type determined by its signature. Off this
support, the type may be arbitrary. In \texttt{Realization} use the
multiplier $\ell^2$ on the product of these supports in the order
$I_1,I_2$, and zero elsewhere. The atomic type on the support then
corresponds to a prime. Each pair is counted only in the indicated order.
For the finitely many small values of $X$, we may set the multiplier to
zero and extend the data arbitrarily, since the estimates concern
sufficiently large $X$.

First split $k=2K$ into the nine products of Appendix~A, (2), and
their nine transposes. In the order of (2) the decomposed factors are
$D_1,D_2,D_3,D_2,T,D_4,B,C,F$, in each case with the same choice
after transposition. Apply the rectangular approximation of Appendix~C,
\S3 to the free factor of each product. The grid acts on the shares
$x_i$ on the limiting section and on $\log p_i/\ell$ for the physical
weights. Set the free factor to zero on flagged cells and use its
rounded value elsewhere.

Add the two correction terms $-M(H_J\otimes 1+1\otimes H_J)$, taking
the constant $1$ as the decomposed factor in each. The same $M$ works
for every mesh since the original scores take only finitely many
values. A grid of spacing $h_J=1/(J+1)$ incurs a total loss of
$O(1/(J+1))$ in the integral of $k$. Fix $J$ sufficiently large that
this loss is at most $3/10^7$.

These twenty ordered tensors form the list used in the transfer.
For the estimates below, expand each decomposed factor by linearity
in the underlying columns only after fixing this list. The expansion
acts on the sum defining $\widehat W$. We keep $V$ and its model
fixed throughout this expansion. Where necessary, interchange the
arguments of the convolution. Each tensor has the following data.
\begin{itemize}
\item $W$ is $\ell$ times the chosen decomposed factor on one of the
two supports.
\item $V$ is $\ell$ times a rectangular function on the free side, on
the other support.
\item $d=\rho g$ is the model for the free side from Appendix C,
\S\S3--4. When $d$ is a numerical index on a set or in $F_d$, it
denotes a modulus.
\item The coefficient $\lambda_i$ is the sign in (2) of Appendix~A
for an ordinary tensor and $-M$ for a correction. The model mass $m_i$ is
the product of the integrals of the two functions over types before
multiplication by $\ell$.
\end{itemize}

For all sufficiently large $X$ we have the pointwise inequality
\[
 \sum_i\lambda_i (W_i*V_i)(n)\le H_X(n),
\]
where $H_X$ is the score obtained by convolution with the original
kernel $k$ and the multiplier specified above. The inequality follows
from correcting the entire kernel before expanding it linearly.
Under the tighter seventeen moment bounds of \texttt{TightBox},
\texttt{tight\_mean} and the boundary estimate give
\[
 m_0=\sum_i\lambda_i m_i
 \ge \iint k-\frac{3}{10^7}
 \ge \frac{4227082872460025458}{10^{24}}-\frac{3}{10^7}
 = \frac{3927082872460025458}{10^{24}} .
\]
The original \texttt{BoxDirect} bounds alone give the weaker
$m_0\ge334380022202718180/10^{24}>3/10^7$, which suffices for the bound on $E(Y)$.
For each tensor separately write $F=\widehat{V-d}$ and $G=\widehat W$,
taking the positive sign in the Fourier exponent. Since $V,W\ll L$ on
their supports, $\rho\ll1$ and
$\sum_{n\le X}|g(n)|^2\ll XL+R^2L^4$, we have
\[
 \int |G|^2+\int|F|^2\ll XL^2 .
\]
Thus for large $X$ each squared norm is at most $XL^3$. By Parseval,
these are precisely the two \texttt{Squares} hypotheses.

\subsection{A sufficient inequality}

For each fixed tensor, the proposed argument uses the estimates in the
other appendices to obtain
\begin{equation}
 \int_{\mathcal S}\min(|F|^2,|G|^2)\,d\alpha=o(XL^{-5}) .
 \tag{M}
\end{equation}
This allows us to estimate just one factor on each region of frequency
space. For $a_1,b_1\ge0$ we have
\[
 2L^4a_1b_1\le L^8\min(a_1^2,b_1^2)+a_1^2+b_1^2 .
\]
Indeed, expand the square of
$L^4\min(a_1,b_1)-\max(a_1,b_1)$. Using the bound $XL^{-5}$ in (M)
gives
\begin{equation}
 \int_{\mathcal S}|FG|\le \frac{3X}{2L},\qquad
 \eta\int |FG|\le\frac{X}{L^2}.
 \tag{1}
\end{equation}
The constant in the first inequality could be improved. What matters
here is that both right-hand sides are $o(X)$.

\subsection{Arcs of small height and small values of \texorpdfstring{\(F\)}{F}}

Appendix C, \S6 gives $\int_{B<X^{1/60}}|F|^2\ll X^{1-\kappa}$ for
some $\kappa>0$. On $\mathcal S'=\mathcal S\cap\{B\ge X^{1/60}\}$,
the argument of Appendix E, equation (4), gives
\[
 |\mathcal S'|\le\eta^{-2}/m,\qquad
 \int_{\mathcal S'}(X/B)^2
 \ll\eta^{-2}X^{1+o(1)}(m^{-1}+X^{-1/60}) .
\]
In the second estimate, the decomposition into layers starts at
$X^{1/60}$ in place of $X^{1/120}$. For $1\le d\le X$ put
\[
 F_d=\widehat{V-\rho u_d},\qquad
 u_d(n)=\frac{d}{\varphi(d)}\mathbf 1_{(d,n)=1}.
\]
Appendix C gives $|F-F_d|\le C_X X/B$ simultaneously for all these
moduli, with a common $C_X=X^{o(1)}$. We may take the supremum of the
relevant ratios together with $1$. The part of $\mathcal S'$ where
$|F|\le2C_X X/B$ therefore contributes $O(X^{1-\kappa'})$ to (M) for
some $\kappa'>0$. On the remaining set $\mathcal U$ we have
\begin{equation}
 |F|\le2|F_d|\qquad(1\le d\le X).
 \tag{2}
\end{equation}

\subsection{Expansion of the column \texorpdfstring{\(W\)}{W}}

After assigning a labelled prime to each marked slot, every column has
one or two nonempty complementary factors $v_i$ subject to
\[
 \Phi_Z(v_i)=\mathbf 1_{\{P^-(v_i)\ge Z\}},\qquad v_i\ge Z,
\]
where the factor $\Phi_Z(v_i)$ is required to equal one. This includes
the constant column, with one complement and an empty list of marked
primes. Dropping squarefreeness before proceeding changes the sum only
on the $O(X/Z)$ integers divisible by some $p^2$ with $p\ge Z$. All
multiplicities are $X^{o(1)}$ by the fixed degree and the divisor bound.
The squared norm of the error is $O(X^{1-s+o(1)})$.

Fix $z=L^{D_0}$ for a sufficiently large constant $D_0$. Then $z<Z$
for all sufficiently large $X$. Retain the condition $v_i\ge Z$
throughout and use
\[
 \Phi_Z(v)=\Phi_z(v)-
 \sum_{\substack{p'\mid v\\ z\le p'<Z\\ p'\ \mathrm{prime}}}\Phi_{p'}(v/p').
\]
Only the least prime divisor can contribute to the sum, provided it
lies in the indicated interval, even if it occurs with multiplicity.
For two complements use $ab-a'b'=(a-a')b+a'(b-b')$. This gives one
part with all factors $\Phi_z$ and at most two parts with a
distinguished prime $p'$. In the latter parts leave the remaining
indicators unexpanded.

In the first part, expand $\Phi_z$ by M\"obius inversion and truncate
each divisor $q_i$ at $X^{r_0}$ for fixed $r_0>0$. Let $Q(n)$ count
the omitted squarefree divisors of $n$ all of whose prime factors are
less than $z$. For each fixed integer $j\ge1$ and $B_1>0$,
\[
 \begin{aligned}
 \sum_{n\le X}Q(n)^j
 &\le X^{1-r_0/\log z}
 \prod_{p'<z}\bigl(1+(2^j-1)(p')^{-1+1/\log z}\bigr)\\
 &\ll_{D_0,r_0,j,B_1} XL^{-B_1}.
 \end{aligned}
\]
The least common multiple of a tuple exceeds $X^{r_0}$. Each prime
dividing it may occur in any of $2^j-1$ nonempty subsets of the slots.
Raising the least common multiple to the power $1/\log z$ gives the
product above, and we use $\sum_{p'<z}1/p'\ll\log\log z$. At $n$ the
error has absolute value $O(L^C\tau(n)^C Q(n))$, since any omitted
divisor also divides $n$. Cauchy--Schwarz and
$\tau(n)^j\le\tau_{2^j}(n)$ give an arbitrary logarithmic saving for
the squared norm. The moment orders depend only on the number of labels.

\subsection{The part without a distinguished prime}

Write $T_0$ for the transform of this part after truncation. We seek
$\int_{\mathcal S'}|T_0|^2\ll X^{1-\kappa_0}$ for some $\kappa_0>0$.

\paragraph{Type I and the constant column.}
After adjoining $q_1$ to the product of the marked primes, the multiplier
has length at most $O(X^{h_s+r_0})$, where $h_s=(1+s)/2$. For a fixed
choice of the marked primes, the variable left after extracting $q_1$
ranges over an interval or a union of a fixed finite number of intervals.
The multiplicities are $X^{o(1)}$. The geometric sum estimate in
Appendix E, \S3, together with \S3 above, gives
\[
 \int_{\mathcal S'}|T_0|^2\ll
 X^{o(1)}\eta^{-2}
 \left(X^{1+s+2r_0-t}+X^{1-t}+X^{1-1/60}\right).
\]
Choose $2r_0<t-s$.

\paragraph{Two complements.}
Apply Appendix E with $a$ as in \S1 and
\[
 \begin{gathered}
 y_s=\tfrac14+\tfrac{3s}{38},\qquad
 \xi=\tfrac{3(a-s)}{76}=\tfrac{3}{30400000000},\\
 y=y_s+\xi,\qquad \delta_S=5\cdot10^{-16}.
 \end{gathered}
\]
Freeze the product and share thresholds on strips of width
$X^{-\gamma}$ in $\log(n/X)$. A boundary of slope $0<b<1$ changes the
values only at multiples $n$ of a proper divisor $d$ satisfying
$|\log d-b\log n|\ll X^{-\gamma}$. Their number is
$O(X^{1-\gamma}+X^b)$, by summing $O(1+X^{1-\gamma}/d)$ over
$d\asymp X^b$. There are finitely many boundaries. Choose
$\gamma<1-b$ for each of them. Account for this cost before splitting
according to the $q_i$, with multiplicity $X^{o(1)}$ per integer.
A threshold of $0$ or $1$ on a proper subsum gives a constant condition
throughout the range. There is no need to compare the sizes of the two
complements. For unordered labels we count both orders with a symmetric
condition on the indices and divide by two.

After freezing the thresholds and subdividing dyadically, there remain
two intervals for the complements after removal of the divisors, an
output interval and a weight on the short product of $q_1q_2$ with one
or two primes. Estimate (S) applies since $a<t$, $B\ge X^{1/60}$ and
$y_s+2r_0<y$. The square of the number of sums is
$X^{4r_0+2\gamma+o(1)}$. It suffices to take
$r_0,\gamma<\delta_S/32$.

\paragraph{LM-3.}
For each label use the ordered split of Appendix~F.6. Its second
group satisfies $v>a$ throughout the restricted box. Keep the
absolute cutoff $p\ge Z$ on all marked primes during smoothing,
so every prime in that group is at least $Y^{3/25}$ at the rescaled
level $Y=\lceil X/q\rceil$. Appendix F, \S6 justifies the simultaneous choice of a compact
region with a positive margin when $a>s$ and of positive parameters
$\rho,\delta,\omega$. With these parameters fixed, decrease $r_0$ so
as to satisfy the conditions of that section. The complementary factor
automatically satisfies $v_{\mathrm{comp}}\ge Z$. Indeed, adding
$3/8$ times the inequality $2u+v<1$ to $1/8$ times the inequality
$2u+5v<2$ gives $u+v<5/8<0.7$. Thus the complement has size at least
$X^{0.3-o(1)}$. Smooth the relative thresholds and the output interval
on the logarithmic scale $X^{-\gamma}$ before summing over $q=q_1$.
The boundary errors are handled as in the case of two complements.
The endpoints of the output interval affect $O(1+X^{1-\gamma})$
integers.

At scale $Y$, divide the primes into dyadic blocks.
Keep only combinations of blocks meeting the support of the smoothed
weights. In exponent coordinates, the scale of each group is within
$O(r_0+1/\log X)$ of the admissible region, owing to the change of
scale and the dyadic endpoints. The group coefficients are bounded
since each product has only a bounded number of labellings at fixed
degree. Both group products are odd. Any further division of a group
product range into dyadic intervals gives only a bounded number of
pieces on the blocks already fixed.

Separate the smooth thresholds by Fourier inversion in the logarithms
of the marked primes and the output variable. After localization to an
interval of length $O(L)$, the derivative of order $j\ge1$ of each
threshold has $L^1$ norm $O_j(X^{(j-1)\gamma})$. For frequencies up to
$X^{2\gamma}$, a single integration by parts and the trivial bound near
zero give an $L^1$ cost $O(L)$ for the transform. Above this cutoff,
repeated integration by parts gives a cost $O_B(X^{-B})$ for each fixed
$B>0$. Write the logarithm of the remaining complement as the logarithm
of the output minus the sum of the logarithms of the marked primes.
Absorb the output phase into $\psi$ in (L), inserting a smooth cutoff
supported on a fixed compact subinterval of $(0,\infty)$ and equal to
one throughout the range in question. Its derivatives are admissible
when $2\gamma<(1-r_0)\omega$. Absorb the remaining phases into the
group coefficients. The additive frequency in (L) is $q\alpha$.
Passing to residue classes modulo $q$ and using the summed bound of
Appendix F, \S6 gives $X^{1-\delta+3r_0+o(1)}$. Choose $3r_0<\delta$.

First fix $s,a,t$ and the internal parameters of S and L. Then choose
$r_0>0$ and finally $\gamma>0$. All the upper bounds involved in these
choices are strictly positive. This gives the required bound for $T_0$
under the stated estimates.

\subsection{The parts with a distinguished prime}

Dyadic subdivision gives rectangles
\[
 M\le u<2M,\qquad N\le n<2N,\qquad MN\le X,\qquad z/2<N<Z,
\]
where $n=p'$ is prime and $u$ is the product of the remaining factors.
For fixed $u$ and a fixed allocation of labels, the conditions on $n$
are interval conditions. They must include $n\le P^-(v/n)$ for the
complement $v$ under consideration, with $P^-(1)=\infty$. This allows
repeated occurrences of the least prime. Each logarithmic condition is
linear in $\log n$ once the remaining factors are fixed. Expand the
interval indicator in a discrete Fourier series modulo $2N+1$.
The geometric sum gives the bound $2/(1+\min(j,2N+1-j))$ for the
absolute values of the coefficients. The resulting sums have the form
\[
 \begin{gathered}
 \sum_j c_j T_j(\alpha),\qquad
 T_j(\alpha)=\sum_{M\le u<2M}\sum_{n\in P_N}
 a_j(u)b_j(n)e(un\alpha),\\
 P_N=[N,2N)\cap[z,Z)\cap\mathbb P.
 \end{gathered}
\]
Choose a constant $C\ge2$ large enough that
\[
 \sum_j|c_j|\le L^C,\qquad
 \|a_j\|_2\le\sqrt M L^C,\qquad
 \|b_j\|_\infty\le L^C,
\]
the number of rectangles is at most $L^C$, and the squared norms of
$F,G$ and the bound (D) of Appendix C are at most $XL^C$, with the
appropriate parenthetical factor in (D). Once the common majorant $c_j$
has been extracted, $a_j(u)$ is a sum over factorizations of $u$ with
bounded weights. The number of factorizations is bounded by a fixed
power of $\tau(u)$, so the divisor moments give the required norm.
The constant $C$ is independent of $D_0$.

For the Fej\'er kernel $K_{2M}$ with coefficients
$(1-|j|/(2M))_+$ put
\[
 \mathcal R_{M,N}(\alpha)=\int |\widehat p(\beta)|^2
 \sum_{N\le n<2N}\sum_{n'\in P_N}
 K_{2M}(n\alpha-n'\beta)\,d\beta .
\]
For every measurable $E\subseteq\mathcal U$,
\begin{equation}
 \int_E |T_j|^2\le
 4\eta^{-2}\|a_j\|_2^2\|b_j\|_\infty^2
 \sup_E\mathcal R_{M,N}.
 \tag{2a}
\end{equation}
Indeed, pair with a function of unit $L^2(E)$ norm and apply
Cauchy--Schwarz in $u$. Extend the sum of squares to all integers $u$
using the majorant
$4(1-|u-\lfloor3M/2\rfloor|/(2M))_+$. Expansion gives the Fej\'er
kernel multiplied by a phase of modulus one arising from the shift.
After taking absolute values, the kernel with both indices in $P_N$
is symmetric and nonnegative. By $2|xy|\le |x|^2+|y|^2$, the supremum
of the row integral suffices. Only at this point do we enlarge the outer
index set to all $N\le n<2N$ and use
$\mathbf 1_E(\beta)\le\eta^{-2}|\widehat p(\beta)|^2$.

Choose $A_0=20C+20$, $D_0=40C+60$ and $\nu=\eta^2 L^{-A_0}$.
For $\rho_p(h)=\sum_u p(u)p(u+h)$ we have
$\sum_h\rho_p(h)=1$ and $\rho_p(0)=1/m$. Expanding the kernel and
integrating in $\beta$ gives a zero mode in $\mathcal R_{M,N}$ of size
\[
 N|P_N|/m\le NZ/m\le \nu N/4
\]
for large $X$, since $s<t$. Hence, with
$D_N(x)=\sum_{N\le n<2N}e(nx)$, we obtain
\begin{equation}
 \tfrac34\nu N\mathbf 1_{\{\mathcal R_{M,N}\ge\nu N\}}
 \le\sum_{h\ne0}\rho_p(h)
 \sum_{\substack{n'\in P_N\\ n'\mid h}}|D_N(h\alpha/n')| .
 \tag{3}
\end{equation}
Indeed, a nonzero kernel index $j$ forces $h=jn'$ up to sign, and its
coefficient has modulus at most one.

Write $d=|h|/n'\le X/N$. By (2) and estimate (D) of Appendix C,
\begin{equation}
 \int_{\mathcal U}|F|^2|D_N(d\alpha)|\ll
 XL^C\bigl(\log(2N)+Nd/X+NX^{-s}\bigr) .
 \tag{4}
\end{equation}
Use the bound $N$ in the first band $\|d\alpha\|\le1/N$, then
$O(N/2^j)$ in the bands with upper endpoint $2^j/N$, stopping at $1/2$.
All the widths are at least $d/X$. The terms involving $X^{-s}$ sum
geometrically. On the support of the differences, $|h|\le X/4$, each
nonzero $h$ has $O(L)$ distinct prime divisors. Multiply (3) by $|F|^2$
and integrate over $\mathcal U$. Dividing by $\nu N$ and summing over
the rectangles gives, for the union $\mathcal B\subset\mathcal U$ of
the sets on which a row is high,
\[
 \int_{\mathcal B}|F|^2\ll
 XL^{2C+2}\nu^{-1}(2L^{-D_0}+X^{-s})
 =o(XL^{-5}).
\]
The implicit constants are harmless since
$2C+2+10+A_0-D_0=-18C-28$.

On $\mathcal U\setminus\mathcal B$, inequality (2a) gives
$\|T_j\|_2\le2\sqrt X L^{2C-A_0/2}$, where the norm is restricted to
this set. Summing with $\sum_j|c_j|\le L^C$ over at most $L^C$
rectangles gives $O(\sqrt X L^{4C-A_0/2})$. Including $T_0$ and the
errors of \S4, we obtain
\[
 \int_{\mathcal U\setminus\mathcal B}|G|^2=o(XL^{-5}),
 \qquad 8C-A_0=-12C-20 .
\]
Use $|F|^2$ on the arcs of small height, on the region of small $|F|$ and on
$\mathcal B$. Use $|G|^2$ on the remainder of $\mathcal S$. This yields
(M) in the stated range, conditional on the estimates invoked above.
The set $\mathcal B$ may depend on the tensor and on $A$. All the
bounds are uniform in $A$.

\subsection{Deduction of the local bound}

Put $F_X=\sum_i\lambda_i W_i*V_i$ and $M_X=\sum_i\lambda_i W_i*d_i$.
Equation (1), Fourier inversion and $|\widehat{\mathbf 1_A}|\le m$ give
\[
 \begin{aligned}
 \left|\sum_{n\in A}\bigl(F_X(n)-M_X(n)\bigr)\right|
 &\le mX\sum_i|\lambda_i|
 \left(\frac{3}{2L}+\frac1{L^2}\right)\\
 &<\frac{m_0}{8}mX
 \end{aligned}
\]
for large $X$, since the number of terms and their weights are fixed.
By Appendix C, \S4,
\[
 M_X(n)=S_R(n)\left(\frac X4m_0+o(X)\right)+o(X)
 \ge \frac{m_0 X}{8}.
\]
First perform the weighted summation inside the parentheses. For large
$X$ each of the two error terms has absolute value at most $m_0X/16$,
and we use only $S_R(n)\ge1$.

If there were at least $X^t$ exceptions in $[X,5X/4]$, we could take
$A$ to be the set of these exceptions. In every pair with positive
multiplier, at least one type would be composite. The sign of $k$ would
then give $F_X(n)\le H_X(n)\le0$, contradicting the preceding two bounds.
Thus the proposed argument gives fewer than $X^t$ exceptions in this
interval. For $x=\lfloor4Y/5\rfloor$, the interval from $x+1$ to $Y$
lies in the block beginning at $x+1$. Iterating the recurrence
$E(Y)\le E(x)+Y^t$ above a fixed threshold and summing a geometric
series gives $E(Y)\ll Y^t$.

Keeping the $o(mX)$ estimate in the first display of this section
and using the refined value of $m_0$ gives the stronger assertion for
$B(Y)$ by Section~1.2. The Lean proof uses (M$_0$) with right-hand
side $XL^{-5}$. Section~3.4 lists the analytic hypotheses still
needed for this route.

\section{Prime sums and moving windows}

We take
\[
  s=0.12280499,\qquad t=0.122804995,\qquad t-s=5\cdot10^{-9}.
\]
The estimates here require only \(1/15<s<1/8\), with the further
restriction \(s>1/9\) when we bound the degree by eight. Throughout
this appendix we assume the generalized Riemann hypothesis for
Dirichlet \(L\)-functions, including the Riemann hypothesis for
\(\zeta\). We make no assumption on the number of exceptions.

We give analytic proofs of the twisted prime sum estimate~(P), its
analogue for an integer variable, and the steps leading to
(A)--(E) used in Appendix~B. We take the admissibility of the columns,
the sign condition on the kernel and the positivity of its mean as
inputs. The large-spectrum estimates S and L are treated separately
in Appendices~E and~F. For the corresponding statements and notation,
see \href{https://hexagonmath.org/pdf/2612.00686v1}{Wang, version~1,
p.~10, (2.2)--(2.3) and \S5.3}, and
\href{https://hexagonmath.org/pdf/2611.01394v1}{Droll, version~1,
Proposition~2.6(1)}. We prove the window estimates directly for the
weights used here.

\subsection{Prime sums with an arbitrary twist}

Let \(U\ge2\), let \(J\subset[1,U]\) be an interval, and let
\(\chi\) be a Dirichlet character modulo \(q\ge1\). For \(\tau\in\mathbb R\)
put
\[
  \delta=\mathbf 1_{\{\chi\ \mathrm{principal}\}},\qquad
  \mathcal L=1+\log\!\bigl(qU(2+|\tau|)\bigr).
\]
Then, with \(\Lambda\) the von Mangoldt function,
\begin{equation}
 \sum_{n\in J}\Lambda(n)\chi(n)n^{-i\tau}
   =\delta\int_J u^{-i\tau}\,du+O\!\left(\sqrt U\,\mathcal L^2\right).
 \tag{P}
\end{equation}
To retain uniformity in \(\tau\), we integrate Perron's formula once
before shifting the contour.

\paragraph{A local estimate for the logarithmic derivative.}
The function
\[
 A(z)=\left(\frac{z-1}{z+1}\right)^\delta L(z,\chi)
\]
is holomorphic in \(\Re z>0\). Indeed, periodicity gives
\[
 \sum_{n\le x}\chi(n)=\delta\frac{\varphi(q)}{q}x+E(x),
 \qquad |E(x)|\le 2q,
\]
and partial summation yields the continuation
\[
 L(z,\chi)=\delta\frac{\varphi(q)}{q}\frac{z}{z-1}
       + z\int_1^\infty E(x)x^{-1-z}\,dx .
\]
For \(z_0=2+iv\) we have \(|A(z)|\ll q(3+|v|)\) throughout the disc
\(|z-z_0|\le1.99\), while the Euler product gives \(|A(z_0)|\gg1\).
Jensen's formula at a radius between \(1.97\) and \(1.99\) bounds
the number of zeros in \(|z-z_0|\le1.93\), counted with multiplicity,
by \(O(\log(q(3+|v|)))\). The extra Euler factors that occur on
passing from a primitive character to an induced one have their zeros
on \(\Re z=0\). Hence GRH places every zero of \(A\) in the open
right half-plane on the line \(\rho=1/2+i\gamma\). In particular,
the same counting bound holds for \(|\gamma-v|\le1/2\).

Choose \(1.90<r<1.92\) so that the circle of radius \(r\) about
\(z_0\) contains no zeros. Divide \(A(z_0+w)\) by the product, with
multiplicities, of the factors
\[
  \frac{r(w-a)}{r^2-\overline a w},
  \qquad a=\rho-z_0,\qquad |a|<r .
\]
The quotient \(H\) is zero-free in the disc, has modulus
\(|A(z_0+w)|\) on the boundary and satisfies \(|H(0)|\gg1\).
Apply the Borel--Carathéodory theorem to \(\log H-\log H(0)\)
on the disc of radius \(1.85\), then apply Cauchy's estimate on the
disc of radius \(1.80\). We obtain
\[
  H'/H\ll\log(q(3+|v|)).
\]
In the latter disc the logarithmic derivative of each factor is
\(1/(w-a)+O(1)\). We conclude, away from the poles, that
\[
 -\frac{L'}{L}(z,\chi)=\frac{\delta}{z-1}
   -\sum_{|\rho-z_0|<r}\frac{1}{z-\rho}
   +O\!\left(\log(q(3+|v|))\right).
\]
On \(\Re z=1/4\) this gives \(O(\log(q(3+|\Im z|)))\).
For each sufficiently large \(M>2+|\tau|\), we can choose
\(T\in[M,M+1]\) so that the logarithmic derivative is
\[
 \ll\log^2\!\bigl(q(3+M+|\tau|)\bigr)
 \quad\text{on both segments}\quad
 z=\sigma+i(\tau\pm T),\quad 1/4\le\sigma\le2 .
\]
Indeed, consider the zero ordinates within distance three of either
interval of heights swept out as \(T\) varies. Their number is
\(O(\log(q(3+M+|\tau|)))\). Excluding a neighbourhood of each
ordinate of radius a sufficiently small constant times the reciprocal
of this logarithm leaves an admissible \(T\).

\paragraph{The contour shift.}
Put \(K_y(w)=y^{w+1}/(w(w+1))\).
The Mellin inversion formula for \((1-v)_+\) follows by taking
residues at \(0\) and \(-1\). Thus
\[
 \begin{aligned}
 M(y)&=\sum_{n\le y}(y-n)\Lambda(n)\chi(n)n^{-i\tau}\\
     &=\frac{1}{2\pi i}\int_{(2)}
       -\frac{L'}{L}(w+i\tau,\chi)K_y(w)\,dw .
 \end{aligned}
\]
The horizontal integrals tend to zero along the heights just chosen.
Shifting to \(\Re w=1/4\) adds the residue terms
\[
 \delta K_y(1-i\tau)-\sum_\rho K_y(\rho-i\tau)
\]
to the integral on the new line. The series converges absolutely by
the local zero count. The shift does not cross \(w=0\).

For \(1\le x\le U\), the difference \(M(x+1)-M(x)\) gives the
partial sum up to \(x\) with an error \(O(\log(2x))\).
For \(w=\sigma+ib\), \(1/4\le\sigma\le1\), we have
\[
 \begin{aligned}
 |\Delta K_x(w)|
 &=|K_{x+1}(w)-K_x(w)|
   =\left|\int_x^{x+1}\frac{y^w}{w}\,dy\right|\\
 &\ll x^\sigma\min\left\{\frac{1}{1+|b|},
                         \frac{x}{(1+|b|)^2}\right\}.
 \end{aligned}
\]
The second bound follows by estimating the two endpoint values of
\(K\) separately. At \(w=1-i\tau\), the derivative of \(y^w/w\)
has modulus one. Hence
\[
 \Delta K_x(1-i\tau)=\int_1^x u^{-i\tau}\,du+O(1).
\]
For \(|b|\le x\) sum the first bound over unit intervals. After
removing \(x^\sigma\), this costs \(O(\mathcal L\log(2x))\).
For \(2^jx<|b|\le2^{j+1}x\), \(j\ge0\), the second bound costs
\(O(2^{-j}(\mathcal L+j))\) on each dyadic range. These estimates
apply both to the zeros with \(b=\gamma-\tau\) and to the integral
on \(\Re w=1/4\), using the bound for the logarithmic derivative
on that line. The total error is
\[
 O\!\left((\sqrt x+x^{1/4})\mathcal L^2\right).
\]
Subtracting two partial sums proves (P) for any convention at the
endpoints of \(J\).

Removing prime powers of exponent at least two costs
\(O(\sqrt U\log^2(2U))\), by summing over exponents up to
\(\log_2 U\). Partial summation with \(1/\log u\) on \([2,U]\)
then gives the corresponding estimate for primes, with density
\(du/\log u\) and the same order of error.

One consequence is the Chebyshev estimate used in the formal
argument. For integers \(t_0\ge2\), \(j\ge1\) and \((b,j)=1\),
take \(\tau=0\) in (P) and average the character sums with weights
\(\overline{\chi(b)}/\varphi(j)\). Only the principal character
contributes a main term. The absolute weights sum to one, so that
removing higher prime powers gives
\[
 \left|\sum_{\substack{p\le t_0\\p\equiv b\pmod j}}\log p
          -\frac{t_0}{\varphi(j)}\right|
 \ll \sqrt{t_0}\,\log^2(jt_0).
\]
The implied constant is absolute. This gives \texttt{ThetaBound}.
For the final formal transfer one can instead take \(J=[1,t_0]\)
and \(\tau=0\) in (P) for each nonprincipal character. Its main term
vanishes, giving \texttt{CharacterBound} directly. Lean deduces
\texttt{PsiGap} by character orthogonality.
The analytic derivation from GRH remains external to Lean.

\subsection{The estimate for an integer variable}

We next prove the analogue of Wang's (2.3). For an integer \(v_0\ge1\),
either \(\lambda(u)=1\) or \(\lambda(u)=\log u\), and any \(\nu>0\),
GRH gives
\[
 \begin{aligned}
 \sum_{\substack{n\in J\\(n,v_0)=1}}\lambda(n)\chi(n)n^{-i\tau}
   & =\delta\frac{\varphi(qv_0)}{qv_0}
       \int_J\lambda(u)u^{-i\tau}\,du\\
   &\quad +O_\nu\!\left(\sqrt U\,
          \bigl(qv_0 U(2+|\tau|)\bigr)^\nu\right).
 \end{aligned}
\]
Fix \(0<\eta<1/8\). In \(\Re z>1/2\) take the branch of \(\log A\)
which agrees on \(\Re z=2\) with the logarithm of the Euler product
plus the logarithm of the factor removing the pole. This branch is
bounded on that line. Apply the Borel--Carathéodory theorem on
discs centred at \(2+iv\) with outer radius \(3/2-\eta/2\) and
inner radius \(3/2-\eta\). We get
\[
 |\log A(\sigma+iv)|\ll_\eta\log(q(3+|v|)),
 \qquad 1/2+\eta\le\sigma\le2 .
\]
For fixed \(v\), apply the three-lines theorem to
\(e^{(z-iv)^2}\log A(z)\) in this strip. The Gaussian factor bounds
the supremum on the left by \(O_\eta(\log(q(3+|v|)))\), and the
supremum on the right is \(O(1)\). Consequently, for some
\(c_\eta>0\),
\[
 |\log A(\sigma+iv)|
    \ll_\eta \bigl(\log(q(3+|v|))\bigr)^{1-c_\eta},
 \qquad 1/2+2\eta\le\sigma\le2 .
\]
In particular \(|A(\sigma+iv)|\ll_{\eta,\epsilon}
(q(3+|v|))^\epsilon\) there for every \(\epsilon>0\).

In the preceding contour argument with \(K_y\), replace the negative
logarithmic derivative by
\[
 L(z,\chi)\prod_{p\mid v_0}(1-\chi(p)p^{-z}),
 \qquad z=w+i\tau,
\]
and shift to \(\Re w=1/2+2\eta\). The extra product has modulus
at most \(2^{\omega(v_0)}\ll_\epsilon v_0^\epsilon\), since
\(2\le p^\epsilon\) for all but finitely many primes. The bound for
\(A\) suffices on the new line and on the distant horizontal segments,
where the inverse of the pole-removing factor is bounded. The only
possible pole has residue \(\delta\varphi(qv_0)/(qv_0)\).

For \(0<\epsilon<1\), splitting at \(|b|=x\) gives
\[
 \int_{\mathbb R}
  \min\left\{\frac{1}{1+|b|},\frac{x}{(1+|b|)^2}\right\}
  (1+|b|)^\epsilon\,db\ll_\epsilon x^\epsilon .
\]
Thus the error after taking the finite difference is
\[
 \ll_{\eta,\epsilon}
 x^{1/2+2\eta+\epsilon}\bigl(qv_0(3+|\tau|)\bigr)^\epsilon .
\]
Choosing \(2\eta+\epsilon<\nu\) leaves room for the logarithm
introduced by partial summation. This proves the assertion for both
weights with the contour strictly to the right of the critical line.

\subsection{Boxes and changes of variables}

We use the notation of Appendix~B. Set
\[
 \begin{gathered}
  \ell=\log X,\qquad L=1+\log(2X),\qquad
  Z=\lceil(2X)^s\rceil,\qquad R=\lfloor X^{1/30}\rfloor,\\
  I_1=(X/4,X/2],\qquad I_2=(X/2,X].
 \end{gathered}
\]
We restrict each slot to squarefree integers all of whose prime factors
are at least \(Z\). For \(u=p_1\cdots p_k\),
put \(x_i=\log p_i/\log u\). Then \(x_i>s\) and \(k\le8\).
If a nonempty proper subset of the \(x_i\) had sum
\(b/c\in(0,1)\) with \(b,c\) positive integers, the corresponding
divisor \(d\) would satisfy \(d^c=u^b\). Comparing prime exponents
rules this out. The values assigned on the walls therefore have no
effect on the arithmetic weights.

For the marked factors in a column \(D\), we divide by the product of
the factorials of the multiplicities of the marking intervals. For
an unordered pair of complementary factors we divide by a further
factor of two, counting both orders even when the interval indices
are equal. Two nonempty complementary products with no prime factor
in common cannot be equal.

\paragraph{The mesh on the free side.}
List the distinct prime factors of a supported integer \(u\) in
increasing order, keep their number \(k\), and then append copies of
\(1\) up to length eight. Thus
\[
 x_i=\frac{\log p_i}{\log u},\qquad
 z_i=\frac{\log p_i}{\ell},\qquad x_i=z_i=0\quad(i>k).
\]
Only the first \(k\) entries are sorted. On the limiting section we
use the ordered shares with the same padding. Take a single finite
family \(\mathcal F\) of all subset tests needed to determine the
signature at any degree, including the additional cuts of Appendix~G.
Write
\[
 L_{S,c}(x)=\sum_{i\in S}x_i-c,\qquad
 S\subseteq\{1,\ldots,8\},\qquad c\in\mathbb Q\cap(0,1).
\]
Comparisons with \(0\) or \(1\) are settled from the active subset
and its complement. Ordering is already fixed. The degree and the
bits \(\mathbf1_{L_{S,c}<0}\) determine the row since every mark
and complementary group is counted by these comparisons. Give unused
bit patterns any composite row for \(k\ge2\), and always give degree
one the prime row. The divisor argument above still applies after
deleting the padded positions from a subset.

Put \(h_J=1/(J+1)\). For a vector \(y\) let
\[
 G_J(y)_i=h_J\lfloor (J+1)y_i\rfloor,\qquad
 H_J(y)=\mathbf1_{\{\exists (S,c)\in\mathcal F:
                      |L_{S,c}(G_J(y))|\le16h_J\}} .
\]
Use \(y=x\) on the section and \(y=z\) for integers. Since
\(X/4<u\le X\) and \(0\le x_i\le1\), we have
\(\|x-z\|_\infty\le\log 4/\ell\le h_J\) for fixed \(J\) and
sufficiently large \(X\). Rounding costs at most one more step per
coordinate. Hence every wall value changes by at most \(16h_J\).
When \(H_J(y)=0\), the strict signs at \(G_J(y)\) and \(x\) agree.
When \(H_J(y)=1\), some \(|L_{S,c}(x)|\le32h_J\).
Choose \(J\) large enough that \(32h_J<\min(c,1-c)\) for every
test. Subsets containing all or none of the active entries can then
never cause a flag. In particular we keep the prime atom intact.

For each ordinary tensor leave the decomposed factor on the exact row.
On the free side take its row value at the rounded signs if unflagged
and zero otherwise. These values and the flag are constant on products
of half-open grid intervals in the labelled \(z_i\). Indeed, rounding
commutes with sorting the active coordinates, even for equal cell
indices. For each sorted list of indices give every distinct permutation
of the list the same coefficient. Sum over all labelled prime tuples
with factor \(1/k!\). Each squarefree product has \(k!\) labellings,
including when several primes occupy the same interval. Equivalently,
a sorted list with cell multiplicities \(m_j\) has
\(k!/\prod_j m_j!\) distinct labelled boxes. The one-variable prime
term can be kept unsplit. Retain all boxes meeting the physical range,
including any meeting the limiting section in a set of measure zero.
The score and flag on such boxes still enter the pointwise inequality.

Write \(\nu\) for the limiting measure described below, including
the atom of mass one. For each exact row \(i\) let \(w_i\) be its
mass and \(d_i\) the mass of its part with \(H_J(x)=1\). Use masses
\(w_i-d_i,d_i\) for the two flags, retaining both labels even at
zero mass. This split preserves every decomposed integral. On each
section of degree \(k\ge2\), eliminate \(x_k\). Every nonconstant
subset sum has coefficient \(1\) or \(-1\) in some remaining active
coordinate. Holding the others fixed leaves length at most \(64h_J\)
in that direction inside its strip. The other coordinates lie in
\([0,1]\), and the density is at most \(s^{-k}\). Summation over the
fixed walls and degrees gives \(\sum_i d_i=O(h_J)\). More generally,
for any finite measure on the complement of the walls the flags tend
pointwise to zero, so dominated convergence gives \(\sum_i d_i=o(1)\).

Let \(K_0=2K\) and let \(K_J\) denote the sum after clipping the free
factors. Choose \(M\) bounding \(|K_J|+|K_0|\) on every pair of
row and flag labels. The sum of these absolute values over all label
pairs works independently of \(J\). On two unflagged labels the
kernels agree. Thus
\[
 K_J-M(H_J\otimes 1+1\otimes H_J)\le K_0
\]
pointwise, with loss in product integral at most
\(4M(\sum_i w_i)(\sum_i d_i)\), since the loss at a pair is
at most twice \(M\) times the sum of its flags. Fix \(J\) so this
bound is at most \(3/10^7\). Subsequent constants may depend on \(J\).

\paragraph{The density on the simplex.}
For continuous variables \(p_i\), write \(y_i=\log p_i\) and
\(Y=\sum_i y_i=\log u\), so that \(y_i=Yx_i\).
The absolute Jacobian for the change from
\((Y,x_1,\ldots,x_{k-1})\) to \((y_1,\ldots,y_k)\) is \(Y^{k-1}\).
We obtain
\[
 \prod_{i=1}^{k}\frac{dp_i}{\log p_i}
  =\frac{du}{\log u}\,
    \frac{dx_1\cdots dx_{k-1}}{\prod_{i=1}^{k}x_i}.
\]
Here the measure on the section is defined by eliminating one
coordinate. For a symmetric score on the full simplex we divide
by \(k!\). On the ordered simplex the ordering already accounts
for that factor.

For \(W=\ell D\) on its support, replace the primes successively
by the preceding continuous densities. With the other variables
fixed, the conditions on the variable being replaced are a finite
combination of intervals. Indeed, the comparisons are linear in
the logarithms, and excluding diagonals removes individual points.
On a dyadic box for the remaining variables, let \(V_0\ll X/Z\)
be the product of their scales. The cost from (P) is
\[
 \ll V_0\sqrt{X/V_0}\,L^C
 \ll X Z^{-1/2}L^C ,
\]
also for mixed discrete and continuous measures. There are
\(O(L^8)\) such boxes. On either slot,
\[
 \frac{\ell}{\log u}=1+O(1/\ell),\qquad
 \frac{\log Z}{\log u}=s+O(1/\ell).
\]
The second relation accounts for the shift in the lower boundary
of the section. Boundedness of the density near that boundary and
the first relation now give, uniformly in any subinterval \(I\) of
the output slot,
\[
 \sum_{u\in I}W(u)=|I|\mu(D)+O(X/\ell).
\]
Here \(\mu(D)=\int D\,d\nu\) denotes the integral of the score over
the space of types. Comparison with a bounded multiple of the constant score
also gives \(\sum_u |W(u)|\ll X\).

\paragraph{The profile on the free side.}
For a box \(z_i\in J_i\) on the free side, first form the continuous
density with respect to \(du\), including the factor \(\ell/k!\).
It is
\[
 \begin{aligned}
 r(u)&=\frac{1}{k!}(f_1*\cdots*f_k)(\log u/\ell),\\
 f_i(x)&=\frac{\mathbf 1_{J_i\cap[\log Z/\ell,\infty)}(x)}{x},
 \end{aligned}
\]
where \(f_i\) is understood to vanish off the indicated set.
For \(k\ge2\) the convolution is uniformly Lipschitz in its
logarithmic argument. Indeed, translating one factor by \(h\)
changes it in \(L^1\) by at most \(|h|\operatorname{Var} f_i\).
A second factor is bounded and the remaining factors have uniformly
bounded \(L^1\) norms. Replacing the lower threshold by \(s\)
costs \(O(1/\ell)\) in the \(L^1\) norm of a single factor.
For the atom the density is simply \(\ell/\log u\) in the range
under consideration.

Write \(I'\) for the output slot on the free side. The contribution
of each density to the profile, before multiplying by its coefficient, is
\[
 \rho_r(n)=\mathbf 1_{I'}(n)\int_{n-1}^{n} r(u)\,du .
\]
We integrate over the full unit cell first and only then apply the
cutoff at its integer endpoint \(n\). After summing the boxes with
their coefficients and including the atom, the resulting profile
\(\rho\) satisfies
\[
 \rho=\mathbf 1_{I'}\mu(V)+O(1/\ell),\qquad
 \|\rho\|_\infty+\operatorname{Var}\rho\ll1 .
\]
The letter \(V\) denotes the score on the free side, with the
physical weight including the factor \(\ell\) as in Appendix~B.

\paragraph{Unit averages and the rescaled density.}
Let \(r_X\) be the sum of the preceding densities with the fixed
box coefficients, before cutting off the output. Keep the atom as
a single term. For \(X/8\le u,w\le X\) the convolution estimate
and the mean value theorem give
\[
 |r_X(u)-r_X(w)|\ll_J\frac{|u-w|}{X\ell},\qquad
 r_X(u)=\mu(V)+O_J(1/\ell).
\]
Indeed, \(|\log u-\log w|\le8|u-w|/X\), and replacing the argument
\(\log u/\ell\) by \(1\) and the threshold by \(s\) gives precisely
the integral on the limiting section, including boxes of zero mass.
The atom satisfies the same estimates directly from \(\ell/\log u\).

Write \(I'=(aX,bX]\) and set \(q(t)=\min(b,\max(a,t))\).
For \(0\le t\le1\) define
\[
 g_X(t)=\int_0^1 r_X(Xq(t)-w)\,dw .
\]
All arguments lie in \([X/8,X]\) for large \(X\). Since \(q\) is
\(1\)-Lipschitz, a fixed \(B\ge0\) gives
\[
 |g_X(t)-g_X(t')|\le (B/\ell)|t-t'|,\qquad
 |g_X(1)-\mu(V)|\le B/\ell .
\]
At every integer \(0\le n\le X\) we have exactly
\(\rho(n)=\mathbf1_{I'}(n)g_X(n/X)\).
These are the hypotheses of \texttt{LocalDensity}. On the slot,
successive samples differ by at most \(B/(X\ell)\). The two possible
jumps and the terminal value each cost at most \(|\mu(V)|+2B\) for
\(\ell\ge1\), giving the asserted variation bound.

\subsection{The residue class model}

For \(d\le R<Z\) the support of \(W\) consists of units modulo
\(d\). In the character expansion of a reduced class, the
normalization \(1/\varphi(d)\) makes the contribution of the
principal character exactly the average over the units. Fixing
the product \(v\) of the other prime factors, we bound each
nonprincipal character sum by \(\ll\sqrt{X/v}\,L^C\) using (P).
For each \(v\) there are only a bounded number of labellings.
Since
\[
 \sum_{v\le X/Z}\sqrt{X/v}\ll XZ^{-1/2},
\]
we obtain, uniformly in subintervals \(I\) and reduced classes
\(b\bmod d\),
\begin{equation}
 \sum_{\substack{u\in I\\u\equiv b\pmod d}}W(u)
  =\frac{1}{\varphi(d)}\sum_{u\in I}W(u)
   +O(XZ^{-1/2}L^C).
 \tag{A}
\end{equation}

\paragraph{Divisor coefficients and the second moment.}
Let \(c_q\) be the Ramanujan sum and, for integer arguments, let
\(\mu\) be the Möbius function. Write
\[
 g(n)=\sum_{q\le R}\frac{\mu(q)c_q(n)}{\varphi(q)}
     =\sum_{d\le R} w_d\mathbf 1_{d\mid n}.
\]
Expanding \(c_q(n)=\sum_{d\mid(q,n)}d\mu(q/d)\) gives
\[
 w_d=\frac{\mu(d)d}{\varphi(d)}
       \sum_{\substack{j\le R/d\\(j,d)=1}}
              \frac{\mu^2(j)}{\varphi(j)} .
\]
We have \(|w_d|\ll L^2\). Indeed, the identity
\[
 \frac{j}{\varphi(j)}
   =\sum_{e\mid j}\frac{\mu^2(e)}{\varphi(e)}
\]
and the convergence of \(\sum_e\mu^2(e)/(e\varphi(e))\) give
\(\sum_{j\le R}1/\varphi(j)\ll L\), and hence also
\(d/\varphi(d)\ll L\) for \(d\le R\).
Orthogonality of distinct reduced fractions gives the mean square
over a full period as \(\sum_{q\le R}\mu^2(q)/\varphi(q)\).
To pass to an interval of length \(X\), expand in pairs of divisors
and count multiples of their least common multiple. The error is at
most one per pair before weighting. Thus
\[
 \sum_{n\le X}|g(n)|^2
   =X\sum_{q\le R}\frac{\mu^2(q)}{\varphi(q)}+O(R^2L^4).
\]

\paragraph{The lower bound with a sharp cutoff.}
For even \(n\) consider the coefficient
\[
 S_R(n)=\sum_{\substack{d\le R\\(d,n)=1}}
             \frac{w_d}{\varphi(d)} .
\]
For a fixed squarefree \(q\) in the expansion, the contribution is
a product over \(p\mid q\). Each factor equals \(1/(p-1)\) if
\(p\mid n\) and \(-1/(p-1)^2\) otherwise. Write \(q=ab\) with
\(a\mid n\) and \((b,n)=1\). For each admissible \(a\le R\),
remove the factor \(1/\varphi(a)\). The sum over \(b\le R/a\)
contains the term \(b=1\), and the remaining absolute values are
bounded by the nonconstant terms of the Euler product over odd
primes, since \(n\) is even. The resulting lower bound is
\[
 2-\prod_{p>2}\left(1+\frac{1}{(p-1)^2}\right)
 \ge 2-\exp\left(\frac{\pi^2}{24}-\frac{1}{64}\right)>\frac12 .
\]
To bound the exponent, sum \((m-1)^{-2}\) over the odd integers
\(m\ge3\), omitting the composite integer \(9\).
When \(R\ge2\), the contributions of \(a=1,2\) alone suffice.
Thus \(S_R(n)\ge1\) even with the sharp truncation.

\paragraph{The convolution.}
If \((n,d)>1\), the term with \(d\mid n-u\) in the convolution
against \(\rho g\) vanishes, since \(u\) is a unit modulo \(d\)
on the support of \(W\). For the other classes, apply (A) by
partial summation, using the variation bound for \(\rho\).
Summing over \(d\) gives
\[
 (W*(\rho g))(n)
  =S_R(n)\sum_u W(u)\rho(n-u)+O(RXZ^{-1/2}L^{C+2}).
\]
Only now do we substitute the mean values. For \(X\le n\le5X/4\)
the intersection of \(I_i\) with \(n-I_{3-i}\) has length \(X/4\)
in either orientation. Its integer count differs from this length
by at most one. Hence
\[
 \sum_u W(u)\rho(n-u)
   =\frac{X}{4}\mu(D)\mu(V)+O(X/\ell).
\]
The error outside \(S_R(n)\) is \(o(X)\), since \(s/2>1/30\).
Combining the last two estimates gives
\begin{equation}
 (W*(\rho g))(n)
  =S_R(n)\left(\frac{X}{4}\mu(D)\mu(V)+O(X/\ell)\right)+o(X).
 \tag{B}
\end{equation}
The error in the mean stays inside the factor \(S_R(n)\). No upper
bound on this factor is needed.

\subsection{From multiplicative windows to arithmetic progressions}

Let \(h=dH\le X\) with \(d,H\) positive integers. In each cell on
the free side, temporarily allow repeated prime factors and omit the
output cutoff. Subdivide the factors into disjoint dyadic intervals
of scales \(P_i\gg Z\), retaining every box whose product range can
meet a required unit cell \((n-1,n]\), \(n\in I'\). Then
\(\prod_i P_i\asymp X\).

For each character \(\chi\bmod d\), let \(\nu_\chi\) be the
difference between the measure on products of primes twisted by
\(\chi\) and the continuous measure \(\delta r(u)\,du\) on the
same boxes. Here \(\delta\) is again the indicator of the principal
character. Both measures include the normalization \(\ell/k!\).
Uniformly for \(|\tau|\le X^3\) we have
\[
 \left|\int u^{-i\tau}\,d\nu_\chi(u)\right|
 \ll L^C\left(\sqrt X+
       \delta\frac{X}{\sqrt Z(1+|\tau|)}\right).
\]
Indeed, expand the product after applying (P) to each prime
variable. The purely continuous term cancels. The product of all
the errors is \(O(\sqrt X\,L^C)\). A mixed term has at least one
error of size \(\ll Z^{-1/2}L^C\) relative to its scale and at least
one continuous integral bounded by \(\ll P_i/(1+|\tau|)\) by
integration by parts. Such terms occur only for the principal
character. The number of dyadic boxes costs at most a fixed power of
\(L\). For larger \(|\tau|\) we use the trivial bound \(O(XL^C)\).

\paragraph{Windows of fixed logarithmic width.}
Pass to the coordinate \(\log u\) and convolve the image measure
with a window of width \(b\ge0\). Its Fourier multiplier has
absolute value at most \(\min\{b,2/|\tau|\}\). Plancherel gives
\[
 \int_{\mathbb R}
    \left|\nu_\chi\bigl((e^y,e^{y+b}]\bigr)\right|^2\,dy
 \ll L^C\left(Xb+\delta\frac{X^2b^2}{Z}+X^{-1}\right).
\]
For the first term we integrate the square of the minimum. For the
second we use the bound \(b^2\) and the integrability of
\((1+|\tau|)^{-2}\). The final term comes from
\(X^2\int_{X^3}^\infty \tau^{-2}\,d\tau\).

\paragraph{Windows of fixed additive length.}
Suppose \(h\le X/32\), \(Y_0\asymp X\) and \(Y_0\le u\le2Y_0\).
For \(h/Y_0\le v\le2h/Y_0\) put \(v'=(uv-h)/(u+h)\).
Then \(v'\ge0\) and the two windows
\[
 (u,u(1+v)]\quad\text{and}\quad
 (u+h,(u+h)(1+v')]
\]
have the same right endpoint. Their difference is \((u,u+h]\).
Bound the squared difference by twice the sum of the squares and
average in \(v\) over the stated range.

In the second term we first change variables from \(v\) to \(v'\)
at fixed \(u\), before applying Plancherel. The inverse Jacobian
\((u+h)/u\) is bounded, and the range lies in
\(0\le v'\ll h/X\). Enlarge to a common range and change to
\(b=\log(1+v')\) or \(b=\log(1+v)\), respectively. Replacing the
starting points \(u+h\) and \(u\) by their logarithms costs
\(O(X)\), and normalization of the average costs \(O(X/h)\).
For a suitable fixed \(c_0>0\) we obtain
\[
 \begin{aligned}
 \int_{Y_0}^{2Y_0}|\nu_\chi((u,u+h])|^2\,du
 &\ll \frac{X^2}{h}L^C
      \int_0^{c_0h/X}
         \left(Xb+\delta\frac{X^2b^2}{Z}+X^{-1}\right)\,db\\
 &\ll L^C\left(Xh+\delta\frac{Xh^2}{Z}\right).
 \end{aligned}
\]
The same bound holds for the sum over integer starting points.
For an integer start, a shift in \([0,1)\) leaves the discrete
measure of the window unchanged, because \(h\) is an integer.
The continuous measure changes by \(O(L^C)\) per window. The
resulting sum of squared errors is absorbed by the first term
since \(h\ge1\).

\paragraph{Restoring the output cutoff.}
We impose the restriction to \(I'\) at the integer positions.
In a fixed tree obtained by successively bisecting a block of
\(h\) integers, the intersection with any interval is a union of
at most two maximal complete blocks at each depth. Cauchy--Schwarz
costs \(O(L)\). At depth \(j\) we may sum the estimates over all
at most \(2^j\) possible blocks. For each such block the shift
of the start relative to \(u\) is fixed. The sum of the lengths
is at most \(h\), and the sum of their squares is at most \(h^2\).
Consequently summing over the depths costs only powers of \(L\).

For \(h>X/32\), first split into at most \(64\) pieces of integer
length at most \(X/32\). We may discard all blocks disjoint from
the output slot. Blocks that meet the support have starting points
in \([X/8,2X]\), so the preceding estimates apply on a bounded
number of dyadic intervals. This proves the claimed logarithmic
cost of the cutoff.

\paragraph{From characters to residue classes.}
Write \(V^*\) for the physical weight with repeated primes still
allowed, now restricted to its output slot. For \((a,d)=1\) set
\[
 E_a(u)=
 \sum_{\substack{u<n\le u+h\\ n\equiv a\pmod d}}V^*(n)
 -\frac{1}{\varphi(d)}\sum_{u<n\le u+h}\rho(n).
\]
Summing the squares over reduced classes and integer starts, character
orthogonality supplies the factor \(1/\varphi(d)\) in front of the
sum over characters. Only the principal character contributes the
second term in the window bound. Thus
\[
 \sum_{u\in\mathbb Z}
 \sum_{\substack{a\bmod d\\(a,d)=1}}|E_a(u)|^2
 \ll L^C\left(Xh+\frac{Xh^2}{Z\varphi(d)}\right).
\]

Put \(u_d(n)=(d/\varphi(d))\mathbf 1_{(n,d)=1}\). In a fixed
reduced class we replace
\[
 \frac{1}{\varphi(d)}\sum_{u<n\le u+h}\rho(n)
 \quad\text{by}\quad
 \sum_{\substack{u<n\le u+h\\n\equiv a\pmod d}}\rho(n)u_d(n).
\]
On each full block of \(d\) consecutive integers the difference is
bounded by \(d/\varphi(d)\) times the variation on that block.
Adding these local variations bounds the error per class by
\(O(d/\varphi(d))\). There are \(O(X)\) relevant starts, so
the total squared cost is
\[
 O\!\left(\frac{Xd^2}{\varphi(d)}\right)\ll XhL .
\]

Nonunit classes and products with repeated prime factors together
involve \(O(X/Z)\) integers. For repetitions use
\(\sum_{p\ge Z}X/p^2\ll X/Z\). For nonunits use the fact that
\(d\le X\) has at most \(1/s\) distinct prime divisors at least
\(Z\), and each has at most \(X/Z\) multiples up to \(X\).
The multiplicities are bounded in terms of the degree. Each integer
belongs to \(h\) windows, and Cauchy--Schwarz within one class costs
a factor of \(H\). Thus the total squared cost of including nonunit
classes and removing repetitions is \(O(XhHL^2/Z)\).

Each progression with first term \(b\), common difference \(d\)
and \(H\) terms occurs in the class \(b\bmod d\) for precisely
the starts \(u=b-d,\ldots,b-1\). We divide the bound for all classes
and starts by \(d\), use \(h=dH\) and \(d/\varphi(d)\ll L\), and
obtain
\begin{equation}
 \sum_{b\in\mathbb Z}
 \left|\sum_{j=0}^{H-1}(V-\rho u_d)(b+dj)\right|^2
 \ll XL^C\left(H+\frac{H^2}{Z}\right).
 \tag{C}
\end{equation}

\subsection{Fourier estimates on the Farey arcs}

Use \(e(x)=\exp(2\pi i x)\), \(\widehat f(\alpha)=\sum_n f(n)e(n\alpha)\),
and let \(\|\cdot\|\) denote distance to the nearest integer. Write
\[
 F_d=\widehat{V-\rho u_d},\qquad F=\widehat{V-\rho g}.
\]
For \(d/X\le w\le1/2\) take
\(H=\max\{1,\lfloor(8w)^{-1}\rfloor\}\). Then \(dH\le X\) and
the geometric sum \(\sum_{j=0}^{H-1}e(jd\alpha)\) has modulus
\(\gg H\) on \(\|d\alpha\|\le w\). Parseval and (C) give
\begin{equation}
 \int_{\|d\alpha\|\le w}|F_d(\alpha)|^2\,d\alpha
   \ll XL^C(H^{-1}+Z^{-1})
   \ll XL^C(w+X^{-s}).
 \tag{D}
\end{equation}

Choose a reduced approximation \(\alpha=b/q+\beta\) with
\(q\le\sqrt X\), \(q|\beta|\le X^{-1/2}\), and put
\(B=q(1+X|\beta|)\le2\sqrt X\). To compare \(F\) and \(F_d\),
expand \(g\) and \(u_d\) in divisibility indicators. For a divisor
index \(m\), partial summation and bounded variation of \(\rho\)
bound the sum over multiples of \(m\) by
\[
 \left|\sum_{\substack{n\le X\\m\mid n}}\rho(n)e(n\alpha)\right|
 \ll \min\{X/m,\,\|m\alpha\|^{-1}\}.
\]
For \(m>\sqrt X/4\) the bound \(X/m\ll X/B\) suffices.
For smaller \(m\) divisible by \(q\) we get
\(\ll(q/m)X/B\). For the remaining small \(m\),
\[
 \|m\alpha\|\ge\|mb/q\|-m|\beta|
              \ge\tfrac34\|mb/q\|.
\]
The expansion of \(u_d\) has \(X^{o(1)}\) terms, with coefficients
bounded by \(d/\varphi(d)\). In the expansion of \(g\), the
multiples of \(q\) give a harmonic sum. For the other terms we
group the reciprocal distances in blocks of \(q\) consecutive
indices. Each full block contributes \(O(q\log(2q))\) before
weighting, and the total with the weights is \(O((R+q)L^3)\).
Since \(R+q\ll X/B\), we have proved
\begin{equation}
 |F(\alpha)-F_d(\alpha)|\ll X^{o(1)}X/B .
 \tag{E}
\end{equation}

\paragraph{Small heights.}
Suppose \(B<Q_0=X^{1/60}\). The means over full periods of
\(e(bn/q)u_q(n)\) and \(e(bn/q)g(n)\) both equal
\(\mu(q)/\varphi(q)\), by orthogonality and \(q\le R\).
Each divisibility indicator contributes an incomplete-period error
\(O(q)\) on its multiples. Summing the coefficients and applying
partial summation with \(\rho(n)e(\beta n)\) gives
\[
 |F(\alpha)-F_q(\alpha)|\ll RqL^2(1+X|\beta|)=RB L^2.
\]
We have \(\|q\alpha\|\le Q_0/X\) on these arcs. Use (D) with
\(d=q\) and \(w=Q_0/X\), sum over \(q\le Q_0\), and bound the
squared comparison error using the measure of the entire circle.
This yields
\[
 \int_{B<Q_0}|F(\alpha)|^2\,d\alpha
 \ll XL^C\left(\frac{Q_0^2}{X}+Q_0 X^{-s}\right)
      +R^2 Q_0^2 L^4=o(X)
\]
with a power saving.

For the specified \(s\), the derivation of (A)--(E) requires no
further hypothesis on the distribution of primes beyond GRH. Three points in the argument are essential.
We integrate each full profile cell before imposing the output cutoff.
We change the width variable in the second moving window before
estimating its norm. Finally, we divide by \(d\) only after summing
over residue classes and starting points. The additional margin
\(t-s\) first enters later in the argument.

\section{A two-frequency Kloosterman estimate}
\label{appK:main}

The argument proposed here derives Wang's Theorem~3.2, equation~(3.9)
of~[W], in its full stated range from the trace formulas and spectral
estimates listed below. We include the derivation of the fixed-level
estimates in Proposition~3.1 of~[W]. This part of the argument uses
neither GRH nor Theorems~1.3(b) and~7.1 of~[W]. It also dispenses with
Droll's hypothesis~(1.1) in~[D].

We are unaware of a separate publication stating precisely~(3.9).
We therefore specify the inputs in detail. In particular, we distinguish
the two directions of the Kuznetsov formula. An index-dependent change
of normalization in just one of these formulas would alter the exponent
in the resulting bound.

\subsection{Statement of the estimate}

Let \(R\ge 1\) be an integer, let \(M,J\ge 1/2\) and \(H,U\ge 1\),
and put \(C=H\sqrt R\). Suppose that \(MJ\le C^2\).
We write \(m\sim M\) for \(M<m\le 2M\), and similarly for \(j\sim J\).
Let \(a=(a_m)_{m\sim M}\) and \(b=(b_j)_{j\sim J}\) be arbitrary complex
sequences. Fix \(s\in\{1,-1\}\) and a smooth function \(w\) on
\(\mathbb R\) supported in \([1/2,5/2]\). Define
\[
\begin{aligned}
 G_R(a)&=\sum_{m,n\sim M}|a_m a_n|\,(R,m,n)^{1/2},\\
 D_R(a;U)&=\|a\|_2+
       \frac{(MU)^{1/4}}{\sqrt R}\,G_R(a)^{1/2}.
\end{aligned}
\]
Here \((R,m,n)\) is the greatest common divisor. For every
\(\varepsilon>0\), with \(P=2+RHMJU\), the estimate we need is
\begin{equation}
\begin{aligned}
 &\left|\sum_{\substack{m\sim M\\j\sim J}}a_m b_j
   \sum_{\substack{h\ge1\\(h,R)=1}}
   w(h/H)\,S(m,sj\bar R;h)\right|\\
 &\qquad\ll_\varepsilon P^\varepsilon\|w\|_{C^6}\,
 C\sqrt{1+J/R}\,\|b\|_2
 \left(1+\frac{H^2}{MU}\right)^{7/64}D_R(a;U).
\end{aligned}
\tag{K}\label{appK:K}
\end{equation}
The bar over \(R\) denotes its multiplicative inverse modulo \(h\).
We use the conventions
\[
 S(m,n;h)=\sideset{}{^*}\sum_{x\bmod h}
 e\!\left(\frac{mx+n\bar x}{h}\right),\qquad
 e(z)=\exp(2\pi iz),\qquad S(m,n;1)=1,
\]
where the star restricts the summation to units.
All implied constants are independent of the coefficients and of the
parameters except as indicated. When \(MJ>C^2\), the argument below
for the Bessel transforms on a bounded interval no longer yields
\eqref{appK:K}.

\subsection{Mean squares at the cusp \texorpdfstring{\(\infty\)}{infinity}}
\label{appK:infty}

We use the normalization of [P, (3.14)--(3.16) and Lemma~3.9] at
level \(R\) with trivial character. For each of the three families
in the regular spectrum, let \(\mathcal N_\infty(a,T)^2\) denote
the corresponding quantity in that lemma. Written out, the three
quantities are
\[
\begin{aligned}
 &\sum_{\substack{f:\ t_f\in\mathbb R\\|t_f|\le T}}
 \frac{1}{\cosh(\pi t_f)}
 \left|\sum_{m\sim M}a_m\rho_{f\infty}(m)\right|^2,\\[2pt]
 &\sum_{\mathfrak c}\int_{-T}^{T}
 \left|\sum_{m\sim M}a_m m^{it}
 \varphi_{\mathfrak c\infty}(m,1/2+it)\right|^2\,dt,\\[2pt]
 &\sum_{\substack{2\le k\le T+1\\ k\ \mathrm{even}}}
 \frac{(k-1)!}{(4\pi)^{k-1}}
 \sum_{f\in\mathcal B_k(R)}
 \left|\sum_{m\sim M}a_m m^{-(k-1)/2}\psi_{f\infty}(m)\right|^2 .
\end{aligned}
\]
The first sum runs over an orthonormal basis of Maass cusp forms with
real spectral parameter in the indicated range. The second runs over
the cusps \(\mathfrak c\). In the third,
\(\mathcal B_k(R)\) is an orthonormal basis of holomorphic cusp forms
of weight \(k\).

For \(T\ge1\) we shall prove
\begin{equation}
 \mathcal N_\infty(a,T)^2
 \ll_\varepsilon T^2(2RM)^\varepsilon D_R(a;1)^2 .
 \tag{A}\label{appK:A}
\end{equation}
For exceptional forms with \(t_f=\pm i\theta_f\),
\(0<\theta_f\le7/64\), we shall prove, for every \(U\ge1\),
\begin{equation}
 \sum_f^{\mathrm{exc}} U^{2\theta_f}
 \left|\sum_{m\sim M}a_m\rho_{f\infty}(m)\right|^2
 \ll_\varepsilon (2RMU)^\varepsilon D_R(a;U)^2 .
 \tag{B}\label{appK:B}
\end{equation}

\paragraph{Normalization of the trace formula.}
We apply [H, Theorem~2.3] to \(\Gamma_0(R)\) in weight zero with the
principal character. That theorem allows arbitrary levels, including
those divisible by squares, and imposes no condition of the form
\((mn,R)=1\). For \(m,n\ge1\), the products of Whittaker coefficients
on the spectral side carry the factors
\[
 \frac{4\pi\sqrt{mn}}{\cosh(\pi t_f)}
 \quad\text{and}\quad
 \frac{\sqrt{mn}}{\cosh(\pi t)}
\]
in the discrete sum and the continuous integral, respectively.
In the notation of~[H], \(r_f(m)\) is the coefficient of
\[
 W_{0,it}(4\pi m y)=2\sqrt{my}\,K_{it}(2\pi my).
\]
Thus \(\rho_{f\infty}(m)=2\sqrt m\,r_f(m)\).
For the Eisenstein series, with \(z=1/2+it\), the expansion at
\(\infty\) gives
\[
 2\sqrt m\,r_{\mathfrak c}(m,t)=
 \frac{2\pi^z}{\Gamma(z)}m^{it}
       \varphi_{\mathfrak c\infty}(m,z).
\]
Indeed, grouping the matrices by their bottom rows as in [P, (3.16)]
leaves the Fourier transform of \(y^z(x^2+y^2)^{-z}\) at frequency \(m\).
Its value is
\[
 \frac{2\pi^z m^{z-1/2}\sqrt y}{\Gamma(z)}
 K_{z-1/2}(2\pi my),
\]
as follows from the gamma integral and the Fourier transform of the
Gaussian for \(\operatorname{Re}z>1\), and then by analytic continuation.
Using \(|\Gamma(1/2+it)|^2=\pi/\cosh(\pi t)\), we obtain, apart from the
test function, precisely \(\pi\) times the Maass mean square in~[P] and
the continuous mean square in~[P] with factor one. This application of~[H]
avoids any ambiguity concerning the normalization of formula~(3.7)
of Conrey and Iwaniec.

\paragraph{A nonnegative test function.}
Take
\[
 h_{T,U}(z)=\frac{z^2+1/4}{z^2+1}\,
 \exp(-z^2/T^2)\bigl(1+\cos(2z\log U)\bigr).
\]
This even function is holomorphic on
\(|\operatorname{Im}z|\le3/4\) and has the required decay for fixed
\(T,U\). It is nonnegative on the real axis and at every exceptional
parameter. When \(U=1\), it is bounded below by an absolute positive
constant on \([-T,T]\). When \(T=1\), it is \(\gg U^{2\theta}\)
at \(z=\pm i\theta\) for \(0\le\theta\le7/64\), since
\(\cosh(2\theta\log U)\ge U^{2\theta}/2\). These are the only two
choices of parameters that we use. Multiplying the trace formula by
\(\bar a_m a_n\) and summing leaves every spectral contribution on the
left nonnegative. The diagonal contributes \(O(T^2\|a\|_2^2)\).

\paragraph{The geometric transform.}
Up to an absolute constant the transform is
\[
 K_{T,U}(x)=\int_{\mathbb R}
 J_{2it}(x)h_{T,U}(t)\frac{t\,dt}{\cosh(\pi t)}.
\]
For \(x>0\) and \(\operatorname{Re}\nu>-1/2\), Poisson's integral
representation [N, (10.9.4)] gives
\[
 |J_\nu(x)|\le
 \frac{(x/2)^{\operatorname{Re}\nu}}{\sqrt\pi\,|\Gamma(\nu+1/2)|}
 \int_{-1}^1(1-u^2)^{\operatorname{Re}\nu-1/2}\,du.
\]
On the real line this gives \(K_{T,U}(x)\ll T^2\).
On the line \(t=v-3i/8\) we have \(\operatorname{Re}(2it)=3/4\).
The reciprocal gamma factor is
\(\ll(1+|v|)^{-3/4}e^{\pi|v|}\), while
\(|\cosh(\pi t)|\gg e^{\pi|v|}\). The remaining part of the weight
is \(\ll U^{3/4}\exp(-v^2/T^2)\). The contour shift crosses no pole.
Poisson's bound throughout the strip and the Gaussian factor imply that
the integrals over the vertical segments tend to zero. Consequently
\[
 |K_{T,U}(x)|\ll T^2\min\bigl(1,(Ux)^{3/4}\bigr).
\]

\paragraph{Summation over the moduli.}
Take \(x=4\pi\sqrt{mn}/(Rk)\), with \(m,n\sim M\). By Weil's bound
[P, Lemma~3.7] and \((Rk,m,n)\le (R,m,n)(k,m,n)\), the absolute
contribution for fixed \(m,n\) is at most a constant depending on
\(0<\eta<1/4\) times
\[
 T^2(R,m,n)^{1/2}R^{-1/2+\eta}
 \sum_{k\ge1} k^{-1/2+\eta}(k,m,n)^{1/2}
 \min\left(1,\left(\frac{MU}{Rk}\right)^{3/4}\right).
\]
Use \((k,m,n)^{1/2}\le\sum_{d\mid(k,m,n)}\sqrt d\), put \(k=d\ell\),
and apply the estimate
\[
 \sum_{\ell\ge1}\ell^{-1/2+\eta}
       \min\bigl(1,(z/\ell)^{3/4}\bigr)
 \ll_\eta z^{1/2+\eta}.
\]
For \(z\ge1\) we split the sum at \(z\). For \(0<z<1\) the whole
sum is \(O_\eta(z^{3/4})\), which suffices since \(\eta<1/4\).
Substitution of \(z=MU/(Rd)\) leaves the factor \(d^{-1/2}\) for
each divisor \(d\). The divisor bound therefore gives
\[
 \ll_\varepsilon T^2(2RMU)^\varepsilon
       (R,m,n)^{1/2}\frac{\sqrt{MU}}{R}.
\]
Summing with weights \(|a_m a_n|\) and adding the diagonal yields
\eqref{appK:A} for the Maass and continuous spectra and
\eqref{appK:B} for the exceptional forms. Here we used
\((x+y)^2\ge x^2+y^2\) for \(x,y\ge0\). On the exceptional spectrum
\(\cos(\pi\theta_f)\) is uniformly bounded away from zero.

\paragraph{Holomorphic forms.}
Apply the Petersson formula [F, (3.12)--(3.13)] for even \(k\ge2\)
and an orthonormal basis. In the normalization of~[F], the coefficient
is \(m^{-(k-1)/2}\psi_{f\infty}(m)\). Multiplication by \(k-1\)
gives the weight in~[P]. The Fourier integral for integer order and
the power series at zero give
\(|J_{k-1}(x)|\ll\min(1,x)\) uniformly, including \(k=2\).
Before multiplication by \(k-1\), the preceding estimate for the sum
over moduli applies at each weight with \(U=1\) and with the factor
\(T^2\) omitted. Summing \(k-1\) over the even weights up to
\(T+1\) gives \eqref{appK:A}. This argument needs neither a
newform basis theorem nor any divisibility restriction on the indices.

\subsection{The cusp zero and the two choices of sign}
\label{appK:zero}

Take the scaling matrices
\[
 \sigma_\infty=I,\qquad
 \sigma_0=\begin{pmatrix}0&-1/\sqrt R\\ \sqrt R&0\end{pmatrix}.
\]
In the notation of~[P] we have \(\mu(0)=\mu(\infty)=1/R\).
For \(T\ge1\), [P, Lemma~3.9] gives, for each regular family,
\[
\begin{aligned}
 \mathcal N_0(b,T)^2
 &\ll_\varepsilon (T^2+J^{1+\varepsilon}/R)\|b\|_2^2\\
 &\ll_\varepsilon (2RJ)^\varepsilon T^2(1+J/R)\|b\|_2^2 .
\end{aligned}
\]
For the holomorphic family we take \(T+1\) in the lemma. For the
exceptional forms we choose \(U_2=\max(1,R/J)\).
By [P, Theorem~1.2, (1.4)--(1.5)],
\[
 \sum_f^{\mathrm{exc}} U_2^{2\theta_f}
 \left|\sum_{j\sim J} b_j\rho_{f0}(j)\right|^2
 \ll_\varepsilon (2RJ)^\varepsilon(1+J/R)\|b\|_2^2 .
\]
Even \(U_2=\max(1,R/J,R^2/J^3)\) is admissible. For our purposes
the classical Deshouillers--Iwaniec large sieve at \(1\) and \(R/J\)
suffices. These estimates hold for arbitrary complex coefficients
and \(J\ge1/2\). If the convention for the endpoints of a dyadic
interval differs, we may split the interval into two blocks of
comparable lengths and extend the vectors by zero. A fixed factor
in the range of \(U_2\) is harmless.

The matrix product
\[
 \begin{pmatrix}a&u\\Rv&h\end{pmatrix}\sigma_0
 =\begin{pmatrix}
    u\sqrt R&-a/\sqrt R\\ h\sqrt R&-v\sqrt R
  \end{pmatrix}
\]
shows that the positive moduli between \(\infty\) and \(0\) are
\(c=h\sqrt R\) with \((h,R)=1\). The determinant condition
\(ah-Ruv=1\) gives \(-v\equiv\bar R\bar u\pmod h\).
Left and right translations change \(u,v\) by multiples of \(h\).
Thus each choice of a unit \(u\bmod h\) determines exactly one
double coset. It follows that
\[
 S_{\infty,0}(m,sj;c)=S(m,sj\bar R;h),
\]
including \(h=1\). For \(R=1\) the cusps are equivalent.
For the geometric-to-spectral direction use the formula with explicit
signed indices in [Dr, Lemma~4.5, (4.13)--(4.19)], at weight zero
and trivial character. Its geometric side is a sum over positive
moduli with no separate diagonal term. This also applies when the
two cusps coincide.

\paragraph{Signed indices and the continuous spectrum.}
Write \(r\) for the Whittaker coefficients of [Dr] and put
\[
 E_{\mathfrak c\mathfrak a}(m,t)
 =m^{it}\varphi_{\mathfrak c\mathfrak a}(m,1/2+it)
 \qquad(m>0).
\]
The computation of \S D.2 in the coordinates at either target cusp
\(\mathfrak a\in\{\infty,0\}\) gives, with \(z=1/2+it\),
\[
 \sqrt m\,r_{f\mathfrak a}(m)=\tfrac12\rho_{f\mathfrak a}(m),
 \qquad
 \sqrt m\,r_{\mathfrak c\mathfrak a}(m,t)
   =\frac{\pi^z}{\Gamma(z)}E_{\mathfrak c\mathfrak a}(m,t).
\]
The reflection \(z\mapsto-\bar z\) normalizes \(\Gamma_0(R)\) and
commutes with both scaling maps. Choose a Maass basis of definite
parity under this reflection. Replacing \(j\) by \(-j\) multiplies the
coefficient by the parity sign of the form. For Eisenstein series the
reflection takes the source cusp \(\mathfrak c\) to its reflected class
\(\mathfrak c^*\). Indeed, reflecting the defining series preserves
the imaginary part and permutes its cosets. A change of source scaling
by translation leaves this imaginary part unchanged. The identity
continues to the critical line. Consequently the opposite-sign
continuous product in [Dr, (4.19)] becomes
\[
 \frac{\sqrt{mj}}{4\pi\cosh(\pi t)}
 \overline{r_{\mathfrak c\infty}(m,t)}r_{\mathfrak c0}(-j,t)
 =\frac{1}{4\pi}
 \overline{E_{\mathfrak c\infty}(m,t)}E_{\mathfrak c^*0}(j,t),
\]
since \(\lvert\pi^z/\Gamma(z)\rvert^2=\cosh(\pi t)\).
For the positive sign use \(\mathfrak c\) on both sides of the
spectral product. Permuting source cusps preserves their squared sum.
For weight \(k\) the holomorphic coefficient of [Dr] is
\((4\pi m)^{-k/2}\psi_{f\mathfrak a}(m)\), so (4.15) gives the
holomorphic weight of \S D.2 up to an absolute constant.
There is no holomorphic contribution for opposite signs.
Thus Cauchy--Schwarz uses exactly the two stated norms for either
sign, possibly with a coefficient vector conjugated.
The same reasoning applies to two copies of the cusp at infinity.

\subsection{Uniform bounds in terms of six derivatives}

Put \(\Delta=4\pi\sqrt{MJ}/C\le4\pi\) and \(W=\|w\|_{C^6}\).
Fix a function \(\chi\in C_c^\infty((0.9,2.1))\), independent of the
parameters, equal to one on \([1,2]\). For positive arguments set
\[
\begin{aligned}
 \Psi(x,y,v)
 &=\chi(x)\chi(y)\sqrt{xy}\,
       w\bigl(\sqrt{xy}/v\bigr),\\
 f_{\xi,\zeta}(t)
 &=\frac{(1+\xi^2)(1+\zeta^2)
       \widehat\Psi(\xi,\zeta,t/\Delta)}{t/\Delta}
\end{aligned}
\]
and extend by zero. The Fourier transform of \(\Psi\) is taken only
in \(x,y\), with kernel \(e(-x\xi-y\zeta)\). On its original support
\(\Psi\) satisfies \(0.36\le v\le4.2\). Integrate by parts twice in
each variable whose frequency has modulus greater than one. Writing
\(f=f_{\xi,\zeta}\), we obtain
\[
 \operatorname{supp}f\subset[0.36\Delta,4.2\Delta],
 \qquad |(t\partial_t)^i f(t)|\ll W,\quad i=0,1,2,
\]
since the total order of differentiation is at most \(2+2+2=6\).
For \(t=4\pi\sqrt{mj}/c\) we have
\(t/\Delta=\sqrt{(m/M)(j/J)}\,C/c\).
Fourier inversion therefore gives the exact identity
\[
 w(c/C)=\frac{C}{c}\int_{\mathbb R^2}
 \frac{f_{\xi,\zeta}(t)\,e(m\xi/M+j\zeta/J)}
      {(1+\xi^2)(1+\zeta^2)}\,d\xi\,d\zeta .
\]
For fixed \(m,j\) the support forces \(c\asymp C\), uniformly in the
frequencies. We make the substitution first in the finite sums.
For each fixed \(\xi,\zeta\) the substitution changes only the phases
of \(a_m,b_j\). Hence it preserves every norm in \eqref{appK:K} as
well as the quantity \(G_R(a)\).

\paragraph{Direct bounds for the Bessel transforms.}
To avoid any need for uniform constants in an infinite family of
derivative estimates, we use the bound \(x\le4.2\Delta\le16.8\pi\)
on the support. For \(|\operatorname{Re}\nu|\le7/32\) the two power
series in~[N] can be written together as
\[
 \bigl(J_\nu(x),I_\nu(x)\bigr)=
 \frac{(x/2)^\nu}{\Gamma(1+\nu)}
 \sum_{l\ge0}\frac{(x^2/4)^l\bigl((-1)^l,1\bigr)}
 {l!\prod_{p=1}^l(p+\nu)}.
\]
The series after the prefactor and its first two derivatives with
respect to \(\log x\) are uniformly bounded, since
\(|p+\nu|\ge(25/32)p\). On the compact range
\(|\operatorname{Im}\nu|\le2\) we can also differentiate in \(\nu\).
For the series this costs at most a factor \(O(\log(2+l))\) per
term. Including the prefactor gives
\[
 |\partial_\nu J_\nu(x)|+|\partial_\nu I_\nu(x)|
 \ll (1+|\log x|)x^{\operatorname{Re}\nu}.
\]

Up to absolute constants, the same-sign kernel is
\((J_{2it}(x)-J_{-2it}(x))/\sinh(\pi t)\), and the opposite-sign
kernel is \(\cosh(\pi t)K_{2it}(x)\), where
\[
 K_\nu(x)=\frac{\pi\bigl(I_{-\nu}(x)-I_\nu(x)\bigr)}
                      {2\sin(\pi\nu)} .
\]
To bound the difference in each numerator we integrate the derivative
along the segment joining the two orders. Both quotients have a limit
at zero. Consequently either transform against \(f(x)\,dx/x\) is
\[
 \ll W(1+|\log\Delta|)
 \begin{cases}
  1, & t\in\mathbb R,\quad |t|\le1,\\
  1+\Delta^{-2\theta},&
      t=\pm i\theta,\quad 0<\theta\le7/64 .
 \end{cases}
\]
The second line uses \(|\sin(2\pi\theta)|\asymp\theta\) and the bounded
upper endpoint of the support. Retaining the logarithm makes the bound
uniform as \(\theta\to0\).

For real \(t\) with \(|t|\ge1\),
\[
 |\Gamma(1+2it)|^{-1}\ll e^{\pi|t|}|t|^{-1/2}.
\]
The factors \(1/|\sinh(\pi t)|\) and
\(\cosh(\pi t)/|\sinh(2\pi t)|\) each cancel the exponential growth.
Isolate \((x/2)^{\pm2it}\) in the series and integrate by parts twice
in \(\log x\). The interval in this variable has bounded length, and
the required derivatives of the remaining factors were bounded above.
This gives \(O(W|t|^{-5/2})\). For the holomorphic forms the series
for \(J_{k-1}\), together with the bounded support, gives
\(O(W(1+k)^{-5/2})\) by the factorial in the denominator. The argument
requires only two derivatives of \(f\).

\subsection{Completion of the estimate and range of application}

Apply [Dr, Lemma~4.5] to the sum with weight \(f/c\).
By \eqref{appK:A} and the large sieve at the cusp zero from
Section~\ref{appK:zero}, the regular contribution up to height one is
\[
 \ll_\varepsilon P^\varepsilon W(1+|\log\Delta|)
 D_R(a;1)\sqrt{1+J/R}\,\|b\|_2.
\]
On each range \(T<|t|\le2T\), with \(T=1,2,4,\ldots\), the product
of the norms contributes \(O(T^2)\) times factors independent of \(T\).
The transform contributes \(T^{-5/2}\), so the dyadic series converges.
The same reasoning applies to the holomorphic weights, with height
\(k-1\).

For the exceptional contribution we use
\[
\begin{aligned}
 \frac{\Delta^{-2}}{UU_2}
 &=\frac{H^2R}{16\pi^2MJ U U_2}
 \le\frac{H^2}{16\pi^2MU},\\
 1+\Delta^{-2\theta}
 &\le 2(UU_2)^\theta
       \left(1+\frac{H^2}{MU}\right)^{7/64}.
\end{aligned}
\]
These inequalities follow from \(JU_2\ge R\), \(UU_2\ge1\) and the
Kim--Sarnak bound [P, Theorem~3.3]. After Cauchy--Schwarz the factors
\(U^{2\theta}\) and \(U_2^{2\theta}\) are precisely those in
\eqref{appK:B} and in the exceptional large sieve. The weight
\(1/\cosh(\pi t_f)\) is bounded on this spectrum.
As \(D_R(a;1)\le D_R(a;U)\), it remains to integrate against
\[
 \frac{d\xi\,d\zeta}{(1+\xi^2)(1+\zeta^2)}
\]
and multiply by \(C\).
Since \(\Delta^{-1}\le H\sqrt R/(2\pi)\) and \(M,J\ge1/2\), the
logarithm and all small powers are absorbed into \(P^\varepsilon\)
upon reducing the intermediate exponents. This completes the
derivation of \eqref{appK:K}.

\paragraph{Substitution in [W, Section~4, Step~4].}
At this stage we take as given only the numerical conditions that
hold after grouping terms. For the cutoff parameter \(\sigma>0\),
denoted by \(s\) in~[W], these are
\[
 \tfrac12 X^{1/2-2r}\le H\le\sqrt X,\qquad
 R=c n'_1n'_2\asymp cF^2,\qquad c\ge1,
 \qquad J\ll F^2X^{25r},\qquad M\le X^{1-\sigma}.
\]
Here \(c\) denotes the integer multiplier in the grouped level \(R\).
It follows that
\[
 J/R\ll X^{25r},\qquad MJ/(H^2R)\ll X^{-\sigma+29r}.
\]
Thus \(29r<\sigma\) and sufficiently large \(X\) suffice.
For nonzero frequencies the dyadic scales start at \(1/2\).
A negative sign on the first index is transferred to the second
by \(x\mapsto-x\). Taking \(U=X^{1-\sigma}/M\ge1\), we bound the
exceptional factor by \(O(X^{7\sigma/64})\), while
\((MU)^{1/4}=X^{(1-\sigma)/4}\).
For \(\omega(u)e(\ell u/4)\) the six derivatives cost
\(O_\omega((1+|\ell|)^6)\). The Fourier decay
\((1+|\ell|)^{-8}\) from Appendix~E gives a summable series.

The range of \(h\) must be covered by a smooth weight before applying
\eqref{appK:K}, as it is after majorizing the nonnegative square in
Step~3. An additional sharp restriction on \(h\) would require a
separate justification. The cases of zero determinant and zero
frequency require separate treatment as well. The proof of
\eqref{appK:K} alone does not establish these reductions or the rest
of Section~4 of~[W].

\paragraph{Relation to [D].}
Condition~(1.1) of~[D] concerns one fixed \(m\) and a sum over \(j\).
Applying it separately for each \(m\) would incur the \(\ell^1\)-norm
even on the diagonal. The gain in \eqref{appK:K} comes from
\(\|a\|_2^2\) in the diagonal term of the formula in~[H].
Conversely, for a vector supported at a single \(m\sim M\), take
\[
 U=\max\left(1,\frac{R^2}{(R,m)m}\right).
\]
Then
\[
 D_R(a;U)\ll |a_m|\sqrt{1+\frac{\sqrt{(R,m)m}}{R}} .
\]
Choosing \(U_2=\max(1,R/J,R^2/J^3)\) before the final simplification
gives the exceptional factor in [W, (1.9)] in the range
\(mJ\le H^2R\), at the cost of six derivatives.
We make no claim here about a four-derivative version for unrestricted
\(mJ\). Estimate~\eqref{appK:K} does not require that stronger
uniformity.

\subsection*{References for Appendix D}

\begin{description}[leftmargin=2.8em,labelwidth=2.3em,font=\normalfont]
\item[{[W]}] Y.~Wang,
\href{https://hexagonmath.org/pdf/2612.00686v1}{\emph{Exact Endpoint Bounds and Uniform Growing-Order Additive Energy for the Binary Goldbach Exceptional Set}},
Section~3.2, pp.~15--17, and Section~4, pp.~19--20.
Source of the estimate, the test function \(h_{T,U}\) and the
decomposition of the bound.

\item[{[H]}] P.~Humphries,
\href{https://arxiv.org/pdf/1609.06740}{\emph{Density Theorems for Exceptional Eigenvalues for Congruence Subgroups}},
Section~2, especially Theorem~2.3 and the Whittaker expansion.
Trace formula from the spectrum to the geometric side at arbitrary level.

\item[{[Dr]}] S.~Drappeau,
\href{https://arxiv.org/pdf/1504.05549v4}{\emph{Sums of Kloosterman sums in arithmetic progressions, and the error term in the dispersion method}},
Lemma~4.5, (4.13)--(4.19). These formulas include the negative
Fourier indices and the complex conjugations.

\item[{[P]}] A.~Pascadi,
\href{https://www.cambridge.org/core/journals/forum-of-mathematics-pi/article/large-sieve-inequalities-for-exceptional-maass-forms-and-the-greatest-prime-factor-of-n21/DC9B30CB4824955671C7B018C473863A}{\emph{Large sieve inequalities for exceptional Maass forms and the greatest prime factor of \(n^2+1\)}},
\emph{Forum of Mathematics, Pi} \textbf{14} (2026), e8.
Numbering in this appendix follows the journal version. We use its
normalizations and the Deshouillers--Iwaniec large sieves. The original paper is
J.-M.~Deshouillers and H.~Iwaniec,
\href{https://doi.org/10.1007/BF01390728}{\emph{Kloosterman sums and Fourier coefficients of cusp forms}}.

\item[{[F]}] \'E.~Fouvry, E.~Kowalski and P.~Michel,
\href{https://www.epfl.ch/labs/tan/wp-content/uploads/2018/10/Algebraic-Twists-of-Modular-Forms-and-Hecke-Orbits.pdf}{\emph{Algebraic twists of modular forms and Hecke orbits}},
Section~3.1.4. The Petersson formula includes \(k=2\).

\item[{[N]}] NIST Digital Library of Mathematical Functions.
See the formulas for
\href{https://dlmf.nist.gov/10.2.E2}{\(J_\nu\)},
\href{https://dlmf.nist.gov/10.25.E2}{\(I_\nu\)},
\href{https://dlmf.nist.gov/10.27.E4}{\(K_\nu\)},
\href{https://dlmf.nist.gov/10.9.E4}{Poisson's integral} and
\href{https://dlmf.nist.gov/13.18.E9}{the Whittaker function}.

\item[{[D]}] A.~D.~Droll,
\href{https://hexagonmath.org/pdf/2611.01394v1}{\emph{Goldbach's conjecture holds for all but \(O(X^{0.129})\) even numbers up to \(X\)}},
equation~(1.1) and Section~12.
\end{description}

\section{Two complementary factors}

\subsection{Statement and hypotheses}

We give a conditional derivation of estimate \textup{(S)} from Appendix~B,
\S5, in the range required for the kernel in Appendix~A. Our reference is
\href{https://hexagonmath.org/pdf/2612.00686v1}{Yafu Wang, version~1, \S\S2--4}.
The argument uses GRH for Dirichlet \(L\)-functions, classical results
of analysis, and the spectral estimate \textup{(K)} stated below.
Appendix~D gives the argument for \textup{(K)} with \(B=6\).
The twisted sums follow from Appendix~C, \S\S1--2. In \S2 below we also
give a shorter route to the weaker version needed here. We do not assume
Wang's Theorem~1.3(b) or Theorem~7.1.

\paragraph{The spectral input.}
The argument in \S4 of Wang's paper requires Theorem~3.2, equation~(3.9).
Theorem~1.3(a), equation~(1.9), estimates a sum with the first frequency
fixed. Summing absolute values over that frequency forfeits the saving
from replacing \(\|a_m\|_1\) by \(\|a_m\|_2\) in the main term. We identify
the precise step at which this distinction matters, so that the sufficiency
of the input from Appendix~D can be checked independently.

Fix the exponents and thresholds
\[
\begin{gathered}
 s=0.12280499,\qquad t=0.122804995,\qquad s<a<t,\\
 y_b=\tfrac14+\tfrac{3b}{38},\qquad
 \xi=\tfrac{3(a-s)}{76},\qquad y=y_s+\xi=y_a-\xi .
\end{gathered}
\]
For example, \(a=0.1228049925\) gives
\(\xi=7.5\cdot10^{-9}/76>9.86\cdot10^{-11}\).
We allow \(a\) to be decreased provided \(a>s\). Let
\(A\subseteq [X,2X]\cap\mathbb Z\), \(m=|A|\ge X^a\), and set
\[
 \eta=(1+\log(2X))^{-5},\qquad e(x)=\exp(2\pi i x),\qquad
 \widehat A(\alpha)=\sum_{n\in A}e(n\alpha).
\]
Choose a rational approximation measurably, with
\[
 \alpha=l/q+\beta,\qquad (l,q)=1,\qquad q\le\sqrt X,\qquad
 q|\beta|\le X^{-1/2},\qquad B_X(\alpha)=q(1+X|\beta|).
\]
Integrals on the circle use probability measure. It suffices to consider
\[
 \mathcal E=\{\alpha:|\widehat A(\alpha)|\ge\eta m,\ B_X(\alpha)\ge X^{1/120}\}.
\]
Suppose \(YD_1D_2\asymp X\), \(Y,D_1,D_2\ge1\), and \(Y\le X^y\).
Consider the sum
\[
 T(\alpha)=\sum_{\substack{n\in I_0,\ v\in I_1,\ w\in I_2\\nvw\in I}}
 c_X(n)e(nvw\alpha).
\]
The intervals \(I_0,I_1,I_2,I\) lie respectively in
\([Y,2Y]\), \([D_1,2D_1]\), \([D_2,2D_2]\), and \([X/8,2X]\).
The coefficient \(c_X(n)\) counts labelled factorizations
\(n=e_0p_1\cdots p_i\), \(i\in\{1,2\}\), for an arbitrary fixed integer
\(1\le e_0\le 2X\). Each prime lies in a prescribed interval, and
their product satisfies a common interval constraint. We also allow a
linear combination of a bounded number of such weights with bounded
coefficients.

\paragraph{Spectral estimate (K).}
Let \(M,J\ge1/2\), let \(R\ge1\) be an integer, and suppose \(U,H\ge1\),
\(MJ\le H^2R\). Let \(W\) be smooth and supported in \([1/2,5/2]\).
The ranges \(i\sim M,j\sim J\) are \((M,2M],(J,2J]\).
For either sign and arbitrary complex vectors \(a_i,b_j\), we assume
\begin{equation}
\begin{aligned}
 &\left|\sum_{i\sim M,\,j\sim J}a_i b_j
 \sum_{\substack{h\ge1\\(h,R)=1}}W(h/H)S(i,\pm j\overline R;h)\right|\\
 &\quad\ll_\epsilon (2+RHMJU)^\epsilon\|W\|_{C^B}
 H\sqrt R\,\sqrt{1+J/R}\,\|b\|_2\\
 &\qquad{}\times\left(1+\frac{H^2}{MU}\right)^{7/64}
 \left(\|a\|_2+\frac{(MU)^{1/4}}{\sqrt R}G_R(a)^{1/2}\right),\\
 &G_R(a)=\sum_{i,i'}|a_i a_{i'}|(R,i,i')^{1/2},\qquad
 S(u,v;h)=\sum_{x\bmod h}^{*}e\bigl((ux+v\bar x)/h\bigr).
\end{aligned}
\tag{K}
\end{equation}
A bar over a unit in the Kloosterman sum denotes its inverse modulo \(h\).
For \(h=1\) we assign the sum the value \(1\). Any finite integer order
\(B\ge0\) suffices and may depend on the chosen \(\epsilon\). The order
of the choices matters. We take
\[
 \epsilon=\xi/1000,\qquad
 0<r\le\frac{\xi}{10^4(1+B)},\qquad \delta_S=r/2 .
\]
If \textup{(K)} holds for a smaller fixed \(\epsilon\), we may use that
value in the same formulae with the corresponding \(B\).
For the midpoint choice of \(a\) and \(B=6\), one admissible choice is
\(r=10^{-15}\). The parameter \(r\) is internal to this appendix. We
denote the divisor cutoff parameter of Appendix~B by \(r_0\).

\paragraph{Claim.}
Uniformly in the data above, with the constants in \(\asymp\) fixed,
the proposed estimate is
\begin{equation}
 \int_{\mathcal E}|T|^2\,d\alpha\ll \eta^{-2} X^{1-\delta_S}.
 \tag{S}
\end{equation}
Throughout the proof, \(X^{o(1)}\) denotes an admissible loss
\(O_\nu(X^\nu)\) for every fixed \(\nu>0\). The losses in estimates for
discarded ranges can be chosen independently of the \(\epsilon\)
in \textup{(K)}.

\subsection{Two estimates under GRH and a localization argument}

Let \(J_0\subseteq[F,2F]\) be an interval, \(1/2\le F\ll X\),
\(q_0,v_0\ll X^{O(1)}\), \(\chi\) a character modulo \(q_0\), and
\(|u|\le X^5\). Then
\begin{equation}
 \sum_{\substack{j\in J_0\\(j,v_0)=1}}\chi(j)j^{-iu}
 =\mathbf 1_{\chi=\chi_0}\frac{\varphi(q_0v_0)}{q_0v_0}
 \int_{J_0}x^{-iu}\,dx+O(\sqrt F X^{o(1)}).
 \tag{1}
\end{equation}
For a nonprincipal character, the corresponding sum over primes in such
an interval is also \(O(\sqrt F X^{o(1)})\).

Here is a proof of the version we need. Under GRH the function
\[
 L(z,\chi)\left(\frac{z-1}{z+1}\right)^{\mathbf 1_{\chi=\chi_0}}
\]
has a holomorphic logarithm in \(\sigma=\Re z>1/2\), with the branch
fixed on the right. For \(\sigma\ge1/2+\nu/2\) this logarithm is
\(O_\nu(\log(2q_0(2+|\Im z|)))\) by the Borel--Carathéodory theorem on
discs centred at \(2+i\Im z\) with radii \(3/2-\nu/2\) and
\(3/2-\nu/4\). The polynomial growth needed to bound the real part
follows for nonprincipal characters from partial summation and
periodicity. For the principal character it follows from the analogous
formula for \(\zeta\) after removal of its pole, together with the Euler
factors. To the right of \(\sigma=2\) the logarithm is bounded.
Apply the three-lines theorem on \([1/2+\nu/2,2]\) to the logarithm
multiplied by \(\exp((z-iu_0)^2)\). At \(\Im z=u_0\) and
\(\sigma\ge1/2+\nu\) this gives a power of the logarithm with exponent
strictly less than \(1\). Hence \(L\) has subpolynomial growth on the
line \(1/2+\nu\), and \(L'/L\) grows at most logarithmically by Cauchy's
estimate on a wider strip.

We may now shift the Mellin integral from the line \(2\) to \(1/2+\nu\)
for \(L(z+iu,\chi)\) and, for a nonprincipal character, for
\(-L'/L(z+iu,\chi)\). First move the interval endpoints to neighbouring
half-integers without changing the set of integer points. Then smooth
over a width \(X^{-3}\) in the logarithm of the variable.
For \(F<2\) the trivial bound suffices. After division by \(F^\sigma\)
the transform has \(L^1\)-norm \(O(\log X)\). By integration by parts,
the tail for \(|\Im z|>X^{10}\) decays faster than any fixed negative
power of \(X\). The only possible pole in the first integral gives
the stated main integral with an endpoint error \(O(1)\). In the
second sum the contribution of higher prime powers is
\(O(\sqrt F\log^2(2F))\), and partial summation removes the logarithm.
The additional coprimality condition in (1) is imposed by inducing the
character to modulus \(q_0v_0\). For primes it suffices to remove the
prime divisors of \(v_0\). Taking \(\nu\) and the exponent in the
subpolynomial loss arbitrarily small gives (1).

In particular, for \(d\le2X\), nonprincipal \(\chi\), and \(|u|\le X^4\),
\begin{equation}
 \sum_{\substack{k\in J_0\\(k,v_0)=1}}c_X(dk)\chi(k) k^{-iu}
 \ll\sqrt F X^{o(1)}.
 \tag{2}
\end{equation}
After cancelling \((e_0,d)\), the integer \(d'=d/(e_0,d)\) must divide
the product of the labelled primes. If \(d'>1\), at most one free prime
remains. If one factor has two possible assignments, we subtract their
intersection. If the fixed part of the product defining \(k\) is not
a unit modulo \(q_0v_0\), its contribution vanishes. When two free
primes remain, split them into dyadic intervals at scales \(P_1,P_2\)
with \(P_1P_2\ll F\). On each rectangle the product constraints combine
into a single interval. Move the endpoints to half-integers as above
and smooth with width \(X^{-2}\), truncating the Mellin frequency
at \(X^4\). The product of the two prime-sum bounds costs
\(\sqrt{P_1P_2}X^{o(1)}\). Summing over the rectangles proves (2).

\paragraph{Localization.}
Let \(\nu_0\) be a complex measure supported on a fixed compact
subinterval of \((0,\infty)\), with total variation \(O(X^K)\).
Suppose \(\bigl|\int v^{-iu}\,d\nu_0(v)\bigr|\le V_0\) for
\(|u|\le X^3\). For \(X^{-1}\le\Delta\le2X^{-1/2}\) we have
\begin{equation}
 \int_{-\Delta}^{\Delta}\left|\int e(\beta Xv)\,d\nu_0(v)\right|^2d\beta
 \ll \Delta V_0^2+O_A(X^{-A}).
 \tag{3}
\end{equation}
Indeed, duality against \(\|g\|_{L^2[-\Delta,\Delta]}=1\) gives the function
\[
 f(u)=\psi(u)\int_{-\Delta}^{\Delta} g(\beta)e(\beta Xe^u)\,d\beta ,
\]
where the smooth cutoff equals \(1\) on the logarithm of the support.
Plancherel in \(Xe^u\) gives
\(\|f^{(j)}\|_2\ll_j X^{-1/2}(X\Delta)^j\).
Cauchy--Schwarz with weight \(1+(\tau/(X\Delta))^2\) yields
\(\|\widehat f\|_1\ll\sqrt\Delta\), and the tail above \(X^3\) is
\(O_j(X^{-1/2}(X\Delta)^j X^{3(1/2-j)})\).
Fourier inversion with \(j\) sufficiently large in terms of \(K,A\)
proves the assertion.

\subsection{Preliminary truncations and projection onto characters}

Parseval and orthogonality over residue classes give
\begin{equation}
 |\mathcal E|\le\eta^{-2}X^{-a},\qquad
 \int_{\mathcal E}(X/B_X)^2\,d\alpha\ll
 \eta^{-2}X^{1+o(1)}(X^{-a}+X^{-1/120}).
 \tag{4}
\end{equation}
For the second bound, on \(q\asymp Q\), \(B_X\asymp B_0\), extend
the integration to \(|\beta|\ll B_0/(QX)\) and sum
\(|\widehat A(l/q+\beta)/m|^2\) over all residues and denominators
in the block. The diagonal and the divisor bound for a nonzero
difference give \(\ll Q^2/m+QX^{o(1)}\). Multiply by
\(\eta^{-2}(X/B_0)^2\) and sum over scales, using \(Q\ll B_0\).

If \(\max_i D_i>X^{(1-a)/2+r}\), combine the shorter variable with \(n\).
The remaining sum is geometric over an interval. Any constant factor
in the numerator of \(X/j\) is absorbed into the implied constant.
For \(D\ll X^{(1+a)/2-r}\) we use
\[
 \sum_{j\le D}\min(X/j,\|j\alpha\|^{-1})
 \ll (D+X/B_X)(1+\log X)^2 .
\]
On a block \(j\asymp U\) with \(U\le (8q|\beta|)^{-1}\), treat
multiples of \(q\) separately by \(\min(X/j,1/(j|\beta|))\).
Summing the remaining terms by residue classes modulo \(q\) costs
\(O((U+q)\log(2q))\). We have \(q\ll X/B_X\).
For larger \(U\), put \(T_1=(q|\beta|)^{-1}\ge\sqrt X\).
By separation from \(l/q\), a Dirichlet approximation of order
\(\lfloor4T_1\rfloor\) has reduced denominator
\(q'\in[3T_1/4,4T_1]\). In blocks of length \(\le q'/2\) the
points have spacing \(\gg1/q'\). The resulting cost is
\[
 O\bigl((1+U/q')(X/U+q'\log X)\bigr)\ll U\log X .
\]
For \(\beta=0\) the first case suffices. Multiplicities are
\(X^{o(1)}\), so (4) saves \(2r-o(1)\) in the exponent.

Henceforth assume \(\max_i D_i\le X^{(1-a)/2+r}\). Then
\(Y\gg X^{a-2r}\) and \(D_i\gg X^{(1+a)/2-y-r}\).
Replace the three indicators of \(I_1,I_2,I\) by smooth inner cutoffs
of width \(X^{-10r}\) in logarithmic coordinates. For very narrow
intervals we may take the cutoff to be zero. The number of affected
triples is
\[
 \ll X^{o(1)}(X^{1-10r}+X/D_1+X/D_2),
\]
and the multiplicity of each product is \(X^{o(1)}\).
The integral of the squared error is \(O(X^{1-10r+o(1)})\).
In (3), for the measure in the variable \(nvw/X\), separate the smooth
product cutoff by Mellin inversion at logarithmic cost up to \(X^3\)
and with an arbitrary power saving in the tail. The individual
cutoffs have bounded variation. The combined frequency is less
than \(X^4\).

For fixed \(q\), split the sum according to the exact greatest common
divisors \(d_0=(n,q)\), \(d_1=(v,q)\), \(d_2=(w,q)\), writing
\(n=d_0n'\), \(v=d_1v'\), \(w=d_2w'\). Put
\[
 F=Y/d_0,\qquad D=d_0d_1d_2,\qquad h_0=q/(q,D),\qquad
 \Delta_q=2/(q\sqrt X).
\]
In each nonempty sum the rescaled variables have scales at least
\(1/2\). For fixed \(\beta\), decompose the function of \(l\) into
its mean on the units modulo \(q\) and a mean-zero part.
Reduction to the units modulo any divisor \(h\mid q\) has constant
fibre size. Cauchy--Schwarz over the divisors of a fixed \(q\) costs
\(X^{o(1)}\).

\paragraph{The mean.}
After removing the common divisors, each of the three variables is a
unit modulo \(h_0\). The average of the rational phase is therefore
\(\mu(h_0)/\varphi(h_0)\). For \(v',w'\), write the counting measure
on units modulo \(q/d_i\) as Lebesgue measure times the density
\(\varphi(q/d_i)/(q/d_i)\), plus the difference. In any term containing
a density, integration by parts in that variable gives a bound
\[
 \ll \frac{X^{1+o(1)}}{D h_0(1+X|\beta|)}\ll X^{1+o(1)}/B_X.
\]
We have used total variation for the other measures and \(D h_0\ge q\).
Apply (4) before enlarging the arcs. For the product of the two
differences, (1) bounds the Mellin transform without the mean factor by
\[
 X^{o(1)}F\sqrt{D_1D_2/(d_1d_2)}\ll X^{o(1)}\sqrt{FX/D}.
\]
After extending to all units and \(|\beta|\le\Delta_q\), (3) gives
a cost per \(q\) of
\[
 \ll X^{o(1)}q\Delta_q FX/(D h_0^2)\ll X^{1/2+o(1)}Y/q .
\]
Summation costs \(X^{1/2+y+o(1)}\).

\paragraph{The mean-zero part.}
First apply the projection that subtracts the mean over the units.
Then expand \((v',q/d_1)=(w',q/d_2)=1\) by Möbius inversion,
substituting \(v'=t_1x_1\), \(w'=t_2x_2\), \(t_i\mid q/d_i\).
The projection acts on each term separately. Put
\[
 V=Dt_1t_2,\qquad g_0=(q,V),\qquad h=q/g_0,\qquad
 c=V/g_0,\qquad D'_i=D_i/(d_it_i).
\]
We have \((h,c)=1\), \(d_0\mid g_0\), and \(F D'_1D'_2\asymp X/V\).
The rational phase is \(e(lcn'x_1x_2/h)\).
To control the ranges to be discarded, split once more according to
\(b_i=(x_i,h)\) and write \(x_i=b_i z_i\). The reduced modulus of
the phase is \(h'=h/(h,b_1b_2)\). The variables \(n',z_1,z_2\) are
units modulo \(h'\), subject to additional coprimality conditions
modulo \(q/d_0,h/b_1,h/b_2\), respectively.
For \(h'=1\) the projection vanishes. Otherwise expand the phase in
characters of the unit group modulo \(h'\). The principal coefficient
vanishes under projection. By Parseval on the group the sum of the
squared moduli of the remaining coefficients is at most \(1\).
Each nonprincipal character permits the use of (1) or (2) for each of
the three variables. The Mellin transform for a fixed character is
therefore bounded by
\[
 \ll X^{o(1)}\sqrt{F(D'_1/b_1)(D'_2/b_2)}
 \ll X^{o(1)}\sqrt{X/V}.
\]
At fixed \(\beta\), extending to all units and lifting the characters
from \(h'\mid q\) gives the identity
\[
 \sum_{l\bmod q}^*
 \left|\sum_{\chi\ne\chi_0}a_\chi\chi(l)T_\chi(\beta)\right|^2
 =\varphi(q)\sum_{\chi\ne\chi_0}|a_\chi|^2|T_\chi(\beta)|^2 .
\]
Here \(a_\chi\) denotes a coefficient of the phase and \(T_\chi\)
the remaining character sum.
Orthogonality in \(l\) and (3) give a cost per \(q\) of
\(\ll X^{o(1)}q\Delta_q X/V\ll X^{1/2+o(1)}/V\).
Either condition \(q\le X^{1/2-r}\) or \(V>X^r\) suffices to obtain
\(X^{1-r+o(1)}\) after summation. Up to this point we have made no use
of a majorant for the large spectrum.

\subsection{Retained denominators and double Poisson summation}

It remains to consider \(q>X^{1/2-r}\) and \(V\le X^r\). Return to
the sum before the subdivision by \(b_i\). Fix
\(d_0,d_1,d_2,t_1,t_2,g_0\) and a dyadic block \(h\in[H,2H)\), where
\[
 \tfrac12 X^{1/2-2r}\le H\le\sqrt X,\qquad
 F\gg X^{a-3r},\qquad |\beta|\le 2X^{-1+r}.
\]
We have \((n',q/d_0)=1\) if and only if
\((n',g_0/d_0)=(n',h)=1\). For \(\lambda=lcn'\) invertible modulo \(h\),
orthogonality in \(x_1\) gives the exact identity
\[
 \sum_{x_1,x_2\bmod h}e\bigl((\lambda x_1x_2+j_1x_1+j_2x_2)/h\bigr)
 =h\,e(-j_1j_2\bar\lambda/h).
\]
Apply Poisson summation on the residue classes of \(x_1,x_2\).
In real variables \(u_i=x_i/D'_i\), let
\(P_{n',\beta}(u_1,u_2)\) be the product of the three smooth cutoffs
from \S3 and the phase \(e(\beta V n'D'_1D'_2u_1u_2)\).
Its support lies in \([1,2]^2\), and its derivatives of order \(j\)
are \(O_j(X^{11jr})\). Before projection, Poisson summation gives the
factor \(D'_1D'_2/h\) and, for each pair \(j_1,j_2\), the coefficient
\[
 c_X(d_0n')\,\widehat P_{n',\beta}
 (j_1D'_1/h,j_2D'_2/h)\,e(-j_1j_2\overline{lcn'}/h).
\]
We use the negative sign in the Fourier transform on \(\mathbb R^2\).
Terms with \(j_1j_2=0\) vanish under projection. We may restrict
\(|j_i|\le3H X^{12r}/D'_i\) at a cost \(O(X^{-50})\) even after
summation over all indices, by integrating by parts to a sufficiently
high fixed order depending on \(r\). These cutoffs are fixed within
each \(H\)-block, preserving smooth dependence on \(h/H\).

Grouping by \(k=j_1j_2\ne0\) and factoring out \(D'_1D'_2/h\), we
obtain the projection of
\[
 Z_h(l)=\sum_{\substack{n'\in I_0/d_0\\(n',g_0/d_0)=(n',h)=1}}
 \sum_{0<|k|\le K} B_{n',k}(h/H)e(-k\overline{lcn'}/h).
\]
The coefficient \(B_{n',k}(u)\) sums the transforms above, including
the factor \(c_X(d_0n')\) and omitting the rational phases, with
\(h\) replaced by \(Hu\). Thus
\[
 K\ll \frac{H^2 X^{24r}}{D'_1D'_2}\ll F X^{25r},\qquad
 \sup_{1/3\le u\le3}|B_{n',k}^{(j)}(u)|\ll_j X^{12jr+o(1)} .
\]
The second bound follows by counting the divisors of \(|k|\) and
differentiating the Fourier kernel. For fixed \(u\) each frequency in
the transform is \(O(X^{12r})\).

Split the square of the projection using
\[
 |Z_h-\operatorname{avg}Z_h|^2
 \le 2|Z_h|^2+2|\operatorname{avg}Z_h|^2 .
\]
For any \(K\), the sum of the absolute values of the Ramanujan sums
over \(0<|k|\le K\) is at most \(2K\tau(h)\), since
\(|c_h(k)|\le(h,k)\). Thus
\(|\operatorname{avg}Z_h|\ll FK X^{o(1)}/H\).
After summation over \(h\) and the units, and division by \(g_0H^2F^2\),
but before inclusion of the factor \((D'_1D'_2/H)^2\), this gives
\begin{equation}
 \ll K^2H^{-2}X^{o(1)}\ll X^{2y-1+54r+o(1)} .
 \tag{5}
\end{equation}
We do not multiply this mean term by the spectral majorant.

\subsection{Joint summation over the two frequencies}

Write \(\sigma=32a/57\), \(\lambda_0=a-\sigma=25a/57\).
Partition \(A\) into nonempty pieces \(A_i\) lying in intervals
of length \(X^{1-\sigma}\). There are \(O(X^\sigma)\) pieces. Put
\[
 W_A(\alpha)=\frac{1}{\eta^2 m}\sum_i
 \frac{|\widehat A_i(\alpha)|^2}{|A_i|}
 =\sum_f w_f e(f\alpha).
\]
Cauchy--Schwarz gives \(W_A\ge1\) on \(\mathcal E\).
The coefficients satisfy
\[
 w_f\ge0,\quad \sum_f w_f=\eta^{-2},\quad
 \max_f w_f\ll\eta^{-2}X^{-\lambda_0},\quad
 w_f=0\quad\text{for }|f|>X^{1-\sigma}.
\]
Indeed, each difference occurs at most \(|A_i|\) times in piece \(i\).
For a partition into consecutive blocks of
\(\lfloor X^{1-\sigma}\rfloor\) integers, there are at most
\(3X^\sigma\) nonempty pieces for large \(X\). The implied constant
in the maximum bound can therefore be taken to be three.

\paragraph{Uniformity over the packets.}
For the comparison in \texttt{Retained.cancellation} we must allow
every \texttt{Packet} of the formal statement at its fixed midpoint
parameters. More generally, the rest of the argument works for any
finite Fourier polynomial \(W_A\) with the same nonnegativity,
majorization, nonnegative coefficients, mass and support as above,
provided its coefficients satisfy
\[
 \left(\sum_{f\in D'}|w_f z_f|^2\right)^{1/2}
 \le\sqrt3\,\eta^{-2}X^{-\lambda_0/2}
 \qquad (D'\subset\mathbb Z\text{ finite},\ |z_f|=1).
\]
Here coefficients absent from the polynomial are taken to be zero.
For the partition this follows by bounding the sum of squares by
the maximum times the mass. For a general packet use the
\texttt{twist} bound. Taking \(D'=\{0\}\) and \(z_0=1\) gives
\[
 |w_0|\le\sqrt3\,\eta^{-2}X^{-\lambda_0/2}.
\]
Only this weaker bound at zero is used below.

Insert \(W_A(l/(g_0h)+\beta)\) only in the nonnegative term
\(|Z_h(l)|^2\). Extend to all \(l\bmod g_0h\) with \((l,h)=1\)
and all \(h\) with \((h,c)=1\). Use a nonnegative smooth weight
\(W(h/H)\) supported in \([1/2,5/2]\) and majorizing \((h/H)^{-2}\)
on \([1,2]\). The condition \((h,c)=1\) must be retained for the
inverse to exist. The remaining conditions on \(q\) may be dropped,
since \(Z_h\) with the fixed parameters is defined for the additional
values of \(h\) as well. Extend integration to the common interval in
\(\beta\) from \S4. There is now no \(h\)-dependent cutoff in \(\beta\).

More explicitly, on the circle use the signed representative of
\(\beta\) with \(|\beta|\le2X^{-1+r}\).
For each choice of the six fixed indices and the block, include one
slice for every \(h\) in the support of \(W(h/H)\) with \((h,c)=1\).
Its numerator subset consists of the original admissible lifts giving
points of \(\mathcal E\) for the chosen approximation. Take that subset
empty on additional moduli. Before majorization give the slice weight
\((D'_1D'_2/H)^2W(h/H)\) times the nonnegative constants from splitting
the square and applying Cauchy--Schwarz. Any divisor-count cost depending
on \(q\) is replaced by a uniform upper bound \(X^{o(1)}\) before
extending the sum. The slice count is finite and independent of the
shift. The transforms are continuous in the signed shift, and the
numerator restrictions are measurable, giving integrability of the
restricted energies. After majorization, the sums run over \emph{all}
lifts coprime to \(h\), including those at the additional moduli.
This retains a smooth modulus weight. The projected mean in (5) has
already been set aside.

Each unit modulo \(h\) has \(g_0\) lifts. Summing the phase
\(e(fl/(g_0h))\) over them gives zero unless \(g_0\mid f\).
In the latter case the result is \(g_0\) times \(e((f/g_0)l/h)\).
Expanding the square therefore gives, for each pair \(n_1,n_2\)
of values of \(n'\), a Kloosterman sum
\[
 g_0 S(f/g_0,-d\overline R;h),\qquad
 R=cn_1n_2,\qquad d=k_1n_2-k_2n_1,\qquad(h,R)=1 .
\]
The constraints \((n_i,g_0/d_0)=1\) and the intervals for \(n_i\)
are independent of \(h\).

\paragraph{Sizes of the determinant fibres.}
For \(g=(n_1,n_2)\) and fixed \(d\), there are \(O(1+Kg/F)\)
pairs \(k_1,k_2\), since consecutive solutions differ by
\((n_1/g,n_2/g)\). There are \(O(K^2)\) pairs in total.
The vector \(b_d(u)\) obtained by grouping the products
\(B_{n_1,k_1}(u)\overline{B_{n_2,k_2}(u)}\) satisfies
\begin{equation}
 \|\partial_u^j b(u)\|_2
 \ll_j K\sqrt{1+Kg/F}\, X^{12jr+o(1)}
 \ll_j F\sqrt g X^{(38+12j)r+o(1)} .
 \tag{6}
\end{equation}
Multiply by a smooth cutoff supported in \((1/3,3)\) and equal to
\(1\) on \([1/2,5/2]\). In the Fourier series of period \(4\), the
vector coefficient of index \(\ell\) satisfies (6) with \(j=B+2\),
multiplied by \(O_B((1+|\ell|)^{-B-2})\).
The \(C^B\)-norm of the weight \(W(u)e(\ell u/4)\) costs
\(O_B((1+|\ell|)^B)\). The sum over \(\ell\) converges.

\paragraph{The nondegenerate contribution.}
Split \(d\ne0\) and \(f/g_0\ne0\) by sign and into dyadic blocks at
scales \(J\) and \(M\), respectively, including the scale \(1/2\).
When the first frequency is negative, substitute \(l\mapsto-l\).
This also negates the inverse, so the second sign is reversed.
For a first frequency of sign \(\varepsilon_1\) and a determinant
of sign \(\varepsilon_2\), the sign in \textup{(K)} is
\(-\varepsilon_1\varepsilon_2\).
Take \(a_i=w_{\varepsilon_1 g_0 i}e(\varepsilon_1 g_0 i\beta)\) and
\(U=X^{1-\sigma}/M\ge1\). The vector \(a_i\) is common to all
\(n_1,n_2\) in the given block. The map
\(i\mapsto\varepsilon_1 g_0 i\) is injective, so mass and the twist
bound give
\[
 \|a\|_1\le\eta^{-2},\qquad \|a\|_2\ll\eta^{-2}X^{-\lambda_0/2}.
\]
The restrictions \(F^2\ll R\ll F^2X^r\) and \(J\ll F^2X^{25r}\)
give
\[
 \begin{gathered}
 \frac{MJ}{H^2R}\ll X^{-\sigma+29r}<1,\qquad
 H\sqrt R\sqrt{1+J/R}\ll HF X^{13r},\\
 \left(1+\frac{H^2}{MU}\right)^{7/64}\ll X^{7\sigma/64}.
 \end{gathered}
\]
The bound \(2+RHMJU\ll X^5\) suffices. For summation over \(n_1,n_2\)
we use
\[
 \sum_{n_1,n_2\asymp F}g\ll F^2\log(2F),\qquad
 \sum_{n_1,n_2\asymp F}G_R(a)\ll c^{1/2}F^2 X^{o(1)}\|a\|_1^2 .
\]
The first bound follows by counting common divisors. For the second,
use \((R,i,i')\le c(n_1,i,i')(n_2,i,i')\) and
\(\sum_{n\asymp F}(n,u)^{1/2}\ll F\tau(u)\).
Cauchy--Schwarz therefore yields
\[
 \sum_{n_1,n_2\asymp F}\sqrt g\, G_R(a)^{1/2}
 \ll c^{1/4}F^2 X^{o(1)}\|a\|_1 .
\]

After division by \(g_0H^2F^2\), the bound from \textup{(K)} and (6),
with \(\theta=7/64\), is
\begin{equation}
 \begin{aligned}
 &\ll \eta^{-2} X^{(80+12B)r+5\epsilon+o(1)}\\
 &\qquad{}\times\left(X^{2y-1/2+\sigma\theta-\lambda_0/2}
       +X^{y-1/4-(1/4-\theta)\sigma}\right).
 \end{aligned}
 \tag{7}
\end{equation}
Indeed, before normalization, omitting \(g_0\) and setting aside the
losses in \(r,\epsilon\), the bound is
\[
 \eta^{-2} HF^4 X^{\sigma\theta}
 \left(X^{-\lambda_0/2}+X^{(1-\sigma)/4}/F\right).
\]
Measured in units of \(r\), the losses are \(38+12(B+2)\) from (6),
\(13\) from the level factor, at most \(1/4\) from \(c^{1/4}\),
and another \(2\) when bounding \(H^{-1}\). The total is less
than \(80+12B\). The two critical exponents in parentheses in (7)
are precisely \(-2\xi\) and \(-\xi\). Replacing \(\|a\|_2\) by
\(\|a\|_1\) in the first gives \(-2\xi+\lambda_0/2>0\). This
explains why this argument requires an estimate that sums both
frequencies jointly.

\paragraph{Zero frequencies.}
For \(d=0\) the total number of quadruples \(n_1,n_2,k_1,k_2\)
is \(\ll F^2X^{25r+o(1)}\), by the bound on the number of solutions
for fixed \(d\) and the sum over \(g\).
For \(j\ne0\), grouping by divisors gives
\(\sum_{h\le 3H}|c_h(j)|\ll H\tau(|j|)\).
For \(d\ne0\) multiplication by \(\overline R\) does not affect the
greatest common divisor with \(h\).
On the filter \(g_0\mid f\), the quotient \(f/g_0\) vanishes exactly
when \(f=0\). Its coefficient mass at zero, after removing the lift
factor, is at most \(|w_0|\), and is zero if that frequency is absent.
The surviving nonzero coefficients have total mass at most
\(\eta^{-2}\). The table gives bounds after
division by \(g_0H^2F^2\), suppressing the factor \(\eta^{-2}X^{o(1)}\).

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Case & Bound & Estimate used\\
\midrule
\(d=f=0\) & \(X^{-\lambda_0/2+25r}\) &
\(\sum_{h\le3H}\varphi(h)\ll H^2\) and \(w_0\)\\
\(d\ne0,\ f=0\) & \(X^{2y-1/2-\lambda_0/2+52r}\) &
\(F^2K^2\) quadruples, Ramanujan sum and \(w_0\)\\
\(d=0,\ f\ne0\) & \(X^{-1/2+27r}\) &
Ramanujan sum and \(\sum_f w_f\)\\
\bottomrule
\end{tabular}
\end{center}

In the middle row
\[
 2y-\tfrac12-\lambda_0/2+52r
 =-\tfrac7{64}\sigma-2\xi+52r
 =-7a/114-2\xi+52r .
\]
For \(B=6\) all three exponents, in particular
\(-\lambda_0/2+25r\) and the displayed exponent, are strictly below
\(-\xi+152r+5\epsilon\) from (7). Thus the larger allowance for
\(w_0\) leaves the maximum unchanged. The midpoint comparisons and
the normalized bounds in this table are checked in
\path{PacketZero.lean} after the arithmetic estimates supplying the
three factors have been assumed.

\subsection{Total cost and application to the transfer argument}

Restoring the factor \(g_0(D'_1D'_2/H)^2H^2F^2\) costs
\(\ll g_0X^2/V^2\le X^2\). The common \(\beta\)-range has length
\(\ll X^{-1+r}\). There are \(\ll X^{6r}\log X\) choices of the
six fixed indices and the block \(H\). Even charging this number
twice, once by Cauchy--Schwarz and once when summing the integrals,
the loss in the exponent, including the width in \(\beta\), is at
most \(13r+o(1)\). Hence the largest contribution from (5), (7)
and the table is bounded by
\[
 \eta^{-2}X^{1-\xi+(93+12B)r+5\epsilon+o(1)}
 \ll\eta^{-2}X^{1-\xi/2}.
\]
In the remaining ranges the smallest saving is \(r-o(1)\).
This gives \textup{(S)} with the stated \(\delta_S\).
The implied constant and the threshold for sufficiently large \(X\)
depend on the fixed parameters. We obtain no numerical threshold.

\paragraph{Comparison with the formal budget.}
At the midpoint, with \(B=6\) and \(r=10^{-15}\), put
\(\omega=-\xi+152r+5\epsilon\), the value of \texttt{Joint.worst}.
For each fixed shift the weighted sum of the complete forms is at
most \(X^{2+\omega+12r+r/8}\) for large \(X\), uniformly over the
packets. Here \(12r\) pays twice for the six indices, and \(r/8\)
absorbs the constants, the logarithmic factors and the subpower losses.
The common shift interval has measure at most \(X^{-1+r+r/8}\).
Thus the final exponent relative to \(X\) is at most
\[
 \omega+13r+r/4
 =-\xi+165r+5\epsilon+r/4
 =-\frac{7449941}{76000000000000000}<-\xi/2.
\]
The bounds for the discarded characters, the mean, the long variable
and smoothing give \(O(X^{1-r+o(1)})\), eventually bounded by
\(X^{1-3r/4}\). These are the two budgets used in
\texttt{Retained} and \texttt{Localized}. Their analytic verification
remains external to the formal argument.

\paragraph{Passage to Appendix B.5.}
Let \(\delta_L\) be the saving from Appendix~F. For a common power
in the packet comparison choose \(0<\delta\le\min(\delta_S,\delta_L/2)\),
then take
\[
 0<r_0<\min(\xi/4,\delta/32),\qquad 0<\gamma<\delta/32
\]
and decrease both further as required by the individual thresholds
and by the marked groups in Appendix~F.
Those groups use the additional condition \(v>a\) verified in \S F.6.
For the two complementary factors, \(2r_0+\gamma<\delta/4\)
covers the number of pieces even with logarithmic subdivisions. After extracting a divisor \(q_i\le X^{r_0}\) from
either complementary factor, its range remains an interval once the
relative cutoffs have been frozen. Both divisors enter
\(e_0=q_1q_2\). The resulting short variable satisfies
\(Y\ll X^{y_s+2r_0}<X^y\) for large \(X\). The two primes are
subject to separate interval restrictions and, where applicable, a
restriction on their product. For unordered complementary factors we
include the two orders symmetrically with multiplier \(1/2\).
Once squarefreeness is relaxed, we also count factorizations with
repetition. In any range originally requiring two distinct primes,
allowing repetition affects only integers divisible by \(p^2\) for
some \(p\ge Z\), of which there are \(O(X/Z)\).

It is important to retain the narrow approximation of Appendix~B.
Its height on \(\mathcal S'\) exceeds \(X^{1/120}\), so
\textup{(S)} applies there with the same choice of fraction.
The square of the number of sums is \(X^{4r_0+2\gamma+o(1)}\).
Multiplying the bound in \textup{(S)} by this factor still leaves
a saving of at least \(\delta_S/2\) for large \(X\).
The error from freezing the cutoffs is estimated separately before
this summation. Near a single wall
\(|\log d-b\log n|\ll X^{-\gamma}\), \(0<b<1\), with \(n\asymp X\),
we have \(d\asymp X^b\) and \(O(1+X^{1-\gamma}/d)\) admissible
multiples per \(d\). Thus the cost in squared norm is
\(X^{1-\gamma+o(1)}\) when \(\gamma<1-b\) for each of the finitely
many walls. This completes the conditional derivation of this part
of the column estimate from the hypotheses of \S1.

\paragraph{Scope.}
The derivation does not assume Wang's (1.11). It covers the fixed
negative power of the logarithm used as the spectral threshold and
sets \(A\) in the full dyadic block. Extending it to all the weights
and parameters of Theorem~1.3(b) would require further justification.
A Lean formalization would also need, among other ingredients, GRH,
the spectral input, Poisson summation and the Mellin transform estimates.

\section{The large spectrum for two groups of marked factors}

\subsection{Statement of estimate L and scope of the argument}

We derive the case of input \textbf{L} used in \S B.5.
The initial reduction follows
\href{https://hexagonmath.org/pdf/2612.00686v1}{Wang, version~1,
Lemma~5.1 and Proposition~5.2}. We use the lower bound for the primes
in the second marked group to arrange coprimality before taking a
square. A second Poisson summation then permits a direct application
of the Kuznetsov formula at infinity at a single level.
We use the spectral estimates specified in \S F.5 and the
\href{https://doi.org/10.1090/S0894-0347-02-00410-1}{Kim--Sarnak bounds,
Appendix~2 to Kim's paper}, both at the finite places and at infinity.
Put \(\vartheta=7/32\), twice the exponent \(7/64\).
The argument is external to Lean and uses no GRH.

Let \(0<a<1\), \(R=X^u\), \(S=X^v\) and \(D=RS\).
Suppose that \((u,v)\) ranges over a fixed compact subset of the region
\begin{equation}
\begin{gathered}
 u>0,\quad v>a,\qquad 2u+v<1,\qquad 2u+5v<2-(1-a)\vartheta,\\
 (2+2\vartheta)u+(5-2\vartheta)v<2,\qquad 4u+5v<3.
\end{gathered}
\tag{F.1}\label{appL:eq1}
\end{equation}
Write \(r\sim R\) for \(R<r\le2R\), and put \(e(z)=\exp(2\pi iz)\).
Let \(b_r,c_s\) be coefficients of modulus at most \((\log X)^C\) that vanish at even indices.
Assume also that \(c_s=0\) unless every prime divisor of \(s\)
is at least \(X^{3/25}\). The last two upper inequalities in
\eqref{appL:eq1} are retained for comparison with the certificate.
The estimate below uses only the first two upper inequalities.
Let \(\psi\) be smooth, supported in a fixed compact subset of \((0,\infty)\), with
\(\|\psi^{(j)}\|_\infty\ll_j X^{j\omega}\) for every \(j\ge0\). Define
\[
 T(\alpha)=\sum_{r\sim R,\ s\sim S} b_rc_s
 \sum_{k\ge1}\psi(rsk/X)e(rsk\alpha).
\]
Choose measurably any reduced fraction \(b/q\) with \(q\le\sqrt X\) and
\(\|\alpha-b/q\|\le2/(q\sqrt X)\), where \(\|\cdot\|\) denotes distance to the nearest integer.
Put \(B_X(\alpha)=q(1+X\|\alpha-b/q\|)\).

For every sufficiently small fixed \(0<\rho<1/60\) there exist \(\omega,\delta>0\)
such that for every \(A\subset[X,2X]\cap\mathbb Z\) with \(m=|A|\ge X^a\)
and every \(0<\eta\le1\), the estimate in question is
\begin{equation}
 \int_{\{|\widehat A(\alpha)|\ge\eta m,\ B_X(\alpha)\ge X^\rho\}}
 |T(\alpha)|^2\,d\alpha\ll \eta^{-2}X^{1-\delta},
 \qquad \widehat A(\alpha)=\sum_{n\in A}e(n\alpha).
\tag{L}\label{appL:main}
\end{equation}
Integration is on \(\mathbb R/\mathbb Z\) with total mass one.
The implied constants are uniform for the fixed compact set of exponents and the fixed derivative bounds.

\subsection{Removing the zero frequency}

Let \(\sigma>0\) be a common lower bound for the six margins in \eqref{appL:eq1},
decreased if necessary so that \(\sigma\le1/10\). Then \(D\le X^{1-\sigma}\).
Fix
\[
 \rho<\sigma/4,\qquad 0<\tau<\min(a,\sigma)/10,\qquad
 0<\nu<\min(\rho,\tau,\sigma)/100.
\]
We choose the remaining parameters smaller still, in particular \(\omega<\rho/4\).

Partition the interval into consecutive blocks of \(\lfloor X^{1-a+\tau}\rfloor\) integers,
allowing a shorter final block. Denote the nonempty intersections with \(A\) by \(A_i\)
and put \(m_i=|A_i|\). By Cauchy--Schwarz,
\[
 W(\alpha)=\frac{1}{\eta^2 m}\sum_i\frac{|\widehat A_i(\alpha)|^2}{m_i}
 =\sum_f w_f e(-f\alpha)\ge\frac{|\widehat A(\alpha)|^2}{\eta^2m^2}.
\]
The coefficients \(w_f\) are even in \(f\) and nonnegative.
Their sum is \(M=\eta^{-2}\). Counting the blocks gives \(w_0\ll M X^{-\tau}\),
and \(w_f=0\) for \(|f|>X^{1-a+\tau}\).
Write \(\gamma_d=\sum_{rs=d}b_rc_s\), retaining the original ranges.
Then \(\gamma_d\ll X^{o(1)}\), with support on odd \(d\) in \(D<d\le4D\).
The divisor bound also gives \(O(X^{o(1)})\) for the Fourier coefficients of \(T\).

In \(\int W|T|^2\), the term \(f=0\) contributes \(O(MX^{1-\tau+o(1)})\)
by Parseval's identity. For fixed \(f\ne0\) we must solve \(d_1k_1-d_2k_2=f\).
Writing \(g=(d_1,d_2)\), we necessarily have \(g\mid f\).
The contribution of \(g>X^\nu\), before multiplication by \(w_f\), is \(O(X^{1-\nu+o(1)})\).
Indeed, \(d_1k_1\ll X\) is a multiple of \(g\) and determines the second product,
and \(|f|\) has \(X^{o(1)}\) divisors.

For \(g\le X^\nu\) write \(d'_i=d_i/g\), \(x=X/g\) and \(F=f/g\).
Set \(\Psi_f(y)=\psi(y)\overline{\psi(y-f/X)}\), with the Fourier convention
\(\widehat\Psi(\xi)=\int\Psi(y)e(-y\xi)\,dy\).
After factoring out \(\gamma_{d_1}\overline{\gamma_{d_2}}\), Poisson summation
in the class \(k_1\equiv F\overline{d'_1}\pmod{d'_2}\) gives
\begin{equation}
 \frac{x}{d'_1d'_2}\sum_{j\in\mathbb Z}
 \widehat\Psi_f\!\left(\frac{jx}{d'_1d'_2}\right)
 e\!\left(\frac{jF\overline{d'_1}}{d'_2}\right).
\tag{F.2}\label{appL:eq2}
\end{equation}
A bar over an integer in a phase denotes the modular inverse.
The support forces both \(k_i\) to be positive.
Let \(\mathcal P(f)\) denote the sum of the terms \(j\ne0\), including the coefficients
and the restriction \(g\le X^\nu\).

For \(j=0\) we may restore the larger divisors \(g\mid f\) at a cost of \(O(X^{1-\nu+o(1)})\).
There are \(O((D/g)^2)\) pairs of multiples of \(g\), each with weight \(O(Xg/D^2)\)
apart from the coefficients. Defining
\[
 c_q(f)=\sum_{\substack{b\bmod q\\(b,q)=1}}e(bf/q)
 \quad\text{and using}\quad
 \sum_{q\mid g}c_q(f)=g\mathbf 1_{g\mid f},
\]
we obtain
\[
 X\widehat\Psi_f(0)\sum_{q\ge1}c_q(f)|H_q|^2,
 \qquad H_q=\sum_{d:\,q\mid d}\frac{\gamma_d}{d}\ll X^{o(1)}/q.
\]
The tail \(q>X^\nu\) costs the same. Möbius inversion gives
\(|c_q(f)|\le\sum_{h\mid(q,f)}h\), so that
\[
 \sum_{q>X^\nu}\frac{|c_q(f)|}{q^2}
 \le\sum_{h\mid |f|}\frac1h\sum_{k>X^\nu/h}k^{-2}\ll X^{-\nu+o(1)}.
\]
For \(q\le X^\nu\) we also include \(f=0\).
Since \(c_q(0)\le q\), the weighted cost is \(O(MX^{1-\tau+o(1)})\).

Up to an error smaller than any prescribed negative power of \(X\) times \(M\),
the retained terms give the integral over the disjoint arcs
\[
 \alpha=b/q+\beta,\qquad (b,q)=1,\qquad q\le X^\nu,\qquad
 |\beta|\le X^{-1+\rho/2}.
\]
Indeed, distinct centres are separated by at least \(X^{-2\nu}\).
Any other reduced fraction with denominator \(q'\le\sqrt X\) satisfying the wider
approximation condition would imply
\(1\le 2q/\sqrt X+qq'X^{-1+\rho/2}=o(1)\).
On these arcs \(B_X<X^\rho\).
For any fixed \(B>0\), Poisson summation in \(k\) gives
\[
\begin{aligned}
 T(b/q+\beta)
 &=X\sum_d\frac{\gamma_d}{d}\sum_{\ell\in\mathbb Z}
 \widehat\psi\!\left(X(\ell/d-b/q-\beta)\right)\\
 &=XH_q\widehat\psi(-X\beta)+O_B(X^{-B}).
\end{aligned}
\]
Unless \(\ell=db/q\), the argument has modulus \(\gg X/(Dq)\gg X^{\sigma-\nu}\),
and successive arguments are spaced \(X/d\) apart.
Integration by parts gives decay of order \((1+|\xi|/X^\omega)^{-k}\) for arbitrary \(k\).
By the same decay, after taking the squared modulus of the main term
and multiplying by \(W\le M\), we may integrate over the entire real line
with a total error \(O_B(MX^{-B})\). Plancherel's identity gives
\[
 X^2\int_{\mathbb R}|\widehat\psi(-X\beta)|^2e(-f\beta)\,d\beta
 =X\widehat\Psi_f(0).
\]
Summing over \(b\) gives \(c_q(-f)=c_q(f)\).
Subtracting the integral over these arcs and using \(W|T|^2\ge0\),
we bound the left-hand side of \eqref{appL:main} by
\begin{equation}
 \sum_{0<|f|\le X^{1-a+\tau}}w_f|\mathcal P(f)|+O(MX^{1-\nu+o(1)}).
\tag{F.3}\label{appL:eq3}
\end{equation}

\subsection{Cauchy--Schwarz and the determinant}

Fix \(f\ne0\) in \eqref{appL:eq3}.
In the factorization \(d_2=rs\) omit those terms for which
\((s,f)>1\). This affects only the estimation of \(\mathcal P(f)\),
after the arc subtraction. To bound the deleted part, first include
all Poisson modes. For each prime \(p\mid f\) that can divide \(s\),
the product \(d_2k_2\ll X\) is a multiple of \(p\ge X^{3/25}\)
and determines \(d_1k_1\). Divisor bounds give a total
\(O(X^{1-3/25+o(1)})\), including all choices of \(p\).
For the deleted zero mode at a fixed \(g\mid f,\ g\le X^\nu\),
there are \(O(D/g)\) choices of \(d_1\) and \(O(D/p)\) choices
of \(d_2\), with weight \(O(X^{1+o(1)}g/D^2)\) per pair.
Summation over \(p,g\) gives the same bound. Subtracting these
two estimates therefore controls the omitted nonzero modes.
In this section and the next we absorb the restriction \((s,f)=1\)
into \(c_s\) for this fixed shift.

Fix \(g\mid f\) with \(g\le X^\nu\). We may restrict attention to odd \(g\),
since both \(d_i\) are odd on the support of \(\gamma\).
In \(d_2=rs\), fix \(g_1=(r,g)\) and \(g_2=g/g_1\).
Then \(r=g_1r'\), \(s=g_2s'\), \((r',g_2)=1\) and \(d'_2=r's'\).
These conditions are equivalent to the original divisibility conditions
even when \(g\) contains repeated prime factors.
For \(d_1\) the coefficient remains \(\gamma_{g d'_1}\).
We now denote \(d'_1,r',s'\) by \(d,r,s\), respectively, and use the scales
\[
 P=R/g_1,\qquad V=S/g_2,\qquad H=PV=D/g.
\]
Put \(J=\lfloor X^\kappa H^2/x\rfloor\), where \(0<\kappa<\min(a,\sigma)/1000\) and \(\omega<\kappa/2\).
We discard \(|j|>J\) in \eqref{appL:eq2} with error \(O_B(X^{-B})\) for every \(B>0\).
For such \(j\) we have \(|j|x/H^2>X^\kappa\), and the decay from \S F.2
gives a summable tail in \(j\) with only polynomially many remaining indices.
If \(J=0\), there is nothing further to estimate. Otherwise,
\[
 J/V\le X^\kappa P^2V/x=X^\kappa R^2 S/(g_1 X)\le X^{\kappa-\sigma}.
\]
After extracting \(x/H^2\), the amplitude for \(s,j\), in the variables
\(z=d/H\), \(w=r/P\) and \(\ell_s=s/V\), is
\[
 A_{s,j}(z,w)=\frac{1}{zw\ell_s}
 \widehat\Psi_f\!\left(\frac{jx}{H^2zw\ell_s}\right).
\]
Thus the truncated sum is exactly
\[
 \frac{x}{H^2}
 \sum_{\substack{H<d\le4H,\ r\sim P\\ (r,g_2)=1,\ 2\nmid r}}
 \gamma_{gd}\overline{b_{g_1r}}
 \sum_{\substack{s\sim V,\ (d,rs)=1\\0<|j|\le J}}
 \overline{c_{g_2s}} A_{s,j}(d/H,r/P)
 e\!\left(\frac{jF\bar d}{rs}\right).
\]

Let \(\chi(z,w)\ge0\) be a fixed smooth function, independent of the parameters,
with compact support in the positive quadrant and \(\chi\ge1\) on \([1,4]\times[1,2]\).
Apply Cauchy--Schwarz in the pair \((d,r)\).
The sum of the squared moduli of \(\gamma_{gd}\overline{b_{g_1r}}\) is at most \(HPX^{o(1)}\),
so the part of \(\mathcal P(f)\) under consideration has modulus at most
\[
 X^{o(1)}\frac{x\sqrt{HP}}{H^2}\sqrt{\Sigma}
 =X^{o(1)}\frac{x}{PV^{3/2}}\sqrt{\Sigma},
\]
where
\[
 \Sigma=\sum_{d,r\ge1}
 \chi(d/H,r/P)
 \left|\sum_{\substack{s\sim V,\ (d,rs)=1\\0<|j|\le J}}
 \overline{c_{g_2s}} A_{s,j}(d/H,r/P)
 e\!\left(\frac{jF\bar d}{rs}\right)\right|^2.
\]
The nonnegative square allows us to extend both outer variables
to all positive integers, removing \((r,g_2)=1\) and the restriction
to odd \(r\). The coprimality conditions inside the square remain.

After expansion, put \(g_0=(s,s')\in[G,2G)\) for dyadic \(1\le G\le2V\),
and write \(s=g_0\ell\), \(s'=g_0\ell'\), \((\ell,\ell')=1\) and \(U=V/G\ge1/2\).
Then \(\ell,\ell'\asymp U\) and \(Q=g_0\ell\ell'\asymp V^2/G\), with \(Q\) odd.
Each of \(s,s'\) is coprime to \(f\) on the support of the
modified coefficients, so \((Q,F)=1\).
The combined phase is \(e(Fn\bar d/(rQ))\), where \((d,rQ)=1\) and
\(n=j\ell'-j'\ell\). Indeed, \(\operatorname{lcm}(rs,rs')=rQ\), so the inverse of \(d\)
modulo \(rQ\) reduces to the inverse modulo either smaller modulus.
The ratios \(rQ/(rs)\) and \(rQ/(rs')\) are \(\ell'\) and \(\ell\), respectively.

For \(n=0\), the pair \((j,j')=k(\ell,\ell')\) has \(O(J/U)\) possible values with \(k\ne0\).
Each block therefore contains \(O(GU^2 J/U)=O(JV)\) quintuples \((g_0,\ell,\ell',j,j')\).
Summing over \(d,r,G\) gives the bound for the zero determinant
\[
 \frac{|\Sigma_0|}{P^2V^3}
 \ll X^{o(1)}\frac{HPJV}{P^2V^3}=X^{o(1)}J/V.
\]

\subsection{Separation of the amplitude and the precise spectral input}

For \(n\ne0\) we separate the two signs of \(n\) and split the range of \(Q\)
into a bounded number of intervals \((Z,2Z]\) with \(Z\asymp V^2/G\).
We need the coefficients indexed by \((|n|,Q)\) to be independent of \(d,r\).
To this end, apply a smooth partition of unity to the product
\[
 \chi(z,w)A_{s,j}(z,w)\overline{A_{s',j'}(z,w)}
\]
on a fixed number of rectangles, each with closure contained in some
\((z_\circ,2z_\circ)\times(w_\circ,2w_\circ)\), where \(z_\circ,w_\circ\asymp1\).
On each rectangle introduce the variables \(\log z,\log w\).
Every derivative of total order \(k\) in these variables is \(O_k(X^{k\kappa})\).
Indeed, \(|jx|/H^2\le X^\kappa\), and each derivative of \(\widehat\Psi_f\)
is bounded, up to a constant depending on its order, by a uniformly bounded absolute moment of \(\Psi_f\).

The Fourier transform in these two variables is therefore \(O(1)\),
and at frequency \((\xi,\lambda)\) it is also
\(O_k(X^{k\kappa}(1+|\xi|+|\lambda|)^{-k})\).
We retain \(|\xi|,|\lambda|\le X^{2\kappa}\), a region of measure \(O(X^{4\kappa})\).
After all summations the tail contributes \(O_B(X^{-B})\) for any \(B>0\),
since the number of terms is polynomial in \(X\).
Before truncating, multiply the Fourier inversion formula by a second smooth cutoff
equal to one on the support of the given piece and still supported inside the indicated rectangle.
Thus at each fixed frequency all quintuples share a single function of \(d,r\),
given by this cutoff times
\[
 e\bigl(\xi\log(d/H)+\lambda\log(r/P)\bigr).
\]
The original coefficient of each quintuple is multiplied by the value of the corresponding Fourier transform,
so its modulus is \(X^{o(1)}\).

Choose the second cutoff above to be a product of one-variable cutoffs.
Fix \(G\), the sign of the determinant, the block \(Q\sim Z\), the rectangle
and the two Fourier variables. Put
\[
 A_0=|F|,\qquad N_0=JU,\qquad Z\asymp V^2/G,\qquad U=V/G.
\]
We conjugate the whole sum if necessary and now write \(n\) for the absolute
value of the determinant. Collect the coefficients of the quintuples giving
the same \(n,Q\) into \(B_{n,Q}\). We have to bound
\[
 \sum_{Q\sim Z}\sum_{1\le n\le4N_0} B_{n,Q}
 \sum_{\substack{r,d\ge1\\(d,Qr)=1}}
 \Psi(r/P)\Phi(d/H)\,e\!\left(\frac{A_0 n\bar d}{Qr}\right).
\]
Here \(\Psi,\Phi\) are smooth, supported on fixed compact subintervals of
\((0,\infty)\), with \(j\)-th derivatives \(O_j(X^{2j\kappa})\).
The removal in \S F.3 ensures \((A_0,Q)=1\) whenever \(B_{n,Q}\ne0\).
We impose no coprimality between \(A_0\) and \(r\).

\paragraph{Counting on a dyadic determinant interval.}
For a given \(Q\) there are \(X^{o(1)}\) choices of
\(g_0,\ell,\ell'\) with \(g_0\ell\ell'=Q\). For each such choice,
two solutions at the same signed determinant differ by a multiple of
\((\ell,\ell')\), since \((\ell,\ell')=1\). Thus
\(\lvert B_{n,Q}\rvert\ll X^{o(1)}(1+J/U)\).
For \(N<n\le2N\) and \(h\ge1\) we also have
\begin{equation}
 \sum_{Q\sim Z}\sum_{\substack{n\sim N\\ h\mid n}} |B_{n,Q}|^2
 \ll X^{o(1)}\frac{J^2V^2}{h}\frac{N}{N_0}.
 \tag{F.4}\label{appL:eq4}
\end{equation}
Indeed, choose \(g_0,n,\ell,j'\) in \(O(G(N/h)UJ)\) ways, using
the fact that \(n\) is a positive multiple of \(h\).
The nonzero integer \(j'\ell\pm n=j\ell'\) has \(X^{o(1)}\)
factorizations. Cauchy--Schwarz on each fibre multiplies the resulting
count by at most \(X^{o(1)}(1+J/U)\). This proves \eqref{appL:eq4}
because \((1+J/U)/G=1/G+J/V\ll1\). Retaining \(N/N_0\) will
compensate for small determinants.

\paragraph{Completion of the inverse phase.}
With \(S\) as in Appendix~D, Poisson summation in \(d\) modulo \(Qr\) gives
\begin{equation}
 H\sum_{Q\sim Z}\sum_n B_{n,Q}
 \sum_{m\in\mathbb Z}\sum_{r\ge1}
 \frac{\Psi(r/P)}{Qr}
 \widehat\Phi\!\left(\frac{mH}{Qr}\right) S(m,A_0n;Qr).
 \tag{F.5}\label{appL:eq5}
\end{equation}
For \(m=0\) the Ramanujan sum has modulus at most
\((Q,A_0n)(r,A_0n)\). For positive \(b\ll X^{O(1)}\) the divisor bound gives
\(\sum_{j\asymp W}(j,b)\ll W X^{o(1)}\) by summing \(d\) over
\(d\mid b,\ d\mid j\). Hence the zero mode costs at most
\[
 X^{o(1)}H(1+J/U)N_0
 = X^{o(1)}H(JV/G+J^2)\ll X^{o(1)}P^2V^3/P .
\]

Since \(Qr/H\asymp U\), repeated integration by parts removes
\(|m|>C X^{3\kappa}U\) at cost \(O_B(X^{-B})\) for arbitrary \(B\)
and a fixed \(C>0\). For example, integrate \(j\) times to obtain
\(O_j((X^{2\kappa}U/|m|)^j)\) and sum over the tail.
For \(n=1\) and \(m\ne0\) apply the Weil bound directly.
Summing \((m,Qr)^{1/2}\) over the remaining \(m\) costs
\(O(X^{3\kappa+o(1)}U)\) by the same divisor argument.
This bounds the singleton contribution, divided by \(P^2 V^3\), by
\[
 X^{3\kappa+o(1)}
 \frac{H(1+J/U)U\sqrt{PZ}}{P^2V^3}
 \ll X^{3\kappa+o(1)}
 \frac{1+JG/V}{\sqrt P\,G^{3/2}}
 \ll X^{3\kappa+o(1)}P^{-1/2}.
\]
Thus all subsequent determinant blocks have \(N\ge1\).

\subsection{The spectral estimate at a single level and summation over levels}

Split the remaining sum into signs and dyadic blocks
\(|m|\sim M,\ n\sim N\), where \(M\ge1/2\) now denotes the dual
length. Use \(S(-m,A_0n;c)=S(m,-A_0n;c)\) for \(m>0\).
At level \(Q\) with trivial character take both cusps to be infinity.
The positive moduli are exactly \(Qr\) for all \(r\ge1\).
Use the signed-index version of Kuznetsov in
\href{https://arxiv.org/pdf/1504.05549v4}{Drappeau, Lemma~4.5,
(4.13)--(4.19)}. The cusp conventions and the treatment of both
signs are those of Appendix~D.3. In particular there is no separate
diagonal in this direction of the formula. The scales satisfy
\[
 \frac M Q\ll\frac{X^{3\kappa}}V,\qquad
 \frac N Q\ll\frac JV,\qquad
 \Delta=\frac{4\pi\sqrt{A_0MN}}{QP},\qquad
 \Delta^2\ll\frac{X^{3\kappa}A_0J}{P^2V^2}
 \ll X^{4\kappa-a+\tau}=o(1).
\]
The last step uses \(A_0/x=|f|/X\). Both \(P\) and \(V\)
are at least \(X^{\sigma-\nu}\).

\paragraph{Separation in the trace formula.}
Put \(x_1=|m|/M,\ x_2=n/N,\ z=\sqrt{x_1x_2}P/r\).
The geometric argument is \(t=4\pi\sqrt{|m|A_0n}/(Qr)=\Delta z\).
Choose \(\chi_0\in C_c^\infty((0,\infty))\) equal to one on \([1,2]\).
With \(\epsilon_m\) the fixed sign of \(m\), take the Fourier transform
in \(x_1,x_2\) of
\[
 \chi_0(x_1)\chi_0(x_2)\,
 \Psi\!\left(\frac{\sqrt{x_1x_2}}z\right)
 \widehat\Phi\!\left(
   \frac{\epsilon_m MH x_1 z}{QP\sqrt{x_1x_2}}\right).
\]
This is supported on \(x_1,x_2,z\asymp1\).
Each derivative of \(\widehat\Phi\) is bounded by an absolute
moment of \(\Phi\), and \(MH/(QP)\ll X^{3\kappa}\).
Thus derivatives up to total order six cost at most \(O(X^{18\kappa})\).
Write the transform at frequency \((\mu,\zeta)\) as \(f_{\mu,\zeta}(t)\)
after setting \(z=t/\Delta\). Two integrations by parts in each
variable whose frequency exceeds one in modulus give
\[
 |(t\partial_t)^i f_{\mu,\zeta}(t)|
 \ll W_0,\qquad
 W_0=\frac{X^{18\kappa}}{(1+\mu^2)(1+\zeta^2)},\qquad 0\le i\le2 .
\]
Fourier inversion leaves the vectors
\(e(|m|\mu/M)\) and \(B_{n,Q}e(n\zeta/N)\), allowing conjugation
as required by the sign convention. Formula~\eqref{appL:eq5} already
contains the weight \(1/(Qr)\).

The power series argument in Appendix~D.4 applies with these fixed support
constants, since \(t\asymp\Delta=o(1)\). After division by \(W_0\)
the Bessel transforms cost \(O(1+|\log\Delta|)\) at real height at most
one, \(O(T^{-5/2})\) on dyadic heights \(T\ge1\), and
\[
 O\bigl((1+|\log\Delta|)\Delta^{-2\theta_j}\bigr)
 \quad\text{at }t_j=-i\theta_j,\qquad
 0<\theta_j\le7/64=\vartheta/2.
\]
The logarithm gives uniformity as \(\theta_j\) tends to zero.
Both signs are covered. The opposite sign has no holomorphic contribution.

\paragraph{Two spectral norms.}
Throughout, \(\epsilon>0\) may be arbitrarily small. We decrease the
epsilons in the source estimates to absorb fixed powers of scales
bounded by \(X^{O(1)}\). For the first vector, at each \(Q\), the squared
norm of each regular family up to height \(T\ge1\) is
\(\ll X^\epsilon T^2 M\) by
\href{https://arxiv.org/pdf/2404.04239}{Pascadi, (3.28)--(3.29)}.
For \(M=1/2\) one may use the single-index estimate (3.28).
For the exceptional family insert the weight \(Y^{2\theta_j}\)
in the squared norm, where \(Y=Q/M\ge1\). The bound
\(\ll X^\epsilon M\) follows from Theorem~A, (1.4)--(1.5),
of the same source, also for \(M=1/2\).

For the second vector the indices are \(A_0n\).
We use \href{https://arxiv.org/pdf/2005.13915}{Assing, Blomer and Li,
\emph{Uniform Titchmarsh divisor problems}, (3.1), (3.2), (3.7)--(3.8)}
with their \(q=q_0=1,\ r=1,\ s=Q,\ a=A_0\). Thus their level is \(Q\),
their \(Q''\) is one and their cusp \(1/Q\) is equivalent to infinity.
The hypothesis \((a,rs)=1\) of their Lemma~3.2 holds by \S F.3.
The change of scaling matrix only introduces coefficient phases.
To compare (3.2) with Appendix~D.2 at index \(d=A_0n>0\),
write \(\rho\) for the corresponding Whittaker coefficient in (3.2).
The Maass coefficient in Appendix~D is \(2\sqrt d\,\rho(\pm d)\).
For a holomorphic form the weighted coefficient equals
\(\sqrt{4\pi\Gamma(k)d}\,\rho(d)\), by the factor
\((4\pi d)^{k/2}\) in the Fourier expansion.
For the continuous spectrum
\(\lvert\pi^{1/2+it}/\Gamma(1/2+it)\rvert^2=\cosh(\pi t)\)
cancels the hyperbolic weight as in \S D.2. These conventions also
appear in \href{https://arxiv.org/pdf/1504.05549}{Drappeau, \S4,
Fourier expansions and Proposition~4.7}.
The finite-place exponent in (3.8) is twice \(7/64\)
in the squared estimate.

Specifically, for each regular family the squared norm at height
at most \(T\) is bounded by
\[
 \ll X^\epsilon A_0^\vartheta
 \sum_{\substack{h\mid A_0^\infty\\h\le2N}}
 h^\vartheta\left(T^2+\frac{N}{Qh}\right)
 \sum_{\substack{n\sim N\\ h\mid n}} |B_{n,Q}|^2 .
\]
Here \(h\mid A_0^\infty\) means that each prime dividing \(h\) divides
\(A_0\). In (3.7) the vector at index \(j\) comes from \(n=hj\)
with \((j,A_0)=1\). We drop that condition after taking the squared
coefficient norm. For the unweighted exceptional family, the Maass
sum in (3.2) at \(T=1\) already includes these forms, for either sign,
with \(1/\cosh(\pi t_j)\ge1\). Positivity thus gives the same bound.
Thus the second squared norm, summed over \(Q\sim Z\), is at most
\[
 \ll X^{\epsilon+o(1)}T^2 A_0^\vartheta J^2 V^2\frac{N}{N_0},
\]
with \(T=1\) for the exceptional family. Indeed, apply
\eqref{appL:eq4} and use
\[
 \sum_{h\mid A_0^\infty}h^{\vartheta-1}
 =\prod_{p\mid A_0}(1-p^{\vartheta-1})^{-1}=X^{o(1)} .
\]
Each Euler factor is absolutely bounded and \(2^{\#\{p:p\mid A_0\}}\)
is at most the divisor count of \(A_0\le X\).

\paragraph{Combining the norms.}
Apply Cauchy--Schwarz over the spectrum and the levels \(Q\).
In the regular part the two norms give a factor \(T^2\), so the
transform bound \(T^{-5/2}\) is summable on dyadic blocks.
In the exceptional part absorb \(Y^{\theta_j}\) into the first norm.
The remaining factor is at most
\(\max(1,\Delta^{-2}/Y)^{\vartheta/2}\), and
\[
 A_0\Delta^{-2}/Y=P^2 Q/(16\pi^2 N).
\]
The logarithms cost \(X^{o(1)}\). Integrating \(W_0\) in
\(\mu,\zeta\) therefore bounds the block of \eqref{appL:eq5} by
\[
 \ll X^{18\kappa+\epsilon+o(1)}
 H\sqrt{ZM}\,JV\sqrt{N/N_0}
 \left(A_0+\frac{P^2 Z}{N}\right)^{\vartheta/2}.
\]
The first vector contributes \(\sqrt{ZM}\) after summing its squared
norm over levels. Since \(N\le4N_0\) and \(0<\vartheta<1\), we have
\[
 \frac{N}{N_0}\left(A_0+\frac{P^2 Z}{N}\right)^\vartheta
 \ll\left(A_0+\frac{P^2 Z}{N_0}\right)^\vartheta .
\]
For \(J\ge1\) the floor in its definition loses at most a factor two,
so
\[
 P^2 Z/N_0\asymp P^2 V/J\ll x/V
 = X/(g_1 S)\le X^{1-v}.
\]
This is the step using \(v>a\).

Restore the \(O(X^{4\kappa})\) area of the first frequency integral.
All dyadic sums cost \(X^{o(1)}\).
Write \(\Sigma_*\) for the part with nonzero determinant,
\(m\ne0\) and \(n>1\). Squaring the bound and using
\(M\ll X^{3\kappa}U\) gives
\[
 \begin{aligned}
 \frac{|\Sigma_*|^2}{P^4V^6}
 &\ll X^{47\kappa+2\epsilon+o(1)}
       \frac{J^2 V}{P^2G^2}(A_0+x/V)^\vartheta\\
 &\ll X^{49\kappa+2\epsilon+o(1)}
       \frac{P^2 V^5}{G^2 x^2}(A_0+x/V)^\vartheta\\
 &\ll X^{-\sigma+49\kappa+2\nu+2\epsilon+\vartheta\tau+o(1)} .
 \end{aligned}
\]
Indeed \(H^2 Z U J^2 V^2/(P^4V^6)\asymp J^2V/(P^2G^2)\).
The last step uses \(P\le R,\ V\le S,\ A_0\le X^{1-a+\tau}\),
\(x\ge X^{1-\nu}\) and the second upper inequality of \eqref{appL:eq1}.

Take \(\epsilon<\sigma/100\). The last exponent is below
\(-\sigma/2\) for large \(X\). The estimates for \(m=0\) and for
\(n=1\) also give \(O(X^{-\sigma/4})\) after division by \(P^2V^3\)
and multiplication by \(X^{4\kappa}\), since \(P\ge X^{\sigma-\nu}\).
The zero determinant already has this saving before separation.
The square root in \S F.3 now gives
\(O(xX^{-\sigma/8+o(1)})\) for each \(g,g_1\).
Summing over \(g_1\mid g\mid f\) and reinstating the omitted products
costs at most \(O(X^{1-\sigma/8+o(1)})\) in total.
By \eqref{appL:eq3} this proves \eqref{appL:main},
for example with \(\delta=\min(\nu/4,\sigma/16)\).

\subsection{Application to the marked groups}

Let \(s_*=0.12280499,\ a=0.1228049925,\ t_*=0.122804995\).
Here \(s_*\) denotes the sieve exponent, independently of the
summation index \(s\). The check \path{geo/splits.py} treats all
505 labels of types L and CL on the direct grid.
For each nontrivial ordered split of the labelled slots, sum the
individual lower and upper endpoints in each group to obtain
\([u_0,u_1]\) and \([v_0,v_1]\). If the cap on the total is \(b\),
the maximum of a positive form \(cu+dv\) is attained at
\(w=u+v=\min(b,u_1+v_1)\). Take \(u=\min(u_1,w-v_0)\) if \(c>d\)
and \(u=\max(u_0,w-v_1)\) otherwise.
This checks the entire closed box cut by the upper cap, including
the part below the lower threshold used in a subtraction.

Maximize the least of the four upper slacks and \(u_0,v_0\),
breaking ties by the largest bit mask for the first group with
the first slot at bit zero. The coordinatewise minima over the labels
for the four upper slacks in order, followed by \(u_0,v_0\), are
\[
 \frac{1}{100000},\quad
 \frac{146023}{145920000000},\quad
 \frac{341293}{3200000},\quad
 \frac{158523}{400000},\quad
 \frac13,\quad
 \frac{986841497}{7600000000}.
\]
In particular \(v_0>0.1298>a\). Enlarging the group exponents
by \(10^{-8}\) in each direction keeps all six margins, including
\(v-a\), above \(\sigma=5\cdot10^{-7}\).
One may take
\[
 \rho=\tau=10^{-8},\quad \nu=10^{-11},\quad
 \kappa=10^{-12},\quad \omega=10^{-13},\quad
 \epsilon=10^{-10},\quad \delta=\nu/4 .
\]

For a divisor \(q\le X^{r_0}\) from \S B.5, changing the scale to \(Y=\lceil X/q\rceil\)
changes the exponents by \(O(r_0+1/\log X)\), including the dyadic endpoints.
First fix the compact neighbourhood and the parameters in \eqref{appL:main} on it.
Then decrease \(r_0>0\) so as to remain in that neighbourhood and ensure
\[
 r_0<t_*-a,\qquad r_0+\rho<1/60,\qquad 3r_0<\delta.
\]
For example \(r_0=\gamma=10^{-18}\) meets these constraints
and the displayed upper bounds of \S B.5.
Indeed, changing to \(Y\) dilates the exponents by at most
\(1/(1-r_0)\), and dyadic endpoints and smoothing shift them by
\(O(1/\log X)\). The absolute lower cutoff on each marked prime
is retained throughout. It is at least \((2X)^{s_*}\ge Y^{3/25}\),
so the extra support condition on the second group holds.

Suppose that \(|\widehat A(\alpha)|\ge\eta m\) and that the height for the narrower
approximation is at least \(X^{1/60}\), where the chosen denominator \(d'\le\sqrt X\)
has approximation error at most \(1/(d'\sqrt X)\).
Take \(\eta=(\log X)^{-5}\). The same argument applies directly with
\(\eta=(1+\log(2X))^{-5}\) as in Appendix~B, since it uses only
\(\eta\asymp(\log X)^{-5}\) and the uniformity of \eqref{appL:main} in \(\eta\).
Partitioning \(A\subset[X,5X/4]\) into residue classes modulo \(q\),
we find a class of size \(m_c\ge\eta m/(4q)\)
whose exponential sum has modulus at least \(\eta m_c/2\).
Otherwise the total modulus would be at most \(3\eta m/4\).
Subtract a representative of that class, divide by \(q\), and translate the resulting set into
\([Y,2Y]\). The frequency becomes \(q\alpha\).
If \(m\ge X^{t_*}\), the new set has at least \(Y^a\) elements for large \(X\).
Indeed, the diameter of the image is at most \(X/(4q)\), and
\[
 \eta m/(4q)\gg X^{t_*-r_0}(\log X)^{-5}\gg Y^a
\]
with the ratio to \(Y^a\) tending to infinity.

If \(B_Y(q\alpha)<Y^\rho\), lift the approximant by adding
the integer giving the nearest representative to \(q\alpha\),
then divide by \(q\) and reduce. This
gives a denominator \(d\le qY^\rho\) and \(d\|\alpha-b/d\|\le Y^{\rho-1}\).
A distinct approximation satisfying the narrower condition with \(d'\le\sqrt X\)
would require \(1\le d/\sqrt X+d'Y^{\rho-1}=o(1)\).
The height at scale \(X\) for the narrower approximation would consequently be at most
\[
 qY^\rho+XY^{\rho-1}\le2qY^\rho<X^{1/60},
\]
contrary to the choice of frequency.
We may therefore apply \eqref{appL:main} at scale \(Y\) with threshold \(\eta/2\),
summing over the classes and using the fact that \(\alpha\mapsto q\alpha\) preserves measure.
For each sum at fixed \(q\) the cost is \(\ll q\eta^{-2} Y^{1-\delta}\).
Cauchy--Schwarz in \(q\) followed by summation gives
\(\ll X^{1-\delta+3r_0+o(1)}\), including the logarithmic factors.
The logarithmic frequencies bounded by \(X^{2\gamma}\) in Appendix~B
satisfy the derivative condition once \(2\gamma<(1-r_0)\omega\),
since \(Y\ge X^{1-r_0}\).
The separate errors from smoothing the endpoints require the estimates in Appendix~B.

This proves the required estimate for the marked groups with
\(v>a\) under the spectral results specified above. The other column
estimates and the geometric mass bounds are separate inputs.

\section{Geometry and integration of the certificate}
\label{app:cert-geometry}

For the direct grid of Appendix~A, a second computation gives a mass
interval strictly inside the archived interval for each of the
\(84\,225\) composite signatures. The largest ratio of new width to
archived width is
\[
  \frac{938811607241}{2084700000000}<0.451 .
\]
The remaining row is the atom of mass one. The computation checks
coverage of the ordered sections, reconstructs the labels and integrates
over the simplices using a tighter bound for the cubature remainder.
These checks run outside Lean.

\subsection{Data and reproducibility}

The two grids use the weight vectors in \path{audit/wagi.json}. In this
appendix \(t\) denotes the lower coordinate cutoff, equal to
\(12280499/10^8\) for the direct grid in \path{audit/direct.gz} and
\(24561/200000\) for the earlier grid in \path{audit/original.gz}.
The individual enclosure check concerns the direct grid only.

Run \texttt{python3 -B check\_all.py} in \path{geo} with Python 3.10 or
later, assertions enabled, a C++17 compiler (\texttt{g++}) and the GMP
C++ development libraries on 64-bit Linux. The program checks the input
digests and compares the grid and the individual caps with
\path{check_grid.json}. It takes proposed vertices, simplices and labels
from the generator, then checks them by the method below. The log
\path{check_all.log} records the counts, exact volumes, interval
comparisons and the 17 column bounds. The optional switches
\texttt{--export} and \texttt{--intervals} each take a new filename
and write the geometric data and row intervals, respectively.
The file \path{check_geometry.md} describes the formats.

For either grid, \path{geometria.py} checks the labels at interior points,
LM-3 admissibility and total masses by degree. The separate script
\path{marginalne.py} uses the knots and mass data to test the single
type~I marks. Run these scripts with \texttt{python3 -B}, adding
\texttt{--original} for the earlier grid. The script \path{momenty.py}
checks cubature moments by generating functions. All numerical
comparisons use integers or exact fractions.

The starting points are \S\S\,7.1, 8.1 and 8.3 of
\href{https://hexagonmath.org/pdf/2612.00686v1}{Yafu Wang's preprint}
and the
\href{https://github.com/wangyafu/goldbach-endpoint-29-225/blob/007273247fef2a136d81eb41de5fb57f10d94e2c/certificates/t12/verify.py}{source of \texttt{verify.py}}.
Both grids use shifted cutoffs, so the counts differ from the example
in Wang's \S\,8.

\subsection{Counting and normalization}

Set \(h=(1+t)/2\) and \(y=1/4+3t/38\).
We use ordered coordinates \(x_i\ge t\), \(\sum_i x_i=1\), with measure
\(dx_1\cdots dx_{k-1}/\prod_i x_i\). Away from the walls the coordinates
are distinct. If a mark selects \(m_j\) positions in interval \(j\), counting
each subset once is equivalent to counting labelled selections and dividing
by \(\prod_j m_j!\). This factor depends only on the mark. One may fix the
LM-3 partition on the labelled positions because the test covers the
entire box, including all permutations within each interval.

\paragraph{Single and multiple marks.}
Type~I marks one position. Types I0 and I1 distinguish multiple marks
according to the threshold \(1-h\). The sum of the marked coordinates is
less than \(h\). For I1 the lower bound is implemented as the difference
of two admissible upper cutoffs.

\paragraph{Types L and CL.}
Both types start at \(h\). Again the lower threshold is imposed by
subtracting two upper truncations with the same partition. Both lie in
the region already verified for LM-3. Despite the absence of the CL
prefix, the code applied an extra cutoff to label \texttt{L.11.26}.
It was \(59805629/100000000\) on the earlier grid and \(119611259/200000000\) in
the direct variant. The independent test uses the actual dictionary
of thresholds.

\paragraph{Pairs of complementary groups.}
Type~F counts ordered pairs of nonempty complementary groups, hence
\(2^r-2\) choices for \(r\ge2\) unmarked positions. Types J0 and V count
unordered pairs. The smaller group sum is at most \((1-t)/2=1-h\).
Equality lies on a wall, so the smaller sum has index~0 in every open
cell. Type J0 counts all these pairs. The labels \texttt{V0x0},
\texttt{V0x1} and \texttt{V0x2} classify them by the larger sum at the
thresholds \(1-h\) and \(h\). Equivalently one can count ordered pairs
satisfying the symmetric condition and divide by two. The constraint
at \(y\) on a pair of marked factors is imposed even when the wall passes
through the interior of a box.

In Wang's source the line including \(y\) in the set of walls for
nonsingleton subsets is immediately overwritten by a line omitting \(y\).
For a single position, \(y\) is already a grid node. For two positions
the functions \texttt{score\_chamber} and \texttt{pieces} perform the
additional cut later. The threshold does not apply to larger subsets.

The audit examined every vertex of each LM-3 box after imposing the
bound on its coordinate sum. It suffices to examine the corners below
the threshold and the intersections of the bounding hyperplane with the
edges. For each fixed partition the four slack functions are affine.
For each label we maximize the minimum slack over the available
partitions and then take the minimum over labels. The extremal label
\texttt{CL.0.14.14} gives the respective margins
\[
  \frac{9127}{9120000000}>10^{-6}
  \quad\text{on the earlier grid},\qquad
  \frac{182429}{182400000000}>10^{-6}
  \quad\text{in the direct variant}.
\]
Of the 505 labels tested, 504 belong to Wang's original collection.
The extra label is \texttt{L.4.8.10}, which explains the count of 504
in the first diagnostic message.

\subsection{Disjoint interiors and coverage of the direct grid}
\label{app:direct-cover}

Write \(\Omega_k=\{t\le x_1\le\cdots\le x_k,\ \sum_i x_i=1\}\).
At its vertices the first \(j\) coordinates equal \(t\) and the
others equal \((1-jt)/(k-j)\), for \(0\le j<k\). This follows by
passing to successive differences. The generator cuts \(\Omega_k\)
along coordinate and subset walls, followed by any applicable caps.
Call the final pieces leaves.

\paragraph{Recovering signs and labels.}
The program \path{check_partition.py} takes the convex hull of each
proposed vertex list and discards the generator's incidence masks.
Clearing denominators, it checks the ordering, the total sum, the
coordinate intervals and the signs of every nonempty proper subset
sum relative to \(1-h\) and \(h\). For each relevant affine form
all vertices lie in a single closed half-space, with at least one
strict inequality. By affinity the sign is strict in the relative
interior. These signs and the coordinate bands determine the further
tests at \(y\) and the individual caps. The same check applies to each
of these tests.

There is one base sign record per initial chamber and no repeated
complete record within a degree. Thus any two distinct leaves differ
in the strict sign of a common test, either at the base stage or among
the additional cuts determined by that base record. Their interiors
are disjoint. The verifier reconstructs each mark from the signs by
enumerating all selected subsets. It counts unordered splits by
putting the first unmarked position in the first group. The resulting
tuples agree with the full source labels, including five auxiliary
L labels outside the weight dictionary. Comparing the complete set
of tuples with \path{direct.gz} puts each composite signature in
exactly one degree. Several leaves may contribute to a single tuple.

The walls have zero section measure. The squarefree integers of
Appendix~B avoid them as well. If a nonempty proper subset product
\(d\) of the prime factors of \(n\) had \(\log d/\log n=b/c\)
with integers \(0<b<c\), then \(d^c=n^b\). A prime dividing \(n\)
and absent from \(d\) rules this out. Distinct primes give distinct
coordinates.

\paragraph{An inner volume certificate.}
For each supporting hyperplane found by the sign tests, record its
vertices of equality. In a face of dimension \(d\), choose a vertex
\(v\) and intersect the face with the recorded hyperplanes avoiding
\(v\). Keep distinct maximal intersections with at least \(d\)
vertices, recur on them and join the resulting simplices to \(v\).
With \(d+1\) vertices take their simplex directly. Zero determinants
contribute nothing.

Every cone so obtained is contained in the face. A ray from \(v\)
meeting a retained intersection cannot extend inside the face beyond
that point, by the supporting inequality. Consequently two cones
over distinct facets can overlap only above the intersection of those
facets or at \(v\). Lower-dimensional intersections contribute zero
volume. Induction therefore gives a lower bound for the volume of the
hull even if the list of supporting hyperplanes is incomplete.

The program \path{check_cones.cpp} performs this construction twice.
Choosing the first vertex reproduces the source multiset of simplices
on every leaf, comparing exact vertex indices with multiplicities.
Choosing the last vertex gives the same positive volume on every leaf.
In the first \(k-1\) coordinates, subtracting \(t\) from each share
and accounting for the ordering gives
\[
    \operatorname{vol}(\Omega_k)=\frac{(1-kt)^{k-1}}{k!(k-1)!}.
\]
The determinant sums attain this value in every degree. Disjointness
of interiors precludes cancellation of gaps by overlaps. The union of
the closed simplices is closed in \(\Omega_k\), and any nonempty
relatively open complement would have positive volume. This proves
coverage.

\begin{center}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Degree & Base cells & Leaves & Signatures & \multicolumn{2}{c}{Simplices by apex}\\
\cmidrule(l){5-6}
 & & & & First & Last\\
\midrule
2 & 38 & 38 & 38 & 38 & 38\\
3 & 844 & 868 & 868 & \(1\,693\) & \(1\,693\)\\
4 & \(6\,064\) & \(6\,950\) & \(6\,950\) & \(38\,432\) & \(38\,739\)\\
5 & \(15\,983\) & \(25\,066\) & \(24\,835\) & \(464\,716\) & \(474\,185\)\\
6 & \(16\,274\) & \(35\,346\) & \(34\,771\) & \(2\,234\,792\) & \(2\,306\,224\)\\
7 & \(7\,895\) & \(19\,590\) & \(16\,750\) & \(2\,375\,579\) & \(2\,518\,456\)\\
8 & 4 & 13 & 13 & 210 & 180\\
\midrule
Total & \(47\,102\) & \(87\,871\) & \(84\,225\) & \(5\,115\,460\) & \(5\,339\,515\)\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\subsection{Degree totals and single marks on both grids}

Let \(H_k(s)\) denote the density of the sum \(s\) of \(k\) variables
with measures \(dx/x\) on \(x\ge t\), including the factor \(1/k!\).
Multiplying by the sum of the variables and using symmetry gives
\[
\begin{aligned}
 G_k(u)&=utH_k(ut), & G_1(u)&=1\quad(u\ge1),\\
 G_k(u)&=\int_{k-1}^{u-1}G_{k-1}(v)\frac{dv}{v}
     &&(k\ge2,\ u\ge k).
\end{aligned}
\]
Extend \(G_k\) by zero below \(k\). For \(j\le u\le j+1\), put \(z=j+1-u\).
Then
\[
 G_k(j+1-z)=G_k(j)+\int_z^1\frac{G_{k-1}(j-w)}{j-w}\,dw .
\]
Expand the reciprocal using the bounds
\[
 0\le\frac1{j-w}-\sum_{d=0}^{D-1}\frac{w^d}{j^{d+1}}
 \le \frac{w^D}{(j-1)j^D},\qquad 0\le w\le1,\quad j\ge2.
\]
Nonnegativity yields upper and lower polynomials with rational coefficients
at every step. The script \path{geometria.py} used \(D=33\).
The resulting enclosures of \(G_k(1/t)\) lie inside the sums of the
tabulated intervals at every degree, including the small mass of order
\(4.25\cdot10^{-14}\) at \(k=8\).

The second check, \path{marginalne.py}, uses only the knots and the
mass data, with no import from Wang's code. It recovers the degree from
the type~I labels. At most one coordinate can exceed \(h\). If such a
coordinate exists it is absent from the type~I list, and the sum of the
visible coordinates is less than \(1-h\). Otherwise the sum is one.
The test verifies that the interval endpoints distinguish these alternatives
uniquely for every stored signature.

For a type~I column with marked interval \([a,b]\subseteq[t,h]\) at
degree \(k\), its integral with multiplicities is
\[
 \int_a^b H_{k-1}(1-x)\frac{dx}{x}
 =\int_{(1-b)/t}^{(1-a)/t}G_{k-1}(v)
 \left(\frac1v+\frac1{U-v}\right)dv,\qquad U=1/t .
\]
The \(k\) choices of the marked coordinate reduce the denominator \(k!\)
to \((k-1)!\). On \(v\in[j,j+1]\) we expand \(1/v\) in powers of
\(j+1-v\) and \(1/(U-v)\) in powers of \(v-j\). Since \(x\ge t\),
the second expansion has ratio at most \(q<1\). With \(D=42\),
the correction \(E_D\) to the upper polynomial for the sum of the
reciprocals is given by
\[
 q=\frac{\min(1,U-1-j)}{U-j},\qquad
 E_D=\frac{1}{j(j+1)^D}+\frac{q^D}{(U-j)(1-q)} .
\]

All 301 enclosures for 43 columns and seven degrees agreed with the
tabulated bounds. Of these, 217 were positive. The widest new enclosure
had width less than \(3.32\cdot10^{-15}\).

\clearpage
\subsection{Integration of every direct signature}
\label{app:direct-cubature}

The second implementation in \path{check_integral.cpp} uses the
\(5\,115\,460\) simplices checked above with the first choice of apex.
Let \(V\) be the \(k\times k\) matrix of integral vertex numerators,
with each row summing to the common denominator \(U\).
Replacing the last column by the row sum gives the projected volume
\[
  \frac{|\det V|}{U^k(k-1)!}.
\]
The integrator sums these volumes independently and checks the same
degree totals.

\paragraph{Exact moments.}
Let \(s\) denote the index of a Grundmann--M\"oller rule in this
subsection. In layer \(0\le j\le s\), set \(B=k+2s-2j\).
Every tuple of nonnegative integers with \(\sum_i b_i=s-j\)
gives one node, with barycentric coordinates and normalized weight
\[
 \lambda_i=\frac{2b_i+1}{B},\qquad
 w_{j,b}=\frac{(-1)^j(k-1)!\,B^{2s+1}}{4^s j!(k+2s-j)!}.
\]
The implementation constructs the nodes by enumerating multisets of
\(s-j\) indices. It checks on the resulting lists that the weighted
sum of \(\lambda^\alpha\) equals
\[
 \frac{(k-1)!\prod_i\alpha_i!}{(k-1+|\alpha|)!}
 \qquad (|\alpha|\le 2s+1).
\]
This is the normalized simplex moment, obtained by repeated beta
integration. Symmetry reduces the \(186\,051\) monomials to
\(1\,886\) orbits for the 35 rules with \(2\le k\le8\) and
\(1\le s\le5\). The separate generating-function test sums each layer's
numerators by extracting
\(
 [z^{s-j}]\prod_i\sum_{b=0}^s(2b+1)^{\alpha_i}z^b
\).

\paragraph{A smaller bound for the remainder.}
For the range \([l_i,u_i]\) of coordinate \(i\) on a simplex put
\[
 m_i=(l_i+u_i)/2,\qquad
 \rho_i=(u_i-l_i)/(u_i+l_i),\qquad z_i=x_i/m_i-1 .
\]
Let \(\lambda\) now be uniform on the barycentric simplex. For
\(\rho_i>0\) choose vertices \(a,b\) attaining the minimum and maximum
of \(x_i\). Since the normalized deviations at these vertices are
\(-1,1\), respectively, convexity gives
\[
 \frac{|z_i|}{\rho_i}\le 1-2\min(\lambda_a,\lambda_b).
\]
For \(0\le v\le1\), subtracting \(v/2\) at both indices and scaling
the remaining simplex gives
\(\Pr(2\min(\lambda_a,\lambda_b)>v)=(1-v)^{k-1}\).
The \(d\)-th moment of \(1-2\min(\lambda_a,\lambda_b)\) is therefore
\((k-1)/(k-1+d)\). Terms with a positive exponent on a
constant coordinate vanish. For the other terms with \(|\alpha|=d>0\),
weighted AM--GM gives
\[
 \mathbb E|z^\alpha|
 \le \rho^\alpha\sum_{\alpha_i>0}\frac{\alpha_i}{d}
        \mathbb E\left(\frac{|z_i|}{\rho_i}\right)^d
 \le \rho^\alpha\frac{k-1}{k-1+d}.
\]
At every cubature node all \(\lambda_i\ge1/(k+2s)\), giving
\(
 |z^\alpha|\le \rho^\alpha(1-2/(k+2s))^d
\).

\needspace{17\baselineskip}
\paragraph{Summing the tail.}
Expand \(\prod_i x_i^{-1}=(\prod_i m_i)^{-1}\prod_i(1+z_i)^{-1}\).
The series converges absolutely and uniformly since \(\rho_i<1\).
The terms of degrees below \(r=2s+2\) integrate exactly. Round
each \(\rho_i\) upward to a multiple \(p_i\) of \(2^{-52}\).
For \(h_d(p)=\sum_{|\alpha|=d}p^\alpha\),
\[
 (d+1)h_{d+1}(p)=\sum_{|\alpha|=d}p^\alpha
    \sum_i(\alpha_i+1)p_i
 \le(d+k)\max_i p_i\,h_d(p).
\]
Set \(q=(r+k)\max_i p_i/(r+1)\) and \(W=\sum_{j,b}|w_{j,b}|\).
The code checks \(q<1\). Since the ratio bound and both moment
bounds decrease with degree, the absolute error per unit volume is
bounded by the geometric sum
\[
 \boxed{\displaystyle
 \left(\frac{k-1}{k-1+r}
       +W\left(1-\frac{2}{k+2s}\right)^r\right)
 \frac{h_r(p)}{(1-q)\prod_i m_i}.}
\]
The first term controls the true integral and the second controls
the signed cubature sum. The archived calculation used the coarser
factor \(1+W\).

\needspace{14\baselineskip}
\paragraph{Rounding and comparison.}
Truncating each node evaluation at denominator \(10^{34}\) adds at most
\(W/10^{34}\) per unit volume. The code rounds the error upward, then
multiplies by the exact volume and rounds the simplex endpoints outward
at the same denominator. It checks \(U<2^{58}\), so node coordinate
numerators are at most \(18U<2^{64}\). The spread calculation uses
128-bit numerators. The factorials and individual monomial values fit
in 64 bits since they are at most \(18!\) and \(11^{11}\).
Determinants, large products and divisions use GMP.

The program \path{check_boxes.py} sums the endpoints over all simplices
of each signature, then compares them with the archived integers after
rescaling by \(10^8\). Both comparisons are strict on every composite
row. The program computes the 17 column bounds in Appendix~A by exact
signed summation and outward rounding. This verifies the numerical
enclosures for the specified grid and weights by an external calculation.
The agreement of this computation with the geometric input to the
formal theorem remains outside Lean. The check makes no assertion about
the analytic estimates in Appendices~B--F.

\section{The shifted grid and its integer scores}
\label{app:grid-data}
\begingroup
The following data determine the eight functions in the signed kernel.
For each label $b$ let $w_b$ be its row of eight integers in the score
tables. If $m_b(x)$ is its multiplicity, then
\[
 (D_1,D_2,D_3,D_4,B,C,F,T)(x)=10^{-10}\sum_b m_b(x)w_b .
\]
The label \texttt{1} occurs once at every point. It is the only mark
at the prime atom. Set all unlisted vectors equal to zero.

\subsection{Knots and interval numbers}
Use $s=12280499/10^8$, $\ell=(1-s)/2$, $h=(1+s)/2$ and $y=1/4+3s/38$.
The table gives all 45 endpoints $e_j$ as numerators over
$D=22\,800\,000\,000$. In particular
$(e_0,e_1,e_{18},e_{33},e_{43},e_{44})=(s,y/2,y,\ell,h,1)$.
A coordinate in $[e_j,e_{j+1})$ has index $j$, starting at zero.
\begin{center}
\small\sffamily
\begin{tabular*}{.93\linewidth}{@{\extracolsep{\fill}}rr@{\hskip 12mm}rr@{\hskip 12mm}rr@{}}
\toprule
$j$ & $D e_j$ & $j$ & $D e_j$ & $j$ & $D e_j$ \\
\midrule
0 & 2799953772 & 15 & 5209724000 & 30 & 9236422500 \\
1 & 2960524491 & 16 & 5638896000 & 31 & 9487707000 \\
2 & 3048417000 & 17 & 5700000000 & 32 & 9738991500 \\
3 & 3277386000 & 18 & 5921048982 & 33 & 10000023114 \\
4 & 3506355000 & 19 & 6404862000 & 34 & 10272220800 \\
5 & 3735324000 & 20 & 7170828000 & 35 & 10554165600 \\
6 & 3964293000 & 21 & 7600000000 & 36 & 10836110400 \\
7 & 4193262000 & 22 & 7980000000 & 37 & 11118055200 \\
8 & 4422231000 & 23 & 8231284500 & 38 & 11400000000 \\
9 & 4468800000 & 24 & 8482569000 & 39 & 11681944800 \\
10 & 4560000000 & 25 & 8550000000 & 40 & 11963889600 \\
11 & 4605600000 & 26 & 8733853500 & 41 & 12245834400 \\
12 & 4651200000 & 27 & 8985138000 & 42 & 12527779200 \\
13 & 4810800000 & 28 & 9028800000 & 43 & 12799976886 \\
14 & 4995138000 & 29 & 9120000000 & 44 & 22800000000 \\
\bottomrule
\end{tabular*}
\end{center}

\subsection{Marks on the ordered simplex}
Take $2\le k\le8$, $s\le x_1\le\cdots\le x_k$ and $\sum x_i=1$.
For each nonempty proper subset $A$ of the positions, write $z=\sum_{i\in A}x_i$.
Append to the family name the interval indices of the selected positions,
in increasing order of position, each preceded by a dot. Keep repetitions.
For example, the suffix of a triple in intervals $0,14,14$ is
\texttt{.0.14.14}. Each subset contributes separately.

\begin{itemize}
\item If $z<h$, add one \texttt{I} for a singleton. For two or more
positions add one \texttt{I0} if $z<\ell$, and one \texttt{I1} otherwise.
\item If $h\le z$, add one mark for each listed \texttt{L} or
\texttt{CL} with that suffix for which $z$ is strictly below the cap.
An ordinary \texttt{L} has cap $1$. The cap table specifies every
\texttt{CL} cap and the sole exception among the \texttt{L} caps.
\end{itemize}

\clearpage
\subsection{Complementary groups}
Apply the following rule in addition to the preceding marks whenever
$|A|\le2$, $z<y$ and $k-|A|\ge2$. Split the complementary positions
into two nonempty groups in all unordered ways. For each such split
let $q$ be the larger of the two group sums. Add two \texttt{F} marks,
one \texttt{J0} mark and one mark from the following list, all with the
suffix of $A$ alone.
\[
 \begin{array}{c|ccc}
 & q<\ell & \ell\le q<h & h\le q \\ \hline
 \text{family}&\texttt{V0x0}&\texttt{V0x1}&\texttt{V0x2}
 \end{array}
\]
Thus with $d=k-|A|$ remaining positions the multiplicities added to
\texttt{F} and \texttt{J0} are $2^d-2$ and $2^{d-1}-1$. The three V counts
sum to the latter. For a pair of selected positions, test the actual sum
against $y$ even if the rectangle crosses that threshold. The endpoint
conventions specify a value on walls, which have zero simplex measure.

\subsection{Reconstructing the row indices}
For the full signature retain the following five additional ordinary
\texttt{L} marks with zero vectors.
\begin{center}
\texttt{L.3.11.11}\qquad\texttt{L.4.7.11}\qquad\texttt{L.5.6.11}\qquad
\texttt{L.5.7.7}\qquad\texttt{L.6.6.7}
\end{center}
Omit all other unlisted labels. Form the list of pairs
$(b,m_b)$ with positive multiplicity in increasing ASCII order of the
printed label, comparing digits as characters. Take the distinct lists
attained in the relative interiors of the full-dimensional cells cut out
by the tests above. Sort them lexicographically, comparing multiplicities
as integers and putting a proper prefix first. Include the atom as row $0$.
The counts by degree $1,\ldots,8$ are
\[
  1,\quad 38,\quad 868,\quad 6950,\quad 24\,835,\quad
  34\,771,\quad 16\,750,\quad 13 .
\]
These sum to $84\,226$. The five tabulated labels absent from these lists
are \texttt{I1.4.12.12}, \texttt{I1.5.8.12}, \texttt{I1.6.7.12},
\texttt{I1.6.8.8} and \texttt{I1.7.7.8}.

To encode the rule by finitely many signs, append zeros up to length eight.
Test each nonempty subset sum against the knots below $1$ and the
listed caps, always using $<$. For a given degree, read only the tests on
the actual positions. A sign pattern unattained in the open cells may be
assigned the first composite row when a total rule is needed.

\subsection{Checking the capped boxes}
For a suffix $(j_1,\ldots,j_m)$ take the product of the closed intervals
$[e_{j_i},e_{j_i+1}]$. Intersect it with the half-space where the coordinate
sum is at most the stated cap. To test a partition, use the corners in
this half-space and the intersections of the cutting plane with the edges.
For the two group sums $u,v$ and $\theta=7/32$ the four slacks are
\[
 1-2u-v,\quad 2-(1-s)\theta-2u-5v,\quad
 2-(2+2\theta)u-(5-2\theta)v,\quad 3-4u-5v .
\]
For each of the $505$ weighted \texttt{L} and \texttt{CL} labels, maximize
the minimum of these slacks over all ordered partitions into two nonempty
groups. The least resulting value is $182429/182400000000$, at
\texttt{CL.0.14.14}. The $302$ weighted \texttt{L} labels include \texttt{L.4.8.10}.

\clearpage
\subsection{Effective caps}
Divide every entry by $D=22\,800\,000\,000$. The table includes the
reduced caps for \texttt{CL.0.12.18}, \texttt{CL.0.13.16}, \texttt{CL.0.13.17},
\texttt{CL.0.14.14}, \texttt{CL.0.14.15}, \texttt{CL.2.14.14},
\texttt{CL.3.13.14} and \texttt{L.11.26}. Use each value as printed.
\par\medskip
\begingroup\sffamily\fontsize{9}{10.1}\selectfont
\setlength{\tabcolsep}{2pt}
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrlrlrlr@{}}
\toprule
Label & Numerator & Label & Numerator & Label & Numerator & Label & Numerator \\
\midrule
CL.0.10.18 & 13676124000 & CL.13.25 & 13368324000 & CL.3.7.17 & 13493724000 & CL.6.10.13 & 13676124000 \\
CL.0.11.18 & 13630524000 & CL.14.22 & 13026324000 & CL.3.7.18 & 13493724000 & CL.6.10.14 & 13676124000 \\
CL.0.12.15 & 13391124000 & CL.2.10.17 & 13676124000 & CL.3.8.16 & 13607724000 & CL.6.11.12 & 13630524000 \\
CL.0.12.16 & 13391124000 & CL.2.10.18 & 13676124000 & CL.3.8.17 & 13607724000 & CL.6.11.13 & 13630524000 \\
CL.0.12.17 & 13391124000 & CL.2.11.17 & 13630524000 & CL.3.9.15 & 13653324000 & CL.6.11.14 & 13630524000 \\
\addlinespace[1.5pt]
CL.0.12.18 & 13477595067 & CL.2.11.18 & 13630524000 & CL.3.9.16 & 13630524000 & CL.6.12.12 & 13413924000 \\
CL.0.13.14 & 13117524000 & CL.2.12.15 & 13391124000 & CL.3.9.17 & 13630524000 & CL.6.12.13 & 13505124000 \\
CL.0.13.15 & 13117524000 & CL.2.12.16 & 13448124000 & CL.4.10.15 & 13676124000 & CL.6.12.14 & 13619124000 \\
CL.0.13.16 & 13308303279 & CL.2.12.17 & 13493724000 & CL.4.11.15 & 13630524000 & CL.6.30 & 13379724000 \\
CL.0.13.17 & 13344965679 & CL.2.13.13 & 13117524000 & CL.4.12.13 & 13391124000 & CL.6.6.14 & 13391124000 \\
\addlinespace[1.5pt]
CL.0.14.14 & 12922048480 & CL.2.13.14 & 13117524000 & CL.4.12.14 & 13391124000 & CL.6.6.15 & 13379724000 \\
CL.0.14.15 & 13050800080 & CL.2.13.15 & 13197324000 & CL.4.12.15 & 13470924000 & CL.6.7.14 & 13493724000 \\
CL.0.2.19 & 12923724000 & CL.2.14.14 & 13071126380 & CL.4.13.13 & 13231524000 & CL.6.7.15 & 13493724000 \\
CL.0.3.19 & 13037724000 & CL.2.2.19 & 12923724000 & CL.4.13.14 & 13345524000 & CL.6.8.13 & 13607724000 \\
CL.0.4.19 & 13151724000 & CL.2.3.18 & 13117524000 & CL.4.31 & 13151724000 & CL.6.8.14 & 13607724000 \\
\addlinespace[1.5pt]
CL.0.5.19 & 13265724000 & CL.2.3.19 & 13037724000 & CL.4.4.17 & 13151724000 & CL.6.8.15 & 13607724000 \\
CL.0.6.18 & 13425324000 & CL.2.32 & 12923724000 & CL.4.4.18 & 13151724000 & CL.6.9.13 & 13630524000 \\
CL.0.6.19 & 13379724000 & CL.2.4.18 & 13151724000 & CL.4.5.16 & 13356924000 & CL.6.9.14 & 13630524000 \\
CL.0.7.18 & 13493724000 & CL.2.4.19 & 13151724000 & CL.4.5.17 & 13265724000 & CL.7.10.12 & 13676124000 \\
CL.0.7.19 & 13493724000 & CL.2.5.18 & 13265724000 & CL.4.5.18 & 13265724000 & CL.7.10.13 & 13676124000 \\
\addlinespace[1.5pt]
CL.0.8.18 & 13607724000 & CL.2.5.19 & 13265724000 & CL.4.6.15 & 13425324000 & CL.7.11.11 & 13630524000 \\
CL.0.9.18 & 13630524000 & CL.2.6.18 & 13379724000 & CL.4.6.16 & 13379724000 & CL.7.11.12 & 13630524000 \\
CL.1.1.19 & 12878124000 & CL.2.7.17 & 13596324000 & CL.4.6.17 & 13379724000 & CL.7.11.13 & 13641924000 \\
CL.1.10.18 & 13676124000 & CL.2.7.18 & 13493724000 & CL.4.7.15 & 13493724000 & CL.7.12.12 & 13550724000 \\
CL.1.11.18 & 13630524000 & CL.2.8.17 & 13607724000 & CL.4.7.16 & 13493724000 & CL.7.29 & 13562124000 \\
\addlinespace[1.5pt]
CL.1.12.15 & 13391124000 & CL.2.8.18 & 13607724000 & CL.4.7.17 & 13493724000 & CL.7.30 & 13493724000 \\
CL.1.12.16 & 13402524000 & CL.2.9.17 & 13630524000 & CL.4.8.15 & 13607724000 & CL.7.7.12 & 13562124000 \\
CL.1.12.17 & 13436724000 & CL.2.9.18 & 13630524000 & CL.4.8.16 & 13607724000 & CL.7.7.13 & 13493724000 \\
CL.1.12.18 & 13573524000 & CL.3.10.15 & 13676124000 & CL.4.9.15 & 13630524000 & CL.7.7.14 & 13493724000 \\
CL.1.13.14 & 13117524000 & CL.3.10.16 & 13676124000 & CL.4.9.16 & 13630524000 & CL.7.8.12 & 13607724000 \\
\addlinespace[1.5pt]
CL.1.13.15 & 13140324000 & CL.3.10.17 & 13676124000 & CL.5.10.14 & 13676124000 & CL.7.8.13 & 13607724000 \\
CL.1.14.14 & 13014924000 & CL.3.11.15 & 13630524000 & CL.5.10.15 & 13676124000 & CL.7.9.12 & 13630524000 \\
CL.1.2.19 & 12923724000 & CL.3.11.16 & 13630524000 & CL.5.11.14 & 13630524000 & CL.7.9.13 & 13630524000 \\
CL.1.3.19 & 13037724000 & CL.3.11.17 & 13630524000 & CL.5.11.15 & 13630524000 & CL.8.10.11 & 13676124000 \\
CL.1.32 & 12878124000 & CL.3.12.14 & 13391124000 & CL.5.12.12 & 13391124000 & CL.8.10.12 & 13676124000 \\
\addlinespace[1.5pt]
CL.1.4.19 & 13151724000 & CL.3.12.15 & 13391124000 & CL.5.12.13 & 13391124000 & CL.8.11.11 & 13653324000 \\
CL.1.5.18 & 13345524000 & CL.3.12.16 & 13584924000 & CL.5.12.14 & 13482324000 & CL.8.11.12 & 13687524000 \\
CL.1.5.19 & 13265724000 & CL.3.12.17 & 13630524000 & CL.5.12.15 & 13607724000 & CL.8.29 & 13607724000 \\
CL.1.6.18 & 13379724000 & CL.3.13.13 & 13117524000 & CL.5.13.13 & 13368324000 & CL.8.8.12 & 13607724000 \\
CL.1.6.19 & 13379724000 & CL.3.13.14 & 13208507780 & CL.5.30 & 13311324000 & CL.8.9.11 & 13676124000 \\
\addlinespace[1.5pt]
CL.1.7.18 & 13493724000 & CL.3.13.15 & 13334124000 & CL.5.31 & 13265724000 & CL.8.9.12 & 13630524000 \\
CL.1.8.18 & 13607724000 & CL.3.3.18 & 13037724000 & CL.5.5.15 & 13265724000 & CL.9.10.10 & 13676124000 \\
CL.1.9.18 & 13630524000 & CL.3.3.19 & 13037724000 & CL.5.5.16 & 13265724000 & CL.9.10.11 & 13676124000 \\
CL.10.28 & 13676124000 & CL.3.31 & 13060524000 & CL.5.5.17 & 13265724000 & CL.9.11.11 & 13687524000 \\
CL.11.27 & 13630524000 & CL.3.32 & 13037724000 & CL.5.6.15 & 13379724000 & CL.9.28 & 13676124000 \\
\addlinespace[1.5pt]
CL.11.28 & 13653324000 & CL.3.4.18 & 13151724000 & CL.5.6.16 & 13379724000 & CL.9.29 & 13630524000 \\
CL.12.25 & 13391124000 & CL.3.5.17 & 13368324000 & CL.5.7.15 & 13493724000 & CL.9.9.10 & 13676124000 \\
CL.12.26 & 13482324000 & CL.3.5.18 & 13265724000 & CL.5.8.14 & 13619124000 & CL.9.9.11 & 13630524000 \\
CL.13.22 & 13117524000 & CL.3.6.17 & 13379724000 & CL.5.8.15 & 13607724000 & CL.9.9.12 & 13630524000 \\
CL.13.23 & 13174524000 & CL.3.6.18 & 13379724000 & CL.5.9.14 & 13630524000 & CL.9.9.9 & 13676124000 \\
CL.13.24 & 13334124000 & CL.3.7.16 & 13584924000 & CL.5.9.15 & 13630524000 & L.11.26 & 13635683526 \\
\bottomrule
\end{tabular*}\par
\endgroup
\clearpage
\begingroup
\setlength{\parskip}{0pt}
\setlength{\tabcolsep}{2.8pt}
\newsavebox{\scoretablebox}
\newcommand{\scoreheading}[2]{%
  {\sffamily\bfseries\color{Navy}Integer scores\hfill
   \color{Teal}#1--#2 of 1691}\par\smallskip
  {\sffamily\small\color{Muted}Divide all eight entries by $10^{10}$ before applying multiplicities.}\par\medskip}
\newenvironment{scoretable}{%
  \begin{lrbox}{\scoretablebox}\sffamily\fontsize{9}{10.45}\selectfont
  \begin{tabular}{@{}>{\color{Teal}}lrrrrrrrr@{}}
  \toprule
  Label & $D_1$ & $D_2$ & $D_3$ & $D_4$ & $B$ & $C$ & $F$ & $T$ \\
  \midrule
}{%
  \bottomrule
  \end{tabular}\end{lrbox}%
  \noindent\resizebox{\linewidth}{\height}{\usebox{\scoretablebox}}\par}

\scoreheading{1}{55}
\begin{scoretable}
1 & 10000000000 & 9999990000 & 7412982000 & 10728 & 6009988790 & 10118 & 1451 & 9999997631 \\
CL.0.10.18 & -129000 & 97000 & 686001000 & -2926103220 & 131874204 & -1801945583 & -774518218 & 387516 \\
CL.0.11.18 & 5000 & 134000 & 704893000 & -2954202490 & 119510579 & -2132999583 & -790019738 & 513274 \\
CL.0.12.15 & -65000 & -23000 & 1318636000 & -5477148232 & -2057033166 & -2492958000 & -919214139 & 794843 \\
CL.0.12.16 & -24000 & -18000 & 659366000 & -3657039194 & -587059264 & -2365180885 & -624783277 & 1028914 \\
\addlinespace[1.7pt]
CL.0.12.17 & -14000 & -13000 & 279786000 & -4153900875 & -1109231712 & -2266305216 & -7760189 & 945753 \\
CL.0.12.18 & -26000 & -9000 & 134000 & -3653362078 & -956661294 & -2081645948 & -171103 & 553155 \\
CL.0.13.14 & -172464000 & -22000 & 1724648000 & -4803140683 & -2863153176 & -947042865 & -283664817 & -172269902 \\
CL.0.13.15 & -33000 & -20000 & 702157000 & -5476028161 & -1505643370 & -899834052 & -283402273 & 158191 \\
CL.0.13.16 & -33000 & -18000 & 702168000 & -3656568176 & 312642812 & -772056938 & -283612479 & 229613 \\
\addlinespace[1.7pt]
CL.0.13.17 & -24000 & -15000 & 702159000 & -4158763609 & -189645174 & -710841990 & -283317992 & 171780 \\
CL.0.14.14 & -50000 & -23000 & 1186640000 & -2489083487 & -2489072822 & -917104625 & -101707870 & -109306 \\
CL.0.14.15 & -50000 & -24000 & 615269000 & -2988467431 & -2988467849 & 730040195 & -381000 & -531236 \\
CL.0.2.19 & -1468070000 & -6655000 & 46853000 & -3453112 & 826713590 & -869768404 & -1245553861 & -1469724756 \\
CL.0.3.19 & -1323154000 & -4859000 & -994250000 & -5093343 & 1233141136 & -1377944584 & -952197842 & -1322707534 \\
\addlinespace[1.7pt]
CL.0.4.19 & -11000 & -4838000 & -89060000 & -5098021 & 1058007730 & -1831581766 & -225895078 & 100018 \\
CL.0.5.19 & -8000 & -1161000 & -370665000 & -7976457 & 3521858438 & -1140117391 & -733033386 & 91729 \\
CL.0.6.18 & -1572745000 & -1610000 & -785600000 & -9205147 & 2573202336 & -804948083 & -1651557822 & -1572495601 \\
CL.0.6.19 & -327710000 & -889000 & 524521000 & -9145936 & 2274449253 & -2061079260 & -944972671 & -327475584 \\
CL.0.7.18 & -31000 & 28000 & -94175000 & -2920895932 & -122421142 & -940940000 & -628312813 & 216099 \\
\addlinespace[1.7pt]
CL.0.7.19 & 569276000 & 231000 & 629809000 & -2920703443 & -1295380895 & -1814934032 & 11665133 & 569487242 \\
CL.0.8.18 & -201000 & -14000 & 746803000 & -2920913107 & -122826127 & -1530688583 & -936331429 & 212829 \\
CL.0.9.18 & -147000 & 312000 & 719217000 & -2928793400 & -129921926 & -1612888177 & -909194016 & 317060 \\
CL.1.1.19 & -1699647000 & -7422000 & -245070000 & -4948916 & 2016006970 & -1332982260 & -1454577000 & -1699420301 \\
CL.1.10.18 & -130000 & 101000 & -271000 & -2926084391 & -321542726 & -1801959927 & -347774664 & 360695 \\
\addlinespace[1.7pt]
CL.1.11.18 & 7000 & 138000 & -11784000 & -2954183395 & -28912670 & -2133013927 & -62543674 & 506366 \\
CL.1.12.15 & -75000 & -21000 & 1355215000 & -5477119145 & -3457136873 & -2492984656 & -919251628 & 982186 \\
CL.1.12.16 & -22000 & -13000 & 242068000 & -3657013297 & -52144181 & -2269552302 & -35794038 & 626865 \\
CL.1.12.17 & -16000 & -11000 & 659351000 & -4153872393 & -525306583 & -3248415479 & -457970493 & 996102 \\
CL.1.12.18 & -25000 & -5000 & -28000 & -3653335738 & -1126485731 & -1771791628 & 2810 & 525692 \\
\addlinespace[1.7pt]
CL.1.13.14 & -987296000 & -21000 & 1371055000 & -4800596687 & -2750061096 & -707968427 & -283848390 & -987043662 \\
CL.1.13.15 & -32000 & -18000 & 702159000 & -5476029615 & -3258860057 & -1254675708 & -283585846 & 199332 \\
CL.1.14.14 & -59000 & -22000 & 263259000 & -2489084616 & -2489082743 & -263259000 & -52199025 & -74214 \\
CL.1.2.19 & -1699645000 & -7429000 & 604069000 & -2531309 & -216777995 & -1888560408 & -1851396849 & -1699224070 \\
CL.1.3.19 & -1699669000 & -7436000 & 265687000 & -2565740 & 77540782 & -1730755583 & -1268826877 & -1700415742 \\
\addlinespace[1.7pt]
CL.1.32 & 2000 & 7000 & -2587305000 & -1041 & 7875377206 & 1637646870 & 842811371 & -549220 \\
CL.1.4.19 & -5000 & -4835000 & 342136000 & -4300959 & -892296992 & -378511294 & -215060479 & 137051 \\
CL.1.5.18 & -2743414000 & -4749000 & -885068000 & -5411937 & 1082653879 & -360214862 & -1425566919 & -2743330940 \\
CL.1.5.19 & -10000 & -1158000 & -445256000 & -6769924 & 3523087696 & -1026124055 & -108073759 & 138697 \\
CL.1.6.18 & -1572750000 & -1609000 & -776604000 & -9203717 & 1225919373 & -643392257 & -1314973555 & -1572484269 \\
\addlinespace[1.7pt]
CL.1.6.19 & -327710000 & -886000 & 606861000 & 2683568 & 1187071681 & -1116089921 & -1460370690 & -327474204 \\
CL.1.7.18 & -29000 & 31000 & -6224000 & -2920884510 & -931163193 & -940974875 & -739042825 & 217945 \\
CL.1.8.18 & -198000 & -10000 & 721877000 & -2920893212 & -185698433 & -1530702927 & -722328611 & 208443 \\
CL.1.9.18 & -144000 & 315000 & 293907000 & -2928774523 & -301584630 & -1612898375 & -443584888 & 300781 \\
CL.10.28 & 6913238000 & 15990481000 & 6913054000 & -6189878487 & -2219346578 & -1817215719 & -1072089705 & 6914316154 \\
\addlinespace[1.7pt]
CL.11.27 & 6969006000 & 15990556000 & 6956078000 & -6140374740 & -2169754184 & -2132977583 & 1188791831 & 6969532465 \\
CL.11.28 & 6913029000 & 15990574000 & 6900100000 & -6217978948 & -2247354855 & -2148285417 & 1356720019 & 6913555347 \\
CL.12.25 & 4446864000 & 7998502000 & 4446279000 & -6192140543 & -2220804017 & -2081532365 & -919222952 & 4447437939 \\
CL.12.26 & 6605166000 & 7998709000 & 6604568000 & -6553287387 & -2581953803 & -2081493750 & -919208079 & 6605734308 \\
CL.13.22 & 3443164000 & 7997754000 & 3442963000 & -5464529965 & -1493935602 & -488418000 & -283197746 & 3443281364 \\
\addlinespace[1.7pt]
CL.13.23 & 3035278000 & 7997767000 & 3035088000 & -5828323674 & -1857730078 & -488418000 & -283197040 & 3035397241 \\
CL.13.24 & 2829964000 & 7997773000 & 2829785000 & -6189337130 & -2218747027 & -488417000 & -283207858 & 2830079819 \\
CL.13.25 & 5128774000 & 7997961000 & 5128598000 & -6192117423 & -2221527306 & -488417000 & -283204239 & 5128879832 \\
CL.14.22 & 2880264000 & 4057738000 & 2880219000 & -2969116228 & -2938538517 & -458552313 & -176329 & 2880336102 \\
CL.2.10.17 & -14000 & -1080000 & 587400000 & -3425428678 & -367393702 & -2259859667 & -659984917 & 639080 \\
\end{scoretable}
\clearpage
\scoreheading{56}{110}
\begin{scoretable}
CL.2.10.18 & -125000 & 104000 & 137000 & -4094023217 & -1039152903 & -1801974052 & 138227617 & 385745 \\
CL.2.11.17 & -13000 & -15000 & 454854000 & -3454557321 & -397988220 & -2590919620 & -535287761 & 617785 \\
CL.2.11.18 & 10000 & 142000 & -12582000 & -4213573541 & -1157016703 & -2133028052 & -61742674 & 520692 \\
CL.2.12.15 & -109000 & -21000 & 1396404000 & -5407616181 & -3878170239 & -2492975500 & -919232127 & 604949 \\
CL.2.12.16 & -18000 & -13000 & 95793000 & -3657009708 & -1662709717 & -2269543146 & -95806209 & 623229 \\
\addlinespace[1.7pt]
CL.2.12.17 & -13000 & -11000 & 357489000 & -4153868972 & -2250596054 & -2539483719 & -357502000 & 758817 \\
CL.2.13.13 & -847894000 & -21000 & 1925339000 & -7290892971 & -4991902517 & -2253174667 & -1757693777 & -847385655 \\
CL.2.13.14 & -987303000 & -21000 & 1691861000 & -4798174657 & -4974347924 & -1301867365 & -283830390 & -987059859 \\
CL.2.13.15 & -33000 & -18000 & 152725000 & -5476029519 & -2419415790 & -1184411664 & 262922882 & 9883 \\
CL.2.14.14 & -154000 & -19000 & 1403566000 & -2305468132 & -3385206378 & -1271929125 & -101522472 & -250032 \\
\addlinespace[1.7pt]
CL.2.2.19 & -1699637000 & -7433000 & 672603000 & -110517 & -2998633851 & -2444139681 & -1526678989 & -1699498568 \\
CL.2.3.18 & -2743423000 & -10113000 & -495364000 & -95485 & -2204066186 & -83881228 & -1749190110 & -2744636604 \\
CL.2.3.19 & -1699663000 & -7441000 & 435355000 & -146164 & -1845972693 & -2414349669 & -1511467609 & -1699061279 \\
CL.2.32 & -1000 & 3000 & -2474151000 & -833 & 2384229502 & 1251679722 & 815296484 & -485111 \\
CL.2.4.18 & -2742831000 & -10122000 & -245775000 & -88026 & -3250540602 & -930870214 & -1674013136 & -2742669471 \\
\addlinespace[1.7pt]
CL.2.4.19 & -1376428000 & -4979000 & 847101000 & -149035 & -1742799152 & -1595847479 & -1673971907 & -1376272646 \\
CL.2.5.18 & -2743412000 & -7615000 & -715294000 & -2981955 & -1749495404 & -715041987 & -1425903829 & -2743259596 \\
CL.2.5.19 & -11000 & -1155000 & -445267000 & -5759161 & 3047986181 & -1380554701 & -787489776 & 219692 \\
CL.2.6.18 & -1572755000 & -1607000 & -638169000 & -9206483 & 67976203 & -805003083 & -1651462965 & -1572454452 \\
CL.2.7.17 & -1340327000 & -116000 & -1244143000 & -3426190678 & -1153758435 & -1328435667 & -157822800 & -1339924097 \\
\addlinespace[1.7pt]
CL.2.7.18 & -26000 & 35000 & 96136000 & -2920764459 & -475088486 & -940995000 & -620208446 & 285102 \\
CL.2.8.17 & -6000 & -164000 & 846925000 & -3426302934 & -526407587 & -1988606667 & -1030380217 & 562679 \\
CL.2.8.18 & -198000 & -7000 & 856922000 & -2920883466 & -122781956 & -1530717052 & -811450743 & 209799 \\
CL.2.9.17 & 45000 & -31000 & 774891000 & -3428969008 & -372015709 & -2070801667 & -965039903 & 642716 \\
CL.2.9.18 & -143000 & 319000 & 817189000 & -2928763899 & -301574944 & -1612912500 & -966865888 & 308693 \\
\addlinespace[1.7pt]
CL.3.10.15 & -1548854000 & -2472000 & 182234000 & -4677580594 & -4375929688 & -2213351781 & -1072099582 & -1547525835 \\
CL.3.10.16 & -1548749000 & -2409000 & -1419703000 & -2930711769 & 125157225 & -2213348281 & -411851458 & -1548087907 \\
CL.3.10.17 & -5000 & -1076000 & 258968000 & -4288893196 & -1231835071 & -2024350188 & -222685398 & 618084 \\
CL.3.11.15 & -1549049000 & -2375000 & 169270000 & -4705912012 & -4558006677 & -2544415500 & -1020866323 & -1548455683 \\
CL.3.11.16 & -16000 & -150000 & 489694000 & -3792357400 & -714733196 & -2544406281 & -615713983 & 562593 \\
\addlinespace[1.7pt]
CL.3.11.17 & -5000 & -11000 & 619645000 & -4524311428 & -1447930038 & -2355410141 & -534563976 & 589250 \\
CL.3.12.14 & -1853990000 & -1652000 & 184685000 & -4796542555 & -5491563467 & -3075684667 & -1462198768 & -1853335387 \\
CL.3.12.15 & -912520000 & -27000 & 113624000 & -5407611587 & -6148386158 & -2492965781 & -495964358 & -911919708 \\
CL.3.12.16 & -14000 & -8000 & 701352000 & -4939725384 & -2442492301 & -2492955281 & -537934470 & 674002 \\
CL.3.12.17 & -4000 & -5000 & 701346000 & -5995184061 & -2815974412 & 46919560057 & -919247178 & -19756792 \\
\addlinespace[1.7pt]
CL.3.13.13 & -847913000 & -26000 & 1853365000 & -7290889426 & -4266582618 & -1853365000 & -1953316194 & -847398470 \\
CL.3.13.14 & -987299000 & -23000 & 1054619000 & -4798159421 & -5491676563 & -1054619000 & -1185083140 & -987068470 \\
CL.3.13.15 & -29000 & -14000 & 40257000 & -5476031243 & -2419515627 & -345106116 & 205890161 & 163318 \\
CL.3.3.18 & -2743446000 & -10118000 & -627610000 & -124967 & -2975498318 & -2115836000 & -2115836000 & -2742863665 \\
CL.3.3.19 & -1699687000 & -7447000 & -140499000 & -181946 & -3643971045 & -2197372552 & -826400873 & -1699137074 \\
\addlinespace[1.7pt]
CL.3.31 & -6000 & 11000 & -2070045000 & -28630 & 2199270861 & 666449880 & 78333783 & -204138 \\
CL.3.32 & -29000 & -5000 & -2472266000 & -29892 & 2199149396 & 941157735 & 480732244 & -331590 \\
CL.3.4.18 & -2742849000 & -10123000 & -396426000 & -98955 & -4955963662 & -1640298312 & -2181086010 & -2742449984 \\
CL.3.5.17 & -2393649000 & -4952000 & -6371000 & -511210997 & -2804207847 & -1139079802 & -1968331441 & -2393428013 \\
CL.3.5.18 & -2743403000 & -7618000 & -1159991000 & -2980479 & -2297476442 & -1424999993 & -1583412000 & -2743023604 \\
\addlinespace[1.7pt]
CL.3.6.17 & -2547539000 & -3821000 & -552170000 & -512341260 & -1576315136 & -1166556994 & -1880336113 & -2547152907 \\
CL.3.6.18 & -2721345000 & -5143000 & -1162892000 & -4157750 & -1590502951 & -804982083 & -1147238018 & -2721091226 \\
CL.3.7.16 & -1385615000 & -2544000 & -501109000 & -2926249856 & -2575138483 & -1281924281 & -626666973 & -1385206004 \\
CL.3.7.17 & -1340364000 & -170000 & -1243317000 & -3423567161 & -2342990162 & -1092933188 & -15363001 & -1339990321 \\
CL.3.7.18 & -18000 & 42000 & 97169000 & -2920761958 & -475085797 & -940974000 & -170705703 & 194656 \\
\addlinespace[1.7pt]
CL.3.8.16 & -1643884000 & -2736000 & -1011670000 & -2928228757 & -130149548 & -1942095281 & -898398201 & -1643314813 \\
CL.3.8.17 & 0 & -161000 & 729028000 & -3426174477 & -628072046 & -1753097188 & -654051800 & 537497 \\
CL.3.9.15 & -1548864000 & -2256000 & 117260000 & -4677786987 & -5009403163 & -2024293781 & -1007114584 & -1548325121 \\
CL.3.9.16 & -1548764000 & -2122000 & -1277696000 & -2929244778 & -301551534 & -2024290281 & -526064065 & -1548208102 \\
CL.3.9.17 & 51000 & -26000 & 591800000 & -3426271298 & -799081030 & -1835292188 & -556592229 & 631282 \\
\end{scoretable}
\clearpage
\scoreheading{111}{165}
\begin{scoretable}
CL.4.10.15 & -1548845000 & -2472000 & -223597000 & -4677601947 & -4640709020 & -2213350000 & -914173791 & -1548476784 \\
CL.4.11.15 & -1549039000 & -2375000 & -272156000 & -4705933779 & -4668955340 & -2384737477 & -825725023 & -1548601358 \\
CL.4.12.13 & -1852173000 & -4202000 & 681520000 & -7286728217 & -4292916224 & -2569954000 & -1203008982 & -1851606615 \\
CL.4.12.14 & -1853978000 & -1654000 & 382223000 & -4796556827 & -6211037395 & -382223000 & -919991315 & -1853749799 \\
CL.4.12.15 & -912516000 & -29000 & 665605000 & -5407626952 & -6205831847 & -678825647 & -919802227 & -911874394 \\
\addlinespace[1.7pt]
CL.4.13.13 & -847901000 & -32000 & 1634781000 & -6587364674 & -2301939767 & -125499027 & -1623118043 & -847764839 \\
CL.4.13.14 & -987294000 & -21000 & 1358893000 & -4754200615 & -6165437643 & -1358893000 & -1287219160 & -986942213 \\
CL.4.31 & -1000 & 11000 & -1676933000 & -9204 & 1063224643 & 1676932000 & -86194136 & -391547 \\
CL.4.4.17 & -2393614000 & -7448000 & -820497000 & -508343193 & -7396832136 & -1373345833 & -1216234505 & -2393472450 \\
CL.4.4.18 & -2742235000 & -10121000 & -1427125000 & -106423 & -5527641228 & -691036889 & -443368670 & -2742284647 \\
\addlinespace[1.7pt]
CL.4.5.16 & -2204668000 & -4941000 & -47158000 & -13950789 & -3431401407 & -548153633 & -1426148229 & -2204516446 \\
CL.4.5.17 & -2393628000 & -4948000 & -826573000 & -511236312 & -4007060762 & -1151312778 & -889361705 & -2393387443 \\
CL.4.5.18 & -2742815000 & -7626000 & -1291631000 & -2996668 & -2341554861 & -1702392628 & -1129343980 & -2742389838 \\
CL.4.6.15 & -2358583000 & -3819000 & 358969000 & -1766315894 & -5370290474 & -1216363083 & -1652035413 & -2358249611 \\
CL.4.6.16 & -2358560000 & -3812000 & -537155000 & -15072459 & -1375828238 & -197080217 & -1255751777 & -2358471778 \\
\addlinespace[1.7pt]
CL.4.6.17 & -2547540000 & -3822000 & -502174000 & -512356752 & -1389292644 & -759542836 & -1652026865 & -2547324636 \\
CL.4.7.15 & -1385619000 & -2544000 & 4431000 & -4677513598 & -6185451673 & -1529997000 & -739608731 & -1385323826 \\
CL.4.7.16 & -1385606000 & -2543000 & -138370000 & -2926267133 & -3680231663 & -1529956000 & -742225428 & -1385557079 \\
CL.4.7.17 & -1571871000 & -2527000 & 783360000 & -3423575701 & -6666354456 & -1502194420 & -822803851 & -1571651302 \\
CL.4.8.15 & -1548909000 & -2585000 & 285941000 & -4677474318 & -4821329944 & -1942097000 & -1040786575 & -1548467704 \\
\addlinespace[1.7pt]
CL.4.8.16 & -1643871000 & -2731000 & -1139613000 & -4018240278 & -1121416610 & 3719651728 & -863764491 & -1645536940 \\
CL.4.9.15 & -1548851000 & -2257000 & -26558000 & -4677802158 & -4821307555 & -2024292000 & -950625769 & -1548452068 \\
CL.4.9.16 & -1548751000 & -2118000 & -828723000 & -4198342246 & -1141409267 & -1425504355 & -1007131429 & -1548413981 \\
CL.5.10.14 & -1548833000 & -2475000 & -504850000 & -4068158739 & -4055908368 & -1193103632 & -668443378 & -1548491566 \\
CL.5.10.15 & -1548839000 & -2472000 & -468460000 & -5294969344 & -5295186250 & -1823791001 & -602299189 & -1548427174 \\
\addlinespace[1.7pt]
CL.5.11.14 & -1549029000 & -2380000 & -517831000 & -4096487571 & -4084269958 & -870253355 & -644240074 & -1548712534 \\
CL.5.11.15 & -1549032000 & -2374000 & -349741000 & -5396213789 & -5396435924 & -1465365933 & -629152308 & -1548886454 \\
CL.5.12.12 & -2697974000 & -978000 & -594052000 & -7287470626 & -3589855135 & -1757551110 & -1365517730 & -2697725970 \\
CL.5.12.13 & -1852165000 & -4200000 & 230482000 & -7286730742 & -1825890242 & 393029621 & -1202481030 & -1852692222 \\
CL.5.12.14 & -1853989000 & -1657000 & 176923000 & -4796555837 & -4781286967 & 182826021 & -919463364 & -1853883015 \\
\addlinespace[1.7pt]
CL.5.12.15 & -912502000 & -23000 & 178343000 & -5702616646 & -5702615450 & -178343000 & -362607784 & -912377880 \\
CL.5.13.13 & -847890000 & -28000 & 705103000 & -6492226579 & -480583833 & -705103000 & -1590786593 & -848039370 \\
CL.5.30 & 2626324000 & 2693000 & 2180658000 & -2887312 & 3526979703 & -360171987 & -1425495760 & 2626407369 \\
CL.5.31 & -38000 & 2500000 & -891288000 & -2887593 & 3526979450 & 750971320 & 282714318 & -67853 \\
CL.5.5.15 & -2204703000 & -2459000 & -9300000 & -1768073021 & -2757650746 & -1131758975 & -1835780401 & -2204430595 \\
\addlinespace[1.7pt]
CL.5.5.16 & -2204680000 & -2443000 & -916907000 & -16840938 & -1165476760 & -12164715 & -884408387 & -2204444824 \\
CL.5.5.17 & -2393664000 & -2456000 & -1276017000 & -514120467 & -1944293421 & 1276017000 & -700698158 & -2393822147 \\
CL.5.6.15 & -2358549000 & -1385000 & 264151000 & -1768944082 & -3049754970 & -1216363083 & -1651509919 & -2358219816 \\
CL.5.6.16 & -2358549000 & -3813000 & -362506000 & -15074152 & -1090748069 & 5256292565 & -1651507119 & -2360649120 \\
CL.5.7.15 & -1385611000 & -2546000 & -126438000 & -4677512135 & -4697069635 & -1023717611 & -739082780 & -1385328923 \\
\addlinespace[1.7pt]
CL.5.8.14 & -1548900000 & -2586000 & 522024000 & -4068030666 & -4081101242 & -1989230000 & -1040442269 & -1548411280 \\
CL.5.8.15 & -1548915000 & -2591000 & -431473000 & -4677469870 & -4677783967 & -1241528632 & -593015896 & -1548606267 \\
CL.5.9.14 & -1548844000 & -2260000 & -115892000 & -4068356210 & -4055902988 & -1749029987 & -879284629 & -1548428255 \\
CL.5.9.15 & -1548849000 & -2261000 & -172701000 & -4677798766 & -4677787110 & -2024292000 & -843523860 & -1548577660 \\
CL.6.10.13 & -1547225000 & -5016000 & -190311000 & -6558514833 & -1913718874 & -1634180480 & -1076758487 & -1546816388 \\
\addlinespace[1.7pt]
CL.6.10.14 & -1548843000 & -2480000 & -384798000 & -4299717331 & -4274739558 & 305854171 & -866914070 & -1548703587 \\
CL.6.11.12 & -1360651000 & -624000 & 646842000 & -6590946251 & -2221660538 & -4050247515 & -1940084728 & -1359795537 \\
CL.6.11.13 & -1547417000 & -4925000 & -1287517000 & -6586845537 & -1946741078 & -832611564 & 755154867 & -1547636589 \\
CL.6.11.14 & -1549038000 & -2386000 & -499634000 & -4333375784 & -4333376989 & 499634000 & -671780455 & -1549231860 \\
CL.6.12.12 & -225554000 & 155000 & 2011252000 & -7286177254 & -3652871332 & -2011252000 & -1838452602 & -224856425 \\
\addlinespace[1.7pt]
CL.6.12.13 & -1852166000 & -4205000 & -1731829000 & -7286914773 & -1242467873 & 1731829000 & 959391956 & -1853156201 \\
CL.6.12.14 & -1853988000 & -1659000 & -813033000 & -4834689242 & -4819420384 & 235107123524 & -919418310 & -1951287475 \\
CL.6.30 & 2472416000 & 3823000 & 2472320000 & -3822991 & 3234737531 & -804948083 & -1651441965 & 2472653778 \\
CL.6.6.14 & -2512496000 & -189000 & 245184000 & -1160697537 & -2666367895 & -1657448764 & -2009940093 & -2512137371 \\
CL.6.6.15 & -2512500000 & -189000 & 441829000 & -1770140926 & -3524012017 & -441829000 & -2206037550 & -2512222755 \\
\end{scoretable}
\clearpage
\scoreheading{166}{220}
\begin{scoretable}
CL.6.7.14 & -1346909000 & -127000 & 239961000 & -4068260678 & -4853360597 & -1329063594 & -739222399 & -1347234790 \\
CL.6.7.15 & -1385616000 & -2550000 & -126581000 & -4677695847 & -4696874980 & 126581000 & -739044444 & -1386138370 \\
CL.6.8.13 & -1333291000 & -1438000 & 901635000 & -6562094947 & -2910978169 & -2019095000 & -1323420916 & -1332774013 \\
CL.6.8.14 & -1548907000 & -2593000 & -419607000 & -4068218270 & -4043335192 & -1269699533 & -381008550 & -1548723177 \\
CL.6.8.15 & -1548922000 & -2597000 & 722469000 & -5281685846 & -5282145269 & -722469000 & -1040219933 & -1548591155 \\
\addlinespace[1.7pt]
CL.6.9.13 & -1547221000 & -2347000 & 855967000 & -6558719310 & -2030340757 & -2101290000 & -1290321601 & -1546811437 \\
CL.6.9.14 & -1548851000 & -2266000 & -468976000 & -4068545394 & -4043335174 & -106747124 & -703957540 & -1548780967 \\
CL.7.10.12 & -3530890000 & -4476000 & -903780000 & -6944131045 & -4284202806 & -215231804 & -1991332671 & -3530556111 \\
CL.7.10.13 & -4173586000 & -5208000 & -2752450000 & -6740602159 & -5899146339 & 2752450000 & -726213052 & -4174334829 \\
CL.7.11.11 & 16000 & 94000 & 655448000 & -8802466553 & -5926840089 & -1705608054 & 398919842 & 118861 \\
\addlinespace[1.7pt]
CL.7.11.12 & -5019424000 & -4384000 & -1561779000 & -6587619659 & -3926931188 & 659960505 & -1940092727 & -5019422445 \\
CL.7.11.13 & -4173776000 & -5113000 & -3042791000 & -6731909303 & -5895141553 & 3042791000 & -460329768 & -4174713584 \\
CL.7.12.12 & -5324303000 & -3662000 & -5323664000 & -7287462608 & -3999855836 & 5323664000 & 350419167 & -5325864729 \\
CL.7.29 & 6481501000 & 7997841000 & 5634740000 & -6184499768 & -2214036018 & -870510000 & -739019731 & 6481742204 \\
CL.7.30 & 6071717000 & 5274000 & 5224959000 & -2915199904 & 1055264187 & -870511000 & 1176473885 & 6071957647 \\
\addlinespace[1.7pt]
CL.7.7.12 & -104000 & 532000 & -468359000 & -9473989398 & -6546108789 & -1511767167 & 1838912418 & 28505 \\
CL.7.7.13 & 2061354000 & -12000 & 1760710000 & -9473442785 & -6545453438 & -424251687 & 473891472 & 2061453117 \\
CL.7.7.14 & 2059749000 & 2530000 & 1686077000 & -6983263237 & -7022378852 & -749526707 & 1049957380 & 2060039232 \\
CL.7.8.12 & 1052301000 & 672000 & 957608000 & -9474130587 & -6546334209 & -1722037333 & 204040631 & 1052873743 \\
CL.7.8.13 & -2567935000 & -5225000 & -160913000 & -6587960943 & -5459272280 & 771871579 & -1323419337 & -2567880269 \\
\addlinespace[1.7pt]
CL.7.9.12 & -221000 & 267000 & 552293000 & -8018763224 & -5090640606 & -1929253870 & -562985388 & 317638 \\
CL.7.9.13 & -4173594000 & -4992000 & -2798981000 & -6582978027 & -5607246487 & 3480850240 & -526327435 & -4174488477 \\
CL.8.10.11 & -4648358000 & -5210000 & -768950000 & -6287358504 & -3864943220 & 1119878016 & -2092963717 & -4647940174 \\
CL.8.10.12 & -5019345000 & -4493000 & -2216650000 & -6871985026 & -6751448146 & 1160666069 & -1986959381 & -5019847589 \\
CL.8.11.11 & -4714577000 & -5118000 & -4572330000 & -6348979083 & -3628360581 & 43122950071 & -467292902 & -4732378921 \\
\addlinespace[1.7pt]
CL.8.11.12 & -5019534000 & -4384000 & -3439796000 & -6730400198 & -6730574757 & 233161418534 & -1742211238 & -5115912707 \\
CL.8.29 & 6318202000 & 7997809000 & 6294927000 & -6184689930 & -2214269738 & -1530678583 & -1040206300 & 6318606822 \\
CL.8.8.12 & 889004000 & 629000 & 1617618000 & -8019126011 & -5091408521 & -863768569 & -528983209 & 889499147 \\
CL.8.9.11 & 1194018000 & 368000 & 1868334000 & -7319522844 & -5137558267 & -1159534368 & -134697812 & 1194405674 \\
CL.8.9.12 & 889042000 & 7993366000 & 1575700000 & -9604187521 & -9325431440 & -786489291 & 163058513 & 889495435 \\
\addlinespace[1.7pt]
CL.9.10.10 & -159000 & 424000 & 1538793000 & -7291362101 & -4805019650 & 500477965 & -807767681 & 89755 \\
CL.9.10.11 & -5124156000 & -7997765000 & -2539953000 & 2109194092 & -4509820944 & 3688286887 & 293775970 & -11036061838 \\
CL.9.11.11 & -4714575000 & -5110000 & -4709632000 & -6104703583 & -5239523168 & 65575148330 & -316227617 & -4741647471 \\
CL.9.28 & 6503450000 & 7998135000 & 6438266000 & -6192577654 & -2221827945 & -1643442615 & -1007106815 & 6503900208 \\
CL.9.29 & 6728030000 & 15990689000 & 6662846000 & -6192569322 & -2221823303 & -1612867177 & 748988360 & 6728481298 \\
\addlinespace[1.7pt]
CL.9.9.10 & 1373052000 & 3182000 & 1473523000 & -7294100604 & -3832151513 & -866664898 & 210296764 & 1372638769 \\
CL.9.9.11 & 1603852000 & 7993123000 & 1571614000 & -8819713295 & -7825896825 & -1264050000 & 267948560 & 1603061548 \\
CL.9.9.12 & 1298895000 & 7993845000 & 1931774000 & -9509229631 & -9325946817 & 34819294980 & 216832621 & 1283919900 \\
CL.9.9.9 & 1194258000 & 686000 & 1409222000 & -7291585696 & -4440100081 & -1735034750 & 236159761 & 1194025889 \\
F.0 & -62001412000 & -61999952000 & -61961013000 & -60039287477 & 201207097182 & 13385609791 & -96948376586 & -61984994179 \\
\addlinespace[1.7pt]
F.0.0 & 159641000 & 128000 & 31280000 & 450714297 & 231751927582 & -51067219479 & -56781486921 & -30064168047 \\
F.0.1 & 81377000 & 1000 & 106802000 & 115405671 & 230190250135 & -1522366102 & -58380453427 & 81388093 \\
F.0.2 & 81222000 & 34000 & 81892000 & 71452612 & -30019430728 & -49959405264 & -36056775405 & 30081218832 \\
F.1 & -61999704000 & -61999948000 & -62130343000 & -60034155540 & -54995299162 & 14061989290 & 11791822789 & -31983377754 \\
F.10 & -61977893000 & -62000126000 & -61294805000 & -58958228368 & 430949795096 & 13438753589 & -123924224522 & -91961376836 \\
\addlinespace[1.7pt]
F.11 & -61980836000 & -62000173000 & -61304492000 & -58774257074 & 173345803984 & -136029273262 & -8038841449 & -61964245889 \\
F.12 & -61258259000 & -62000208000 & -61186628000 & -58195426572 & 143189322471 & -86831560237 & -61070732732 & -61241673408 \\
F.13 & -61376798000 & -62000280000 & -61211646000 & -58196892318 & 203953584571 & 13297360860 & -49121743423 & -91360162556 \\
F.14 & -60983631000 & -60999069000 & -60959679000 & -59401872923 & -55194002736 & 38253401367 & 36977962997 & -30966927029 \\
F.15 & -61004898000 & -61001465000 & -60854082000 & -59358266602 & 173902829335 & 13104990086 & -82370036626 & -60988236898 \\
\addlinespace[1.7pt]
F.16 & -60879805000 & -60499868000 & -60649239000 & -59998848668 & 144386579833 & 62619741081 & 39018216090 & -30863114516 \\
F.17 & -60787797000 & -60500557000 & -60673284000 & -59955664421 & -55210851082 & -136608330631 & -28296849301 & -90771035156 \\
F.2 & -61991977000 & -62000074000 & -61641048000 & -60010632604 & 173135991889 & -86501076592 & -47643208003 & -61975576787 \\
F.3 & -61954349000 & -62000197000 & -61873219000 & -60023492698 & 401454853090 & -86918802678 & -50476934101 & -31937935478 \\
F.4 & -61993869000 & -62000133000 & -61549104000 & -60024440820 & 172432387416 & 13167781004 & -28273537925 & -61977254680 \\
\end{scoretable}
\clearpage
\scoreheading{221}{275}
\begin{scoretable}
F.5 & -61945956000 & -62000281000 & -62055432000 & -60019283069 & 141750823491 & 12874784109 & -24805897774 & -31929489834 \\
F.6 & -61960781000 & -62000368000 & -61686336000 & -60007727452 & 171805487124 & 14017050494 & 13243626075 & -61944245641 \\
F.7 & -61960275000 & -62000093000 & -61841988000 & -59521417152 & -56334323140 & 13303267750 & -12060489050 & -61943731996 \\
F.8 & -61975869000 & -62000160000 & -61285001000 & -59506135949 & 142735447875 & -86853119603 & -14324368482 & -61959238143 \\
F.9 & -61973775000 & -62000093000 & -61625334000 & -58960248251 & 232567887270 & 13242231825 & -57903580516 & -31957240676 \\
\addlinespace[1.7pt]
I.0 & -9999993000 & -9999983000 & -7412973000 & -9970 & -6009988780 & 0 & 0 & -9999997254 \\
I.1 & -9999992000 & -9999983000 & -7412972000 & -9974 & -6009988792 & 0 & 0 & -9999996199 \\
I.10 & -9999979000 & -9999981000 & -7412961000 & -10055 & -6009988827 & 0 & 0 & -9999983361 \\
I.11 & -9999974000 & -9999980000 & -7412955000 & -10042 & -6009988823 & 0 & 0 & -9999974000 \\
I.12 & -9999964000 & -9999981000 & -7412944000 & -9987 & -6009988813 & 0 & 0 & -9999969012 \\
\addlinespace[1.7pt]
I.13 & -8604858000 & -9999980000 & -6017838000 & -9924 & -6009988833 & 0 & 0 & -8604862771 \\
I.14 & -8324215000 & -8028701000 & -5737196000 & -9879 & -6009988790 & 0 & 0 & -8324219504 \\
I.15 & -7832587000 & -7969628000 & -5245568000 & -9872 & -6009988643 & 0 & 0 & -7832590720 \\
I.16 & -7656974000 & -7016456000 & -5069956000 & -9799 & -6009988564 & 0 & 0 & -7656977346 \\
I.17 & -7359784000 & -6978853000 & -4772767000 & -8813 & -6009987577 & 1000 & 1000 & -7359787352 \\
\addlinespace[1.7pt]
I.18 & -6703864000 & -6001152000 & -4116846000 & -10009 & -6009988784 & 0 & 0 & -6703866933 \\
I.19 & -5660101000 & -5998484000 & -3073084000 & 724911511 & -5285067255 & 1000 & 1000 & -5660103280 \\
I.2 & -9999992000 & -9999983000 & -7412973000 & -9995 & -6009988791 & 0 & 0 & -9999996220 \\
I.20 & -4616260000 & -5995794000 & -2029243000 & 2177401034 & -3832577708 & 1000 & 1000 & -4616260000 \\
I.21 & -4231086000 & -5995761000 & -1644069000 & 2904958384 & -3105020353 & 1000 & 1000 & -4231086918 \\
\addlinespace[1.7pt]
I.22 & -3716999000 & -5995762000 & -1129981000 & 3632548191 & -2377430548 & 0 & 0 & -3716999899 \\
I.23 & -3309093000 & -5995758000 & -722075000 & 4360132908 & -1649845836 & 0 & 0 & -3309094453 \\
I.24 & -3103770000 & -5995758000 & -516752000 & 5082162959 & -927815813 & 0 & 0 & -3103770000 \\
I.25 & -2776214000 & -5995758000 & -189196000 & 5087722051 & -922256744 & 0 & 0 & -2776231160 \\
I.26 & -2308151000 & -5995772000 & 278868000 & 5809983402 & -199995519 & 0 & 0 & -2308151267 \\
\addlinespace[1.7pt]
I.27 & -1957214000 & -5995776000 & 629805000 & 6382384119 & 372405209 & 0 & 0 & -1957215013 \\
I.28 & -1901237000 & -5995793000 & 685782000 & 6537592203 & 527606339 & 61150000 & 0 & -1901237895 \\
I.29 & -1716037000 & -5995784000 & 870982000 & 6537593048 & 527614232 & 0 & 0 & -1716037000 \\
I.3 & -9999990000 & -9999982000 & -7412971000 & -10007 & -6009988799 & 0 & 0 & -9999990000 \\
I.30 & -1306250000 & 1996783000 & 1280767000 & -10122 & -6009988828 & 1000 & 1000 & -1306250000 \\
\addlinespace[1.7pt]
I.31 & 1320122000 & 1996978000 & 3907138000 & -10116 & -6009988823 & 2000 & 2000 & 1320122000 \\
I.32 & 1320144000 & 1996995000 & 3907159000 & -8507 & -6009987209 & 3000 & 3000 & 1320143975 \\
I.33 & 714976000 & 998418000 & -578140000 & -5063178 & 2999799521 & 771 & -500 & 714978689 \\
I.34 & 714983000 & 998419000 & -578121000 & -5061391 & 2999801844 & 771 & -500 & 714981959 \\
I.35 & 714991000 & 998420000 & -541510000 & -5037672 & 2997371290 & 823 & -528 & 714990759 \\
\addlinespace[1.7pt]
I.36 & 714994000 & 998421000 & 123163000 & -8989 & 3002292345 & 1823 & -360 & 714998268 \\
I.37 & 714994000 & 998421000 & 740494000 & -5630 & 1177123897 & 3250 & 1500 & 714998887 \\
I.38 & 714984000 & 998421000 & 3276499000 & -4526 & -7187112750 & -250 & 1500 & 714979113 \\
I.39 & 55933000 & 998418000 & 3234780000 & -1180 & -9012281222 & 177 & 2360 & 55927958 \\
I.4 & -9999986000 & -9999982000 & -7412967000 & -9996 & -6009988799 & 0 & 0 & -9999990127 \\
\addlinespace[1.7pt]
I.40 & -920705000 & 998410000 & 2922813000 & 5027509 & -9007360168 & 177 & 1528 & -920704759 \\
I.41 & -1946409000 & 998389000 & 1933712000 & 5051220 & -9009790737 & 229 & 1500 & -1946408115 \\
I.42 & -2714497000 & 998371000 & 1165636000 & 5053097 & -9009788353 & 229 & 1500 & -2714499689 \\
I.5 & -9999983000 & -9999982000 & -7412964000 & -10022 & -6009988813 & 0 & 0 & -9999983000 \\
I.6 & -9999985000 & -9999982000 & -7412966000 & -10060 & -6009988838 & 0 & 0 & -9999985000 \\
\addlinespace[1.7pt]
I.7 & -9999982000 & -9999981000 & -7412963000 & -10041 & -6009988821 & 0 & 0 & -9999982000 \\
I.8 & -9999981000 & -9999981000 & -7412963000 & -10044 & -6009988817 & 0 & 0 & -9999985293 \\
I.9 & -9999980000 & -9999981000 & -7412962000 & -10048 & -6009988823 & 0 & 0 & -9999980000 \\
I0.0.0 & 18056371000 & 17999236000 & 15401672000 & 186844345 & 7040878499 & -3812796078 & -40592578811 & 18057496397 \\
I0.0.0.0 & 3392518000 & 1999078000 & 7955920000 & 383540030 & 9752404805 & 938898703 & 55682129772 & 3393752874 \\
\addlinespace[1.7pt]
I0.0.0.1 & 2499339000 & 1999065000 & 5543344000 & 8200672746 & 4038287521 & 4279396605 & -1301254536 & 2499715437 \\
I0.0.0.2 & 2483080000 & 1999702000 & 5424038000 & 252102879 & -26571661 & -4973986580 & -2167375542 & 2484702428 \\
I0.0.0.3 & 2402345000 & 2000089000 & 5675245000 & 278157072 & 231501589 & -2576419652 & -2557619504 & 2403790346 \\
I0.0.0.4 & 2469316000 & 1999816000 & 4522117000 & 283954482 & 1024436689 & -441385880 & -1635479122 & 2469208504 \\
I0.0.0.5 & 3110433000 & 2000112000 & 6280444000 & 261458981 & 764665715 & -234128633 & -2385408028 & 3110105941 \\
\end{scoretable}
\clearpage
\scoreheading{276}{330}
\begin{scoretable}
I0.0.0.6 & 2916305000 & 2000359000 & 5850647000 & 240558211 & 499132354 & -2316416284 & -2336561650 & 2915500628 \\
I0.0.0.7 & 2978113000 & 1999894000 & 5476874000 & 757466702 & -1026732817 & 4930803781 & -1664828571 & 2977140809 \\
I0.0.1 & 18035139000 & 17999305000 & 15246328000 & 124275364 & 4808642399 & -4734030282 & -20210034014 & 18036221965 \\
I0.0.1.1 & 2042133000 & 1999093000 & 4259378000 & 8103659953 & -2932632986 & 1138802836 & -19115467769 & 1685183014 \\
I0.0.1.2 & 2025876000 & 1999730000 & 4140076000 & 4129402023 & -3999730885 & -3764355731 & -20474545863 & 2026999979 \\
\addlinespace[1.7pt]
I0.0.1.3 & 1945149000 & 2000117000 & 4391294000 & 4196023250 & -3701088757 & -1014226929 & -20864793825 & 1946072970 \\
I0.0.1.4 & 2865085000 & 1999846000 & 4091128000 & 4876084886 & -2233918060 & 1112187844 & -19942652214 & 2864561366 \\
I0.0.1.5 & 4207241000 & 2000169000 & 6550494000 & 4499071777 & -2848176628 & 910866220 & -20692580348 & 4206570325 \\
I0.0.1.6 & 3219621000 & 2000421000 & 5327207000 & 4480244344 & -2299225656 & 309641207 & -20643740811 & 3218676007 \\
I0.0.1.7 & 3818217000 & 1999945000 & 5490221000 & 4279438696 & -2449718891 & 4969957191 & -19855422789 & 2864654530 \\
\addlinespace[1.7pt]
I0.0.10 & 17982172000 & 17999639000 & 14022396000 & -1971964721 & 6739789997 & -3433371593 & -20142707091 & 17982952482 \\
I0.0.11 & 17986132000 & 17999629000 & 13878962000 & -2350415829 & 6048381103 & -4359520943 & -19556795668 & 17986868242 \\
I0.0.12 & 15971971000 & 17999487000 & 12988740000 & -3518804625 & 6345191193 & -4966475628 & -20894693488 & 15972650738 \\
I0.0.13 & 15450575000 & 17999023000 & 12408443000 & -3518296379 & 6841292561 & 46498872332 & -18062472516 & 15451224006 \\
I0.0.14 & 14144909000 & 14012708000 & 11676105000 & -1112398653 & 5953641679 & -53144982116 & -23233504592 & 14145654566 \\
\addlinespace[1.7pt]
I0.0.15 & 13946951000 & 13986306000 & 11204930000 & -1179845610 & 5253356196 & -101406392023 & -25764287591 & 13947636534 \\
I0.0.16 & 13501542000 & 12007745000 & 10254493000 & 74483436 & 3823260755 & -101265954508 & -65024757518 & 13501300766 \\
I0.0.17 & 13087109000 & 11989580000 & 9970560000 & 5842336 & 5280549360 & -2061966624 & -18737554891 & 13087263939 \\
I0.0.18 & 10732051000 & 10000773000 & 8111196000 & 93429306 & 6525433477 & -1906399539 & -20296289425 & 10732615097 \\
I0.0.19 & 9688287000 & 9998104000 & 7067455000 & -269040778 & 6162956288 & -650280039 & -20296291906 & 9688850127 \\
\addlinespace[1.7pt]
I0.0.2 & 18018883000 & 17999938000 & 15127025000 & 124299539 & 6739274700 & -5286958481 & -20560984224 & 18020151413 \\
I0.0.2.2 & 2397523000 & 2000366000 & 4408686000 & 5295597459 & -1017530297 & -5313137422 & -20825677543 & 2399084177 \\
I0.0.2.3 & 4055228000 & 2000762000 & 6398329000 & 5468700992 & -1050525214 & -3268954652 & -21215919505 & 4056274009 \\
I0.0.2.4 & 4321215000 & 2000571000 & 5444213000 & 4751978826 & -1293181669 & -1630325029 & -20293781894 & 4321372472 \\
I0.0.2.5 & 4865962000 & 2000843000 & 7106173000 & 4940000266 & -2252060700 & -96132588 & -21043713029 & 4865859523 \\
\addlinespace[1.7pt]
I0.0.2.6 & 5006013000 & 2001033000 & 7010553000 & 4801945673 & -2293587759 & -1678464930 & -20838596593 & 5005279484 \\
I0.0.20 & 8644445000 & 9995418000 & 6023651000 & -995133573 & 5434189778 & -650317039 & -20296291906 & 8644086550 \\
I0.0.3 & 17938125000 & 18000324000 & 15378207000 & 150350115 & 6997346781 & -2889389553 & -20951226186 & 17939160298 \\
I0.0.3.3 & 4012958000 & 2001236000 & 6688000000 & 4956153703 & -2928933248 & 521316252 & -21606162901 & 4013375822 \\
I0.0.3.4 & 4557395000 & 2000974000 & 6012334000 & 6634377016 & -647231952 & 2117242696 & -20684023855 & 4557105051 \\
\addlinespace[1.7pt]
I0.0.3.5 & 5238698000 & 2001262000 & 7810848000 & 7910630098 & -94428644 & 3288638111 & -21433956247 & 5237791551 \\
I0.0.4 & 18005096000 & 18000050000 & 14225082000 & 156122666 & 7790278736 & -2640030769 & -20029088116 & 18005750209 \\
I0.0.4.4 & 5293896000 & 2000721000 & 5528731000 & 9185093040 & 1033960627 & 3828588177 & -19761885244 & 5292548517 \\
I0.0.5 & 17913772000 & 18000283000 & 15250965000 & 130606812 & 7527678000 & -2065487604 & -20779020710 & 17914727599 \\
I0.0.6 & 17967198000 & 18000468000 & 15068731000 & 112102262 & 8077002093 & -4814777992 & -20730180332 & 17968165876 \\
\addlinespace[1.7pt]
I0.0.7 & 17944596000 & 17999991000 & 14610539000 & -825335068 & 7610957667 & -3386809698 & -20391354339 & 17945484452 \\
I0.0.8 & 17975317000 & 17999911000 & 13989585000 & -851389343 & 7452215397 & -2836892377 & -19932257774 & 17976020572 \\
I0.0.9 & 17971778000 & 17999749000 & 14155280000 & -1965042792 & 7257339878 & -4390248266 & -20075609758 & 17972527857 \\
I0.1.1 & 18013906000 & 17999375000 & 15090982000 & 61705140 & 2576404806 & -5655260361 & 172511423 & 18014937966 \\
I0.1.1.1 & 2020897000 & 1999165000 & 4104019000 & 3931324472 & -7321530951 & -3832744010 & 476299286 & 2021108375 \\
\addlinespace[1.7pt]
I0.1.1.2 & 2004657000 & 1999801000 & 3984739000 & 4462247085 & -4870941416 & -4931303506 & -41025118 & 2005244593 \\
I0.1.1.3 & 3773966000 & 2000190000 & 6085989000 & 4125248816 & -6681636659 & -2946748823 & -482423858 & 3775006038 \\
I0.1.1.4 & 4612441000 & 2000013000 & 5704363000 & 5963345451 & -5355522784 & -823793071 & 439713983 & 4611921760 \\
I0.1.1.5 & 4405231000 & 2000262000 & 6614363000 & 3367333845 & -5174099071 & 597764992 & -281736953 & 4404687846 \\
I0.1.1.6 & 4974485000 & 2000517000 & 6947950000 & 11813945848 & -646253252 & 428192763 & -261378685 & 4973538975 \\
\addlinespace[1.7pt]
I0.1.10 & 17960938000 & 17999708000 & 13867050000 & -2034557195 & 4507530688 & -4354602797 & 239840732 & 17961674671 \\
I0.1.11 & 17964899000 & 17999698000 & 13723617000 & -2413009095 & 3816121044 & -5280752147 & 825753860 & 17965595603 \\
I0.1.12 & 15950739000 & 17999556000 & 12833400000 & -3581404374 & 4112924556 & -5887706832 & -512156330 & 15951378409 \\
I0.1.13 & 15429340000 & 17999093000 & 12253096000 & -3580867210 & 4609055784 & 45577641128 & 2320071213 & 15429950629 \\
I0.1.14 & 14123675000 & 14012778000 & 11520757000 & -1174968655 & 3721405741 & -54066213320 & -2850957975 & 14124380010 \\
\addlinespace[1.7pt]
I0.1.15 & 13925718000 & 13986376000 & 11049580000 & -1242415697 & 3021120213 & -102327623227 & -5381740974 & 13926362753 \\
I0.1.16 & 13480308000 & 12007815000 & 10099144000 & 11913347 & 1591024731 & -102282831421 & -44642211636 & 13480700303 \\
I0.1.17 & 13065875000 & 11989651000 & 9815214000 & -56728718 & 3048313341 & -2038765464 & 1644989402 & 13065986857 \\
I0.1.18 & 10710817000 & 10000843000 & 7955848000 & 30858955 & 4293196908 & -2827622524 & 86255711 & 10711339483 \\
I0.1.19 & 9667054000 & 9998172000 & 6912109000 & -331588248 & 3930742570 & -2516517832 & 86254711 & 9667575434 \\
\end{scoretable}
\clearpage
\scoreheading{331}{385}
\begin{scoretable}
I0.1.2 & 17997649000 & 18000008000 & 14971676000 & 61729364 & 4507038562 & -6208189685 & -178437608 & 17998873639 \\
I0.1.2.2 & 3479933000 & 2000438000 & 5356975000 & 6119197792 & -3837842084 & -6029864126 & -220744909 & 3481147918 \\
I0.1.2.3 & 4071367000 & 2000926000 & 6280350000 & 5206843416 & -3792596407 & -3438917840 & -833372888 & 4072208224 \\
I0.1.2.4 & 4536298000 & 2000668000 & 5525178000 & 6071331989 & -3137579854 & -1724908321 & 88764953 & 4536106725 \\
I0.1.2.5 & 5069092000 & 2000939000 & 7175181000 & 4446202876 & -4369501828 & -337732115 & -661167412 & 5068797518 \\
\addlinespace[1.7pt]
I0.1.2.6 & 5161179000 & 2001148000 & 7031601000 & 4427646040 & -5870602777 & -1169315827 & 2216736199 & 5162615418 \\
I0.1.3 & 17916892000 & 18000394000 & 15222860000 & 87779996 & 4765110768 & -3810620757 & -568679569 & 17917887769 \\
I0.1.3.3 & 3554064000 & 2001330000 & 6094988000 & 5235563031 & -4818936249 & 575848585 & -1223616284 & 3554260556 \\
I0.1.3.4 & 4634457000 & 2001076000 & 5955276000 & 7206547774 & -2473679253 & 1758803292 & -301477009 & 4634089219 \\
I0.1.3.5 & 5168660000 & 2001362000 & 7606690000 & 8477918826 & -4014432759 & 3746857417 & -1051410631 & 5167422754 \\
\addlinespace[1.7pt]
I0.1.4 & 17983862000 & 18000120000 & 14069736000 & 93552624 & 5558042810 & -3561261973 & 353458272 & 17984475951 \\
I0.1.4.4 & 5272806000 & 2000855000 & 5373520000 & 7852918774 & -2009847592 & 7022944256 & 830494932 & 5270714798 \\
I0.1.5 & 17892538000 & 18000353000 & 15095618000 & 68036712 & 5295441928 & -2986718808 & -396474093 & 17893449853 \\
I0.1.6 & 17945964000 & 18000538000 & 14913383000 & 49531505 & 5844765346 & -5736009071 & -347627874 & 17946887923 \\
I0.1.7 & 17923362000 & 18000060000 & 14455193000 & -887918438 & 5378707470 & -4308040902 & -8807405 & 17924208196 \\
\addlinespace[1.7pt]
I0.1.8 & 17954083000 & 17999980000 & 13834239000 & -913982187 & 5219955742 & -3758123581 & 450288843 & 17954742652 \\
I0.1.9 & 17950545000 & 17999819000 & 13999935000 & -2027634799 & 5025081891 & -5311483616 & 306936053 & 17951253442 \\
I0.10.10 & 17907970000 & 18000037000 & 12643115000 & -4131268071 & 6438201583 & -3053936056 & 1793860789 & 17908249000 \\
I0.10.11 & 17911929000 & 18000026000 & 12499686000 & -4509544705 & 5746966659 & -3980089624 & 893076705 & 17912322928 \\
I0.10.12 & 15897768000 & 17999884000 & 11609474000 & -5677894749 & 6043815062 & -4587048143 & -444837528 & 15898108466 \\
\addlinespace[1.7pt]
I0.10.13 & 15376374000 & 17999423000 & 11029167000 & -5677352905 & 6539952308 & 46878301005 & 2387396445 & 15376678021 \\
I0.10.14 & 14070709000 & 14013109000 & 10296829000 & -3271455335 & 5652303552 & -52765554631 & -2783631052 & 14071109979 \\
I0.10.15 & 13872750000 & 13986706000 & 9825679000 & -3338901362 & 4952008832 & -101026964538 & -5314415742 & 13873089923 \\
I0.11.11 & 17915886000 & 18000016000 & 12356255000 & -4887822174 & 5055730650 & -4906236974 & 1478986804 & 17916241492 \\
I0.11.12 & 15901728000 & 17999873000 & 11466048000 & -6056171397 & 5352580148 & -5513197493 & 141071689 & 15902018069 \\
\addlinespace[1.7pt]
I0.11.13 & 15380326000 & 17999412000 & 10885741000 & -6055629538 & 5848717229 & 45952150467 & 2973307071 & 15380586036 \\
I0.11.14 & 14074667000 & 14013100000 & 10153400000 & -3649733984 & 4961067147 & -53691695502 & -2197721058 & 14075023581 \\
I0.11.15 & 13876708000 & 13986694000 & 9682243000 & -3717176930 & 4260774302 & -101953113888 & -4728505116 & 13877005200 \\
I0.12.12 & 13887363000 & 17999730000 & 10575828000 & -7224520276 & 5649429118 & -6120152178 & -1196838574 & 13887597192 \\
I0.12.13 & 13365947000 & 17999268000 & 9995505000 & -7223977578 & 6145566903 & 45345195782 & 1635395621 & 13366155515 \\
\addlinespace[1.7pt]
I0.12.14 & 12060492000 & 14012954000 & 9263197000 & -4818080004 & 5257917114 & -54298658666 & -3535633567 & 12060784607 \\
I0.12.15 & 10921050000 & 13984916000 & 8766906000 & -4883890935 & 4557631517 & -102534991573 & -6066416566 & 10921292787 \\
I0.13.13 & 12686030000 & 17993894000 & 9256576000 & -7218522769 & 6641705012 & 98086889409 & 5491949951 & 12685906208 \\
I0.13.14 & 11518164000 & 14010125000 & 8683119000 & -4815170271 & 5754054887 & -1839288146 & 299843045 & 11518118056 \\
I0.14.14 & 10233416000 & 10026202000 & 7950983000 & -2411651602 & 1311186019 & -93564699446 & -4000938279 & 10229932308 \\
\addlinespace[1.7pt]
I0.2.10 & 17944680000 & 18000342000 & 13747743000 & -2034551218 & 6438145592 & -4907530996 & -111112376 & 17945600558 \\
I0.2.11 & 17948641000 & 18000331000 & 13604313000 & -2413000160 & 5746738013 & -5833680346 & 474798250 & 17949518604 \\
I0.2.12 & 15934482000 & 18000189000 & 12714094000 & -3581386210 & 6043550773 & -6440635032 & -863111483 & 15935303478 \\
I0.2.13 & 15413083000 & 17999727000 & 12133788000 & -3580844126 & 6539688043 & 45024712929 & 1969122183 & 15413873082 \\
I0.2.14 & 14107416000 & 14013412000 & 11401449000 & -1174945574 & 5652037989 & -54619141520 & -3201907005 & 14108302915 \\
\addlinespace[1.7pt]
I0.2.15 & 13909460000 & 13987010000 & 10930274000 & -1242392786 & 4951752037 & -102880551427 & -5732690004 & 13910286366 \\
I0.2.16 & 13464050000 & 12008450000 & 9979840000 & 11935203 & 3521655823 & -102835759620 & -44993160666 & 13464624080 \\
I0.2.17 & 13049617000 & 11990286000 & 9695906000 & -56706710 & 4978945456 & -3300616268 & 1294040372 & 13050185027 \\
I0.2.18 & 10694557000 & 10001474000 & 7836540000 & 30885102 & 6223828837 & -3380521442 & -264688100 & 10695261147 \\
I0.2.19 & 9650794000 & 9998805000 & 6792815000 & -331553326 & 5861385195 & -2714998229 & -264694319 & 9651410414 \\
\addlinespace[1.7pt]
I0.2.2 & 17981390000 & 18000642000 & 14852368000 & 61752388 & 6437670790 & -6761117885 & -529386638 & 17982796657 \\
I0.2.2.2 & 4449650000 & 2001091000 & 6223665000 & 5904563586 & -2480499309 & -3794340103 & -400477700 & 4450678992 \\
I0.2.2.3 & 4368779000 & 2001573000 & 6474728000 & 6174114634 & -2080660912 & -2945865227 & -1184321918 & 4369478451 \\
I0.2.2.4 & 4711236000 & 2001334000 & 5597077000 & 6179851050 & -919092372 & -1877511116 & -262184078 & 4711102722 \\
I0.2.2.5 & 5599599000 & 2001608000 & 7602654000 & 9374278156 & 17950369 & 439150839 & -1012116442 & 4594203867 \\
\addlinespace[1.7pt]
I0.2.3 & 17900633000 & 18001027000 & 15103552000 & 87804105 & 6695743316 & -4363548956 & -919628599 & 17901810874 \\
I0.2.3.3 & 4978264000 & 2002016000 & 7416146000 & 8853151670 & 383075675 & 166507893 & -1574565314 & 4978114616 \\
I0.2.3.4 & 5243736000 & 2001761000 & 6461514000 & 7849931110 & 502074059 & 2535675368 & -474765182 & 4881328431 \\
I0.2.4 & 17967604000 & 18000754000 & 13950429000 & 93575763 & 7488675007 & -4114190172 & 2509241 & 17968399006 \\
I0.2.5 & 17876280000 & 18000986000 & 14976311000 & 68060720 & 7226074132 & -3539647008 & -747423123 & 17877374533 \\
\end{scoretable}
\clearpage
\scoreheading{386}{440}
\begin{scoretable}
I0.2.6 & 17929706000 & 18001171000 & 14794077000 & 49554387 & 7775396325 & -6288937395 & -698582745 & 17930811701 \\
I0.2.7 & 17907104000 & 18000693000 & 14335885000 & -888020881 & 7309213119 & -4860969101 & -359756752 & 17908132255 \\
I0.2.8 & 17937824000 & 18000613000 & 13714931000 & -913973663 & 7150572335 & -4311051780 & 99340471 & 17938672537 \\
I0.2.9 & 17934286000 & 18000452000 & 13880628000 & -2027628596 & 6955696173 & -5864411816 & -44013913 & 17935175919 \\
I0.3.10 & 17863924000 & 18000726000 & 13998927000 & -2008705461 & 6696011044 & -2509962068 & -501354337 & 17864866187 \\
\addlinespace[1.7pt]
I0.3.11 & 17867884000 & 18000715000 & 13855497000 & -2386982992 & 6004774933 & -3436111418 & 84556289 & 17868533148 \\
I0.3.12 & 15853725000 & 18000574000 & 12965282000 & -3555335252 & 6301622038 & -4043066103 & -1253355161 & 15854315082 \\
I0.3.13 & 15332329000 & 18000112000 & 12384976000 & -3554792523 & 6797760288 & 47422281857 & 1578880221 & 15332890471 \\
I0.3.14 & 14026660000 & 14013798000 & 11652633000 & -1148894871 & 5910110344 & -52221572591 & -3592148966 & 14027317878 \\
I0.3.15 & 13828705000 & 13987396000 & 11181461000 & -1216342077 & 5209823233 & -100482982498 & -6122931966 & 13829302263 \\
\addlinespace[1.7pt]
I0.3.16 & 13383296000 & 12008835000 & 10231028000 & 37986994 & 3779728415 & -100214761838 & -45383402627 & 13383563399 \\
I0.3.17 & 12968863000 & 11990671000 & 9947096000 & -30655133 & 5237017530 & -1138557099 & 903798410 & 12969215593 \\
I0.3.18 & 10613799000 & 10001857000 & 8087736000 & 56939077 & 6481900826 & -982963795 & -654935280 & 10614272535 \\
I0.3.19 & 9570041000 & 9999190000 & 7044016000 & -305493063 & 6119466572 & -855511066 & -654936280 & 9570513194 \\
I0.3.3 & 17819879000 & 18001412000 & 15354739000 & 113855692 & 6953815593 & -1965979986 & -1309869126 & 17821328011 \\
\addlinespace[1.7pt]
I0.3.3.3 & 5242318000 & 2002418000 & 8012134000 & 9897294928 & 907927929 & 4885781576 & -1964804611 & 4572522293 \\
I0.3.4 & 17886848000 & 18001139000 & 14201615000 & 119627462 & 7746747304 & -1716621244 & -387732720 & 17887413771 \\
I0.3.5 & 17795524000 & 18001371000 & 15227496000 & 94113272 & 7484147310 & -1142078079 & -1137663827 & 17796642196 \\
I0.3.6 & 17848948000 & 18001556000 & 15045260000 & 75599703 & 8033462238 & -3891368467 & -1088824706 & 17849825749 \\
I0.3.7 & 17826348000 & 18001077000 & 14587070000 & -861976195 & 7567277567 & -2463400173 & -749998714 & 17827147823 \\
\addlinespace[1.7pt]
I0.3.8 & 17857067000 & 18000998000 & 13966115000 & -888051748 & 7408514826 & -1913482852 & -290901170 & 17857681550 \\
I0.3.9 & 17853529000 & 18000836000 & 14131810000 & -2004277626 & 7211066874 & -3466842887 & -434255250 & 17854190393 \\
I0.4.10 & 17930893000 & 18000452000 & 12845800000 & -2002934971 & 7488940773 & -2260603283 & 420785871 & 17931202315 \\
I0.4.11 & 17934851000 & 18000441000 & 12702372000 & -2381211554 & 6797705606 & -3186752633 & 1006694129 & 17935117255 \\
I0.4.12 & 15920694000 & 18000299000 & 11812153000 & -3549561711 & 7094554317 & -3793707319 & -331217320 & 15920902910 \\
\addlinespace[1.7pt]
I0.4.13 & 15399299000 & 17999839000 & 11231853000 & -3549020925 & 7590692069 & 47671640641 & 2501018062 & 15399476820 \\
I0.4.14 & 14093631000 & 14013525000 & 10499509000 & -1143123354 & 6703042117 & -51972213807 & -2670011126 & 14093905073 \\
I0.4.15 & 13895676000 & 13987122000 & 10028336000 & -1210569588 & 6002756146 & -100233623714 & -5200794125 & 13895890906 \\
I0.4.16 & 13450265000 & 12008561000 & 9077904000 & 43759576 & 4572660061 & -100188831907 & -44461249793 & 13450228164 \\
I0.4.17 & 13035830000 & 11990395000 & 8793973000 & -24880723 & 6029949080 & -889198315 & 1825937179 & 13035800900 \\
\addlinespace[1.7pt]
I0.4.18 & 10680171000 & 10001582000 & 6934595000 & 62712476 & 7274833874 & -733623230 & 267202560 & 10680262168 \\
I0.4.19 & 9637014000 & 9998916000 & 5891253000 & -299710589 & 6912405880 & 272681218 & 267201560 & 9636847821 \\
I0.4.4 & 17953818000 & 18000865000 & 13048493000 & 125401275 & 8539680538 & -1467262459 & 534405120 & 17954000311 \\
I0.4.5 & 17862493000 & 18001097000 & 14074370000 & 99890374 & 8277083727 & -892719295 & -215525417 & 17862976888 \\
I0.4.6 & 17915918000 & 18001282000 & 13892137000 & 81371656 & 8826393489 & -3642009683 & -166686866 & 17916412610 \\
\addlinespace[1.7pt]
I0.4.7 & 17893317000 & 18000803000 & 13433944000 & -856207472 & 8360205565 & -2214041389 & 172139127 & 17893734533 \\
I0.4.8 & 17924035000 & 18000724000 & 12812989000 & -882320159 & 8201405765 & -1664124068 & 631235692 & 17924266009 \\
I0.4.9 & 17920497000 & 18000562000 & 12978686000 & -1998508327 & 8003995419 & -3217484103 & 487881966 & 17920775751 \\
I0.5.10 & 17839568000 & 18000683000 & 13871683000 & -2028449062 & 7226339877 & -1686060119 & -329144699 & 17840175890 \\
I0.5.11 & 17843526000 & 18000672000 & 13728252000 & -2406725626 & 6535104702 & -2612209469 & 256765505 & 17844091667 \\
\addlinespace[1.7pt]
I0.5.12 & 15829368000 & 18000529000 & 12838045000 & -3575074717 & 6831953442 & -3219164154 & -1081149685 & 15829875269 \\
I0.5.13 & 15307975000 & 18000070000 & 12257732000 & -3574534920 & 7328091075 & 48246183806 & 1751085698 & 15308452850 \\
I0.5.14 & 14002308000 & 14013757000 & 11525393000 & -1168638181 & 6440441327 & -51397670642 & -3419943490 & 14002883395 \\
I0.5.15 & 13804352000 & 13987353000 & 11054220000 & -1236083496 & 5740154137 & -99659080549 & -5950724489 & 13804868455 \\
I0.5.16 & 13358939000 & 12008791000 & 10103785000 & 18246544 & 4310057166 & -99614288743 & -45211190161 & 13359202440 \\
\addlinespace[1.7pt]
I0.5.17 & 12944506000 & 11990626000 & 9819873000 & -50394677 & 5767348306 & -314655151 & 1076003887 & 12944775940 \\
I0.5.18 & 10589390000 & 10001800000 & 7960480000 & 37211412 & 7012232816 & -159084159 & -482729804 & 10589778303 \\
I0.5.5 & 17771168000 & 18001329000 & 15100252000 & 74378114 & 8014485523 & -318176130 & -965457442 & 17771950885 \\
I0.5.6 & 17824592000 & 18001513000 & 14918017000 & 55857539 & 8563792535 & -3067466518 & -916618772 & 17825387391 \\
I0.5.7 & 17801990000 & 18001034000 & 14459826000 & -881721531 & 8097604586 & -1639498224 & -577793237 & 17802707233 \\
\addlinespace[1.7pt]
I0.5.8 & 17832710000 & 18000955000 & 13838871000 & -907834398 & 7938804668 & -1089580903 & -118695615 & 17833240603 \\
I0.5.9 & 17829172000 & 18000794000 & 14004567000 & -2024023546 & 7741394152 & -2642940938 & -262046062 & 17829750840 \\
I0.6.10 & 17892993000 & 18000867000 & 13689452000 & -2046961612 & 7775654461 & -4435350507 & -280308066 & 17893614753 \\
I0.6.11 & 17896952000 & 18000856000 & 13546021000 & -2425238217 & 7084419367 & -5361499857 & 305602143 & 17897530516 \\
I0.6.12 & 15882790000 & 18000713000 & 12655810000 & -3593587198 & 7381268357 & -5968454542 & -1032309307 & 15883310862 \\
\end{scoretable}
\clearpage
\scoreheading{441}{495}
\begin{scoretable}
I0.6.13 & 15361400000 & 18000254000 & 12075504000 & -3593047441 & 7877404906 & 45496893418 & 1799926076 & 15361114695 \\
I0.6.14 & 14055734000 & 14013941000 & 11343161000 & -1187150865 & 6989755686 & -54146957436 & -3371102811 & 14056320613 \\
I0.6.15 & 13857776000 & 13987537000 & 10871988000 & -1254595978 & 6289463608 & -102408370937 & -5901879448 & 13858303031 \\
I0.6.16 & 13412363000 & 12008974000 & 9921565000 & -264912 & 4859368882 & -102363579131 & -45162356773 & 13412639659 \\
I0.6.17 & 12997929000 & 11990809000 & 9637647000 & -68906099 & 6316663103 & -2281776064 & 1124844265 & 12998213183 \\
\addlinespace[1.7pt]
I0.6.18 & 10466845000 & 10001966000 & 7774975000 & 18754714 & 7561259579 & -2864492258 & 305089939 & 10467248386 \\
I0.6.6 & 17878016000 & 18001697000 & 14735784000 & 37344911 & 9113107247 & -5816756906 & -867777103 & 17878823247 \\
I0.6.7 & 17855414000 & 18001218000 & 14277592000 & -900234182 & 8646919234 & -4388788612 & -528952859 & 17856141383 \\
I0.6.8 & 17886134000 & 18001139000 & 13656639000 & -926347022 & 8488119396 & -3838871291 & -69856294 & 17886677007 \\
I0.6.9 & 17882595000 & 18000978000 & 13822334000 & -2042536106 & 8290708605 & -5392231326 & -213210020 & 17883186029 \\
\addlinespace[1.7pt]
I0.7.10 & 17870392000 & 18000389000 & 13231258000 & -2984541638 & 7309465457 & -3007382213 & 58521925 & 17870936074 \\
I0.7.11 & 17874351000 & 18000378000 & 13087828000 & -3362818236 & 6618230467 & -3933531563 & 644428136 & 17874848414 \\
I0.7.12 & 15860192000 & 18000235000 & 12197603000 & -4531167344 & 6915079851 & -4540486248 & -693472940 & 15860636696 \\
I0.7.13 & 15338797000 & 17999775000 & 11617308000 & -4530626501 & 7411216185 & 46924861712 & 2138752864 & 15339210438 \\
I0.7.14 & 14033132000 & 14013462000 & 10884968000 & -2124730052 & 6523567045 & -52718992736 & -3032275945 & 14033638379 \\
\addlinespace[1.7pt]
I0.7.15 & 13835174000 & 13987058000 & 10413797000 & -2192175019 & 5823274678 & -100732331643 & -5563054174 & 13835620154 \\
I0.7.16 & 13389763000 & 12008496000 & 9463406000 & -937844941 & 4393181131 & -100464148482 & -44820922006 & 13389960122 \\
I0.7.17 & 12972613000 & 11990300000 & 9179428000 & -1006455066 & 5850475557 & -1169898072 & 1546873207 & 12972737630 \\
I0.7.7 & 17832815000 & 18000740000 & 13819402000 & -1837814218 & 8180730288 & -2960820318 & -190126866 & 17833466191 \\
I0.7.8 & 17863534000 & 18000660000 & 13198447000 & -1863926115 & 8021931418 & -2410902997 & 268969699 & 17863909914 \\
\addlinespace[1.7pt]
I0.7.9 & 17859996000 & 18000499000 & 13364140000 & -2980115189 & 7824520766 & -3964263032 & 125617699 & 17860514352 \\
I0.8.10 & 17901112000 & 18000309000 & 12610305000 & -3010653569 & 7150666770 & -2457464892 & 517614075 & 17901469056 \\
I0.8.11 & 17905072000 & 18000299000 & 12466885000 & -3388931107 & 6459431038 & -3383613158 & 1198118315 & 17905385537 \\
I0.8.12 & 15890912000 & 18000156000 & 11576662000 & -4557280162 & 6756280323 & -3990568927 & -234386749 & 15891171503 \\
I0.8.13 & 15369515000 & 17999695000 & 10996356000 & -4556738407 & 7252417957 & 47474779033 & 2597849525 & 15369740572 \\
\addlinespace[1.7pt]
I0.8.14 & 14063852000 & 14013383000 & 10264015000 & -2150842777 & 6364768141 & -52169075415 & -2573180554 & 14064174124 \\
I0.8.15 & 13865893000 & 13986978000 & 9792852000 & -2218286872 & 5664477227 & -100430485322 & -5103963553 & 13866153928 \\
I0.8.8 & 17894253000 & 18000581000 & 12577493000 & -1890038898 & 7863131627 & -1860984259 & 991566955 & 17894531577 \\
I0.8.9 & 17890716000 & 18000420000 & 12743190000 & -3006228075 & 7665721063 & -3414344503 & 603979766 & 17891042144 \\
I0.9.10 & 17897575000 & 18000148000 & 12775999000 & -4126842624 & 6953255818 & -4010824927 & 514647437 & 17897978998 \\
\addlinespace[1.7pt]
I0.9.11 & 17901534000 & 18000137000 & 12632569000 & -4505119285 & 6262020954 & -4936973360 & 962009648 & 17901891381 \\
I0.9.12 & 15887370000 & 17999995000 & 11742356000 & -5673469226 & 6558869493 & -5543928962 & -377740475 & 15887676359 \\
I0.9.13 & 15365978000 & 17999533000 & 11162051000 & -5672926453 & 7055007721 & 45921418998 & 2454494908 & 15366251290 \\
I0.9.14 & 14060315000 & 14013220000 & 10429714000 & -3267029799 & 6167358138 & -53722435450 & -2716534280 & 14060685447 \\
I0.9.15 & 13862355000 & 13986816000 & 9958544000 & -3334474942 & 5467066750 & -101983845357 & -5247315279 & 13862664326 \\
\addlinespace[1.7pt]
I0.9.9 & 17887180000 & 18000259000 & 12908886000 & -4122417143 & 7468309850 & -4967705746 & 441367098 & 17887554099 \\
I1.0.0.0.0 & 23082479000 & 24987154000 & 28714062000 & 6497131120 & -24324000364 & 8365482230 & -2613700122 & 11751605261 \\
I1.0.0.0.1 & 24136124000 & 24993095000 & 26468958000 & 4910799555 & -9534693089 & 6919407562 & 7511265705 & 24133033875 \\
I1.0.0.0.2 & 24113350000 & 24993277000 & 25956146000 & 3593208885 & -10962792787 & 728501765 & -3141040006 & 24113465896 \\
I1.0.0.0.3 & 24083819000 & 24993925000 & 26555156000 & 3644296880 & -10614696454 & 679521312 & -3171445479 & 24083124933 \\
\addlinespace[1.7pt]
I1.0.0.0.4 & 24297514000 & 24993791000 & 25390987000 & 5103825021 & -8669072629 & -1643457189 & -2230903540 & 24299938562 \\
I1.0.0.0.5 & 21987957000 & 24994035000 & 24399024000 & 9650867161 & -6226760480 & -3116280177 & -2434430280 & 21992320798 \\
I1.0.0.0.6 & 22751987000 & 24994139000 & 24348331000 & 14205043066 & -4400521614 & -667890852 & -2123592279 & 22756284678 \\
I1.0.0.0.7 & 22472157000 & 24994198000 & 24198914000 & 9613313366 & -1256582317 & 17986024758 & -2680160444 & 22463592007 \\
I1.0.0.1.1 & 24856496000 & 24996925000 & 24445576000 & 3487577702 & -3282960127 & 3933285226 & 2870447165 & 24851960421 \\
\addlinespace[1.7pt]
I1.0.0.1.2 & 24833726000 & 24997105000 & 24628361000 & 6338265669 & 1282917155 & 1253619243 & -12843835 & 24831344520 \\
I1.0.0.1.3 & 24804179000 & 24997755000 & 25237931000 & 9552492187 & 4793624908 & 3283487905 & -2032012305 & 24801854428 \\
I1.0.0.1.4 & 23311951000 & 24997615000 & 22356866000 & 9081123717 & 4808403728 & 415773343 & -1552659043 & 23311918032 \\
I1.0.0.1.5 & 19600319000 & 24997804000 & 19962844000 & 10570719869 & 7364068837 & 1451188417 & -2711806702 & 19602578918 \\
I1.0.0.1.6 & 21951320000 & 24997900000 & 21499116000 & 12121479866 & 4194006028 & -4287843035 & -1828513753 & 21953587024 \\
\addlinespace[1.7pt]
I1.0.0.1.7 & 20597931000 & 24997979000 & 20276151000 & 8672934016 & 5106261714 & -13515392206 & -3325242565 & 20602832925 \\
I1.0.0.10 & 3624733000 & 1000040000 & 5023941000 & -424212577 & -11215421643 & -166431837 & 270674848 & 3624929747 \\
I1.0.0.11 & 3653252000 & 1000114000 & 4829837000 & -808120335 & -11609815926 & -28231882 & -269008761 & 3653494258 \\
I1.0.0.12 & 2016785000 & 1000830000 & 4384142000 & -1868912476 & -17644810196 & 151357042 & 303852191 & 2016989268 \\
I1.0.0.13 & 2780656000 & 1002315000 & 5458654000 & -2169033852 & -16090912846 & -720278943 & 132398367 & 2781116795 \\
\end{scoretable}
\clearpage
\scoreheading{496}{550}
\begin{scoretable}
I1.0.0.14 & 2171407000 & 963299000 & 5161598000 & 222937335 & -15370942915 & -65823883 & 134023805 & 2512432435 \\
I1.0.0.15 & 1170748000 & 1040588000 & 4786349000 & 163122334 & -16101476335 & -838645984 & -438605234 & 1171347448 \\
I1.0.0.16 & 1035060000 & 978360000 & 4391626000 & 1427682107 & -15831441642 & -49935869319 & -2878604925 & 1035970200 \\
I1.0.0.17 & 1267818000 & 1027970000 & 4995533000 & 1363204448 & -15545100770 & -1237564021 & -491291562 & 1268832880 \\
I1.0.0.18 & 146419000 & 997529000 & 4947929000 & 1429419235 & -14410894615 & -300338237 & -655823398 & 147416411 \\
\addlinespace[1.7pt]
I1.0.0.19 & 1190196000 & 1000196000 & 6028270000 & 1791908371 & -14050848721 & -2535924230 & -692420004 & 1191192166 \\
I1.0.0.2.2 & 24035151000 & 24997287000 & 23338676000 & 27176843978 & 25207675853 & 3449845 & -880402004 & 24033575789 \\
I1.0.0.2.3 & 20528743000 & 24997919000 & 20470849000 & 27477004562 & 25958776391 & 728037315 & -1733855349 & 20527521975 \\
I1.0.0.2.4 & 20344407000 & 24997620000 & 18897563000 & 32857402391 & 30113185894 & -1114066390 & -739432200 & 20344551612 \\
I1.0.0.2.5 & 21894863000 & 24997909000 & 21765620000 & 36871008192 & 38320316432 & -8910190427 & -1898570860 & 21899098718 \\
\addlinespace[1.7pt]
I1.0.0.2.6 & 18456324000 & 24998134000 & 17512396000 & 39639380558 & 40500927489 & -7381282752 & -1327862865 & 18460729291 \\
I1.0.0.20 & 2234040000 & 1002888000 & 7072043000 & 3356872084 & -12480527729 & -2030971251 & -692420165 & 2684406959 \\
I1.0.0.3.3 & 20422280000 & 24998394000 & 21003238000 & 34560160419 & 30640412995 & 4457626418 & -1232287775 & 21230888827 \\
I1.0.0.3.4 & 19682343000 & 24998235000 & 18874383000 & 36545374795 & 32352304241 & -1088780804 & -1425651301 & 19682475973 \\
I1.0.0.3.5 & 36979302000 & 24998496000 & 37488943000 & 38318434483 & 39107850484 & -13500324782 & -2309810712 & 26005080152 \\
\addlinespace[1.7pt]
I1.0.0.4.4 & 30519821000 & 24998061000 & 28322942000 & 33614931964 & 34482493186 & 277791221346 & 10669114689 & 25677729363 \\
I1.0.0.6 & 4353445000 & 999357000 & 7126523000 & 1683711737 & -13672450612 & -1871496684 & 177261773 & 4354007096 \\
I1.0.0.7 & 4326842000 & 999453000 & 7163237000 & 729194865 & -14917754819 & -1988030159 & -1102718889 & 4327746523 \\
I1.0.0.8 & 4408970000 & 999674000 & 5836468000 & 681497540 & -15631446992 & -205601050 & 1209526612 & 4409490693 \\
I1.0.0.9 & 3634554000 & 999814000 & 5727361000 & -409665276 & -12790536718 & -715391200 & -803031390 & 3634942691 \\
\addlinespace[1.7pt]
I1.0.1.1.1 & 25243607000 & 24998634000 & 24734035000 & 5574835210 & 3263579573 & 9757626634 & 1401328313 & 25237453490 \\
I1.0.1.1.2 & 25220826000 & 24998816000 & 24197676000 & 22331480532 & 21746276971 & 5383903441 & -1789193218 & 25217867974 \\
I1.0.1.1.3 & 23341239000 & 24999461000 & 22980164000 & 22986622264 & 24401239631 & 6639207035 & -1882535939 & 23337505085 \\
I1.0.1.1.4 & 21077507000 & 24999225000 & 19327523000 & 18712261021 & 21914600923 & 2877446544 & -199139835 & 21076594538 \\
I1.0.1.1.5 & 18214175000 & 24999494000 & 17781796000 & 15382057562 & 16406548256 & 1804517437 & -2888195864 & 18215499114 \\
\addlinespace[1.7pt]
I1.0.1.1.6 & 19801825000 & 24999552000 & 18554717000 & 5458266794 & 4269383856 & -5918259855 & -1976421646 & 19803718098 \\
I1.0.1.10 & 4011850000 & 1001751000 & 4623446000 & -455939328 & -6329517158 & 936960092 & 855653457 & 4011537474 \\
I1.0.1.11 & 4040367000 & 1001826000 & 4321744000 & -834039353 & -7023116792 & 525499934 & 1089870326 & 4039873371 \\
I1.0.1.12 & 1378197000 & 1002531000 & 2897421000 & -1658861422 & -9043896547 & 1339969471 & -767265679 & 1377562069 \\
I1.0.1.13 & 3167770000 & 1004023000 & 4567922000 & -1944691819 & -7543548685 & -867309363 & 960519770 & 3167671126 \\
\addlinespace[1.7pt]
I1.0.1.14 & 1581907000 & 965007000 & 3801988000 & -256069279 & -11390661514 & -723023596 & 454407373 & 1581940215 \\
I1.0.1.15 & 1557781000 & 1042298000 & 4484085000 & -348039805 & -12152124511 & -2302990020 & -199024042 & 1558220585 \\
I1.0.1.16 & 1422173000 & 980070000 & 4186383000 & 916518890 & -11882094390 & -51335407977 & -2735941766 & 1423044648 \\
I1.0.1.17 & 1654934000 & 1029680000 & 4649504000 & 852044782 & -11597587609 & -3801846007 & -207854481 & 1655882287 \\
I1.0.1.18 & 533539000 & 999240000 & 4576846000 & 918256332 & -10465223287 & -1616123958 & -347306865 & 534146893 \\
\addlinespace[1.7pt]
I1.0.1.19 & 1577316000 & 1001909000 & 5620604000 & 918284067 & -10465186153 & -2870112582 & -347313558 & 1577926172 \\
I1.0.1.2.2 & 23318624000 & 24998995000 & 21827049000 & 29977577742 & 34750747875 & 4030001714 & -924920082 & 23315793855 \\
I1.0.1.2.3 & 20878480000 & 24999535000 & 20025783000 & 33685827140 & 34831152393 & 4053771699 & -1388747165 & 20875451612 \\
I1.0.1.2.4 & 19642253000 & 24999300000 & 17400629000 & 38110564710 & 39811160877 & -432911976 & -394348246 & 19640270042 \\
I1.0.1.2.5 & 17402944000 & 24999680000 & 16478937000 & 43575420906 & 49065233841 & -3776386390 & -1553494676 & 17405081813 \\
\addlinespace[1.7pt]
I1.0.1.2.6 & 17775112000 & 24999750000 & 16036409000 & 46243985274 & 54127408835 & -9170490368 & -2751400730 & 17779521832 \\
I1.0.1.3.3 & 21247047000 & 25000080000 & 21033222000 & 39483831288 & 39407119001 & 6071042058 & -1413611440 & 21242944736 \\
I1.0.1.3.4 & 19925987000 & 24999911000 & 18323252000 & 39675932111 & 41560226952 & 156361768 & -1080568347 & 19926136812 \\
I1.0.1.3.5 & 20875430000 & 25000147000 & 20590291000 & 41865131854 & 50473960902 & -6767220019 & -2239696520 & 20878910892 \\
I1.0.1.4.4 & 17237484000 & 26037643000 & 14245831000 & 36111789376 & 43326902110 & -5260320357 & -296005528 & 17238640082 \\
\addlinespace[1.7pt]
I1.0.1.6 & 4740568000 & 1001070000 & 6743681000 & 2407694073 & -6891720506 & -2025493052 & -28161515 & 4740854684 \\
I1.0.1.7 & 4713958000 & 1001165000 & 6804559000 & 1452261274 & -7008314602 & -1752266646 & -530349356 & 4714290816 \\
I1.0.1.8 & 4028002000 & 1001377000 & 4332144000 & 667608759 & -6901645850 & 550603192 & 592152285 & 4027455128 \\
I1.0.1.9 & 4021670000 & 1001519000 & 5167563000 & -557642139 & -6775648376 & 806296647 & -165218551 & 4021481017 \\
I1.0.10.10 & 1460374000 & 1003850000 & 2410337000 & -3611231785 & -7053648546 & -1975046617 & -16976962 & 1460954815 \\
\addlinespace[1.7pt]
I1.0.10.11 & 1488895000 & 1003926000 & 2428994000 & -4207858679 & -7629476835 & -1920411346 & 373648026 & 1489494202 \\
I1.0.10.12 & -147574000 & 1004639000 & 2233402000 & -5395522814 & -9341304365 & -2984779662 & -844953019 & -146689101 \\
I1.0.10.13 & 1642006000 & 1006138000 & 3942635000 & -5374763969 & -10131929013 & -3259161499 & -428707834 & 1642803359 \\
I1.0.10.14 & 1032781000 & 967125000 & 3269297000 & -2982788871 & -9471468561 & -2492120973 & -617123589 & 1033462297 \\
I1.0.10.15 & 1667713000 & 1044421000 & 3789485000 & -3042611248 & -10139625289 & -1960079465 & -449851692 & 1668392841 \\
\end{scoretable}
\clearpage
\scoreheading{551}{605}
\begin{scoretable}
I1.0.11.11 & 1517416000 & 1004002000 & 2447651000 & -4591778901 & -7992598140 & -1865780295 & 248191340 & 1517900120 \\
I1.0.11.12 & -119053000 & 1004716000 & 2288644000 & -5782824050 & -9707807266 & -3074890948 & -992893865 & -118371690 \\
I1.0.11.13 & 1670531000 & 1006215000 & 3961283000 & -5758686374 & -10495052583 & -3086925886 & -540060090 & 1671334127 \\
I1.0.11.14 & 1061300000 & 967202000 & 3287955000 & -3366711981 & -9834591668 & -2428185611 & -728482212 & 1062028903 \\
I1.0.11.15 & 1696232000 & 1044499000 & 3808152000 & -3426535359 & -10502749955 & -1457809383 & -561201650 & 1696775657 \\
\addlinespace[1.7pt]
I1.0.12.12 & -1755316000 & 1005431000 & 2093055000 & -6973872215 & -11420570631 & -3266325502 & -2197379250 & -1754542639 \\
I1.0.12.13 & 34281000 & 1006930000 & 3765749000 & -6949750233 & -12207828601 & -3544218325 & -1744563960 & 35113797 \\
I1.0.12.14 & -575153000 & 967920000 & 3092363000 & -4557776455 & -11547369371 & -2007215951 & -1932976024 & -574483093 \\
I1.0.12.15 & 1001255000 & 1046850000 & 3637672000 & -4619232939 & -12215534897 & -1875460748 & -917245132 & 1001705928 \\
I1.0.13.13 & 1982368000 & 1013341000 & 5597023000 & -6930528176 & -12995074608 & -2683691924 & -1345385938 & 1982682349 \\
\addlinespace[1.7pt]
I1.0.13.14 & 1235350000 & 971786000 & 4764761000 & -4536009509 & -12334615062 & 1829567943 & -1204813330 & 1234186578 \\
I1.0.14.14 & 605207000 & 930385000 & 4091207000 & -2125646455 & -8109549632 & -295166598 & -1692486054 & 603630316 \\
I1.0.19 & 8311366000 & 8997310000 & 6869907000 & -106329149 & 2005113927 & -1227508939 & 127918550 & 8311856167 \\
I1.0.2.10 & 2963389000 & 1001923000 & 2896442000 & -425846181 & -6808178101 & 2707002877 & 1564240154 & 2962666915 \\
I1.0.2.11 & 2991903000 & 1001998000 & 3066435000 & -807441349 & -6605867635 & 2227059550 & 448558646 & 2991270772 \\
\addlinespace[1.7pt]
I1.0.2.12 & 1355429000 & 1002713000 & 2707681000 & -2189355831 & -6133894223 & 2039411127 & -793692452 & 1354865623 \\
I1.0.2.13 & 2168369000 & 1004205000 & 3679535000 & -2358430522 & -7382630127 & 834906214 & 656147523 & 2168243562 \\
I1.0.2.14 & 1287489000 & 965191000 & 3894044000 & -705567526 & -10124950537 & 122830149 & -125426874 & 1287807919 \\
I1.0.2.15 & 1535012000 & 1042483000 & 4147855000 & -916689319 & -11005562863 & -1255969156 & -78924289 & 1535679393 \\
I1.0.2.16 & 1399409000 & 980254000 & 3901234000 & 347873495 & -10735524981 & -52297760789 & -2666895490 & 1400548734 \\
\addlinespace[1.7pt]
I1.0.2.17 & 1632169000 & 1029864000 & 4738141000 & 283755927 & -10450660347 & -4647400498 & -512589454 & 1633617017 \\
I1.0.2.18 & 510778000 & 999426000 & 4062535000 & 349624534 & -9318636039 & -3170662335 & -49097056 & 511960147 \\
I1.0.2.19 & 1554548000 & 1002096000 & 5106223000 & 349615102 & -9318633874 & -5092306048 & -49059304 & 1555819832 \\
I1.0.2.2.2 & 21534091000 & 24999157000 & 19550876000 & 31912164473 & 37419099191 & -4428719035 & 128069891 & 21531879224 \\
I1.0.2.2.3 & 18027824000 & 24999695000 & 16683501000 & 36478297932 & 40743582701 & 908178879 & -659329402 & 18026745100 \\
\addlinespace[1.7pt]
I1.0.2.2.4 & 17746289000 & 24999361000 & 15013052000 & 42057338900 & 49674741976 & -3410719079 & -96055900 & 17746424668 \\
I1.0.2.2.5 & 16408397000 & 24999683000 & 14992793000 & 40089944637 & 53964429761 & -8918240074 & -1255192330 & 16411079487 \\
I1.0.2.3.3 & 16730544000 & 25000192000 & 16025092000 & 41039674327 & 46304305474 & -2798151350 & -1376059317 & 16730501481 \\
I1.0.2.3.4 & 17517885000 & 24999945000 & 15423532000 & 41771781850 & 50816901419 & -5230004263 & -870554653 & 17519014290 \\
I1.0.2.5 & 4696429000 & 1000965000 & 7215939000 & 5265566931 & -4690489297 & -1457766792 & -262133919 & 4696818508 \\
\addlinespace[1.7pt]
I1.0.2.6 & 4717801000 & 1001256000 & 6121083000 & 4326317158 & -6709844337 & -1860833479 & 59071618 & 4718213546 \\
I1.0.2.7 & 3923109000 & 1001343000 & 5406420000 & 4997740952 & -5650244456 & 2036263 & -414487249 & 3923187848 \\
I1.0.2.8 & 4005234000 & 1001560000 & 4036127000 & 4069182450 & -6364264672 & 1574741199 & 1067128251 & 4004858461 \\
I1.0.2.9 & 3968774000 & 1001702000 & 4744222000 & 344501729 & -7324078280 & 1100031975 & -68692228 & 3968492601 \\
I1.0.20 & 7455393000 & 8996911000 & 6013939000 & -832529688 & 1278913968 & -1227514523 & 127908001 & 7455881791 \\
\addlinespace[1.7pt]
I1.0.21 & 7070231000 & 8996922000 & 5628774000 & -1196280617 & 915163816 & -1227512523 & 127912024 & 7070710946 \\
I1.0.22 & 6556147000 & 8996923000 & 5114689000 & -1560110294 & 551335044 & -1227515814 & 127914460 & 6556636968 \\
I1.0.23 & 6370992000 & 8996917000 & 4929530000 & -1923902816 & 187543024 & -1227514481 & 127916664 & 6371482147 \\
I1.0.24 & 6338001000 & 8996918000 & 4896539000 & -2284917917 & -173471730 & -1227513106 & 127915980 & 6338490210 \\
I1.0.25 & 6010458000 & 8996919000 & 4568995000 & -2287697388 & -176250832 & -1227519273 & 127916242 & 6010955254 \\
\addlinespace[1.7pt]
I1.0.26 & 5542402000 & 8996934000 & 4100936000 & -2648786665 & -537339182 & -1227513700 & 127919303 & 5542891858 \\
I1.0.27 & 5191467000 & 8996937000 & 3749997000 & -2934984589 & -823536751 & -1227516502 & 127921687 & 5191957788 \\
I1.0.28 & 5135491000 & 8996955000 & 3694019000 & -3012588666 & -901137244 & -1258094064 & 127922624 & 5135981875 \\
I1.0.29 & 4950298000 & 8996949000 & 3508821000 & -3012598158 & -901149967 & -1227514502 & 127926211 & 4950788390 \\
I1.0.3.10 & 2720822000 & 1002565000 & 3901312000 & -493957497 & -4809199274 & 1605655694 & -527574410 & 2720119138 \\
\addlinespace[1.7pt]
I1.0.3.11 & 2139030000 & 1002639000 & 3308644000 & -779874761 & -5105589206 & 2060634999 & -693853930 & 2138302824 \\
I1.0.3.12 & 349307000 & 1003355000 & 2738357000 & -2503806455 & -5685442908 & 2315282225 & -1844569029 & 348422364 \\
I1.0.3.13 & 1479826000 & 1004850000 & 4007782000 & -2484688931 & -6998172154 & -29291702 & -410022477 & 1479516210 \\
I1.0.3.14 & 870600000 & 965838000 & 3619917000 & -810802022 & -9933625690 & -230561503 & -317567823 & 870746154 \\
I1.0.3.15 & 1505522000 & 1043131000 & 4757327000 & -870616095 & -10662927844 & -2959931790 & -764187775 & 1506244557 \\
\addlinespace[1.7pt]
I1.0.3.16 & 1369923000 & 980902000 & 5175255000 & 398972177 & -10387665301 & -52632066309 & -4016728126 & 1370988866 \\
I1.0.3.17 & 1602685000 & 1030512000 & 5347672000 & 334493756 & -10104801495 & -4435527190 & -1197923322 & 1603908671 \\
I1.0.3.18 & 481298000 & 1000078000 & 4676406000 & 395695307 & -8976003343 & -3230756558 & -735693191 & 482316153 \\
I1.0.3.19 & 1525059000 & 1002746000 & 5715580000 & 395676898 & -8976012868 & -4614329787 & -731157110 & 1526078612 \\
I1.0.3.3.3 & 17310304000 & 25000650000 & 17243730000 & 47628674498 & 57932087458 & -6063202103 & -2462891252 & 17311446595 \\
\end{scoretable}
\clearpage
\scoreheading{606}{660}
\begin{scoretable}
I1.0.3.4 & 4779194000 & 1001179000 & 6131927000 & 6986842099 & -4669968763 & -422129429 & 787192919 & 4779024977 \\
I1.0.3.5 & 4666944000 & 1001615000 & 7287587000 & 8255787139 & -1772842634 & -1900926663 & -1019145169 & 4667584004 \\
I1.0.3.6 & 3920238000 & 1001897000 & 5768619000 & 9080565020 & -3138439597 & -704833262 & -522768481 & 3920098466 \\
I1.0.3.7 & 3461113000 & 1001984000 & 5584005000 & 960507938 & -5217434908 & 671568029 & -1109589843 & 3460864339 \\
I1.0.3.8 & 2950047000 & 1002195000 & 3802568000 & 906811139 & -4709232024 & 2019078152 & -170199420 & 2949264520 \\
\addlinespace[1.7pt]
I1.0.3.9 & 2943715000 & 1002336000 & 4632012000 & -194213719 & -4567945667 & 1161934792 & -1028911249 & 2943188655 \\
I1.0.30 & 4540519000 & 1004384000 & 3098951000 & 261246083 & 2372694491 & -1227432502 & 128012685 & 4541008009 \\
I1.0.31 & 1914155000 & 1004193000 & 472304000 & 261244669 & 2372694074 & -1227516502 & 128291160 & 1914601725 \\
I1.0.32 & 1914137000 & 1004179000 & 472288000 & 261240545 & 2372810675 & -1227527033 & 128088699 & 1914625434 \\
I1.0.4.10 & 2170946000 & 1002426000 & 1999279000 & -883607847 & -4707434828 & 3222355899 & 598750227 & 2169931980 \\
\addlinespace[1.7pt]
I1.0.4.11 & 2199462000 & 1002502000 & 2046321000 & -1267808265 & -5101980613 & 3142366527 & 300541530 & 2198440508 \\
I1.0.4.12 & 316869000 & 1003217000 & 1636286000 & -2379281129 & -6669968722 & 1998386996 & -682104341 & 316101453 \\
I1.0.4.13 & 1693505000 & 1004716000 & 3117822000 & -3156688512 & -8292719088 & 362267949 & 300920569 & 1693206152 \\
I1.0.4.14 & 1084273000 & 965701000 & 3061797000 & -764713579 & -9457429072 & -837497538 & 61530275 & 1084435736 \\
I1.0.4.15 & 1719200000 & 1042994000 & 4246676000 & -819502651 & -10120673975 & -2943014812 & -435308904 & 1719850772 \\
\addlinespace[1.7pt]
I1.0.4.16 & 1583604000 & 980765000 & 4036598000 & 445079748 & -9853079845 & -52395264132 & -3059858249 & 1584442455 \\
I1.0.4.17 & 1816374000 & 1030376000 & 4209776000 & 380603371 & -9570220039 & -3362358016 & -241464769 & 1817195649 \\
I1.0.4.18 & 695580000 & 999943000 & 3620367000 & 441780141 & -8441441348 & -2121100165 & 258702269 & 696181132 \\
I1.0.4.19 & 1738737000 & 1002613000 & 4539980000 & 441748965 & -8441457265 & -4383525113 & 258704750 & 1739574160 \\
I1.0.4.4 & 4992872000 & 1001044000 & 5446038000 & 9527053659 & -3247150985 & -478058155 & 554644275 & 4992789331 \\
\addlinespace[1.7pt]
I1.0.4.5 & 4112540000 & 1001466000 & 5321096000 & 7664980976 & -2535853836 & -18184766 & -242291391 & 4112497201 \\
I1.0.4.6 & 3798498000 & 1001750000 & 4351821000 & 2682771117 & -4137653134 & 487481862 & 335016103 & 3798055990 \\
I1.0.4.7 & 3081593000 & 1001833000 & 3671259000 & 838371712 & -3623580391 & 1991923050 & 154459472 & 3081076978 \\
I1.0.4.8 & 2623790000 & 1002054000 & 2134797000 & 500889037 & -4626550958 & 3327144328 & 832895408 & 2622767453 \\
I1.0.4.9 & 2292524000 & 1002197000 & 2718607000 & -513711802 & -4398944732 & 2726389581 & -153102644 & 2291634991 \\
\addlinespace[1.7pt]
I1.0.5.10 & 1399663000 & 1002861000 & 2826126000 & -921502598 & -3305968617 & 2128101540 & -725175477 & 1399227531 \\
I1.0.5.11 & 1428164000 & 1002939000 & 2846147000 & -1312596361 & -3676264711 & 2003161813 & -731376671 & 1427781693 \\
I1.0.5.12 & -208320000 & 1003654000 & 2650528000 & -2735110600 & -5620487804 & 344978387 & -1445739452 & -208301559 \\
I1.0.5.13 & 1581252000 & 1005152000 & 4940497000 & -3189665135 & -8711598152 & -2097869678 & -1475309514 & 1581924149 \\
I1.0.5.14 & 972024000 & 966136000 & 4374983000 & -792770175 & -8046219800 & -2409364403 & -1205209860 & 972694520 \\
\addlinespace[1.7pt]
I1.0.5.15 & 1606952000 & 1043429000 & 5488629000 & -852455159 & -8716813391 & -3863045232 & -1631151049 & 1607959646 \\
I1.0.5.16 & 1471361000 & 981200000 & 5241968000 & 412104570 & -8446892751 & -53278709553 & -4219099181 & 1472675397 \\
I1.0.5.17 & 1704128000 & 1030811000 & 5414258000 & 347629020 & -8163926980 & -4245810437 & -1400178543 & 1705305847 \\
I1.0.5.18 & 582779000 & 1000392000 & 4702001000 & 408789689 & -7037440283 & -3004548492 & -900027649 & 583724327 \\
I1.0.5.5 & 3442530000 & 1001885000 & 6265067000 & 2724638712 & -3327871604 & -577541947 & -1735327721 & 3442688642 \\
\addlinespace[1.7pt]
I1.0.5.6 & 2995955000 & 1002170000 & 4919525000 & 1820470768 & -2684073649 & 504522508 & -696351402 & 2996021687 \\
I1.0.5.7 & 1992712000 & 1002262000 & 4088750000 & 255735684 & -2764652856 & 941312117 & -1108763517 & 1992626472 \\
I1.0.5.8 & 2074831000 & 1002485000 & 2945818000 & 291152332 & -3393905958 & 2256763272 & -382138072 & 2074355829 \\
I1.0.5.9 & 1409501000 & 1002629000 & 3273812000 & -727163318 & -3337611516 & 2345297156 & -1055092951 & 1409089779 \\
I1.0.6.10 & 1421004000 & 1003156000 & 2034112000 & -1356597572 & -5356832604 & 735139141 & 753395366 & 1421015037 \\
\addlinespace[1.7pt]
I1.0.6.11 & 1449525000 & 1003232000 & 2052826000 & -1738238348 & -7283406431 & 853849039 & 641985527 & 1449644107 \\
I1.0.6.12 & -186947000 & 1003947000 & 2474477000 & -2933692888 & -9000569896 & -420057527 & -515094175 & -186295671 \\
I1.0.6.13 & 1602622000 & 1005447000 & 4147560000 & -3256864579 & -10135233699 & -2683120410 & -62720400 & 1603305747 \\
I1.0.6.14 & 993396000 & 966429000 & 4138449000 & -864891388 & -9474775427 & -2834017121 & -878747963 & 994269926 \\
I1.0.6.15 & 1628330000 & 1043721000 & 4695274000 & -924683290 & -10145363514 & -3620570668 & -747874122 & 1629188413 \\
\addlinespace[1.7pt]
I1.0.6.16 & 1492739000 & 981496000 & 4448596000 & 339872679 & -9875339303 & -53036230989 & -3335807809 & 1493970253 \\
I1.0.6.17 & 1725500000 & 1031109000 & 4620879000 & 275392851 & -9592484101 & -4785495347 & -516885005 & 1743245709 \\
I1.0.6.18 & 780125000 & 1000703000 & 3911899000 & 336502325 & -8463420266 & -2805936217 & -405135846 & 780920935 \\
I1.0.6.6 & 2040703000 & 1002460000 & 3344330000 & 1314975978 & -5065315129 & 1578017292 & 53145847 & 2040388716 \\
I1.0.6.7 & 1355037000 & 1002553000 & 2874537000 & 163226356 & -4732910332 & 534250569 & -216828661 & 1354906426 \\
\addlinespace[1.7pt]
I1.0.6.8 & 1437159000 & 1002777000 & 1900827000 & 113087665 & -5448065831 & 1318247774 & 453760720 & 1436866267 \\
I1.0.6.9 & 1430824000 & 1002921000 & 2737531000 & -1066990343 & -5217439025 & 667331000 & 188398354 & 1430970007 \\
I1.0.7.10 & 1394391000 & 1003248000 & 2755258000 & -2493537747 & -7091188638 & -2322648407 & 535905344 & 1394970057 \\
I1.0.7.11 & 1422912000 & 1003327000 & 2773920000 & -2882518169 & -7459370589 & -2209786017 & 424550504 & 1423454297 \\
I1.0.7.12 & -213558000 & 1004042000 & 3242939000 & -4151066267 & -9249734475 & -3846540943 & -1444558740 & -212424422 \\
\end{scoretable}
\clearpage
\scoreheading{661}{715}
\begin{scoretable}
I1.0.7.13 & 1576015000 & 1005541000 & 4915622000 & -4211655296 & -10121708386 & -4230004132 & -955184415 & 1577036599 \\
I1.0.7.14 & 966793000 & 966521000 & 4278877000 & -1819654016 & -9463679784 & -3292158351 & -1180174857 & 967761788 \\
I1.0.7.15 & 1601726000 & 1043817000 & 4799096000 & -1879473763 & -10131836343 & -3985179144 & -1012701928 & 1602667593 \\
I1.0.7.16 & 1466130000 & 981593000 & 4552383000 & -614919773 & -9861814185 & -53624224818 & -3603651334 & 1467118685 \\
I1.0.7.17 & 1701605000 & 1031235000 & 4724729000 & -679428653 & -9578959068 & -3302176910 & -865335844 & 1702088018 \\
\addlinespace[1.7pt]
I1.0.7.7 & 1328414000 & 1002647000 & 3147532000 & -792947291 & -4720768204 & -888486850 & -74500195 & 1328515841 \\
I1.0.7.8 & 1410544000 & 1002870000 & 2621860000 & -926077840 & -7344089149 & -1325021781 & 189044388 & 1410795093 \\
I1.0.7.9 & 1404210000 & 1003015000 & 3458681000 & -2112696060 & -7120000683 & -2157090215 & -693762565 & 1404883424 \\
I1.0.8.10 & 1476522000 & 1003472000 & 1613170000 & -2414946295 & -7677720078 & -1055587290 & 1415870341 & 1476790081 \\
I1.0.8.11 & 1505043000 & 1003547000 & 2295691000 & -3093581458 & -8335558416 & -1664830322 & 546052472 & 1505452952 \\
\addlinespace[1.7pt]
I1.0.8.12 & -131425000 & 1004262000 & 2100099000 & -4284646486 & -10048339122 & -2871867446 & -563840784 & -130654768 \\
I1.0.8.13 & 1658150000 & 1005764000 & 3809320000 & -4260474636 & -10837998765 & -3208586626 & -111008929 & 1658853057 \\
I1.0.8.14 & 1048929000 & 966746000 & 3136003000 & -1868507844 & -10177554553 & -2234164845 & -299422101 & 1049553840 \\
I1.0.8.15 & 1683863000 & 1044042000 & 3656220000 & -1928329059 & -10845714049 & -2679100638 & -131947154 & 1684464379 \\
I1.0.8.8 & 1492676000 & 1003093000 & 1479097000 & -1399864932 & -8482898461 & -777927873 & 974913985 & 1492658685 \\
\addlinespace[1.7pt]
I1.0.8.9 & 1486342000 & 1003238000 & 2315802000 & -2602640972 & -8274967747 & -1085659507 & 832391684 & 1486667694 \\
I1.0.9.10 & 1470187000 & 1003615000 & 3113748000 & -3813244344 & -7665313698 & -2204585242 & -150877265 & 1470950585 \\
I1.0.9.11 & 1498709000 & 1003702000 & 3132408000 & -4192589207 & -8023858066 & -2149957107 & -243887814 & 1499455856 \\
I1.0.9.12 & -137752000 & 1004406000 & 2936815000 & -5388257909 & -9741245014 & -3224583034 & -1409941039 & -136748300 \\
I1.0.9.13 & 1651820000 & 1005908000 & 4646051000 & -5364101272 & -10530920061 & -3808424751 & -993720264 & 1652740203 \\
\addlinespace[1.7pt]
I1.0.9.14 & 1042596000 & 966892000 & 3972708000 & -2972120830 & -9870460320 & -2833983971 & -1182115327 & 1043458322 \\
I1.0.9.15 & 1677530000 & 1044189000 & 4492927000 & -3031943474 & -10538620328 & -2504716031 & -1014643639 & 1678360475 \\
I1.0.9.9 & 1480009000 & 1003381000 & 3154772000 & -3792022078 & -8053751480 & -1771747920 & -33303600 & 1480733355 \\
I1.1.1.1.1 & 25297466000 & 24998218000 & 25212101000 & 34516304536 & 31604469200 & 133297888722 & 2696152179 & 25240247880 \\
I1.1.1.1.2 & 25274654000 & 24998399000 & 24734219000 & 35326851920 & 34164272120 & -391109005 & 1092838488 & 25274721394 \\
\addlinespace[1.7pt]
I1.1.1.1.3 & 19694995000 & 24999043000 & 19792741000 & 34704765571 & 35744535011 & 4056374685 & -2507713550 & 19692766936 \\
I1.1.1.1.4 & 17594185000 & 24998620000 & 16302936000 & 36141500988 & 35519172869 & -3424895260 & -1179927452 & 17595264497 \\
I1.1.1.1.5 & 17829604000 & 24999005000 & 17855946000 & 45094400023 & 41286029812 & -6488616235 & -2498549302 & 17831337971 \\
I1.1.1.10 & 3040009000 & 1001324000 & 4003571000 & -127436595 & -6129142335 & 1377689846 & 1003790678 & 3039628746 \\
I1.1.1.11 & 3068524000 & 1001400000 & 3819961000 & -366555905 & -7367843691 & -302796004 & -197576767 & 3067969487 \\
\addlinespace[1.7pt]
I1.1.1.12 & 1432052000 & 1002117000 & 3627262000 & -1610613145 & -9848074627 & -1238794913 & -711203396 & 1431920661 \\
I1.1.1.13 & 2244994000 & 1003608000 & 4045802000 & -1585603842 & -8967121879 & -1354712201 & 415410214 & 2244882924 \\
I1.1.1.14 & 1635762000 & 964594000 & 3187624000 & 442710027 & -11273445293 & -2042709739 & 978171929 & 1635655103 \\
I1.1.1.15 & 1611636000 & 1041886000 & 4558162000 & -694946127 & -13080592766 & -4704898127 & -363697486 & 1612297424 \\
I1.1.1.16 & 1476033000 & 979660000 & 4928430000 & 568479377 & -12811692800 & -54670427462 & -3568599030 & 1477165556 \\
\addlinespace[1.7pt]
I1.1.1.17 & 1708792000 & 1029266000 & 5448225000 & 504003735 & -12527188375 & -8226820570 & -1097173738 & 1710461224 \\
I1.1.1.18 & 587401000 & 998828000 & 5089586000 & 570237048 & -11394799956 & -5413714375 & -950654755 & 588670527 \\
I1.1.1.19 & 1631176000 & 1001498000 & 6133311000 & 570217321 & -11394810032 & -6035923760 & -950635066 & 1632445412 \\
I1.1.1.2.2 & 22268813000 & 24998594000 & 21236109000 & 33764856801 & 35364311624 & -2211060590 & -792104070 & 22267329313 \\
I1.1.1.2.3 & 19044903000 & 24999024000 & 18651048000 & 40641910773 & 38176761277 & 1986575150 & -2043190650 & 19043578532 \\
\addlinespace[1.7pt]
I1.1.1.2.4 & 17692935000 & 24998760000 & 15910177000 & 42691436277 & 41483785803 & -4351404651 & -1048794960 & 17695396931 \\
I1.1.1.2.5 & 17517484000 & 24999093000 & 17052310000 & 54221049909 & 53828226391 & -9271737123 & -1395530814 & 17520712116 \\
I1.1.1.3.3 & 18038476000 & 24999637000 & 18283509000 & 49286878320 & 46652736577 & -1141963135 & -2605183580 & 18037693170 \\
I1.1.1.3.4 & 16744380000 & 24999367000 & 15600498000 & 47344637622 & 50102267204 & -5780188401 & -1683857282 & 16745494584 \\
I1.1.1.5 & 4773054000 & 1000365000 & 8530501000 & 2878968109 & -4671550070 & -2371303281 & -482854675 & 4689921578 \\
\addlinespace[1.7pt]
I1.1.1.6 & 4794426000 & 1000661000 & 7277698000 & 12559209064 & -2785320465 & -3168583691 & -772417162 & 4794796014 \\
I1.1.1.7 & 3999731000 & 1000745000 & 6450003000 & 1142298348 & -6604923269 & -1339817033 & -611713992 & 3999826970 \\
I1.1.1.8 & 4081861000 & 1000963000 & 5046536000 & 882709300 & -7207642992 & -879467655 & 180974041 & 4081503509 \\
I1.1.1.9 & 4075526000 & 1001105000 & 5876958000 & -17428019 & -6633859349 & 65075529 & -1138082285 & 4075520949 \\
I1.1.10.10 & 1514234000 & 1003441000 & 2923171000 & -3540575147 & -7564550897 & -3920957182 & -530385447 & 1515052648 \\
\addlinespace[1.7pt]
I1.1.10.11 & 1542754000 & 1003517000 & 2941834000 & -3919053659 & -7924684412 & -3717234862 & -243903574 & 1543334878 \\
I1.1.10.12 & -93709000 & 1004229000 & 2782819000 & -5372418969 & -9899758741 & -3886471717 & -1484968292 & -92993298 \\
I1.1.10.13 & 1695866000 & 1005726000 & 4455471000 & -5348306881 & -10687031508 & -4945877699 & -1032149678 & 1696809255 \\
I1.1.10.14 & 1086643000 & 966713000 & 3782140000 & -2956335960 & -10026574528 & -3369340397 & -1029065068 & 1087489334 \\
I1.1.10.15 & 1721572000 & 1044010000 & 4302317000 & -3016158397 & -10694731022 & -3041968442 & -1053098144 & 1721674059 \\
\end{scoretable}
\clearpage
\scoreheading{716}{770}
\begin{scoretable}
I1.1.11.11 & 1571279000 & 1003589000 & 2997087000 & -4565194002 & -8550026373 & -3470032829 & -391855007 & 1571718077 \\
I1.1.11.12 & -65191000 & 1004305000 & 2801475000 & -5756341389 & -10262882619 & -3438151312 & -1422703419 & -64275174 \\
I1.1.11.13 & 1724391000 & 1005804000 & 4474124000 & -5732229944 & -11050155723 & -4458394041 & -1143508638 & 1725328349 \\
I1.1.11.14 & 1115160000 & 966789000 & 3800789000 & -3340257189 & -10389696690 & -2938963508 & -1024339933 & 1115922933 \\
I1.1.11.15 & 1750092000 & 1044086000 & 4320983000 & -3400080513 & -11057854985 & -2500758775 & -1164445602 & 1750161458 \\
\addlinespace[1.7pt]
I1.1.12.12 & -1701456000 & 1005022000 & 2605884000 & -6947381827 & -11975636094 & -3191659267 & -2421412907 & -1700798422 \\
I1.1.12.13 & 88142000 & 1006522000 & 4278554000 & -6923292879 & -12762926169 & -3827183673 & -2347986139 & 89077945 \\
I1.1.12.14 & -521293000 & 967510000 & 3605172000 & -4531318204 & -12102467819 & -1314769114 & -2536399090 & -520975155 \\
I1.1.13.13 & 2036239000 & 1012930000 & 6109821000 & -6904095901 & -13550201999 & -3208800775 & -1751170981 & 2036754959 \\
I1.1.13.14 & 1289212000 & 971384000 & 5277585000 & -4509584138 & -12889743446 & 76300967 & -1579403719 & 1288512635 \\
\addlinespace[1.7pt]
I1.1.19 & 8327931000 & 8996687000 & 7345453000 & -79876396 & 1450006078 & -2706839604 & -475513796 & 8328563652 \\
I1.1.2.10 & 3017244000 & 1001505000 & 3614968000 & -288844245 & -5027971520 & 681893701 & 92105624 & 3016961081 \\
I1.1.2.11 & 3045761000 & 1001583000 & 3633591000 & -616899784 & -5941799568 & 343102754 & -489404653 & 3045366964 \\
I1.1.2.12 & 432667000 & 1002296000 & 2329652000 & -2519924361 & -6535699866 & 875899341 & -1482846669 & 432198934 \\
I1.1.2.13 & 2222227000 & 1003790000 & 3183336000 & -2499802287 & -8451192927 & 409707185 & 1061756529 & 2221866650 \\
\addlinespace[1.7pt]
I1.1.2.14 & 953950000 & 964775000 & 3523182000 & -830349849 & -10831288896 & -1200411679 & -232552757 & 954151846 \\
I1.1.2.15 & 1588869000 & 1042069000 & 4660697000 & -890255855 & -11560695453 & -3756014064 & -682364945 & 1589956621 \\
I1.1.2.16 & 1453270000 & 979840000 & 4811662000 & 374305477 & -11290440187 & -54561459904 & -3667933845 & 1454437716 \\
I1.1.2.17 & 1686030000 & 1029448000 & 5250983000 & 314854701 & -11001125146 & -7034565569 & -1116043219 & 1704557873 \\
I1.1.2.18 & 564641000 & 999013000 & 4575319000 & 376056382 & -9873763777 & -4649987312 & -652500387 & 565967842 \\
\addlinespace[1.7pt]
I1.1.2.19 & 1608412000 & 1001684000 & 5619035000 & 376024268 & -9873785028 & -5626624218 & -652482342 & 1610068786 \\
I1.1.2.2.2 & 18277046000 & 24998697000 & 16752841000 & 35523232708 & 39975022789 & -397293403 & -446715911 & 18273776747 \\
I1.1.2.2.3 & 16903294000 & 24999093000 & 16017957000 & 40175623090 & 43953448000 & 2710889131 & -1916272362 & 16898793015 \\
I1.1.2.2.4 & 16046271000 & 24998896000 & 13772012000 & 44301031156 & 51540394118 & -2571226310 & -698203689 & 16047084991 \\
I1.1.2.2.5 & 20920996000 & 24999452000 & 19964344000 & 46054895414 & 55453359889 & -15979034594 & -1857401832 & 20926547203 \\
\addlinespace[1.7pt]
I1.1.2.3.3 & 17501076000 & 24999566000 & 17254632000 & 44089736086 & 47401481420 & -3205611464 & -2228263714 & 17502813148 \\
I1.1.2.3.4 & 18442312000 & 24999499000 & 16806936000 & 43440213461 & 49857442911 & -8591983480 & -1448090803 & 18444924097 \\
I1.1.2.4 & 4862541000 & 1000115000 & 7762005000 & 6495787651 & -5565361439 & -1346306031 & -70282956 & 4820441578 \\
I1.1.2.5 & 4750290000 & 1000550000 & 7686860000 & 4848538618 & -4951770846 & -2911152363 & -1177219600 & 4750998457 \\
I1.1.2.6 & 4670531000 & 1000839000 & 6523886000 & 4283242933 & -6970934796 & -2964315523 & -555112164 & 4670971406 \\
\addlinespace[1.7pt]
I1.1.2.7 & 3976963000 & 1000923000 & 5899311000 & 5344184032 & -5911328033 & -1391840446 & -937352929 & 3977171545 \\
I1.1.2.8 & 3033436000 & 1001138000 & 3555339000 & 887585029 & -5983698717 & 748024443 & 197048359 & 3032962423 \\
I1.1.2.9 & 3027061000 & 1001276000 & 4370085000 & -213434573 & -5388354042 & 607432916 & -921393622 & 3026874108 \\
I1.1.20 & 7509253000 & 8996501000 & 6526778000 & -806097893 & 723785459 & -2706844406 & -475528081 & 7509883968 \\
I1.1.21 & 7124091000 & 8996512000 & 6141615000 & -1169871135 & 360013069 & -2706842281 & -475528104 & 7124702594 \\
\addlinespace[1.7pt]
I1.1.22 & 6610015000 & 8996505000 & 5627536000 & -1533670055 & -3785101 & -2706845500 & -475525607 & 6610647180 \\
I1.1.23 & 6597182000 & 8996504000 & 5614701000 & -1897471053 & -367585547 & -2706845615 & -475525248 & 6597815162 \\
I1.1.24 & 6391870000 & 8996504000 & 5409388000 & -2258485920 & -728600005 & -2706827427 & -475521768 & 6392501648 \\
I1.1.25 & 6064321000 & 8996505000 & 5081837000 & -2261266851 & -731380546 & -2706837063 & -475522263 & 6064962352 \\
I1.1.26 & 5596261000 & 8996520000 & 4613774000 & -2622373848 & -1092487059 & -2706845604 & -475521392 & 5596894064 \\
\addlinespace[1.7pt]
I1.1.27 & 5245327000 & 8996524000 & 4262836000 & -2908574386 & -1378687229 & -2706842135 & -475517053 & 5245960234 \\
I1.1.28 & 5189352000 & 8996542000 & 4206860000 & -2986178656 & -1456287977 & -2737420698 & -475517116 & 5189986366 \\
I1.1.29 & 5004158000 & 8996534000 & 4021664000 & -2986188716 & -1456301259 & -2706833135 & -475514702 & 5005028620 \\
I1.1.3.10 & 2011131000 & 1002150000 & 3373517000 & -675059956 & -5110566312 & 986680792 & 273677634 & 2010418617 \\
I1.1.3.11 & 2039642000 & 1002226000 & 3392747000 & -1102391551 & -5711220511 & 869879148 & -1297291366 & 2039065815 \\
\addlinespace[1.7pt]
I1.1.3.12 & 403160000 & 1002941000 & 3210418000 & -2474145933 & -6237344214 & 358062598 & -2501765867 & 402523988 \\
I1.1.3.13 & 1533689000 & 1004436000 & 4805878000 & -2452204508 & -8658277417 & -1957868362 & -1357934728 & 1533611388 \\
I1.1.3.14 & 924454000 & 965424000 & 4133138000 & -784370411 & -10488819275 & -2334972785 & -980615910 & 924716799 \\
I1.1.3.15 & 1559381000 & 1042718000 & 5934748000 & -839156708 & -11212960042 & -5556940022 & -2002597520 & 1560592091 \\
I1.1.3.16 & 1423783000 & 980487000 & 5688096000 & 425404201 & -10942931823 & -55075422210 & -4590527590 & 1424971291 \\
\addlinespace[1.7pt]
I1.1.3.17 & 1656547000 & 1030097000 & 5896992000 & 360950331 & -10659911900 & -6895753313 & -1808225952 & 1657887734 \\
I1.1.3.18 & 535161000 & 999666000 & 5184724000 & 422125640 & -9531131506 & -4710089535 & -1216168062 & 536319933 \\
I1.1.3.19 & 1578922000 & 1002336000 & 6228418000 & 422083972 & -9531164086 & -5148647957 & -1216154461 & 1580081404 \\
I1.1.3.3 & 4619374000 & 1000898000 & 9444182000 & 4612687419 & -7930263239 & -4268104507 & -2053052259 & 4264600656 \\
I1.1.3.3.3 & 16446760000 & 25011403000 & 16839178000 & 43603843029 & 51191554954 & 60065271256 & -3066325777 & 16420285260 \\
\end{scoretable}
\clearpage
\scoreheading{771}{825}
\begin{scoretable}
I1.1.3.4 & 4833052000 & 1000766000 & 6531691000 & 6613518633 & -5396129522 & -2833069019 & 418142466 & 4833462297 \\
I1.1.3.5 & 4720790000 & 1001198000 & 7840792000 & 8910972061 & -1934576780 & -3108416049 & -1830257231 & 4721417312 \\
I1.1.3.6 & 3974089000 & 1001479000 & 6414358000 & 6386104906 & -3718662593 & -1901769522 & -1278766180 & 3974090705 \\
I1.1.3.7 & 2921779000 & 1001559000 & 5250653000 & 977850184 & -2937919518 & 102074470 & -1585677923 & 2921466077 \\
I1.1.3.8 & 3003900000 & 1001776000 & 4315244000 & 657130811 & -5417288935 & -4079005 & -756583464 & 3003300956 \\
\addlinespace[1.7pt]
I1.1.3.9 & 2387597000 & 1001919000 & 4352519000 & -454754973 & -4901854369 & 434295366 & -1243182828 & 2386945556 \\
I1.1.30 & 4594382000 & 1003970000 & 3611878000 & 287677998 & 1817565909 & -2706823135 & -475507057 & 4594994945 \\
I1.1.31 & 1968016000 & 1003779000 & 985151000 & 287676732 & 1817565542 & -2352009135 & -475158366 & 1968597494 \\
I1.1.32 & 1967993000 & 1003765000 & 985126000 & 287672290 & 1817681487 & -2352007698 & -474955904 & 1968547731 \\
I1.1.4.10 & 2294444000 & 1002012000 & 2366288000 & -770813941 & -4264638314 & 1290503580 & 73619477 & 2293605903 \\
\addlinespace[1.7pt]
I1.1.4.11 & 2067590000 & 1002089000 & 2108503000 & -783256197 & -4899250244 & 2155945562 & 215543324 & 2066797748 \\
I1.1.4.12 & -42188000 & 1002804000 & 1958032000 & -2443299540 & -7349505113 & -33292448 & -1507369178 & -42677796 \\
I1.1.4.13 & 1747380000 & 1004302000 & 3630710000 & -3130234054 & -8847825345 & -1431031152 & -256209706 & 1747346786 \\
I1.1.4.14 & 1138136000 & 965287000 & 3574640000 & -738281356 & -10012558519 & -2819161715 & -541689168 & 1138522369 \\
I1.1.4.15 & 1773063000 & 1042581000 & 4759523000 & -793071406 & -10678256560 & -4422350570 & -1038862357 & 1773856016 \\
\addlinespace[1.7pt]
I1.1.4.16 & 1637470000 & 980350000 & 4549451000 & 471513790 & -10408208447 & -53778951182 & -3663412810 & 1638182161 \\
I1.1.4.17 & 1870237000 & 1029961000 & 4721767000 & 407037419 & -10125349657 & -4552599874 & -844495507 & 1871081280 \\
I1.1.4.18 & 749442000 & 999531000 & 4009498000 & 468210310 & -8996569420 & -3600433143 & -344334528 & 750181125 \\
I1.1.4.4 & 5046723000 & 1000626000 & 6107528000 & 6789013354 & -4613857542 & -2288763988 & -134051714 & 4789395433 \\
I1.1.4.5 & 4166397000 & 1001050000 & 5793557000 & 6265881166 & -3430097906 & -1069119945 & -960600851 & 4166382004 \\
\addlinespace[1.7pt]
I1.1.4.6 & 3162073000 & 1001326000 & 4192384000 & 2029200537 & -2322470622 & -31890444 & -318138136 & 3161661579 \\
I1.1.4.7 & 2899126000 & 1001416000 & 3968442000 & 561489019 & -2865861695 & 234262966 & -465319515 & 2898656374 \\
I1.1.4.8 & 2342340000 & 1001638000 & 2284147000 & 262113527 & -5323405872 & 1659155659 & 296746728 & 2341335435 \\
I1.1.4.9 & 2335626000 & 1001782000 & 3120354000 & -737966601 & -4696214087 & 985834516 & -477083272 & 2334928385 \\
I1.1.5.10 & 1453500000 & 1002449000 & 3340331000 & -930078999 & -3896104814 & -191056582 & -1094026857 & 1453542607 \\
\addlinespace[1.7pt]
I1.1.5.11 & 1482013000 & 1002526000 & 3358978000 & -1316628649 & -4261855570 & -107142965 & -1462033617 & 1482048791 \\
I1.1.5.12 & -154461000 & 1003243000 & 3163371000 & -2833472897 & -8125578569 & -1839101258 & -2049184518 & -154151726 \\
I1.1.5.13 & 1635110000 & 1004741000 & 5453336000 & -3138251699 & -9241745611 & -4836407803 & -1549019146 & 1636086727 \\
I1.1.5.14 & 1025883000 & 965723000 & 5444657000 & -766229662 & -8601347091 & -4897457251 & -2402096097 & 1027044509 \\
I1.1.5.15 & 1660816000 & 1043016000 & 6001478000 & -826023765 & -9271941660 & -5342381991 & -2216289693 & 1661967478 \\
\addlinespace[1.7pt]
I1.1.5.16 & 1525224000 & 980787000 & 5754813000 & 438537347 & -9001914084 & -54662398603 & -4804238298 & 1526275115 \\
I1.1.5.17 & 1757989000 & 1030397000 & 5927093000 & 374060979 & -8719055836 & -6596696020 & -1985307915 & 1759314099 \\
I1.1.5.18 & 636645000 & 999980000 & 5214833000 & 435219655 & -7593203087 & -4483878469 & -1503864747 & 637736392 \\
I1.1.5.5 & 3028449000 & 1001467000 & 6155196000 & 2043619227 & -346076585 & -827024449 & -1987351883 & 3028520992 \\
I1.1.5.6 & 2789588000 & 1001754000 & 5134363000 & 1769834999 & -1128450345 & -968940417 & -1075075079 & 2789603975 \\
\addlinespace[1.7pt]
I1.1.5.7 & 2046569000 & 1001849000 & 4535659000 & 282760971 & -1702394990 & -634202562 & -1353338523 & 2046627014 \\
I1.1.5.8 & 1469664000 & 1002073000 & 3206875000 & 215140072 & -4571244907 & 628652355 & -946532284 & 1469423313 \\
I1.1.5.9 & 1463341000 & 1002216000 & 4043773000 & -911102231 & -4286782543 & -89068148 & -1604029393 & 1463382141 \\
I1.1.6.10 & 1474867000 & 1002743000 & 3164269000 & -1463513106 & -7611040446 & -2376858121 & -467371207 & 1475274219 \\
I1.1.6.11 & 1503384000 & 1002819000 & 3182929000 & -1842280738 & -7969009368 & -1956207206 & -578732749 & 1503889406 \\
\addlinespace[1.7pt]
I1.1.6.12 & -133090000 & 1003535000 & 2987312000 & -3254650302 & -9903087174 & -3321091112 & -1118538074 & -132313225 \\
I1.1.6.13 & 1656481000 & 1005033000 & 5324623000 & -3230430426 & -10690361025 & -5340919139 & -1330392878 & 1658306789 \\
I1.1.6.14 & 1047258000 & 966015000 & 4687159000 & -838435399 & -10032334341 & -4654236353 & -1518058769 & 1048270225 \\
I1.1.6.15 & 1682195000 & 1043309000 & 5208121000 & -898252405 & -10700491249 & -5099904552 & -1351315928 & 1683196943 \\
I1.1.6.16 & 1546602000 & 981082000 & 4961435000 & 366304983 & -10430467603 & -54419912164 & -3939244880 & 1547420652 \\
\addlinespace[1.7pt]
I1.1.6.17 & 1779362000 & 1030693000 & 5133713000 & 301827170 & -10147612320 & -5833194258 & -1120741746 & 1780287157 \\
I1.1.6.6 & 2094551000 & 1002045000 & 3902819000 & 1183987764 & -3083299819 & -276892529 & -556660626 & 2094459194 \\
I1.1.6.7 & 1408891000 & 1002140000 & 3556573000 & 189383328 & -5288313908 & -1055801727 & -1030451545 & 1409193136 \\
I1.1.6.8 & 1491015000 & 1002364000 & 2413680000 & 30926488 & -6111786866 & 685151785 & 541449291 & 1491087258 \\
I1.1.6.9 & 1484684000 & 1002509000 & 3415469000 & -1229504715 & -7786682894 & -1814241356 & -580150206 & 1485028714 \\
\addlinespace[1.7pt]
I1.1.7.10 & 1448252000 & 1002837000 & 3268099000 & -2258061498 & -7437378395 & -4117140819 & -67542704 & 1449060407 \\
I1.1.7.11 & 1476770000 & 1002915000 & 3550997000 & -3011079571 & -8169598020 & -4058924255 & -443139249 & 1477647897 \\
I1.1.7.12 & -159698000 & 1003630000 & 3755818000 & -4208600543 & -9888827766 & -4849383553 & -2011440471 & -158607704 \\
I1.1.7.13 & 1629879000 & 1005127000 & 5429420000 & -4185185827 & -10679252011 & -5710295890 & -1559583370 & 1631044816 \\
I1.1.7.14 & 1020657000 & 966108000 & 4791725000 & -1793207462 & -10018793146 & -4771497110 & -1783625363 & 1021765656 \\
\end{scoretable}
\clearpage
\scoreheading{826}{880}
\begin{scoretable}
I1.1.7.15 & 1655590000 & 1043405000 & 5311944000 & -1853029656 & -10686951064 & -5464509903 & -1616144560 & 1656670982 \\
I1.1.7.16 & 1519993000 & 981178000 & 5065224000 & -588472843 & -10416928903 & -55007911869 & -4207093441 & 1520935073 \\
I1.1.7.7 & 1382269000 & 1002235000 & 4109709000 & -767828553 & -7102379627 & -2308474901 & -1127290353 & 1382850070 \\
I1.1.7.8 & 1464404000 & 1002458000 & 3134811000 & -1059542625 & -8059113088 & -2483900448 & -388261511 & 1465053869 \\
I1.1.7.9 & 1458069000 & 1002604000 & 3971517000 & -2262686020 & -7851548464 & -4117226395 & -632538424 & 1458899937 \\
\addlinespace[1.7pt]
I1.1.8.10 & 1530386000 & 1003059000 & 2789885000 & -2625361001 & -8469695559 & -3500135275 & 148561610 & 1530977870 \\
I1.1.8.11 & 1558903000 & 1003135000 & 2808529000 & -2977895883 & -8801431923 & -2779937627 & -57384964 & 1559638628 \\
I1.1.8.12 & -77565000 & 1003851000 & 2612930000 & -4149282083 & -10496986563 & -3624070286 & -1130679862 & -76653001 \\
I1.1.8.13 & 1712015000 & 1005352000 & 4322183000 & -4234036054 & -11393119202 & -4687921384 & -714450567 & 1712848823 \\
I1.1.8.14 & 1102791000 & 966334000 & 3648850000 & -1842053328 & -10732659017 & -3092843131 & -757720750 & 1103546693 \\
\addlinespace[1.7pt]
I1.1.8.15 & 1737724000 & 1043630000 & 4169054000 & -1901875615 & -11400819432 & -2971374819 & -551766116 & 1738439408 \\
I1.1.8.8 & 1546537000 & 1002681000 & 1991943000 & -1000262632 & -8664855349 & -1545620850 & 867394602 & 1546980610 \\
I1.1.8.9 & 1540205000 & 1002825000 & 3493295000 & -2569777654 & -8823772735 & -4005989063 & -435699035 & 1540966009 \\
I1.1.9.10 & 1524050000 & 1003204000 & 3626589000 & -3732176149 & -8165803342 & -3036785435 & -873676211 & 1525042106 \\
I1.1.9.11 & 1552567000 & 1003285000 & 3645240000 & -4113720478 & -8526549075 & -3391090462 & -810728791 & 1553581486 \\
\addlinespace[1.7pt]
I1.1.9.12 & -83888000 & 1003995000 & 3486236000 & -5354994318 & -10291993589 & -4729739194 & -2049959299 & -82821635 \\
I1.1.9.13 & 1705682000 & 1005496000 & 5158891000 & -5337649391 & -11086026849 & -5287741364 & -1597152086 & 1706743430 \\
I1.1.9.14 & 1096460000 & 966479000 & 4485557000 & -2945667712 & -10425567048 & -4015910025 & -1548576259 & 1097433452 \\
I1.1.9.15 & 1731391000 & 1043776000 & 5005763000 & -3005490908 & -11093726775 & -4117100828 & -1387486547 & 1732051207 \\
I1.1.9.9 & 1533871000 & 1002969000 & 4330009000 & -3771743856 & -8615032443 & -4604718834 & -1299142513 & 1534704191 \\
\addlinespace[1.7pt]
I1.10.15 & 13493380000 & 12983869000 & 10589514000 & -3238015882 & 2578317011 & -1709540962 & -577925999 & 13493900846 \\
I1.10.16 & 13006453000 & 11015230000 & 9991510000 & -2039670970 & 2782131362 & -51029554574 & -3165893834 & 13006587647 \\
I1.10.17 & 10907107000 & 10988285000 & 7831708000 & -2106917430 & 3062227330 & -2092288166 & -346974860 & 10924081312 \\
I1.10.18 & 8124139000 & 8998571000 & 5457839000 & -2036838189 & 4199904506 & -851016263 & 153193379 & 8124301703 \\
I1.10.19 & 8344079000 & 8998772000 & 5677773000 & -2399522483 & 3837219976 & -838666909 & 153195148 & 8344242315 \\
\addlinespace[1.7pt]
I1.10.20 & 8014242000 & 8998664000 & 5347928000 & -3126081514 & 3110660596 & -851014826 & 153198805 & 8014406870 \\
I1.10.21 & 7629098000 & 8998632000 & 4962782000 & -3500005470 & 2736736476 & -851020326 & 153197892 & 7629262075 \\
I1.10.22 & 7115016000 & 8998634000 & 4448701000 & -3863827083 & 2372914715 & -851020857 & 153194407 & 7115180359 \\
I1.10.23 & 6707114000 & 8998631000 & 4040801000 & -4227822000 & 2008919625 & -851020857 & 153194407 & 6707278856 \\
I1.11.15 & 13521882000 & 12983939000 & 10608152000 & -3622174455 & 2214958448 & -1718363241 & -689275596 & 13522105355 \\
\addlinespace[1.7pt]
I1.11.16 & 11486031000 & 11013138000 & 8461225000 & -2423700862 & 2418901136 & -51038382571 & -3277244621 & 11486161213 \\
I1.11.17 & 10935418000 & 10987388000 & 7850154000 & -2490042005 & 2699902486 & -2101114211 & -458317616 & 10935531894 \\
I1.11.18 & 8152315000 & 8998703000 & 5476151000 & -2420991767 & 3836550613 & -859848261 & 41848210 & 8152473167 \\
I1.11.19 & 8384979000 & 8998833000 & 5708807000 & -2783503038 & 3474039178 & -859845261 & 41847506 & 8385138554 \\
I1.11.20 & 8042756000 & 8998739000 & 5366582000 & -3512880962 & 2744660940 & -859845323 & 41846059 & 8042916079 \\
\addlinespace[1.7pt]
I1.11.21 & 7657610000 & 8998709000 & 4981435000 & -3884228343 & 2373313488 & -859849323 & 41846035 & 7657770422 \\
I1.11.22 & 7143525000 & 8998710000 & 4467353000 & -4248041514 & 2009500220 & -859848854 & 41843949 & 7143685673 \\
I1.12.14 & 12233425000 & 13025502000 & 10874971000 & -4646890387 & 1276880190 & -670711435 & 635194764 & 12233559921 \\
I1.12.15 & 10031395000 & 12983017000 & 8558594000 & -4812660794 & 502763035 & -1909808279 & -1893756651 & 10031706290 \\
I1.12.16 & 9544566000 & 11014438000 & 7960614000 & -3616962438 & 703930545 & -51229821891 & -4481699415 & 9544783553 \\
\addlinespace[1.7pt]
I1.12.17 & 8993956000 & 10988823000 & 7349545000 & -3681857827 & 986376654 & -2292555431 & -1662771410 & 8994157781 \\
I1.12.18 & 6210884000 & 9000286000 & 4975569000 & -3612958031 & 2122874433 & -1051273216 & -1162600948 & 6211130929 \\
I1.12.19 & 7011123000 & 9000148000 & 5775820000 & -3975433490 & 1760398574 & -649280226 & -1162628264 & 7011362774 \\
I1.12.20 & 6406265000 & 8999459000 & 5170956000 & -4706210545 & 1029621164 & -1051282674 & -1162623869 & 6406516417 \\
I1.12.21 & 6021118000 & 8999428000 & 4785816000 & -5074519880 & 661311621 & -1051289174 & -1162630292 & 6021369441 \\
\addlinespace[1.7pt]
I1.12.22 & 5507033000 & 8999429000 & 4271735000 & -5438316193 & 297515074 & -1051288174 & -1162629292 & 5507284555 \\
I1.13.14 & 10224867000 & 13024640000 & 8749703000 & -4624215878 & 488171726 & -1801533853 & -1607980100 & 10225109280 \\
I1.13.15 & 9876514000 & 12983779000 & 8286713000 & -4788915863 & -284874061 & -2246537458 & -1440942536 & 9876731356 \\
I1.13.16 & 9389691000 & 11015206000 & 7688798000 & -3592571135 & -83061255 & -51566551070 & -4028895560 & 9389813094 \\
I1.13.17 & 8839086000 & 10989594000 & 7077743000 & -3652131579 & 204719136 & -2629284662 & -1209990222 & 8839193392 \\
\addlinespace[1.7pt]
I1.13.18 & 6056006000 & 9001063000 & 4703757000 & -3588140953 & 1336307357 & -1388015134 & -709814073 & 6056160501 \\
I1.13.19 & 6404398000 & 9001072000 & 5052152000 & -3950620746 & 973826732 & -1379928457 & -709819899 & 6404553974 \\
I1.13.20 & 5405647000 & 9000955000 & 4053395000 & -4682110805 & 242336401 & -1388015405 & -709817927 & 5405801836 \\
I1.13.21 & 5020485000 & 9000923000 & 3668238000 & -5051128801 & -126682244 & -1388018405 & -709821927 & 5020639162 \\
I1.13.22 & 4506397000 & 9000925000 & 3154151000 & -5414922534 & -490476136 & -1388015457 & -709820851 & 4506555685 \\
\end{scoretable}
\clearpage
\scoreheading{881}{935}
\begin{scoretable}
I1.14.14 & 9052744000 & 9045614000 & 7513535000 & -2224448424 & 1156422975 & -827184312 & -1695331443 & 9052921106 \\
I1.14.15 & 8704400000 & 9004756000 & 7050480000 & -2394322142 & 378204709 & -1272113678 & -1629358206 & 8704550553 \\
I1.14.16 & 8217581000 & 7036182000 & 6452576000 & -1198122592 & 579871528 & -50592127289 & -4217320631 & 8217638965 \\
I1.14.17 & 7666973000 & 7010575000 & 5841509000 & -1262590016 & 862743935 & -1654857929 & -1398404840 & 7667012796 \\
I1.14.18 & 5056226000 & 5022048000 & 3639858000 & -1198720873 & 1994211897 & -409906634 & -898230691 & 5056319858 \\
\addlinespace[1.7pt]
I1.14.19 & 5278978000 & 5022043000 & 3862608000 & -1563887143 & 1629045809 & -413591416 & -898232465 & 5279067487 \\
I1.14.20 & 4235137000 & 5019385000 & 2818767000 & -2290136682 & 902796472 & -413591302 & -898229642 & 4235226137 \\
I1.14.21 & 3849978000 & 5019352000 & 2433612000 & -2653918902 & 539014183 & -413592562 & -898236208 & 3850066151 \\
I1.15.15 & 8356056000 & 8963898000 & 6587423000 & -2506588229 & -342416979 & -1717041043 & -1462243190 & 8356182045 \\
I1.15.16 & 7869239000 & 6995325000 & 5989521000 & -1257937009 & -88295646 & -51037054655 & -4050214379 & 7869274314 \\
\addlinespace[1.7pt]
I1.15.17 & 7318638000 & 6969716000 & 5378458000 & -1322402197 & 194584640 & -2099782294 & -1231292431 & 7318656325 \\
I1.15.18 & 5271391000 & 4981212000 & 3740315000 & -1258553372 & 1326033327 & -192506469 & -731124831 & 5271270524 \\
I1.15.19 & 4930643000 & 4981221000 & 3399551000 & -1518815687 & 1065772908 & -858520063 & -731123831 & 4930881938 \\
I1.15.20 & 3886133000 & 4978534000 & 2355352000 & -2349964040 & 234623951 & -858517417 & -731125859 & 3886197589 \\
I1.16.16 & 7382428000 & 5026752000 & 5391628000 & 6621569 & 181731376 & -100357065767 & -6638170179 & 7382145620 \\
\addlinespace[1.7pt]
I1.16.17 & 6885944000 & 5001147000 & 4834685000 & -57847350 & 464602836 & -51250501552 & -3819253829 & 6885677666 \\
I1.16.18 & 5343771000 & 3015316000 & 3701615000 & 8357136 & 1598408612 & -50071723081 & -3319087629 & 5033825290 \\
I1.16.19 & 4443823000 & 3012651000 & 2801651000 & -178011328 & 1412042924 & -50178531175 & -3319084492 & 4443793513 \\
I1.17.17 & 6813657000 & 4975558000 & 4701948000 & -122330628 & 744391635 & -1870044785 & -1000331339 & 6813538402 \\
I1.17.18 & 5088991000 & 2989722000 & 3386355000 & -56122555 & 1881230999 & -1204663622 & -500151128 & 5088942237 \\
\addlinespace[1.7pt]
I1.17.19 & 4082215000 & 2987057000 & 2379580000 & -240156216 & 1697231109 & -1241266674 & -500163239 & 4082171933 \\
I1.18.18 & 2692738000 & 1003886000 & 1399217000 & 5080523 & 3010066447 & 402292447 & 9541 & 2402555086 \\
I1.18.19 & 1648989000 & 1001223000 & 355465000 & -183851650 & 2821132657 & 655897276 & 12812 & 1648759423 \\
I1.2.10.10 & 1491479000 & 1003625000 & 2445525000 & -3842506237 & -6153724796 & -2934693202 & -184170610 & 1492460994 \\
I1.2.10.11 & 1520001000 & 1003703000 & 2464178000 & -4309249158 & -6599668088 & -2957222516 & 17661609 & 1520935707 \\
\addlinespace[1.7pt]
I1.2.10.12 & -116468000 & 1004415000 & 2268573000 & -5500547640 & -8312674956 & -2475263876 & -1107835493 & -115449216 \\
I1.2.10.13 & 1673109000 & 1005911000 & 3941228000 & -5542464614 & -9165977530 & -3378036582 & -407469181 & 1674114127 \\
I1.2.10.14 & 1063874000 & 966896000 & 3267871000 & -3150493295 & -8505515523 & -1044312674 & -922421717 & 1064514575 \\
I1.2.11.11 & 1548521000 & 1003775000 & 2482834000 & -4568297025 & -6837916106 & -2979754830 & -93695322 & 1549394918 \\
I1.2.11.12 & -87948000 & 1004490000 & 2287233000 & -5950494324 & -8741822153 & -2486429996 & -1298162074 & -86849743 \\
\addlinespace[1.7pt]
I1.2.11.13 & 1701634000 & 1005989000 & 3959881000 & -5926390151 & -9529103363 & -3436914360 & -845357532 & 1702636449 \\
I1.2.11.14 & 1092399000 & 966973000 & 3286529000 & -3534421304 & -8868644574 & -352547251 & -1033773543 & 1093042828 \\
I1.2.12.12 & -1724216000 & 1005206000 & 2091629000 & -7141562897 & -10454600167 & -2416124872 & -2502632680 & -1723346164 \\
I1.2.12.13 & 65382000 & 1006705000 & 3764292000 & -7117461084 & -11241882103 & -2583726177 & -1731146286 & 65960964 \\
I1.2.12.14 & -544054000 & 967692000 & 3090917000 & -4725490632 & -10581425076 & -561577787 & -2238247441 & -544069706 \\
\addlinespace[1.7pt]
I1.2.13.13 & 2013477000 & 1013113000 & 5595559000 & -7098270112 & -12029165100 & -2506179924 & -1504157594 & 2013684911 \\
I1.2.19 & 7991498000 & 8996840000 & 6517526000 & -274045733 & 2971052216 & -1943099885 & -177380082 & 7992196976 \\
I1.2.2.10 & 2395860000 & 1001685000 & 2691108000 & -936577764 & -4414816265 & 1228330319 & 221238569 & 2395514502 \\
I1.2.2.11 & 2202121000 & 1001762000 & 2219013000 & -1360376150 & -4814696720 & 1906253348 & -70956188 & 2201538688 \\
I1.2.2.12 & 409892000 & 1002477000 & 1796807000 & -2720374634 & -6888300524 & 1170458249 & -1166167363 & 409431093 \\
\addlinespace[1.7pt]
I1.2.2.13 & 1540427000 & 1003972000 & 2821587000 & -3057067293 & -7844489157 & 139073849 & 1379828279 & 1540280724 \\
I1.2.2.14 & 931184000 & 964960000 & 3011487000 & -1024616627 & -9310349913 & -1073518733 & 63025508 & 931716716 \\
I1.2.2.15 & 1566108000 & 1042253000 & 4451097000 & -1084429363 & -10039649387 & -4384729073 & -688883288 & 1567460005 \\
I1.2.2.16 & 1430512000 & 980022000 & 4564448000 & 185160857 & -9764385883 & -54028158633 & -3636813956 & 1431879863 \\
I1.2.2.17 & 1663271000 & 1029630000 & 4773328000 & 120700631 & -9481505505 & -5598487746 & -854479331 & 1664656545 \\
\addlinespace[1.7pt]
I1.2.2.18 & 541885000 & 999199000 & 4061070000 & 181877409 & -8352725205 & -3886277374 & -354347098 & 543063262 \\
I1.2.2.19 & 1585652000 & 1001871000 & 5104767000 & 181833135 & -8352758660 & -5217324801 & -354322063 & 1586405014 \\
I1.2.2.2.2 & 15955551000 & 24998983000 & 13939793000 & 40107365092 & 43326040669 & -2131354481 & -1068484230 & 15954214421 \\
I1.2.2.2.3 & 15619951000 & 24999254000 & 14243092000 & 41307407553 & 47821781779 & -3791942191 & -858013177 & 15619443780 \\
I1.2.2.2.4 & 14655730000 & 24999330000 & 11889953000 & 49634132988 & 57281573511 & -1349293150 & 1664961754 & 14655685074 \\
\addlinespace[1.7pt]
I1.2.2.3 & 4626103000 & 1000436000 & 8320907000 & 6361618298 & -4661531571 & -3026235590 & -816487168 & 3859147109 \\
I1.2.2.3.3 & 13857390000 & 24999675000 & 13119427000 & 41488810759 & 52331777324 & -3757492629 & -798183949 & 13857952641 \\
I1.2.2.4 & 4839780000 & 1000300000 & 6334846000 & 6407729080 & -3758873888 & -2683561178 & 362257624 & 4840517246 \\
I1.2.2.5 & 4727526000 & 1000735000 & 7054065000 & 9599715384 & 1693760443 & -2960413320 & -632436391 & 4728386040 \\
I1.2.2.6 & 3980819000 & 1001016000 & 5208741000 & 10514049366 & 1154408979 & -789670321 & -342292939 & 3980880830 \\
\end{scoretable}
\clearpage
\scoreheading{936}{989}
\begin{scoretable}
I1.2.2.7 & 3201737000 & 1001101000 & 4539060000 & 1105326305 & -3103217183 & 406480590 & -587303507 & 3201853823 \\
I1.2.2.8 & 3010630000 & 1001314000 & 3247826000 & 695768953 & -4286769458 & 1222325534 & 116135880 & 3010357652 \\
I1.2.2.9 & 3004295000 & 1001456000 & 4080413000 & -405315660 & -4290611703 & 388089112 & -766564288 & 3004229028 \\
I1.2.20 & 7486494000 & 8996690000 & 6012521000 & -1000280995 & 2244817485 & -1943101031 & -177380554 & 7487192966 \\
I1.2.21 & 7101333000 & 8996693000 & 5627358000 & -1364056312 & 1881042673 & -1943101031 & -177381019 & 7102031457 \\
\addlinespace[1.7pt]
I1.2.22 & 6982314000 & 8996691000 & 5508338000 & -1727852928 & 1517246477 & -1943100552 & -177380054 & 6983014018 \\
I1.2.23 & 6574433000 & 8996687000 & 5100455000 & -2091643764 & 1153455934 & -1943100552 & -177379589 & 6575133394 \\
I1.2.24 & 6369110000 & 8996688000 & 4895131000 & -2452657046 & 792442792 & -1943101052 & -177379337 & 6369810347 \\
I1.2.25 & 6041558000 & 8996689000 & 4567577000 & -2455435533 & 789664342 & -1943101052 & -177379526 & 6042265246 \\
I1.2.26 & 5573500000 & 8996704000 & 4099517000 & -2816560019 & 428540357 & -1943101073 & -177379526 & 5574200515 \\
\addlinespace[1.7pt]
I1.2.27 & 5222565000 & 8996708000 & 3748580000 & -3102760510 & 142339863 & -1943101073 & -177379526 & 5223265497 \\
I1.2.28 & 5166591000 & 8996726000 & 3692605000 & -3180365176 & 64739243 & -1973676073 & -177379589 & 5167292311 \\
I1.2.29 & 4981398000 & 8996718000 & 3507413000 & -3180373026 & 64727774 & -1943101073 & -177379554 & 4982098353 \\
I1.2.3.10 & 1988364000 & 1002334000 & 2851832000 & -1093726036 & -4272442760 & 1016625528 & -546187752 & 1987943308 \\
I1.2.3.11 & 2016876000 & 1002411000 & 2851973000 & -1381297871 & -4560143924 & 1321944227 & -377454261 & 2016463038 \\
\addlinespace[1.7pt]
I1.2.3.12 & -230957000 & 1003125000 & 2236946000 & -2672532888 & -6447823801 & 813084817 & -1773869218 & -231454210 \\
I1.2.3.13 & 1510924000 & 1004620000 & 4291658000 & -3370512239 & -7861384512 & -1829833022 & -998549800 & 1511322418 \\
I1.2.3.14 & 901694000 & 965609000 & 4235638000 & -978543590 & -9026084716 & -2573582788 & -1237947034 & 902434745 \\
I1.2.3.15 & 1536621000 & 1042902000 & 5420517000 & -1033330938 & -9691879137 & -4768252525 & -1735118222 & 1537899523 \\
I1.2.3.16 & 1401025000 & 980669000 & 5210447000 & 231253394 & -9421735514 & -54348270991 & -4359668575 & 1402299553 \\
\addlinespace[1.7pt]
I1.2.3.17 & 1633789000 & 1030278000 & 5382753000 & 166773749 & -9138874604 & -5423083490 & -1540751338 & 1634978587 \\
I1.2.3.18 & 512401000 & 999852000 & 4670468000 & 227944640 & -8010094611 & -3946371598 & -1040598505 & 513624532 \\
I1.2.3.19 & 1556162000 & 1002522000 & 5714149000 & 227893718 & -8010138039 & -4739348540 & -1040580686 & 1557472040 \\
I1.2.3.3 & 4596615000 & 1001087000 & 8197116000 & 9063223007 & -1591679753 & -3406739710 & -1448461110 & 4597519826 \\
I1.2.3.4 & 4810291000 & 1000949000 & 6633923000 & 8102845613 & -2247615334 & -2472231124 & -399590964 & 4811021655 \\
\addlinespace[1.7pt]
I1.2.3.5 & 3929954000 & 1001374000 & 6678592000 & 6554591096 & -247556760 & -1594908909 & -1660876967 & 3930335635 \\
I1.2.3.6 & 3130173000 & 1001651000 & 4999159000 & 2465557691 & -1440663630 & 277056427 & -805580963 & 3130042609 \\
I1.2.3.7 & 2899013000 & 1001738000 & 4874386000 & 552473485 & -2559994729 & 3219006 & -1212349837 & 2899014186 \\
I1.2.3.8 & 2162630000 & 1001960000 & 2885511000 & 507951683 & -4076229783 & 1081226659 & -334089064 & 2162218844 \\
I1.2.3.9 & 1999199000 & 1002103000 & 3479436000 & -961887240 & -4120855141 & 715498447 & -1217977852 & 1998826769 \\
\addlinespace[1.7pt]
I1.2.30 & 4571619000 & 1004154000 & 3097625000 & 93500172 & 3338600948 & -1943085073 & -177372909 & 4215217346 \\
I1.2.31 & 1945253000 & 1003963000 & 470889000 & 93496431 & 3338597805 & -1588279073 & -177028839 & 1945896491 \\
I1.2.32 & 1945230000 & 1003948000 & 470864000 & 93493793 & 3338582999 & -1588280073 & 819809313 & 1945823982 \\
I1.2.4.10 & 1923169000 & 1002197000 & 2000898000 & -1069435453 & -3759518729 & 1401649074 & 106606519 & 1922658344 \\
I1.2.4.11 & 1741387000 & 1002274000 & 1809246000 & -1448293600 & -4117577011 & 1605142941 & -4741571 & 1740795846 \\
\addlinespace[1.7pt]
I1.2.4.12 & -64953000 & 1002988000 & 1443781000 & -2643924809 & -6761189124 & 502862828 & -591898668 & -65293010 \\
I1.2.4.13 & 1724600000 & 1004486000 & 3733727000 & -3318993518 & -9146545303 & -2324879727 & -91751419 & 1725050618 \\
I1.2.4.14 & 1115373000 & 965471000 & 3725045000 & -927432411 & -8486600236 & -3250262611 & -908187096 & 1116273374 \\
I1.2.4.15 & 1750302000 & 1042765000 & 4281856000 & -987226729 & -9157196200 & -3695187351 & -777287285 & 1751167032 \\
I1.2.4.16 & 1614709000 & 980532000 & 4035198000 & 277337728 & -8887170014 & -53015203963 & -3365327375 & 1615489164 \\
\addlinespace[1.7pt]
I1.2.4.17 & 1847475000 & 1030143000 & 4207506000 & 212860410 & -8604311498 & -4313445316 & -546399072 & 1848245025 \\
I1.2.4.18 & 726681000 & 999717000 & 3495227000 & 274027841 & -7475532390 & -2836715205 & -46234311 & 727484851 \\
I1.2.4.4 & 4255886000 & 1000802000 & 4601918000 & 6377807533 & -3668503813 & 800125806 & 84211487 & 4255496945 \\
I1.2.4.5 & 3407759000 & 1001218000 & 4780763000 & 2578475388 & 586215150 & 687298787 & -908431932 & 3407546174 \\
I1.2.4.6 & 3139301000 & 1001505000 & 3826225000 & 1797387348 & -1433594390 & 522330067 & -16526092 & 3138998538 \\
\addlinespace[1.7pt]
I1.2.4.7 & 2136066000 & 1001599000 & 2723332000 & 104227800 & -2170182951 & 1202860918 & 109573230 & 2135712867 \\
I1.2.4.8 & 2218185000 & 1001821000 & 1725842000 & 422251749 & -3772190384 & 1927328349 & 844922155 & 2217542622 \\
I1.2.4.9 & 1985335000 & 1001966000 & 2585988000 & -1047948927 & -4147681654 & 1220716860 & -287726671 & 1984990396 \\
I1.2.5.10 & 1430761000 & 1002633000 & 3242995000 & -1199693481 & -4275678210 & -888097401 & -852102616 & 1431102951 \\
I1.2.5.11 & 1459256000 & 1002711000 & 3461984000 & -2151998238 & -5207183385 & -1073323034 & -985584766 & 1459662201 \\
\addlinespace[1.7pt]
I1.2.5.12 & -177226000 & 1003426000 & 3266433000 & -3343522143 & -6920415456 & -2261178729 & -1703689701 & -176306755 \\
I1.2.5.13 & 1612347000 & 1004923000 & 5603728000 & -3352379252 & -7740768452 & -4984378065 & -1915526620 & 1613654399 \\
I1.2.5.14 & 1003122000 & 965907000 & 4930411000 & -960409600 & -7080312076 & -4097123979 & -2067352104 & 1004353724 \\
I1.2.5.15 & 1638054000 & 1043200000 & 5487228000 & -1020201919 & -7750902608 & -4578642772 & -1936463900 & 1639264948 \\
\end{scoretable}
\clearpage
\scoreheading{990}{1043}
\begin{scoretable}
I1.2.5.16 & 1502461000 & 980971000 & 5240562000 & 244357812 & -7480875737 & -53898656384 & -4524414505 & 1503585463 \\
I1.2.5.17 & 1735222000 & 1030582000 & 5412836000 & 179879930 & -7198018399 & -5196897737 & -1705478122 & 1753058943 \\
I1.2.5.18 & 613881000 & 1000166000 & 4700572000 & 241037327 & -6069241794 & -3720163532 & -1205722439 & 614292952 \\
I1.2.5.5 & 3005677000 & 1001647000 & 5608877000 & 2479874390 & 2639581540 & -92527791 & -1639903243 & 3005804185 \\
I1.2.5.6 & 2050423000 & 1001937000 & 4082441000 & 1242379394 & 59858504 & 150790803 & -1042305236 & 2050375822 \\
\addlinespace[1.7pt]
I1.2.5.7 & 1364779000 & 1002032000 & 3835698000 & 68387513 & -2337766194 & -309199614 & -1615011997 & 1365001715 \\
I1.2.5.8 & 1446884000 & 1002256000 & 2692788000 & 18609534 & -3052559452 & 621844482 & -117518243 & 1446813789 \\
I1.2.5.9 & 1440554000 & 1002401000 & 3529499000 & -1117225472 & -3067841378 & 101628888 & -1000214349 & 1440811787 \\
I1.2.6.10 & 1452104000 & 1002928000 & 2650027000 & -1865852459 & -6298219702 & -1566443238 & 495432406 & 1452646313 \\
I1.2.6.11 & 1480624000 & 1003004000 & 2668700000 & -2254755869 & -6666378518 & -1725609375 & 384060365 & 1481253935 \\
\addlinespace[1.7pt]
I1.2.6.12 & -155848000 & 1003720000 & 3137728000 & -3448409491 & -8381740425 & -3776227186 & -1448449620 & -154599171 \\
I1.2.6.13 & 1633721000 & 1005217000 & 4810382000 & -3424582176 & -9171754056 & -4829066196 & -995656539 & 1634871252 \\
I1.2.6.14 & 1024500000 & 966200000 & 4173640000 & -1032613466 & -8511296076 & -3891220009 & -1220652446 & 1025584740 \\
I1.2.6.15 & 1659433000 & 1043494000 & 4693864000 & -1092429964 & -9179452793 & -4336158208 & -1053173880 & 1660499245 \\
I1.2.6.16 & 1523839000 & 981267000 & 4447179000 & 172128997 & -8909428439 & -52712079842 & -3641510632 & 1524537881 \\
\addlinespace[1.7pt]
I1.2.6.17 & 1756597000 & 1030878000 & 4619460000 & 107647104 & -8626574167 & -4083137228 & -822588379 & 1757520956 \\
I1.2.6.6 & 1412752000 & 1002230000 & 2959508000 & 953674278 & -3777127152 & 391575122 & -49979256 & 1412814907 \\
I1.2.6.7 & 1386125000 & 1002325000 & 3636940000 & -5817957 & -5593473059 & -1278681670 & -709618002 & 1386597007 \\
I1.2.6.8 & 1468254000 & 1002549000 & 2516737000 & -280744154 & -6533414902 & -484012134 & 148474923 & 1468491858 \\
I1.2.6.9 & 1461922000 & 1002695000 & 3353446000 & -1507146208 & -6349111823 & -1212113128 & -69568735 & 1462611550 \\
\addlinespace[1.7pt]
I1.2.7.10 & 1425493000 & 1003023000 & 3418514000 & -2726722481 & -6190827570 & -3358709283 & -397462812 & 1426391923 \\
I1.2.7.11 & 1454012000 & 1003101000 & 3437168000 & -3111397566 & -6554728362 & -3419098090 & -508814855 & 1455005390 \\
I1.2.7.12 & -182457000 & 1003816000 & 3241590000 & -4403224694 & -8370692679 & -3707707555 & -1713315185 & -181151571 \\
I1.2.7.13 & 1607122000 & 1005312000 & 4950813000 & -4379233293 & -9158087602 & -4982185671 & -1297072527 & 1608358286 \\
I1.2.7.14 & 997897000 & 966296000 & 4277475000 & -1987264045 & -8497628799 & -4007761891 & -1484730003 & 998954800 \\
\addlinespace[1.7pt]
I1.2.7.15 & 1632828000 & 1043590000 & 4797686000 & -2047083247 & -9165787317 & -4116245711 & -1318383607 & 1633703719 \\
I1.2.7.7 & 1359510000 & 1002421000 & 3763441000 & -1163669929 & -5783011757 & -2365603924 & -332463026 & 1360326512 \\
I1.2.7.8 & 1441642000 & 1002644000 & 2620582000 & -1344831312 & -6629291881 & -1738155125 & 548268899 & 1442124613 \\
I1.2.7.9 & 1435310000 & 1002790000 & 4121928000 & -2713514308 & -6587270001 & -3234033145 & -962454345 & 1436371104 \\
I1.2.8.10 & 1507625000 & 1003247000 & 2275634000 & -2660789783 & -6792363997 & -2480289499 & 483296527 & 1508510454 \\
\addlinespace[1.7pt]
I1.2.8.11 & 1536146000 & 1003319000 & 2330873000 & -3133558945 & -7244333846 & -3169483660 & 240768455 & 1537027879 \\
I1.2.8.12 & -100321000 & 1004036000 & 2135281000 & -4452298462 & -9084785920 & -2690644369 & -869112888 & -99355442 \\
I1.2.8.13 & 1689256000 & 1005536000 & 3807934000 & -4428194090 & -9872063891 & -3866144782 & -416303699 & 1690155477 \\
I1.2.8.14 & 1080035000 & 966517000 & 3134599000 & -2036217227 & -9211606896 & -2448599943 & -604717758 & 1080729003 \\
I1.2.8.15 & 1714963000 & 1043813000 & 3654793000 & -2096039161 & -9879766594 & -1967824202 & -437602546 & 1715337124 \\
\addlinespace[1.7pt]
I1.2.8.8 & 1523775000 & 1002868000 & 2142344000 & -1763056409 & -7712537458 & -1429097030 & 632669623 & 1524316510 \\
I1.2.8.9 & 1517443000 & 1003013000 & 2979050000 & -2757306406 & -7296080952 & -2332799376 & -100978243 & 1518311307 \\
I1.2.9.10 & 1501292000 & 1003388000 & 3148927000 & -3980906812 & -6701775803 & -3821235671 & -576368387 & 1502433108 \\
I1.2.9.11 & 1529815000 & 1003469000 & 3167589000 & -4364841126 & -7064910750 & -3830064585 & -549177430 & 1530921521 \\
I1.2.9.12 & -106648000 & 1004181000 & 2971993000 & -5555908904 & -8777689149 & -3096220259 & -1751812714 & -105448341 \\
\addlinespace[1.7pt]
I1.2.9.13 & 1682925000 & 1005681000 & 4644644000 & -5531806905 & -9564970816 & -4247422497 & -1299003633 & 1684059155 \\
I1.2.9.14 & 1073700000 & 966663000 & 3971300000 & -3139830235 & -8904512405 & -2640219190 & -1487418584 & 1074367820 \\
I1.2.9.15 & 1708629000 & 1043958000 & 4491503000 & -3199651100 & -9572671606 & -1755937570 & -1320306530 & 1709069654 \\
I1.2.9.9 & 1511109000 & 1003157000 & 3815759000 & -3967853991 & -7098376195 & -3048457833 & -964410135 & 1512262453 \\
I1.3.10.10 & 1461998000 & 1004275000 & 3054942000 & -3945092532 & -5959748052 & -3521641739 & -759825963 & 1462764040 \\
\addlinespace[1.7pt]
I1.3.10.11 & 1490520000 & 1004351000 & 3073598000 & -4329189692 & -6323045516 & -3334090618 & -668565492 & 1491348021 \\
I1.3.10.12 & -145952000 & 1005066000 & 2877983000 & -5520293811 & -8035858707 & -2361337136 & -1873035950 & -145303002 \\
I1.3.10.13 & 1643621000 & 1006563000 & 4550631000 & -5496189574 & -8823140833 & -1030914483 & -1392977990 & 1644029032 \\
I1.3.11.11 & 1519040000 & 1004427000 & 3092250000 & -4713285164 & -6686341226 & -2766683833 & -717293662 & 1519866989 \\
I1.3.11.12 & -117433000 & 1005142000 & 2896633000 & -5904389356 & -8399154770 & -2523771029 & -1984384998 & -116870985 \\
\addlinespace[1.7pt]
I1.3.11.13 & 1672147000 & 1006641000 & 4569276000 & -5880286313 & -9186437969 & -1389480472 & -1531576633 & 1672377422 \\
I1.3.12.12 & -1753702000 & 1005859000 & 2701022000 & -7095495422 & -10111969360 & -1861958033 & -2617583183 & -1753345240 \\
I1.3.12.13 & 35894000 & 1007356000 & 4373687000 & -7071392270 & -10899252271 & -669871479 & -2736049874 & 35648966 \\
I1.3.19 & 7961884000 & 8997307000 & 7126803000 & -227973530 & 3313685393 & -2003206837 & -863600653 & 7962412721 \\
\end{scoretable}
\clearpage
\scoreheading{1044}{1097}
\begin{scoretable}
I1.3.20 & 7457002000 & 8997342000 & 6621918000 & -954213502 & 2587445922 & -2003206817 & -863600732 & 7457530219 \\
I1.3.21 & 7412795000 & 8997339000 & 6577706000 & -1317989083 & 2223670801 & -2003206817 & -863600014 & 7413323436 \\
I1.3.22 & 6952841000 & 8997340000 & 6117751000 & -1681782241 & 1859877893 & -2003206056 & -863598332 & 6953370854 \\
I1.3.23 & 6544946000 & 8997338000 & 5709854000 & -2045571451 & 1496088831 & -2003206317 & -863598796 & 6545483644 \\
I1.3.24 & 6339622000 & 8997338000 & 5504530000 & -2406583899 & 1135076571 & -2003206317 & -863598796 & 6340159809 \\
\addlinespace[1.7pt]
I1.3.25 & 6012068000 & 8997339000 & 5176973000 & -2409363113 & 1132297592 & -2003206317 & -863598606 & 6012607554 \\
I1.3.26 & 5544011000 & 8997354000 & 4708914000 & -2770494151 & 771166878 & -2003206296 & -863598678 & 5544541533 \\
I1.3.27 & 5193077000 & 8997357000 & 4357978000 & -3056694805 & 484966389 & -2003206296 & -863598606 & 5193608427 \\
I1.3.28 & 5137099000 & 8997375000 & 4302000000 & -3134298839 & 407365954 & -2033780733 & -863598655 & 5137630191 \\
I1.3.29 & 4951907000 & 8997367000 & 4116809000 & -3134298970 & 407362246 & -2003206296 & -863598578 & 4952443119 \\
\addlinespace[1.7pt]
I1.3.3.10 & 1301396000 & 1002985000 & 3406940000 & -1063643479 & -3945655891 & 471922081 & -1574007338 & 1301191905 \\
I1.3.3.11 & 1328343000 & 1003061000 & 3424026000 & -1441793798 & -4303741244 & 441825807 & -1121685234 & 1328056353 \\
I1.3.3.12 & -308139000 & 1003775000 & 3228417000 & -2633580839 & -7070250880 & 26792347 & -2272526177 & -308148398 \\
I1.3.3.13 & 1481428000 & 1005271000 & 5518380000 & -3324434668 & -9343907537 & -3138757457 & -1772375644 & 1482168255 \\
I1.3.3.14 & 872205000 & 966260000 & 5509707000 & -927445621 & -8678534489 & -4420006331 & -2471041888 & 873307444 \\
\addlinespace[1.7pt]
I1.3.3.15 & 1507133000 & 1043551000 & 6066520000 & -987237272 & -9349127495 & -4864934071 & -2457748004 & 1508248206 \\
I1.3.3.16 & 1371537000 & 981320000 & 5819850000 & 277324094 & -9079103211 & -54360588017 & -5046283749 & 1372719576 \\
I1.3.3.17 & 1604301000 & 1030931000 & 5992152000 & 212843767 & -8796242066 & -5247679276 & -2227364512 & 1605307281 \\
I1.3.3.18 & 482915000 & 1000505000 & 5279863000 & 274011707 & -7667464150 & -4006465862 & -1727196732 & 483971407 \\
I1.3.3.3 & 4567115000 & 1001738000 & 8529404000 & 10129890560 & 147220195 & -3189756548 & -2387868173 & 3472779370 \\
\addlinespace[1.7pt]
I1.3.3.4 & 4012716000 & 1001587000 & 6528522000 & 6831076704 & -2295043780 & -548619055 & -1391520191 & 4012523288 \\
I1.3.3.5 & 3208522000 & 1002010000 & 7031807000 & 2583867322 & -536561918 & -682992834 & -2755532007 & 3208493243 \\
I1.3.3.6 & 2896136000 & 1002292000 & 5655982000 & 1793368811 & -1622461663 & 718509589 & -1623538450 & 2895960255 \\
I1.3.3.7 & 1892888000 & 1002386000 & 4505988000 & 236609999 & -3036028237 & 312872323 & -1569060995 & 1892622289 \\
I1.3.3.8 & 1975013000 & 1002609000 & 3406622000 & 453105104 & -4249254970 & 575012789 & -671872557 & 1974550591 \\
\addlinespace[1.7pt]
I1.3.3.9 & 1689479000 & 1002753000 & 4494543000 & -1043182313 & -4334836396 & -111992198 & -1911232065 & 1689385089 \\
I1.3.30 & 4542128000 & 1004802000 & 3707028000 & 139570574 & 3681231521 & -2003200296 & -863599375 & 4186465212 \\
I1.3.31 & 1915758000 & 1004611000 & 1080290000 & 139566582 & 3681227690 & -1648385296 & 92084478 & 1916220401 \\
I1.3.4.10 & 1514513000 & 1002849000 & 2683023000 & -1371009975 & -5589702889 & 233156419 & -414183723 & 1514208294 \\
I1.3.4.11 & 1542032000 & 1002925000 & 2866101000 & -1757123182 & -5955016616 & -362803903 & -420465267 & 1541771780 \\
\addlinespace[1.7pt]
I1.3.4.12 & -94460000 & 1003641000 & 2670490000 & -2948668550 & -7668271723 & -1225423312 & -1230780885 & -94340959 \\
I1.3.4.13 & 1695108000 & 1005137000 & 5007788000 & -3273330680 & -8804429251 & -4284791896 & -1305728748 & 1695866681 \\
I1.3.4.14 & 1085886000 & 966123000 & 4334662000 & -881362799 & -8143972056 & -3273987063 & -1594643671 & 1086596436 \\
I1.3.4.15 & 1720817000 & 1043414000 & 4891277000 & -941154183 & -8814563310 & -3755295856 & -1463553467 & 1721512354 \\
I1.3.4.16 & 1585214000 & 981182000 & 4644597000 & 323408454 & -8544538468 & -53298738322 & -4051511076 & 1585899232 \\
\addlinespace[1.7pt]
I1.3.4.17 & 1817984000 & 1030795000 & 4816904000 & 258928852 & -8261678495 & -4138041060 & -1232576618 & 1818571238 \\
I1.3.4.18 & 697195000 & 1000370000 & 4104622000 & 320094660 & -7132902072 & -2896809428 & -732802121 & 697808571 \\
I1.3.4.4 & 3427216000 & 1001438000 & 4313311000 & 2659173235 & -4137525064 & 2277855931 & 299644495 & 3426258821 \\
I1.3.4.5 & 3088440000 & 1001862000 & 5648120000 & 2275228431 & 1377535094 & 194431805 & -1761144872 & 3088135270 \\
I1.3.4.6 & 2133182000 & 1002153000 & 3417418000 & 1273653030 & -1466835784 & 1413873847 & -500332678 & 2132517058 \\
\addlinespace[1.7pt]
I1.3.4.7 & 1451520000 & 1002249000 & 3243720000 & 150284362 & -3398578124 & 777729116 & -1137578931 & 1451104901 \\
I1.3.4.8 & 1529655000 & 1002472000 & 2096888000 & 100201493 & -4113676719 & 1334741754 & 355344593 & 1529083958 \\
I1.3.4.9 & 1570166000 & 1002616000 & 2980395000 & -1333851456 & -5568943214 & 403757293 & -527302537 & 1569946341 \\
I1.3.5.10 & 1401261000 & 1003285000 & 4052822000 & -1743644603 & -4523146048 & -1849296503 & -1074092806 & 1401701059 \\
I1.3.5.11 & 1429770000 & 1003361000 & 4071463000 & -2138830563 & -4897561319 & -2216135110 & -1185445842 & 1430260075 \\
\addlinespace[1.7pt]
I1.3.5.12 & -206709000 & 1004077000 & 4540494000 & -3330396040 & -6610835856 & -3711372952 & -3017967371 & -205688775 \\
I1.3.5.13 & 1582859000 & 1005572000 & 6213159000 & -3306287776 & -7400569958 & -5131663264 & -2565178006 & 1583986297 \\
I1.3.5.14 & 973639000 & 966558000 & 5576418000 & -914316790 & -6740112015 & -4193819484 & -2790173957 & 974679024 \\
I1.3.5.15 & 1608570000 & 1043851000 & 6096642000 & -974132919 & -7408271931 & -4638748276 & -2622695753 & 1609614728 \\
I1.3.5.16 & 1472974000 & 981622000 & 5849965000 & 290426019 & -7138247028 & -54182190742 & -5211032089 & 1473822002 \\
\addlinespace[1.7pt]
I1.3.5.17 & 1705736000 & 1031233000 & 6022239000 & 225948296 & -6855389173 & -5021493481 & -2392102846 & 1706621553 \\
I1.3.5.5 & 1999554000 & 1002293000 & 5393627000 & 1416424628 & 1520163271 & 385035993 & -2321397789 & 1999401850 \\
I1.3.5.6 & 1361884000 & 1002587000 & 4341272000 & 1072164105 & -2005746720 & 55526852 & -1703117102 & 1361766032 \\
I1.3.5.7 & 1335265000 & 1002683000 & 4878848000 & 113600847 & -3821162513 & -1381960123 & -2118272469 & 1335615632 \\
\end{scoretable}
\clearpage
\scoreheading{1098}{1151}
\begin{scoretable}
I1.3.5.8 & 1417395000 & 1002908000 & 3919515000 & -119586627 & -4719366543 & -928381829 & -1280163065 & 1417446372 \\
I1.3.5.9 & 1411067000 & 1003051000 & 4756227000 & -1389117843 & -4578192140 & -1676269945 & -1639092163 & 1411682065 \\
I1.3.6.10 & 1422621000 & 1003580000 & 3924099000 & -1825593417 & -5961454504 & -2846935361 & -818850723 & 1423302039 \\
I1.3.6.11 & 1451141000 & 1003656000 & 3942754000 & -2211307822 & -6326373626 & -3138065845 & -930206764 & 1451769705 \\
I1.3.6.12 & -185328000 & 1004372000 & 3747160000 & -3400966563 & -8040190564 & -3717109938 & -2134700005 & -184255277 \\
\addlinespace[1.7pt]
I1.3.6.13 & 1604240000 & 1005868000 & 5456390000 & -3378504970 & -8829117018 & -4925759700 & -1718463640 & 1605226832 \\
I1.3.6.14 & 995019000 & 966852000 & 4783061000 & -986535207 & -8168657881 & -3951339514 & -1906878864 & 995942693 \\
I1.3.6.15 & 1629950000 & 1044146000 & 5303278000 & -1046353356 & -8836815170 & -4396263712 & -1739407822 & 1630845118 \\
I1.3.6.6 & 1383250000 & 1002882000 & 4165058000 & 992373362 & -5267038579 & -1166792096 & -1153545660 & 1383480722 \\
I1.3.6.7 & 1356639000 & 1002978000 & 4269033000 & -116550377 & -5407646615 & -2176618608 & -753859935 & 1357038124 \\
\addlinespace[1.7pt]
I1.3.6.8 & 1438773000 & 1003203000 & 3490369000 & -358177147 & -6314394549 & -1986339965 & -237322331 & 1439100311 \\
I1.3.6.9 & 1432439000 & 1003348000 & 4627513000 & -1664717412 & -6210228963 & -2851119889 & -1383841489 & 1433221138 \\
I1.3.7.10 & 1396013000 & 1003677000 & 4064524000 & -2655951562 & -5825948387 & -3163803077 & -1120272913 & 1396987476 \\
I1.3.7.11 & 1424534000 & 1003753000 & 4083179000 & -3133120530 & -6282317847 & -3467773047 & -1231624956 & 1425545659 \\
I1.3.7.12 & -211939000 & 1004467000 & 3887581000 & -4357087676 & -8027993986 & -3655617857 & -2436111570 & -210768646 \\
\addlinespace[1.7pt]
I1.3.7.13 & 1577637000 & 1005963000 & 5560227000 & -4333156666 & -8815449140 & -4905147314 & -1983293628 & 1578702544 \\
I1.3.7.14 & 968412000 & 966947000 & 4886886000 & -1941184525 & -8154988938 & -2878492270 & -2171439120 & 969268549 \\
I1.3.7.15 & 1603341000 & 1044242000 & 5407090000 & -2001006178 & -8823148497 & -3076986959 & -2004602708 & 1603907599 \\
I1.3.7.7 & 1330026000 & 1003076000 & 5037511000 & -1382397780 & -5705281219 & -3795184321 & -1646747155 & 1330996940 \\
I1.3.7.8 & 1412160000 & 1003300000 & 3894636000 & -1563856721 & -6554209743 & -2796450156 & -765994551 & 1412875352 \\
\addlinespace[1.7pt]
I1.3.7.9 & 1405829000 & 1003444000 & 4732536000 & -2758839729 & -6338487263 & -3114364060 & -1649877407 & 1406833720 \\
I1.3.8.10 & 1478146000 & 1003898000 & 2921642000 & -2827139468 & -6662152453 & -2255238114 & -239506894 & 1478835684 \\
I1.3.8.11 & 1506667000 & 1003973000 & 2940315000 & -3214984630 & -7029198076 & -2781855778 & -445450966 & 1507388490 \\
I1.3.8.12 & -129803000 & 1004688000 & 2744696000 & -4406096142 & -8742021948 & -2705693951 & -1442117245 & -129219352 \\
I1.3.8.13 & 1659772000 & 1006186000 & 4417344000 & -4381996610 & -9529305348 & -2261215479 & -1102523120 & 1660425531 \\
\addlinespace[1.7pt]
I1.3.8.14 & 1050562000 & 967169000 & 3744018000 & -1990019152 & -8868847100 & 268740360 & -1290937180 & 1050714807 \\
I1.3.8.8 & 1494297000 & 1003523000 & 2788350000 & -1716707347 & -7371981214 & -1976819275 & -185303638 & 1494905997 \\
I1.3.8.9 & 1487965000 & 1003666000 & 3625062000 & -2817740610 & -7062407125 & -2574764489 & -823771305 & 1488640451 \\
I1.3.9.10 & 1471813000 & 1004041000 & 3758355000 & -3931926671 & -6356233163 & -3372852677 & -1260516244 & 1472683074 \\
I1.3.9.11 & 1500334000 & 1004121000 & 3777008000 & -4316035438 & -6719542412 & -3381681591 & -1235397156 & 1501266005 \\
\addlinespace[1.7pt]
I1.3.9.12 & -136130000 & 1004832000 & 3581409000 & -5507135984 & -8432355672 & -3169327895 & -2204093103 & -135296938 \\
I1.3.9.13 & 1653439000 & 1006332000 & 5254051000 & -5483035314 & -9219637476 & -2817382107 & -1895687114 & 1654056668 \\
I1.3.9.14 & 1044222000 & 967311000 & 4580714000 & -3091056296 & -8559180925 & -733169532 & -2173638310 & 1044456515 \\
I1.3.9.9 & 1481633000 & 1003806000 & 4461773000 & -3918778266 & -6752742588 & -3176467818 & -1687213493 & 1482499089 \\
I1.4.10.10 & 1675680000 & 1004139000 & 1879698000 & -3899007284 & -5425179264 & -1845981320 & 258451257 & 1675854010 \\
\addlinespace[1.7pt]
I1.4.10.11 & 1704202000 & 1004215000 & 1898346000 & -4283106659 & -5788479172 & -857715691 & 325827829 & 1704391883 \\
I1.4.10.12 & 67728000 & 1004932000 & 1702735000 & -5474212908 & -7501294004 & 1419974113 & -878642628 & 67181970 \\
I1.4.11.11 & 1732724000 & 1004291000 & 1916999000 & -4666448775 & -6151021570 & -674664533 & 333875491 & 1733145506 \\
I1.4.11.12 & 96249000 & 1005009000 & 1721380000 & -5858214304 & -7864495892 & 524037196 & -689884911 & 95341746 \\
I1.4.12.12 & 0 & 0 & 5000 & 0 & -3569 & 3560 & -2949 & -3 \\
\addlinespace[1.7pt]
I1.4.18 & 8832134000 & 8998479000 & 6608119000 & 180553237 & 4210691662 & -893022361 & 130830017 & 8832243625 \\
I1.4.19 & 7519793000 & 8997145000 & 5295785000 & -181888678 & 3848250040 & -893569309 & 130794006 & 7519903501 \\
I1.4.20 & 7533340000 & 8997216000 & 5309324000 & -908131258 & 3122008281 & -893566861 & 130796612 & 7533449992 \\
I1.4.21 & 7680601000 & 8997204000 & 5456581000 & -1271906708 & 2758233493 & -893568132 & 130797318 & 7680711484 \\
I1.4.22 & 7166518000 & 8997206000 & 4942494000 & -1635698526 & 2394442132 & -893567455 & 130798562 & 7166627998 \\
\addlinespace[1.7pt]
I1.4.23 & 6758621000 & 8997203000 & 4534593000 & -1999489746 & 2030651298 & -893564414 & 130799200 & 6758732702 \\
I1.4.24 & 6553298000 & 8997203000 & 4329268000 & -2360503789 & 1669637563 & -893567414 & 130800453 & 6553409561 \\
I1.4.25 & 6225746000 & 8997203000 & 4001715000 & -2363283113 & 1666858408 & -893565653 & 130798957 & 6225866120 \\
I1.4.26 & 5757687000 & 8997218000 & 3533653000 & -2724413566 & 1305728168 & -893567434 & 130799083 & 5757798626 \\
I1.4.27 & 5406752000 & 8997222000 & 3182717000 & -3010613275 & 1019528485 & -893565903 & 130799429 & 5406863603 \\
\addlinespace[1.7pt]
I1.4.28 & 5350775000 & 8997240000 & 3126739000 & -3088217112 & 941928063 & -924135341 & 130801492 & 5350886329 \\
I1.4.29 & 5165581000 & 8997232000 & 2941542000 & -3088209699 & 941932245 & -893556903 & 130805905 & 5165694614 \\
I1.4.30 & 4755797000 & 1004665000 & 2531720000 & 185656491 & 4215798205 & -893508903 & 1647902316 & 4681100898 \\
I1.4.4.10 & 1727175000 & 1002713000 & 1672203000 & -1646669260 & -5376987148 & -61203366 & 1079430767 & 1726965260 \\
\end{scoretable}
\clearpage
\scoreheading{1152}{1205}
\begin{scoretable}
I1.4.4.11 & 1755696000 & 1002790000 & 1718341000 & -2060251439 & -5769769532 & -345439362 & 940590046 & 1755514387 \\
I1.4.4.12 & 119217000 & 1003507000 & 2159902000 & -3251334278 & -7482561521 & -1814201481 & -846409902 & 119663512 \\
I1.4.4.13 & 1908788000 & 1005000000 & 3832636000 & -3227227414 & -8272311176 & -2832165946 & -411742858 & 1909145220 \\
I1.4.4.14 & 1299570000 & 965987000 & 3195818000 & -835255319 & -7611839445 & -2200729889 & -636642782 & 1299875272 \\
I1.4.4.15 & 1934501000 & 1043280000 & 3716041000 & -895071610 & -8280001835 & -2645657682 & -469166111 & 1934778449 \\
\addlinespace[1.7pt]
I1.4.4.16 & 1798902000 & 981055000 & 3469370000 & 369484113 & -8009976549 & -51965671294 & -3057523939 & 1799087312 \\
I1.4.4.17 & 2031675000 & 1030658000 & 3641660000 & 305013629 & -7727116479 & -3028402886 & -238573555 & 2031852987 \\
I1.4.4.4 & 3414365000 & 1001293000 & 3138551000 & 2703032390 & -231498836 & 4636527875 & 1526545522 & 3321435401 \\
I1.4.4.5 & 2325484000 & 1001723000 & 3621550000 & 1593649077 & 98379791 & 2587749028 & -102976577 & 2324375663 \\
I1.4.4.6 & 1687810000 & 1002017000 & 2558365000 & 1146848537 & -2881849149 & 1375056999 & 116548786 & 1687127672 \\
\addlinespace[1.7pt]
I1.4.4.7 & 1661194000 & 1002114000 & 2681795000 & 189129593 & -4696420795 & -55764137 & -148279321 & 1660768953 \\
I1.4.4.8 & 1743323000 & 1002337000 & 1539020000 & 140332234 & -5410235688 & 494652544 & 844303920 & 1742642785 \\
I1.4.4.9 & 1736988000 & 1002481000 & 2375628000 & -1312008669 & -5451871267 & 9303288 & 514417945 & 1736898170 \\
I1.4.5.10 & 1614926000 & 1003149000 & 3542218000 & -1709036652 & -4000084679 & -1336421391 & -707756082 & 1615344228 \\
I1.4.5.11 & 1643449000 & 1003227000 & 3560872000 & -2093234251 & -4363484126 & -2285260244 & -819109750 & 1643890397 \\
\addlinespace[1.7pt]
I1.4.5.12 & 6974000 & 1003943000 & 3401850000 & -3284092946 & -6078506148 & -2552324484 & -2060171251 & 7669329 \\
I1.4.5.13 & 1796542000 & 1005437000 & 5074507000 & -3260209224 & -6866009993 & -4058606090 & -1607363886 & 1797253435 \\
I1.4.5.14 & 1187324000 & 966422000 & 4401182000 & -868233544 & -6205550928 & -3084182310 & -1795778838 & 1187913982 \\
I1.4.5.15 & 1822253000 & 1043717000 & 4921389000 & -928054325 & -6873714493 & -3529110102 & -1628295064 & 1822879735 \\
I1.4.5.5 & 1554189000 & 1002157000 & 3980149000 & 1207111956 & -1669212016 & 1612009938 & -1290516188 & 1553522129 \\
\addlinespace[1.7pt]
I1.4.5.6 & 1575554000 & 1002453000 & 3783320000 & 1112267253 & -3302332084 & 230948963 & -1042583302 & 1575190605 \\
I1.4.5.7 & 1548945000 & 1002549000 & 3887799000 & -8184685 & -3454467075 & -1132418585 & -643407181 & 1549013112 \\
I1.4.5.8 & 1631077000 & 1002773000 & 3408890000 & -407334909 & -4518743214 & -1155617502 & -426625655 & 1631100781 \\
I1.4.5.9 & 1624747000 & 1002917000 & 4245639000 & -1528552384 & -4229255032 & -1629195599 & -1272757447 & 1625184724 \\
I1.4.6.10 & 1636304000 & 1003445000 & 2785449000 & -1781320834 & -5431152919 & -1768858973 & 138960598 & 1636645794 \\
\addlinespace[1.7pt]
I1.4.6.11 & 1664826000 & 1003521000 & 2804102000 & -2165395250 & -5794427723 & -2414197515 & 27604926 & 1665170169 \\
I1.4.6.12 & 28358000 & 1004238000 & 2608497000 & -3356530859 & -7507271488 & -1815009732 & -1176871315 & 28623424 \\
I1.4.6.13 & 1817921000 & 1005732000 & 4281141000 & -3332422310 & -8294551795 & -3396075202 & -724067950 & 1818335341 \\
I1.4.6.14 & 1208700000 & 966717000 & 3607814000 & -940452583 & -7634093908 & -1637978577 & -912483202 & 1208990703 \\
I1.4.6.15 & 1843630000 & 1044012000 & 4128040000 & -1000272676 & -8302252492 & -2270396162 & -745378545 & 1843867169 \\
\addlinespace[1.7pt]
I1.4.6.6 & 1596928000 & 1002749000 & 2989972000 & 762717496 & -5008319861 & -37791421 & 505351198 & 1596708209 \\
I1.4.6.7 & 1570322000 & 1002845000 & 3758447000 & -383020985 & -5185739827 & -1964806508 & -387523273 & 1570506201 \\
I1.4.6.8 & 1652456000 & 1003068000 & 2615575000 & -523140456 & -5993328844 & -1484318781 & 493221982 & 1652534354 \\
I1.4.6.9 & 1646124000 & 1003213000 & 3465965000 & -1628746379 & -5688228974 & -2025909154 & -403151175 & 1646475148 \\
I1.4.7.10 & 1609700000 & 1003543000 & 2889291000 & -2735912005 & -5417425511 & -1890532673 & -125888592 & 1610150095 \\
\addlinespace[1.7pt]
I1.4.7.11 & 1638221000 & 1003618000 & 2907944000 & -3120071892 & -5780785712 & -2565520520 & -237232266 & 1638610760 \\
I1.4.7.12 & 1747000 & 1004333000 & 2712349000 & -4311107159 & -7493529304 & -1659948357 & -1441715880 & 1841938 \\
I1.4.7.13 & 1791317000 & 1005828000 & 4384980000 & -4287071546 & -8280881559 & -927426343 & -988897938 & 1791397255 \\
I1.4.7.14 & 1182091000 & 966812000 & 3711634000 & -1895098995 & -7620424227 & 1369128471 & -1177313268 & 1181655557 \\
I1.4.7.7 & 1543712000 & 1002942000 & 3898867000 & -1336328225 & -5173182795 & -2233337416 & -688937465 & 1544237708 \\
\addlinespace[1.7pt]
I1.4.7.8 & 1625849000 & 1003166000 & 2755995000 & -1619703335 & -6121573772 & -1907136288 & 191823118 & 1626081688 \\
I1.4.7.9 & 1619516000 & 1003310000 & 3592701000 & -2722199014 & -5813363560 & -2465997657 & -690879093 & 1620069686 \\
I1.4.8.10 & 1691832000 & 1003765000 & 1746411000 & -2784776687 & -6131305731 & -1418562360 & 754887406 & 1692097082 \\
I1.4.8.11 & 1720355000 & 1003838000 & 1765187000 & -3168872001 & -6494603722 & -2026425845 & 548945702 & 1720664227 \\
I1.4.8.12 & 83881000 & 1004554000 & 1569453000 & -4359973052 & -8207419246 & 33596085 & -560933925 & 83606314 \\
\addlinespace[1.7pt]
I1.4.8.13 & 1873451000 & 1006051000 & 3242086000 & -4335873795 & -8994701306 & 696539257 & -108126452 & 1872762194 \\
I1.4.8.8 & 1707986000 & 1003388000 & 1613121000 & -1670419197 & -6837311846 & -1316552143 & 1072563158 & 1708163380 \\
I1.4.8.9 & 1701655000 & 1003531000 & 2449830000 & -2771613007 & -6527800710 & -2233388277 & 170625988 & 1701782860 \\
I1.4.9.10 & 1685498000 & 1003907000 & 2583114000 & -3885847939 & -5821670627 & -2394392051 & -268201166 & 1685731381 \\
I1.4.9.11 & 1714021000 & 1003983000 & 2601768000 & -4269948764 & -6184974064 & -2196605803 & -239168389 & 1714234583 \\
\addlinespace[1.7pt]
I1.4.9.12 & 77553000 & 1004698000 & 2406161000 & -5461049641 & -7897789596 & 191116596 & -1443635409 & 77114170 \\
I1.4.9.13 & 1867116000 & 1006197000 & 4078793000 & -5364184070 & -8612303919 & -381625107 & -990827044 & 1866522706 \\
I1.4.9.9 & 1695322000 & 1003674000 & 3286540000 & -3872689558 & -6218171725 & -2715894709 & -692816555 & 1695701333 \\
I1.5.18 & 8913223000 & 8999504000 & 8006811000 & 147575476 & 5616983912 & -1777008782 & -1028337541 & 8913682937 \\
\end{scoretable}
\clearpage
\scoreheading{1206}{1259}
\begin{scoretable}
I1.5.19 & 7407504000 & 8996395000 & 6501098000 & -214868536 & 5254540038 & -1777020282 & -1028340194 & 7407961298 \\
I1.5.20 & 7953515000 & 8997665000 & 7047101000 & -941109379 & 4528299571 & -1777019813 & -1028338646 & 7953975655 \\
I1.5.21 & 7568350000 & 8997641000 & 6661934000 & -1304885875 & 4164523431 & -1777020553 & -1028337222 & 7568811585 \\
I1.5.22 & 7054266000 & 8997643000 & 6147847000 & -1668676943 & 3800732709 & -1777020292 & -1028336722 & 7054728167 \\
I1.5.23 & 6646368000 & 8997640000 & 5739947000 & -2032469030 & 3436940828 & -1777021282 & -1028336258 & 6646831162 \\
\addlinespace[1.7pt]
I1.5.24 & 6441047000 & 8997640000 & 5534625000 & -2393484275 & 3075925675 & -1777021282 & -1028334875 & 6441509096 \\
I1.5.25 & 6113495000 & 8997641000 & 5207072000 & -2396263232 & 3073146721 & -1777021282 & -1028335875 & 6113964952 \\
I1.5.26 & 5645434000 & 8997655000 & 4739011000 & -2757390471 & 2712019503 & -1777021324 & -1028336375 & 5645896384 \\
I1.5.27 & 5294497000 & 8997659000 & 4388075000 & -3043590595 & 2425819509 & -1777021324 & -1028336447 & 5294959453 \\
I1.5.28 & 5238521000 & 8997677000 & 4332099000 & -3121194322 & 2348219102 & -1807583667 & -1028336575 & 5238983535 \\
\addlinespace[1.7pt]
I1.5.5.10 & 1502678000 & 1003586000 & 4784177000 & -1742093581 & -2596325942 & -2230477193 & -1903480080 & 1503496974 \\
I1.5.5.11 & 1531202000 & 1003664000 & 4802836000 & -2126193890 & -2959626431 & -3403287760 & -1937862453 & 1531954773 \\
I1.5.5.12 & -105271000 & 1004381000 & 4607219000 & -3317247217 & -4672390804 & -3051490126 & -3219306791 & -104705303 \\
I1.5.5.13 & 1684297000 & 1005874000 & 6279878000 & -3293191284 & -5459721568 & -4200060556 & -2766498426 & 1685170879 \\
I1.5.5.14 & 1075075000 & 966858000 & 5606539000 & -901213942 & -4799263446 & -2619591620 & -2954913377 & 1075852137 \\
\addlinespace[1.7pt]
I1.5.5.15 & 1710002000 & 1044154000 & 6126744000 & -961035722 & -5467425686 & -3191821377 & -2787806357 & 1710711138 \\
I1.5.5.5 & 1441930000 & 1002595000 & 5782059000 & 1153679671 & -465322770 & -243885208 & -3085009443 & 1441882812 \\
I1.5.5.6 & 1463309000 & 1002892000 & 4988917000 & 859369881 & -2144108463 & -1340734460 & -1537288444 & 1463291164 \\
I1.5.5.7 & 1436696000 & 1002986000 & 5757174000 & -224085856 & -2231204699 & -2997488849 & -2429956748 & 1437349284 \\
I1.5.5.8 & 1518832000 & 1003208000 & 4614349000 & -495164580 & -3169761072 & -2487958269 & -1454025451 & 1519306748 \\
\addlinespace[1.7pt]
I1.5.5.9 & 1512499000 & 1003353000 & 5487595000 & -1505238080 & -2769127678 & -3231886473 & -2468483264 & 1513232747 \\
I1.5.6.10 & 1524061000 & 1003884000 & 3990825000 & -1814304369 & -4024865872 & -3065758926 & -1020190853 & 1524642984 \\
I1.5.6.11 & 1552582000 & 1003959000 & 4009479000 & -2198403914 & -4388165473 & -3417768359 & -1131541472 & 1553199586 \\
I1.5.6.12 & -83887000 & 1004678000 & 3813860000 & -3389503914 & -6100972141 & -2103113766 & -2108079520 & -83810994 \\
I1.5.6.13 & 1705677000 & 1006171000 & 5486509000 & -3365400918 & -6888259202 & -2052925448 & -1883202608 & 1705806272 \\
\addlinespace[1.7pt]
I1.5.6.14 & 1096449000 & 967154000 & 4813162000 & -973431219 & -6227803580 & -48410489 & -2071615860 & 1096380902 \\
I1.5.6.6 & 1484687000 & 1003187000 & 4859985000 & 626807486 & -3732772879 & -1761192086 & -1281823945 & 1485172453 \\
I1.5.6.7 & 1458079000 & 1003283000 & 5000408000 & -458265083 & -3824167498 & -3337945747 & -1583238931 & 1458682068 \\
I1.5.6.8 & 1540211000 & 1003506000 & 3857533000 & -653195331 & -4684115442 & -3242206176 & -702483405 & 1540573144 \\
I1.5.6.9 & 1533881000 & 1003650000 & 4694242000 & -1801126315 & -4421339247 & -3894808478 & -1585188169 & 1534584897 \\
\addlinespace[1.7pt]
I1.5.7.10 & 1497452000 & 1003980000 & 4094650000 & -2768870739 & -4011112822 & -1969788875 & -1285024586 & 1497758833 \\
I1.5.7.11 & 1525973000 & 1004055000 & 4113303000 & -3153051915 & -4374494368 & -2171878863 & -1396370206 & 1526212168 \\
I1.5.7.12 & -110502000 & 1004773000 & 3917693000 & -4344160066 & -6087310125 & -584225397 & -2584606958 & -111014609 \\
I1.5.7.13 & 1679068000 & 1006268000 & 5590331000 & -4318842983 & -6873381876 & -518943802 & -2148032139 & 1678486298 \\
I1.5.7.7 & 1431471000 & 1003380000 & 5104241000 & -1605897582 & -4003521580 & -3092681617 & -1848082665 & 1432235151 \\
\addlinespace[1.7pt]
I1.5.7.8 & 1513605000 & 1003603000 & 3961366000 & -1654720753 & -4717321602 & -2823528321 & -967312140 & 1514069943 \\
I1.5.7.9 & 1507271000 & 1003747000 & 4798072000 & -2755748016 & -4407642678 & -3438587987 & -1850018630 & 1507866471 \\
I1.5.8.10 & 1579583000 & 1004201000 & 2951766000 & -2651838051 & -4559097242 & -647043786 & -404249645 & 1579412146 \\
I1.5.8.11 & 1608105000 & 1004278000 & 2970537000 & -3020542751 & -4907002541 & -150461499 & -537487472 & 1607688171 \\
I1.5.8.12 & 0 & 0 & 10000 & 0 & -7138 & 7120 & -5898 & -6 \\
\addlinespace[1.7pt]
I1.5.8.8 & 1595740000 & 1003825000 & 2818486000 & -1703516592 & -5431140379 & -2004718095 & -350042306 & 1595941799 \\
I1.5.8.9 & 1589405000 & 1003968000 & 3655188000 & -2804591932 & -5121510623 & -2326987691 & -988513606 & 1589469858 \\
I1.5.9.10 & 1573249000 & 1004345000 & 3788472000 & -3587080821 & -4083633439 & -1984092999 & -1071032861 & 1572774469 \\
I1.5.9.9 & 1583070000 & 1004111000 & 4491895000 & -3905667982 & -4811880885 & -2465901951 & -1851950186 & 1583066485 \\
I1.6.17 & 12374020000 & 10988989000 & 10243764000 & 9399373 & 3054884919 & -2636617346 & -416322966 & 12374279941 \\
\addlinespace[1.7pt]
I1.6.18 & 8847691000 & 8998257000 & 7126540000 & 75458592 & 4188541616 & -1534533218 & -145042432 & 8848002122 \\
I1.6.19 & 7602666000 & 8997544000 & 5881515000 & -287056501 & 3826026574 & -1534532072 & -145043917 & 7602978191 \\
I1.6.20 & 7974898000 & 8997969000 & 6253742000 & -1013311572 & 3099771291 & -1534534489 & -145042148 & 7975211005 \\
I1.6.21 & 7589729000 & 8997938000 & 5868571000 & -1377120389 & 2735962452 & -1534534489 & -145042841 & 7590041367 \\
I1.6.22 & 7075644000 & 8997939000 & 5354483000 & -1740924995 & 2372157790 & -1534535437 & -145043072 & 7075959410 \\
\addlinespace[1.7pt]
I1.6.23 & 6667746000 & 8997936000 & 4946584000 & -2104719259 & 2008363295 & -1534536760 & -145042072 & 6668060353 \\
I1.6.24 & 6462425000 & 8997936000 & 4741263000 & -2465735945 & 1647346487 & -1534536760 & -145043057 & 6462738151 \\
I1.6.25 & 6134872000 & 8997937000 & 4413712000 & -2468516526 & 1644565907 & -1534536760 & -145043057 & 6135194372 \\
I1.6.26 & 5666813000 & 8997951000 & 3945653000 & -2829653268 & 1283429066 & -1534536760 & -145043057 & 5667126100 \\
\end{scoretable}
\clearpage
\scoreheading{1260}{1313}
\begin{scoretable}
I1.6.6.10 & 1545439000 & 1004180000 & 3197463000 & -1886437352 & -5453326926 & -1685185583 & -136895291 & 1545133485 \\
I1.6.6.11 & 1573961000 & 1004256000 & 3216127000 & -2270412013 & -5816502192 & -2314708340 & -171295411 & 1573397197 \\
I1.6.6.12 & -62508000 & 1004974000 & 3020499000 & -3461730971 & -7529528041 & 18318036 & -1147828199 & -63785490 \\
I1.6.6.13 & 1727055000 & 1006469000 & 4693136000 & -3437611705 & -8316797889 & 623390923 & -999909791 & 1726051616 \\
I1.6.6.6 & 1506071000 & 1003483000 & 4103218000 & 406857111 & -5283692595 & -1553810712 & 4102843 & 1505963555 \\
\addlinespace[1.7pt]
I1.6.6.7 & 1479462000 & 1003580000 & 4207058000 & -723491482 & -5445723731 & -3777661543 & -129229487 & 1479969998 \\
I1.6.6.8 & 1561596000 & 1003802000 & 3064190000 & -772293842 & -6159541333 & -3071103446 & 299497508 & 1561568830 \\
I1.6.6.9 & 1555264000 & 1003946000 & 3900885000 & -1873156645 & -5849697813 & -3575238723 & -701891015 & 1555160972 \\
I1.6.7.10 & 1518829000 & 1004277000 & 3301281000 & -2814459793 & -5413030466 & 1213752718 & -401726732 & 1518107340 \\
I1.6.7.11 & 1547349000 & 1004352000 & 3319938000 & -3103963551 & -5681734918 & 1247616247 & -513072358 & 1546649554 \\
\addlinespace[1.7pt]
I1.6.7.12 & 0 & 0 & 10000 & 0 & -7138 & 7120 & -5898 & -6 \\
I1.6.7.7 & 1452850000 & 1003676000 & 4310877000 & -1677407547 & -5431319328 & -1938253299 & -63702260 & 1453096680 \\
I1.6.7.8 & 1534982000 & 1003900000 & 3167996000 & -1726941543 & -6145869251 & -351137577 & -84016974 & 1534692902 \\
I1.6.7.9 & 1528650000 & 1004043000 & 4004701000 & -2828018792 & -5836240911 & -764744641 & -966720184 & 1528073558 \\
I1.6.8.8 & 0 & 0 & 4000 & 0 & -2855 & 2848 & -2359 & -3 \\
\addlinespace[1.7pt]
I1.7.15 & 13427337000 & 12983269000 & 11599048000 & -2140595267 & 2520394760 & -1705025713 & -323726478 & 13427740467 \\
I1.7.16 & 12940575000 & 11014697000 & 11001206000 & -879011214 & 2787449115 & -51829603952 & -3728955886 & 12940937557 \\
I1.7.17 & 12344648000 & 10986653000 & 10344827000 & -942832499 & 3070970654 & -2892337544 & -910041517 & 12344997761 \\
I1.7.18 & 8221306000 & 8997974000 & 6630589000 & -878825094 & 4202575519 & -1580637694 & -409874277 & 8221699445 \\
I1.7.19 & 7652010000 & 8997778000 & 6061285000 & -1241474550 & 3839925759 & -1629957714 & -409873250 & 7652405766 \\
\addlinespace[1.7pt]
I1.7.20 & 7948285000 & 8998064000 & 6357553000 & -1967870702 & 3113529096 & -1651066714 & -409869073 & 7948682803 \\
I1.7.21 & 7563119000 & 8998033000 & 5972383000 & -2331862572 & 2749537064 & -1651065954 & -409868891 & 7563516804 \\
I1.7.22 & 7049036000 & 8998034000 & 5458298000 & -2695803960 & 2385595337 & -1651070235 & -409867375 & 7049435281 \\
I1.7.23 & 6641137000 & 8998031000 & 5050399000 & -3059600754 & 2021798474 & -1651070235 & -409867375 & 6641536847 \\
I1.7.24 & 6435814000 & 8998031000 & 4845077000 & -3420619060 & 1660779955 & -1651070235 & -409869186 & 6436212839 \\
\addlinespace[1.7pt]
I1.7.25 & 6108260000 & 8998031000 & 4517524000 & -3423399209 & 1657999661 & -1651069944 & -409870750 & 6108665523 \\
I1.7.7.7 & 1426235000 & 1003772000 & 4414690000 & -2632787482 & -5418380495 & -1071049853 & -498107090 & 1425462242 \\
I1.7.7.8 & 0 & 0 & 4000 & 0 & -2855 & 2848 & -2359 & -3 \\
I1.8.15 & 13509535000 & 12983491000 & 10456234000 & -2189395081 & 1806574707 & -1451576834 & -66688409 & 13509655379 \\
I1.8.16 & 13117675000 & 11015067000 & 9953299000 & -927822915 & 2073617182 & -50771590446 & -2848189082 & 13117702404 \\
\addlinespace[1.7pt]
I1.8.17 & 10923191000 & 10986879000 & 7698357000 & -991631828 & 2357151170 & -1834324038 & -29266934 & 10939898562 \\
I1.8.18 & 8140299000 & 8998193000 & 5324567000 & -927616847 & 3488763669 & -593056135 & 470898305 & 8140354432 \\
I1.8.19 & 7755086000 & 8998139000 & 4939343000 & -1290263889 & 3126117212 & -592885208 & 470898575 & 7755143353 \\
I1.8.20 & 8030411000 & 8998286000 & 5214667000 & -2016720343 & 2399660885 & -593056448 & 470899541 & 8030467612 \\
I1.8.21 & 7645251000 & 8998255000 & 4829504000 & -2380781989 & 2035599363 & -593056448 & 470898469 & 7645307731 \\
\addlinespace[1.7pt]
I1.8.22 & 7131166000 & 8998256000 & 4315419000 & -2744614351 & 1671766911 & -593056490 & 470899333 & 7131224082 \\
I1.8.23 & 6723266000 & 8998253000 & 3907520000 & -3108564090 & 1307817277 & -593056729 & 470899333 & 6723323442 \\
I1.9.15 & 13503199000 & 12983635000 & 11292933000 & -3223485715 & 2183191538 & -2051401814 & -1142924318 & 13503546054 \\
I1.9.16 & 13016277000 & 11014926000 & 10694934000 & -2028174601 & 2383972275 & -51371415425 & -3730891672 & 13016538839 \\
I1.9.17 & 10916861000 & 10987218000 & 8535063000 & -2092904250 & 2666585409 & -2434149018 & -911970446 & 10917096892 \\
\addlinespace[1.7pt]
I1.9.18 & 8133964000 & 8998340000 & 6161266000 & -2023676466 & 3803411031 & -1192880667 & -411804179 & 8134246859 \\
I1.9.19 & 8010284000 & 8998503000 & 6037580000 & -2388856618 & 3438231112 & -836915761 & -411803292 & 8010471060 \\
I1.9.20 & 8024071000 & 8998432000 & 6051360000 & -3117849318 & 2709238295 & -1192879938 & -411801561 & 8024355745 \\
I1.9.21 & 7638916000 & 8998400000 & 5666202000 & -3484370990 & 2342716594 & -1192880709 & -411800096 & 7639200741 \\
I1.9.22 & 7124832000 & 8998402000 & 5152118000 & -3848175921 & 1978911645 & -1192881709 & -411802151 & 7125117206 \\
\addlinespace[1.7pt]
I1.9.23 & 6716931000 & 8998399000 & 4744219000 & -4214664788 & 1612422776 & -1192881709 & -411802151 & 6717216526 \\
J0.0 & 120003955000 & 120000093000 & 120038704000 & 119960296358 & -406161657945 & -25477914805 & 195792870410 & 119970604990 \\
J0.0.0 & 169645000 & 209000 & 45040000 & 546339115 & -456986053856 & 99963744567 & 145823145176 & 60169824609 \\
J0.0.1 & 81378000 & 1000 & 122826000 & 115055847 & -457479747310 & -219132939 & 116407154327 & 81622265 \\
J0.0.2 & 81222000 & 34000 & 85156000 & 72389481 & 60009755320 & 4298011 & 6430463330 & -59918775622 \\
\addlinespace[1.7pt]
J0.1 & 120005288000 & 120000115000 & 119887775000 & 119965877215 & 111219292798 & -25351628155 & -22899714976 & 59971743035 \\
J0.10 & 120011289000 & 119999871000 & 120097625000 & 120041883915 & -406090132277 & -25509192466 & 109704047105 & 179977954277 \\
J0.11 & 120008528000 & 119999845000 & 119938998000 & 120026055022 & -346224291860 & 174622021920 & 10314012453 & 119975149861 \\
J0.12 & 120099505000 & 119999746000 & 120158926000 & 120004561510 & -286267716138 & 174521533511 & 75657646419 & 120066144905 \\
\end{scoretable}
\clearpage
\scoreheading{1314}{1367}
\begin{scoretable}
J0.13 & 119980394000 & 119999528000 & 120147036000 & 120002584822 & -406046496853 & -25597593215 & 110861823072 & 179947088452 \\
J0.14 & 120011084000 & 120001008000 & 120031383000 & 119998356381 & 111337045025 & -25477749233 & -70115489617 & 59977580392 \\
J0.15 & 119989754000 & 119998526000 & 120126843000 & 120041749472 & -346047648097 & -25558319780 & 164419628424 & 119956433917 \\
J0.16 & 120002549000 & 120000155000 & 120231889000 & 120001168286 & -286011018671 & -25644861399 & -45148559197 & 59969254091 \\
J0.17 & 120003219000 & 119999343000 & 120119054000 & 120044555639 & 111441209498 & 174463760798 & 37281530700 & 179969738336 \\
\addlinespace[1.7pt]
J0.2 & 120013358000 & 119999995000 & 120324824000 & 119989357134 & -345951464814 & 174272940169 & 94776307926 & 119980090847 \\
J0.3 & 120015828000 & 119999877000 & 120089416000 & 119976509981 & -346158270963 & 174493753965 & 10187167892 & 59982487487 \\
J0.4 & 120005133000 & 119999925000 & 119978807000 & 119975393375 & -346163101147 & -25429840864 & 116233187266 & 119971769153 \\
J0.5 & 120014790000 & 119999805000 & 119885125000 & 119980543753 & -286310328968 & -25344502334 & 50602555377 & 59981397373 \\
J0.6 & 120028590000 & 119999743000 & 120219924000 & 119992296437 & -346037328670 & -25625706000 & -26240600242 & 119995289637 \\
\addlinespace[1.7pt]
J0.7 & 120000443000 & 119999874000 & 119896689000 & 120078860622 & 111260130576 & -25336312067 & 24685762869 & 119966900547 \\
J0.8 & 120004079000 & 119999855000 & 120098150000 & 120093793518 & -286036270230 & 174490904101 & 75360352223 & 119970746536 \\
J0.9 & 120005951000 & 119999875000 & 119763804000 & 120039528384 & -406341778418 & -25227301895 & 49999998608 & 59972523354 \\
L.0.0.0.10 & 3671082000 & 23983108000 & 4695314000 & -16012738645 & -5481311894 & -5500354723 & -3431111170 & 3672607379 \\
L.0.0.0.11 & 3598022000 & 23983205000 & 5247801000 & -16048971371 & -5423597366 & -6126854542 & -2443644442 & 3599756694 \\
\addlinespace[1.7pt]
L.0.0.0.5 & 9094539000 & 23981074000 & 4322289000 & -18731557264 & -715503800 & 18250420321 & 761506704 & 9085363995 \\
L.0.0.0.6 & 9683274000 & 23982003000 & 6711520000 & -18109541008 & -986197860 & -487560150 & -2488683502 & 9681948360 \\
L.0.0.0.7 & 7421083000 & 23983114000 & 6513919000 & -19630391384 & 2001801720 & -7568725738 & -1240734130 & 11450601349 \\
L.0.0.0.8 & 2670176000 & 23982982000 & 3138140000 & -17710401497 & 3924654998 & -9310284893 & -4330942741 & 2671383207 \\
L.0.0.0.9 & 3598445000 & 23983308000 & 4557686000 & -17664600102 & -3592948776 & -9272086915 & -2413523884 & 3599883690 \\
\addlinespace[1.7pt]
L.0.0.1.10 & 6779120000 & 23983162000 & 7789048000 & -4157880835 & 8385984181 & -5343354885 & -4481067657 & 6780472203 \\
L.0.0.1.11 & 6714192000 & 23982924000 & 8564545000 & -4139261799 & 9108578511 & -8789735784 & -4211180533 & 6717020383 \\
L.0.0.1.5 & 11517451000 & 23981109000 & 6180368000 & 8091890860 & 28940534475 & -9152757293 & -1128110739 & 11520725193 \\
L.0.0.1.6 & 11038721000 & 23981990000 & 10062444000 & -3052462250 & 12828169158 & -5159672221 & -3445583539 & 11040592874 \\
L.0.0.1.7 & 7329973000 & 23983144000 & 6324962000 & -7112925622 & 11759934512 & -10031118354 & -1708234285 & 7332298413 \\
\addlinespace[1.7pt]
L.0.0.1.8 & 7265569000 & 23983056000 & 8391308000 & -5247595566 & 10748132799 & -9206960908 & -3924686386 & 7268176702 \\
L.0.0.1.9 & 8033435000 & 23983381000 & 9296985000 & -4726727736 & 8866864740 & -13479599783 & -3012204389 & 8035984439 \\
L.0.0.2.4 & 12172106000 & 23978681000 & 7473956000 & 28023186192 & 41452484678 & -5563679138 & -44718192 & 12173084195 \\
L.0.0.2.5 & 10167501000 & 23981021000 & 7386909000 & 26728189191 & 48404133011 & -6219694497 & -3057044140 & 10170031440 \\
L.0.0.2.6 & 9584743000 & 23981931000 & 10166482000 & 28493773173 & 49325586735 & -6841373965 & -2479801425 & 9587792109 \\
\addlinespace[1.7pt]
L.0.0.3.3 & 12493147000 & 23978673000 & 7207488000 & 30455713982 & 43477596975 & -4175323688 & -84857926 & 12492633962 \\
L.0.0.3.4 & 11538210000 & 23978635000 & 9751479000 & 26519121355 & 45022525059 & -8012941884 & -4057806871 & 11540948798 \\
L.0.1.1.10 & 9429737000 & 23982876000 & 10539733000 & 4444951033 & 15100233300 & -9909774972 & -4850951226 & 9432690466 \\
L.0.1.1.5 & 12393911000 & 23981095000 & 6491250000 & 20325572551 & 42800890332 & -4223526850 & -1647141991 & 12395566986 \\
L.0.1.1.6 & 11949277000 & 23981975000 & 12169211000 & -1258224178 & 18488297980 & -13780161433 & -3645879499 & 11952407524 \\
\addlinespace[1.7pt]
L.0.1.1.7 & 10868993000 & 23983147000 & 9915007000 & 2216499731 & 16325198616 & -10802564758 & -2950858758 & 10871451181 \\
L.0.1.1.8 & 9597809000 & 23983095000 & 10850600000 & 4386317995 & 15060410031 & -8895097684 & -3600879572 & 9600639998 \\
L.0.1.1.9 & 9587695000 & 23983090000 & 10807033000 & 4721127679 & 15451220833 & -2991913744 & -3428132353 & 9587668826 \\
L.0.1.2.4 & 13732509000 & 23978696000 & 8468155000 & 38713872930 & 54031805670 & -9379021827 & -1540820533 & 13734028766 \\
L.0.1.2.5 & 11038812000 & 23981000000 & 9184310000 & 38132512779 & 60402433011 & -10084218301 & -3228485708 & 11041773462 \\
\addlinespace[1.7pt]
L.0.1.2.6 & 11303357000 & 23981931000 & 11894048000 & 33557225329 & 53404323085 & -8072009533 & -2612638433 & 11306622425 \\
L.0.1.3.3 & 15580458000 & 23978696000 & 9729048000 & 44385230377 & 59210052946 & -2737674260 & -866124088 & 15581170017 \\
L.0.1.3.4 & 13236618000 & 23978636000 & 11959026000 & 36139433721 & 56374306936 & -12380019151 & -4749824675 & 13239658990 \\
L.0.10.15 & -1548867000 & -2479000 & -914143000 & -4682801408 & -2845560428 & -987920840 & -506421338 & -1548513898 \\
L.0.10.16 & -1548764000 & -2416000 & -864088000 & -2930956675 & 124079765 & -2085564354 & -968787646 & -1547666831 \\
\addlinespace[1.7pt]
L.0.10.17 & -21000 & -1082000 & 684734000 & -3425464750 & -367457746 & -2024358938 & -966686199 & 928234 \\
L.0.11.14 & -1317470000 & -2374000 & 2969753000 & -4101523727 & -4012622457 & -3385717147 & -2415785231 & -1316476487 \\
L.0.11.15 & -1549061000 & -2379000 & -959955000 & -4710964021 & -2596335556 & -1317845365 & -265443873 & -1548675632 \\
L.0.11.16 & -30000 & -157000 & 704797000 & -2959177862 & 111255450 & -2416622354 & -778334431 & 1050765 \\
L.0.11.17 & -18000 & -19000 & 704866000 & -3454589909 & -380872279 & -2355418891 & -758762617 & 928218 \\
\addlinespace[1.7pt]
L.0.12.14 & -1622437000 & -1649000 & 2662941000 & -4801551298 & -4672285682 & -3334260051 & -2314149841 & -1621666104 \\
L.0.13.13 & -616326000 & -12000 & 4239003000 & -7295873475 & -2974107736 & -2802126227 & -2934315343 & -615595496 \\
L.0.2.2.3 & 12354535000 & 23978779000 & 7124428000 & 39327673758 & 55370923255 & -993812249 & -285333754 & 12354217929 \\
L.0.2.2.4 & 11681029000 & 23978564000 & 7511274000 & 43883819009 & 60947339848 & -3409296178 & -2259526029 & 11681989781 \\
\end{scoretable}
\clearpage
\scoreheading{1368}{1421}
\begin{scoretable}
L.0.3.18 & -2511857000 & -10111000 & 1596037000 & -5065526 & -751242312 & -2162725220 & -3091113308 & -2510654304 \\
L.0.4.18 & -2511263000 & -10109000 & -350392000 & -1153726 & -713993912 & 266757696 & -1656826298 & -2511142721 \\
L.0.5.17 & -2162053000 & -4937000 & 1343366000 & -516192888 & -1702896524 & -949569096 & -2441213917 & -2572275623 \\
L.0.5.18 & -1564731000 & -4280000 & -1035748000 & -7960391 & 2346330389 & 181951411 & -567776531 & -1564629930 \\
L.0.6.16 & -2126993000 & -3796000 & 2488826000 & -20050796 & -2216327789 & -2186478558 & -2891929540 & -2125628335 \\
\addlinespace[1.7pt]
L.0.6.17 & -2315983000 & -3810000 & 199771000 & -512584872 & -1806921565 & -1166549212 & -1880522410 & -2315310293 \\
L.0.7.15 & -1269851000 & -2538000 & 1824767000 & -4682624350 & -5621026263 & -2029818933 & -1556480709 & -1269516858 \\
L.0.7.16 & -1385614000 & -2543000 & -1257760000 & -2928399799 & -1665204398 & -931526010 & -168613508 & -1384919345 \\
L.0.7.17 & -1340314000 & -117000 & -1321057000 & -3426330739 & -629087219 & -1092925406 & -143287543 & -1339663083 \\
L.0.8.15 & -1548935000 & -2587000 & -615230000 & -4682634334 & -3391989594 & -1037540414 & -306183751 & -1548523816 \\
\addlinespace[1.7pt]
L.0.8.16 & -1643894000 & -2742000 & -791554000 & -2928393759 & -130592231 & -1814311354 & -912434682 & -1642885106 \\
L.0.8.17 & -17000 & -169000 & 840348000 & -3426337095 & -628322177 & -1753096406 & -716798815 & 822975 \\
L.0.9.15 & -1548879000 & -2261000 & -819845000 & -4685495176 & -3015687908 & -1014308000 & -478640946 & -1548583480 \\
L.0.9.16 & -1548778000 & -2129000 & -825426000 & -2931980986 & 34346108 & -1896510500 & -913177371 & -1547727952 \\
L.0.9.17 & 33000 & -35000 & 723325000 & -3429004425 & -462621886 & -1835295552 & -609978304 & 17613259 \\
\addlinespace[1.7pt]
L.1.1.1.4 & 11376257000 & 23978621000 & 5263394000 & 35059066506 & 52705401786 & 72789923694 & 1376972224 & 11346082217 \\
L.1.1.1.5 & 11723891000 & 23981055000 & 10429487000 & 16255987893 & 25950614551 & -7095616100 & -5038079038 & 11727194030 \\
L.1.1.1.6 & 10022481000 & 23981910000 & 9624547000 & -9733407169 & 16104322187 & -3097955321 & -2840105391 & 10023773875 \\
L.1.1.1.7 & 12405176000 & 23983161000 & 11650826000 & 18743792042 & 28309544682 & -6023173433 & -2977206000 & 12407681476 \\
L.1.1.1.8 & 7278742000 & 23982757000 & 8128549000 & 19706011166 & 28306052052 & -6069468778 & -2170069600 & 7280706998 \\
\addlinespace[1.7pt]
L.1.1.2.3 & 13063426000 & 23978711000 & 6984057000 & 48472388268 & 58520441247 & 109377384 & -1112229454 & 13062067690 \\
L.1.1.2.4 & 11496025000 & 23978575000 & 8412001000 & 44927751669 & 58210183030 & -7980167066 & -4288255430 & 11498526236 \\
L.1.1.2.5 & 10363638000 & 23980954000 & 9981475000 & 47463198565 & 65101915575 & -8903632223 & -2509518697 & 10366735861 \\
L.1.1.3.3 & 12086495000 & 23978665000 & 8265963000 & 53404862592 & 66477001122 & -2703417218 & -1782300793 & 12087138990 \\
L.1.10.14 & -1548853000 & -2466000 & 1074608000 & -4070800989 & -2790491797 & -2615863656 & -1733585036 & -1548292360 \\
\addlinespace[1.7pt]
L.1.10.15 & -1548866000 & -2476000 & 755092000 & -4680236280 & -3307540874 & -2568192656 & -1072474298 & -1548218611 \\
L.1.10.16 & -1548766000 & -2415000 & -889024000 & -2930934751 & -331745463 & -1989945302 & -905154660 & -1548149424 \\
L.1.10.17 & -16000 & -1081000 & 738972000 & -3425442154 & -823168124 & -2968797427 & -818661718 & 1378641 \\
L.1.11.14 & -1549043000 & -2373000 & 1403334000 & -4098955462 & -3118440361 & -2946930135 & -1769158496 & -1548487492 \\
L.1.11.15 & -1549063000 & -2379000 & 363761000 & -4708395425 & -2692572583 & -2544441375 & -1020893849 & -1548441686 \\
\addlinespace[1.7pt]
L.1.11.16 & -30000 & -155000 & 605207000 & -2959153751 & -30418667 & -2321003302 & -751692587 & 491447 \\
L.1.11.17 & -16000 & -17000 & 751889000 & -3454567695 & -530716843 & -3299857380 & -820151853 & 884956 \\
L.1.12.13 & -1852175000 & -4195000 & 1226377000 & -7289151886 & -3585343676 & -2747643828 & -2054174418 & -1851155888 \\
L.1.12.14 & -1853997000 & -1650000 & 1206992000 & -4798974774 & -3600552297 & -2895470656 & -1770404869 & -1852932497 \\
L.1.13.13 & -847894000 & -15000 & 3141510000 & -7293323787 & -2367660914 & -2430865495 & -2200521709 & -847287690 \\
\addlinespace[1.7pt]
L.1.2.2.2 & 12288857000 & 23978890000 & 6830654000 & 39981581716 & 54685052640 & 437845943103 & 15425653268 & 12107711050 \\
L.1.2.2.3 & 10944583000 & 23978589000 & 7735221000 & 44161610415 & 56846994859 & -3659173041 & -1115162148 & 10945301956 \\
L.1.3.18 & -2743427000 & -10110000 & -778125000 & -2520981 & -218145513 & -1129951578 & -1428390796 & -2742975479 \\
L.1.4.18 & -2742833000 & -10118000 & -528589000 & -2512947 & -1247284054 & -930858089 & -1674025917 & -2742670901 \\
L.1.5.17 & -2393629000 & -4939000 & 167926000 & -513645653 & -1369347205 & -1882397415 & -1957762671 & -2868271658 \\
\addlinespace[1.7pt]
L.1.6.15 & -2358568000 & -3800000 & 172918000 & -1768748670 & -2966795588 & -1571743864 & -2071679234 & -2358122091 \\
L.1.6.16 & -2358565000 & -3802000 & 719446000 & -17498864 & -1335229067 & -1348311510 & -2434456049 & -2358071325 \\
L.1.6.17 & -2547546000 & -3816000 & 1773000 & -514777375 & -1832452021 & -2465823358 & -1880712389 & -2781751203 \\
L.1.7.15 & -1385624000 & -2540000 & 373546000 & -4680063049 & -4486943483 & -1885377656 & -1367438225 & -1385194686 \\
L.1.7.16 & -1385624000 & -2545000 & 71739000 & -2928398069 & -2738334207 & -1413336302 & -739399114 & -1385604437 \\
\addlinespace[1.7pt]
L.1.7.17 & -1340332000 & -117000 & -1132313000 & -3426316336 & -1436480451 & -1792995283 & 10389695 & -1339749861 \\
L.1.8.15 & -1548932000 & -2586000 & 732493000 & -4680066976 & -3031369356 & -2296939656 & -1234117446 & -1548390421 \\
L.1.8.16 & -1643894000 & -2740000 & -839681000 & -2928372093 & -191004733 & -2073507302 & -945295662 & -1643362439 \\
L.1.8.17 & -11000 & -167000 & 875601000 & -3426313719 & -688483050 & -2697555427 & -809520392 & 837049 \\
L.1.9.14 & -1548852000 & -2252000 & 1324583000 & -4073492340 & -2820457893 & 60605333344 & -1668599983 & -1574204755 \\
\addlinespace[1.7pt]
L.1.9.15 & -1548874000 & -2259000 & 690110000 & -4682930270 & -3074652594 & -2379134656 & -1007485534 & -1548286591 \\
L.1.9.16 & -1548779000 & -2127000 & -951022000 & -2931961219 & -302503241 & -2155702302 & -771460581 & -1548211011 \\
L.1.9.17 & 38000 & -33000 & 833801000 & -3428982567 & -799108180 & -2779750427 & -817522201 & 933595 \\
L.10.22 & 5692811000 & 7997669000 & 5692574000 & -4737075179 & -766537182 & -1801936000 & -1072056739 & 5693329987 \\
\end{scoretable}
\clearpage
\scoreheading{1422}{1475}
\begin{scoretable}
L.10.23 & 5284910000 & 7997666000 & 5284688000 & -5100870009 & -1130332350 & -1801935000 & -1072071571 & 5285428420 \\
L.10.24 & 5079600000 & 7997679000 & 5079390000 & -5461886640 & -1491349896 & -1801935000 & -1072076148 & 5080116032 \\
L.10.25 & 4752056000 & 7997683000 & 4751855000 & -5464666419 & -1494131290 & -1801934000 & -1072082959 & 4753140617 \\
L.10.26 & 6910362000 & 7997892000 & 6910174000 & -5826004034 & -1855473024 & -1801927385 & -1072088922 & 6910878840 \\
L.10.27 & 6969178000 & 15990459000 & 6968993000 & -6112274305 & -2141745144 & -1801923583 & -1072088754 & 6970255998 \\
\addlinespace[1.7pt]
L.11.22 & 5692602000 & 7997763000 & 5679624000 & -4765350696 & -794720366 & -2132994000 & -1020826065 & 5693119294 \\
L.11.23 & 5284703000 & 7997759000 & 5271742000 & -5129144526 & -1158514586 & -2132993000 & -1020843065 & 5285219394 \\
L.11.24 & 5079402000 & 7997775000 & 5066454000 & -5490160852 & -1519532278 & -2132993000 & -1020852277 & 5079918877 \\
L.11.25 & 4751850000 & 7997777000 & 4738908000 & -5492941175 & -1522313883 & -2132992000 & -1020856277 & 4752373683 \\
L.11.26 & 6910157000 & 7997985000 & 6897226000 & -5854111377 & -1883488434 & -2132981385 & -1020857620 & 6910673008 \\
\addlinespace[1.7pt]
L.12.22 & 5387618000 & 7998486000 & 5386998000 & -5464554465 & -1493213909 & -2081532656 & -919197293 & 5388180626 \\
L.12.23 & 4979719000 & 7998485000 & 4979108000 & -5828346583 & -1857006949 & -2081533937 & -919200196 & 4980287703 \\
L.12.24 & 4774415000 & 7998499000 & 4773825000 & -6189361495 & -2218023784 & -2081539000 & -919220448 & 4774979958 \\
L.13.21 & 3957245000 & 7997753000 & 3957032000 & -5100736544 & -1130141780 & -488413208 & -283185063 & 3957362196 \\
L.2.10.13 & -1547228000 & -5016000 & 2135239000 & -6558526479 & -4263432890 & -2846860315 & -2413538224 & -1546444875 \\
\addlinespace[1.7pt]
L.2.10.14 & -1548842000 & -2471000 & 1265286000 & -4068356321 & -5712607255 & -2816995127 & -1893437577 & -1548099143 \\
L.2.10.15 & -1548862000 & -2476000 & 764397000 & -4677789307 & -4292070523 & -2213368500 & -1072107151 & -1548206312 \\
L.2.10.16 & -1548757000 & -2413000 & -908794000 & -2930915160 & 126281843 & -1989919146 & -921104164 & -1548155545 \\
L.2.11.13 & -1547420000 & -4922000 & 2516595000 & -6586684994 & -4291498972 & -3177917127 & -2326928018 & -1546553006 \\
L.2.11.14 & -1549040000 & -2377000 & 1371997000 & -4096512759 & -5226282885 & -3148061606 & -1798601378 & -1548429747 \\
\addlinespace[1.7pt]
L.2.11.15 & -1549056000 & -2377000 & 751403000 & -4705948987 & -4145308947 & -2544415219 & -1020866246 & -1548401168 \\
L.2.11.16 & -25000 & -153000 & 75712000 & -2959141524 & 97404216 & -2320977146 & -11616680 & 556147 \\
L.2.12.12 & -2697949000 & -3473000 & 1504592000 & -7287448884 & -4801954207 & -4163077000 & -2757498699 & -2696771798 \\
L.2.12.13 & -1852171000 & -4202000 & 1584821000 & -7286717463 & -4893528825 & -3126466127 & -2263226788 & -1851266893 \\
L.2.12.14 & -1853993000 & -1655000 & 882104000 & -4796542274 & -5459967887 & -3096602127 & -1659035753 & -1853171362 \\
\addlinespace[1.7pt]
L.2.2.18 & -2743403000 & -10109000 & -236096000 & -65930 & -3435010664 & 358586037 & -1511513284 & -2743324295 \\
L.2.31 & 22000 & 19000 & -2313799000 & 814 & 2193177788 & 1091350159 & 654767022 & -409824 \\
L.2.4.17 & -2393588000 & -7436000 & 1074826000 & -508337471 & -6375353613 & -1589900507 & -1985659026 & -2393239085 \\
L.2.5.15 & -2204651000 & -4932000 & 911446000 & -1765186000 & -4034392884 & -1328098115 & -2023247626 & -2204353783 \\
L.2.5.16 & -2204645000 & -4935000 & 824855000 & -13935103 & -2913335741 & -749176991 & -2011772962 & -2204539482 \\
\addlinespace[1.7pt]
L.2.5.17 & -2393629000 & -4948000 & 335883000 & -511214950 & -3407583489 & -1374606281 & -1783784677 & -2393158329 \\
L.2.6.15 & -2358566000 & -3807000 & 226074000 & -1766318745 & -3859563477 & -1772875210 & -1684252626 & -2358026428 \\
L.2.6.16 & -2358563000 & -3810000 & 490261000 & -15067837 & -2185485307 & -1549442856 & -2391502056 & -2358050517 \\
L.2.6.17 & -2547543000 & -3823000 & -73797000 & -512348380 & -2682714195 & -1402076473 & -1845090147 & -3043901447 \\
L.2.7.14 & -1385597000 & -2538000 & 794645000 & -4068072266 & -6014985065 & -1885571127 & -1025791946 & -1385138119 \\
\addlinespace[1.7pt]
L.2.7.15 & -1385623000 & -2544000 & 241428000 & -4677510561 & -5648717272 & -2086509127 & -1289377489 & -1385187169 \\
L.2.7.16 & -1385622000 & -2547000 & 145601000 & -2926258342 & -3809405797 & -1058512146 & -739035727 & -1385265975 \\
L.2.8.14 & -1548906000 & -2584000 & 1500521000 & -4068187127 & -5198157771 & -2545742127 & -1923772562 & -1548286836 \\
L.2.8.15 & -1548928000 & -2588000 & 901556000 & -4677627671 & -5594389214 & -1942115500 & -1233755034 & -1548379506 \\
L.2.8.16 & -1643890000 & -2740000 & -1007634000 & -2928356325 & -28483799 & -1718683146 & -819706769 & -1643343904 \\
\addlinespace[1.7pt]
L.2.9.13 & -1547237000 & -4802000 & 2192454000 & -6561225054 & -4265863416 & -2599241074 & -2344583526 & -1546690303 \\
L.2.9.14 & -1548850000 & -2256000 & 1171195000 & -4071048898 & -5200690353 & -2612859775 & -1636105077 & -1548184701 \\
L.2.9.15 & -1548871000 & -2259000 & 859651000 & -4680490299 & -5440193543 & -2024310500 & -1007121528 & -1548285184 \\
L.2.9.16 & -1548772000 & -2126000 & -1060808000 & -2931944038 & 124461073 & -1800878146 & -613330638 & -1548192682 \\
L.3.10.12 & -2393006000 & -4295000 & 767843000 & -6559084351 & -3728894211 & -4666832949 & -2708229132 & -2391633789 \\
\addlinespace[1.7pt]
L.3.10.13 & -1547254000 & -5024000 & 1356135000 & -6558347794 & -2825053028 & -3355151068 & -2441358622 & -1546337657 \\
L.3.10.14 & -1548859000 & -2473000 & 1069027000 & -4068147465 & -5160285572 & -2816978408 & -1615070246 & -1548134892 \\
L.3.11.12 & -2393208000 & -4202000 & 640375000 & -6587412264 & -3756762851 & -4735385365 & -2611824765 & -2391846957 \\
L.3.11.13 & -1547447000 & -4929000 & 1320558000 & -6586677604 & -3371063365 & -3686207880 & -2352284594 & -1546527300 \\
L.3.11.14 & -1549039000 & -2377000 & 682673000 & -4096474707 & -4820868146 & -3148044888 & -1563835494 & -1547993738 \\
\addlinespace[1.7pt]
L.3.12.12 & -2698036000 & -3480000 & 300830000 & -7287474714 & -4064365997 & -4163078000 & -2576334112 & -2696880527 \\
L.3.12.13 & -1852195000 & -4208000 & 1026389000 & -7286726465 & -3543901341 & -3634756880 & -2117482000 & -1851231505 \\
L.3.3.17 & -2393610000 & -7432000 & 178972000 & -508375148 & -5067368283 & -871250650 & -1421569978 & -2429967502 \\
L.3.30 & 2626366000 & 203000 & 2285079000 & -25981 & 2199273749 & -508306472 & -1110155587 & 2626651411 \\
\end{scoretable}
\clearpage
\scoreheading{1476}{1529}
\begin{scoretable}
L.3.4.15 & -2204634000 & -7430000 & 862154000 & -1762332785 & -7867977707 & -1749055217 & -1701094695 & -2204310282 \\
L.3.4.16 & -2204632000 & -7433000 & 1340195000 & -11082100 & -6193800956 & -2051680594 & -2062110012 & -2204164198 \\
L.3.4.17 & -2393613000 & -7443000 & 440878000 & -508364610 & -6764008030 & -1862681500 & -2407310470 & -2393180049 \\
L.3.5.15 & -2204674000 & -4942000 & 278748000 & -1765211158 & -4059568427 & -1836388868 & -1679028345 & -2204221649 \\
L.3.5.16 & -2204670000 & -4944000 & 278755000 & -13961206 & -2385386124 & -1836385368 & -1753129452 & -2204193627 \\
\addlinespace[1.7pt]
L.3.6.14 & -2358570000 & -3810000 & 573358000 & -1156899487 & -3328031749 & -2328303556 & -2371885339 & -2357437514 \\
L.3.6.15 & -2358586000 & -3815000 & 693198000 & -1766320919 & -4047369935 & -1772858491 & -2194242865 & -2357710700 \\
L.3.6.16 & -2358577000 & -3811000 & -233261000 & -15058900 & -2219018918 & -1772854991 & -1528466089 & -2358175631 \\
L.3.7.13 & -1384009000 & -5086000 & 693310000 & -6558267848 & -3725537067 & -2423726880 & -1347685139 & -1383390250 \\
L.3.7.14 & -1385619000 & -2548000 & 521713000 & -4068088580 & -5175321953 & -2393861880 & -1281538250 & -1385055809 \\
\addlinespace[1.7pt]
L.3.7.15 & -1385640000 & -2545000 & -98332000 & -4677500118 & -5814079840 & -2086492408 & -1281816183 & -1385312258 \\
L.3.8.13 & -1547316000 & -5132000 & 1397466000 & -6558265704 & -3343227150 & -3083897880 & -2289164941 & -1546510527 \\
L.3.8.14 & -1548926000 & -2592000 & 1224489000 & -4068083412 & -5160335909 & -3054032880 & -1867815660 & -1547994860 \\
L.3.8.15 & -1548924000 & -2585000 & 379950000 & -4677498075 & -5420774942 & -1942098781 & -1233747786 & -1548426253 \\
L.3.9.12 & -2393009000 & -4081000 & 564005000 & -6559280125 & -2642770595 & -4347362893 & -2450251329 & -2391708246 \\
\addlinespace[1.7pt]
L.3.9.13 & -1547260000 & -4808000 & 1373921000 & -6558551510 & -2825035502 & -3166091880 & -2276494015 & -1546407928 \\
L.3.9.14 & -1548871000 & -2263000 & 1189902000 & -4068356411 & -5160281386 & -3136227880 & -1793405550 & -1548222338 \\
L.4.10.10 & -2087845000 & -5119000 & 858080000 & -5830680645 & -6597143805 & -2635508651 & -2190274884 & -2086787660 \\
L.4.10.11 & -2088039000 & -5023000 & 822740000 & -5859011310 & -4961252134 & -4102705116 & -2055159777 & -2086940410 \\
L.4.10.12 & -2393008000 & -4305000 & 472541000 & -6559072744 & -3748910131 & -4458938214 & -2535667987 & -2391837589 \\
\addlinespace[1.7pt]
L.4.10.13 & -1547233000 & -5031000 & 1191485000 & -6558326657 & -3565317993 & -2290348187 & -1355881137 & -1546625960 \\
L.4.10.14 & -1548834000 & -2473000 & 550113000 & -4068157850 & -5015751877 & -2260483000 & -1072865162 & -1548258958 \\
L.4.11.11 & -2088231000 & -4939000 & 820720000 & -5887332795 & -4969181728 & -3387516845 & -3050570868 & -2087241482 \\
L.4.11.12 & -2393202000 & -4210000 & 445855000 & -6587385506 & -3777131574 & -4789996214 & -2498870012 & -2392085737 \\
L.4.11.13 & -1547425000 & -4926000 & 1042327000 & -6586667436 & -3593566453 & -2621405000 & -1304644649 & -1546852208 \\
\addlinespace[1.7pt]
L.4.11.14 & -1549024000 & -2377000 & 501264000 & -4096486884 & -5043388624 & -2591549479 & -1021628042 & -1548470734 \\
L.4.12.12 & -2697948000 & -3486000 & 148054000 & -7287450651 & -4885137254 & -4163078000 & -1839023553 & -2697144687 \\
L.4.28 & 3221312000 & 7992764000 & 3131332000 & -3268877498 & -2205639969 & -606046214 & -1166204845 & 3221415528 \\
L.4.29 & 3036133000 & 7992756000 & 2946053000 & -3268869130 & -2205634425 & -575465214 & -1673042758 & 3036236672 \\
L.4.30 & 2626352000 & 193000 & 2536273000 & 969 & 1063235564 & -575466214 & -1673043758 & 2628835461 \\
\addlinespace[1.7pt]
L.4.4.15 & -2204680000 & -7440000 & 885364000 & -1762324392 & -8650840490 & -1562347427 & -1411216043 & -2204402322 \\
L.4.4.16 & -2204654000 & -7441000 & 408962000 & -11075663 & -6899586578 & -1338915073 & -2203416881 & -2204387220 \\
L.4.5.14 & -2204644000 & -4945000 & 405069000 & -1155769114 & -4585487639 & -1394187201 & -1725327250 & -2204376301 \\
L.4.5.15 & -2204670000 & -4951000 & 402130000 & -1765189505 & -5259722551 & -771585987 & -1426129372 & -2202992709 \\
L.4.6.13 & -2356953000 & -6356000 & 490938000 & -3647069449 & -2904367163 & -1607041689 & -2070196098 & -2356645957 \\
\addlinespace[1.7pt]
L.4.6.14 & -2358561000 & -3820000 & 496824000 & -1156889226 & -4812093234 & -1838966890 & -2066771059 & -2358147561 \\
L.4.7.12 & -2229760000 & -4368000 & 102610000 & -6558989014 & -5081811133 & -3527515214 & -1741753689 & -2228888611 \\
L.4.7.13 & -1384014000 & -5094000 & 946070000 & -6558257433 & -3565369317 & -1934390214 & -2284697653 & -1383611270 \\
L.4.7.14 & -1385620000 & -2557000 & 615580000 & -4068057737 & -6284113440 & -1329059000 & -739793049 & -1385336680 \\
L.4.8.10 & -2087904000 & -5228000 & 941182000 & -5830553561 & -5933778339 & -3908079214 & -2314553969 & -2086924651 \\
\addlinespace[1.7pt]
L.4.8.11 & -2088100000 & -5130000 & 461771000 & -5858887399 & -5962621175 & -3299843927 & -1787695844 & -2087114700 \\
L.4.8.12 & -2393066000 & -4416000 & 449330000 & -6558942841 & -5081768909 & -4187686214 & -2130807600 & -2391979117 \\
L.4.8.13 & -1547317000 & -5141000 & 1292719000 & -6558200903 & -3565356500 & -2594561214 & -2211848937 & -1546793338 \\
L.4.8.14 & -1548900000 & -2594000 & 1200702000 & -4068022458 & -6044579803 & -1989230000 & -1040975664 & -1548420877 \\
L.4.9.10 & -2087853000 & -4898000 & 747871000 & -5830883049 & -6438303889 & -3628765521 & -2090432962 & -2086808056 \\
\addlinespace[1.7pt]
L.4.9.11 & -2088048000 & -4784000 & 694052000 & -5859215850 & -6111623645 & -3992333754 & -2016252946 & -2087014083 \\
L.4.9.12 & -2393006000 & -4090000 & 407485000 & -6559268360 & -3748777185 & -4269880214 & -2319378350 & -2391881977 \\
L.4.9.13 & -1547262000 & -4809000 & 1027075000 & -6558529382 & -3565357540 & -2363231036 & -1963736200 & -1546805307 \\
L.4.9.14 & -1548849000 & -2258000 & 622819000 & -4068357950 & -5530190449 & -1714835355 & -1007877241 & -1548374075 \\
L.4.9.9 & -2087854000 & -4683000 & 1252938000 & -5831078577 & -5933644884 & -3125597823 & -2416884002 & -2087012350 \\
\addlinespace[1.7pt]
L.5.10.10 & -2087876000 & -2623000 & 53533000 & -5833548432 & -2411843873 & -2799199172 & -2029322140 & -2087085086 \\
L.5.10.11 & -2088062000 & -2524000 & 40617000 & -5861883307 & -2421957439 & -3590888185 & -2138487348 & -2087221503 \\
L.5.10.12 & -2393026000 & -1795000 & -413585000 & -6561953403 & -2350073483 & -3863205265 & -1944486847 & -2392179139 \\
L.5.10.13 & -1547219000 & -2611000 & 594362000 & -6558330961 & -1420290829 & -2290348187 & -1355348480 & -1546673244 \\
\end{scoretable}
\clearpage
\scoreheading{1530}{1583}
\begin{scoretable}
L.5.11.11 & -2088249000 & -2426000 & 27683000 & -5890214975 & -2450031022 & -3850416551 & -1983343879 & -2087455629 \\
L.5.11.12 & -2393218000 & -1699000 & -325198000 & -6590091880 & -2361103368 & -3892700626 & -1986887135 & -2392287560 \\
L.5.11.13 & -1547411000 & -4916000 & 513016000 & -6586661545 & -1446152587 & -2580294987 & -1304113938 & -1546782798 \\
L.5.26 & 3628172000 & 7995232000 & 3182510000 & -2907948971 & 621919368 & -360171987 & -1425502050 & 3628259636 \\
L.5.27 & 3277253000 & 7995236000 & 2831591000 & -3194150571 & 335717946 & -360171987 & -1425506332 & 3277341828 \\
\addlinespace[1.7pt]
L.5.28 & 3221280000 & 7995253000 & 2775618000 & -3271754438 & 258117353 & -390747550 & -1425507395 & 3221369797 \\
L.5.29 & 3036092000 & 7995247000 & 2590431000 & -3271745933 & 258122271 & -360170987 & -1425501260 & 3036180564 \\
L.5.5.13 & -2203075000 & -4991000 & -6844000 & -3648837352 & -3420775213 & -1060424868 & -1611160790 & -2202895766 \\
L.5.5.14 & -2204683000 & -2450000 & -223984000 & -1158656490 & -2081482942 & -1178891975 & -1519753603 & -2204411160 \\
L.5.6.12 & -3202731000 & -3133000 & -258824000 & -3650689421 & -1735019528 & -3246658070 & -2462507777 & -3201823948 \\
\addlinespace[1.7pt]
L.5.6.13 & -2356989000 & -3866000 & 135053000 & -3649949766 & -2802441612 & -1388485463 & -2674009426 & -2356681803 \\
L.5.6.14 & -2358597000 & -1330000 & 133609000 & -1159750566 & -2361433065 & -1623671664 & -1925605336 & -2358193722 \\
L.5.7.10 & -1924631000 & -2688000 & -527686000 & -5833479197 & -3868105344 & -2628478077 & -1088886185 & -1923961605 \\
L.5.7.11 & -1924827000 & -2594000 & -624141000 & -5861810075 & -3663044754 & -3104134905 & -1012957478 & -1924117417 \\
L.5.7.12 & -2229796000 & -1872000 & -917018000 & -6561874285 & -2618039158 & -3312219987 & -1524058008 & -2228973394 \\
\addlinespace[1.7pt]
L.5.7.13 & -1384044000 & -2599000 & -70848000 & -6561127447 & -1710328787 & -1237962874 & -1363656577 & -1383776764 \\
L.5.7.14 & -1385591000 & -113000 & 131965000 & -4068077043 & -4551887754 & -1329059000 & -739258598 & -1385366866 \\
L.5.7.8 & -1924689000 & -2798000 & -256705000 & -5833352072 & -3452996489 & -1394670654 & -1031301338 & -1924399679 \\
L.5.7.9 & -1924636000 & -2473000 & -676462000 & -5833676561 & -3452668596 & -894402403 & -820412620 & -1924387693 \\
L.5.8.10 & -2087940000 & -2735000 & 211490000 & -5833435492 & -3630029762 & -3097537077 & -1880047254 & -2087046839 \\
\addlinespace[1.7pt]
L.5.8.11 & -2088135000 & -2641000 & 35668000 & -5861765530 & -3663021999 & -4023843071 & -1749411022 & -2087352070 \\
L.5.8.12 & -2393103000 & -1916000 & -256895000 & -6561813733 & -2618022971 & -3972390987 & -1918380538 & -2392243076 \\
L.5.8.13 & -1547329000 & -2637000 & 589312000 & -6561089579 & -1710345434 & -1763062374 & -1628705113 & -1546896334 \\
L.5.8.8 & -2087996000 & -2845000 & 28554000 & -5833306685 & -3408205239 & -2285224404 & -2047995904 & -2087236427 \\
L.5.8.9 & -2087942000 & -2520000 & -27430000 & -5833631148 & -3362012765 & -2252286494 & -1551786869 & -2087247452 \\
\addlinespace[1.7pt]
L.5.9.10 & -2087886000 & -2410000 & -11407000 & -5833760016 & -3655224468 & -2668274920 & -1959960155 & -2086981780 \\
L.5.9.11 & -2088082000 & -2314000 & -24409000 & -5862074216 & -2449333848 & -3625891606 & -1939056650 & -2087251647 \\
L.5.9.12 & -2393036000 & -1585000 & -316975000 & -6562144067 & -2618026948 & -3945347702 & -2006917259 & -2392293093 \\
L.5.9.13 & -1547275000 & -2311000 & 529192000 & -6561221216 & -1556961078 & -2063040982 & -1290371292 & -1546881346 \\
L.5.9.9 & -2087890000 & -2195000 & -76471000 & -5833955635 & -3387206640 & -2226290583 & -1424007955 & -2087143295 \\
\addlinespace[1.7pt]
L.6.10.10 & -2241767000 & -1478000 & 345235000 & -5834499235 & -3159730522 & -3255699329 & -2211737956 & -2240795071 \\
L.6.10.11 & -2241962000 & -1385000 & 332270000 & -5862827686 & -3349703243 & -3819318036 & -2177582383 & -2240914375 \\
L.6.10.12 & -1348084000 & -664000 & 870144000 & -6562890093 & -3070632566 & -3883472000 & -1867723499 & -1347103832 \\
L.6.11.11 & -1572772000 & -1298000 & 551861000 & -5891150470 & -3539671746 & -3810287493 & -1640143607 & -1571827618 \\
L.6.25 & 3942322000 & 7996344000 & 3942190000 & -2547980840 & 690583881 & -804945062 & -1651417045 & 3942574143 \\
\addlinespace[1.7pt]
L.6.26 & 3474281000 & 7996357000 & 3474155000 & -2909115486 & 329449124 & -804948083 & -1651417347 & 3474522110 \\
L.6.27 & 3123354000 & 7996361000 & 3123243000 & -3195315939 & 43248131 & -804948083 & -1651430347 & 3123595117 \\
L.6.28 & 3067381000 & 7996384000 & 3067276000 & -3272921321 & -34355133 & -835539645 & -1651435284 & 3067622867 \\
L.6.29 & 2882200000 & 7996387000 & 2882102000 & -3272944499 & -34383040 & -804947083 & -1651443319 & 2882441496 \\
L.6.6.10 & -3051482000 & -2823000 & -464521000 & -2923411435 & -3189131825 & -1592287619 & -3295805909 & -3050976374 \\
\addlinespace[1.7pt]
L.6.6.11 & -3051679000 & -2730000 & -477376000 & -2951742063 & -517353989 & -1856057069 & -1876681363 & -3051575417 \\
L.6.6.12 & -3356639000 & -2009000 & -1141521000 & -3651810735 & -1867099031 & -2215765064 & -2168488902 & -3355943743 \\
L.6.6.13 & -2510899000 & -2736000 & -60416000 & -3651066620 & -2186532931 & -1461661853 & -1780987699 & -2510525676 \\
L.6.6.8 & -3051542000 & -2935000 & -381748000 & -2923290343 & -4401502414 & -1288602156 & -2851387490 & -3051183408 \\
L.6.6.9 & -3051487000 & -2609000 & -377214000 & -2923614864 & -4403867332 & -1771917896 & -1711956192 & -3050767325 \\
\addlinespace[1.7pt]
L.6.7.10 & -2078542000 & -1553000 & -411139000 & -5834598056 & -3886860301 & -2839008438 & -2329814130 & -2077793325 \\
L.6.7.11 & -2078736000 & -1466000 & -448558000 & -5862921033 & -3735166910 & -3179284713 & -1127585244 & -2077968221 \\
L.6.7.12 & -2383685000 & -737000 & -661966000 & -6562991271 & -3070798971 & -2762344809 & -1576443894 & -2383313606 \\
L.6.7.13 & -1537938000 & -1463000 & 237087000 & -6562069032 & -2910907327 & -1358924000 & -1022237031 & -1537576015 \\
L.6.7.7 & -1915293000 & -1623000 & -1022678000 & -5834517761 & -3663123285 & -1044314742 & -1451283091 & -1914825449 \\
\addlinespace[1.7pt]
L.6.7.8 & -2078603000 & -1670000 & -432296000 & -5834478352 & -3673456207 & -2638945170 & -2421338270 & -2077995759 \\
L.6.7.9 & -2078547000 & -1343000 & -433592000 & -5834802743 & -3769253595 & -2584310300 & -2480604394 & -2077854786 \\
L.6.8.10 & -2241833000 & -1599000 & 140930000 & -5834553379 & -3480267964 & -3151962046 & -2334752460 & -2241119144 \\
L.6.8.11 & -2242027000 & -1503000 & 290907000 & -5862885193 & -3670244659 & -3479675861 & -2169447793 & -2241273087 \\
\end{scoretable}
\clearpage
\scoreheading{1584}{1637}
\begin{scoretable}
L.6.8.12 & -2546992000 & -783000 & -1756000 & -6562752567 & -3070605152 & -2489281002 & -2055764109 & -2546479629 \\
L.6.8.8 & -2241913000 & -1716000 & 280564000 & -5834433364 & -3700607233 & -2746734752 & -2338352563 & -2241002726 \\
L.6.8.9 & -2241853000 & -1386000 & 249838000 & -5834747177 & -3613124141 & -3035762532 & -1862287800 & -2240961079 \\
L.6.9.10 & -2241779000 & -1269000 & 280115000 & -5834881963 & -3384470600 & -3377132565 & -2356803878 & -2241053913 \\
L.6.9.11 & -2241975000 & -1175000 & 267245000 & -5863019653 & -2742328732 & -3147809671 & -1999280190 & -2241281313 \\
\addlinespace[1.7pt]
L.6.9.12 & -2158953000 & -455000 & 17307000 & -6563079634 & -3070605850 & -3188414786 & -1642099056 & -2158374690 \\
L.6.9.9 & -2241784000 & -1058000 & 215156000 & -5835074589 & -3517324682 & -2975262739 & -2151502730 & -2241027008 \\
L.7.10.10 & 1357531000 & -17000 & 1950874000 & -8602312978 & -5690495722 & -1814524688 & -1269296596 & 1358006019 \\
L.7.10.11 & 1357333000 & 82000 & 1937850000 & -7319255921 & -4425534314 & -1456792628 & -513110241 & 1357710687 \\
L.7.23 & 5448139000 & 7997603000 & 4601330000 & -5095613513 & -1125142137 & -870512000 & -738975446 & 5448382456 \\
\addlinespace[1.7pt]
L.7.24 & 5242832000 & 7997603000 & 4396029000 & -5456661993 & -1486190698 & -870512000 & -738986363 & 5243074966 \\
L.7.25 & 4915283000 & 7997603000 & 4068486000 & -5459482425 & -1489011348 & -870511000 & -738992363 & 4915536706 \\
L.7.26 & 4447228000 & 7997626000 & 3600449000 & -5820677665 & -1850208667 & -870510000 & -739008489 & 4447472855 \\
L.7.27 & 4096311000 & 7997639000 & 3249543000 & -6106894264 & -2136426961 & -870510000 & -739015208 & 4096554542 \\
L.7.28 & 4040337000 & 7997662000 & 3193572000 & -6184501482 & -2214033174 & -931660000 & -739017145 & 4040580709 \\
\addlinespace[1.7pt]
L.7.7.10 & -1105588000 & -283000 & -378309000 & -8745747099 & -5818671206 & -2210905223 & -1007786606 & -1105135017 \\
L.7.7.11 & -1105784000 & -186000 & -240755000 & -8773930810 & -5810389252 & -2625099152 & -1030110416 & -1105338380 \\
L.7.7.7 & -942355000 & -360000 & -2490841000 & -8745697337 & -5849335468 & -66683500 & 923488842 & -942537996 \\
L.7.7.8 & -1105650000 & -401000 & -1713537000 & -8745655021 & -5849254586 & -843984167 & 700210703 & -1105600176 \\
L.7.7.9 & -1105595000 & -70000 & -1608588000 & -8745985408 & -5849258355 & -1072968500 & 568927302 & -1105697194 \\
\addlinespace[1.7pt]
L.7.8.10 & -262000 & -161000 & 776754000 & -8745720801 & -5818728867 & -1332217188 & 15273898 & 290535 \\
L.7.8.11 & 692117000 & -76000 & 1231611000 & -8774041540 & -5865144067 & -1571107660 & -692623532 & 692617057 \\
L.7.8.8 & -1268953000 & -440000 & -1009302000 & -8745617452 & -5849280753 & -901010573 & 882007597 & -1268856593 \\
L.7.8.9 & -1268900000 & -111000 & 376176000 & -8745751501 & -5803258167 & -2285494049 & -1015481892 & -1268321295 \\
L.7.9.10 & 575306000 & 181000 & 445421000 & -8746062240 & -5818743844 & -764833539 & 698934894 & 575692015 \\
\addlinespace[1.7pt]
L.7.9.11 & 1357321000 & 281000 & 1872827000 & -8774273465 & -5865050571 & -2280819553 & -391782875 & 1357920872 \\
L.7.9.9 & -233000 & 353000 & 463029000 & -8746214786 & -5803395195 & -1554985503 & 279016502 & 197681 \\
L.8.10.10 & 1538335000 & 7992486000 & 2796214000 & -9101181255 & -6665558278 & -2483870056 & -1630318487 & 1538877763 \\
L.8.23 & 5284846000 & 7997556000 & 5261531000 & -5095728448 & -1125300433 & -1530683000 & -1040190761 & 5285254929 \\
L.8.24 & 5079527000 & 7997555000 & 5056217000 & -5456745139 & -1486317267 & -1530683000 & -1040195077 & 5079941777 \\
\addlinespace[1.7pt]
L.8.25 & 4751978000 & 7997558000 & 4728683000 & -5459524940 & -1489097450 & -1530682000 & -1040207300 & 4752392648 \\
L.8.26 & 4283937000 & 7997589000 & 4260655000 & -5820695779 & -1850271382 & -1530681000 & -1040207229 & 4284345996 \\
L.8.27 & 6559365000 & 7997785000 & 6536088000 & -6107026533 & -2136605184 & -1530681000 & -1040207300 & 6559772289 \\
L.8.28 & 6503392000 & 7997803000 & 6480115000 & -6184653109 & -2214229132 & -1561252021 & -1040206300 & 6503800353 \\
L.8.8.10 & 1194156000 & -171000 & 1923113000 & -8745705240 & -5818695918 & -1823692821 & -302890174 & 1194277791 \\
\addlinespace[1.7pt]
L.8.8.11 & 1193963000 & -94000 & 1910188000 & -8774025065 & -5811232212 & -638547000 & -722420590 & 1184427342 \\
L.8.8.8 & 1155323000 & -298000 & 1236842000 & -8744501204 & -5756420579 & 4157554015 & 870068611 & 1152896198 \\
L.8.8.9 & 1194147000 & 43000 & 1193485000 & -8745906506 & -5849248530 & -1172153265 & 689146430 & 1193376754 \\
L.8.9.10 & 1194212000 & 146000 & 1518852000 & -7291065945 & -4409559457 & -1385793314 & 862563184 & 1194188281 \\
L.8.9.9 & 1194203000 & 355000 & 1151616000 & -8746218016 & -5895061111 & -1208433862 & 537246736 & 1194364771 \\
\addlinespace[1.7pt]
L.9.23 & 5284901000 & 7997882000 & 5219676000 & -5101073482 & -1130318946 & -1612878000 & -1007083428 & 5285352662 \\
L.9.24 & 5079581000 & 7997883000 & 5014365000 & -5462090101 & -1491335963 & -1612877000 & -1007087511 & 5080026780 \\
L.9.25 & 4752038000 & 7997898000 & 4686833000 & -5464870302 & -1494117192 & -1612877000 & -1007098511 & 4752497516 \\
L.9.26 & 4283992000 & 7997919000 & 4218800000 & -5826042571 & -1855293639 & -1612870979 & -1007103932 & 4284442339 \\
L.9.27 & 6559420000 & 7998112000 & 6494234000 & -6114921363 & -2144174501 & -1612870177 & -1007107524 & 6559869423 \\
\addlinespace[1.7pt]
V0x0.0 & 1127001000 & 5798000 & 728240000 & 123278780 & -2257286642 & -195407657 & 842590591 & 1127123695 \\
V0x0.0.0 & 2392335000 & -414000 & 2774423000 & 8355629913 & 3285335258 & 5035186161 & -32260207957 & 2392223416 \\
V0x0.0.1 & 1083105000 & 11000 & 991547000 & 7154113389 & 2646132963 & 6381610682 & 353727244 & 1082519589 \\
V0x0.0.2 & 592085000 & -30000 & 586905000 & 858743598 & 355681791 & 99914501079 & 65683070141 & 540539654 \\
V0x0.1 & 1353824000 & 5771000 & 2015754000 & 104885784 & -7148629012 & -2416974770 & 777596309 & 1354296554 \\
\addlinespace[1.7pt]
V0x0.10 & 648508000 & 1462000 & -803833000 & 789883863 & -456864671035 & 433618287 & 139216493680 & 647695004 \\
V0x0.11 & 657359000 & 1488000 & -612882000 & 466101015 & -1494290774 & 99569515603 & 6784528065 & 657035464 \\
V0x0.12 & -573793000 & 933000 & -775921000 & 29998038 & -438549183 & 1223126963 & 47403040997 & -574170945 \\
V0x0.13 & 331747000 & 2028000 & -165040000 & 34172633 & -2188282729 & -508712506 & -12335127657 & 331663081 \\
\end{scoretable}
\clearpage
\scoreheading{1638}{1691}
\begin{scoretable}
V0x0.14 & -203022000 & -33140000 & -271220000 & -41814889 & 173190466 & -50570501502 & -3840245476 & -203001125 \\
V0x0.15 & 352490000 & 33215000 & -86241000 & 437015694 & 4231533 & -240241392 & 320446643 & 352405239 \\
V0x0.16 & 265121000 & -18434000 & -425360000 & 7511310 & -2751153547 & -99406634117 & -32887872296 & 264907651 \\
V0x0.17 & 566611000 & 21373000 & 221737000 & 375035121 & -511246436 & 98975318870 & 19312167901 & 566439400 \\
V0x0.2 & 1330302000 & 6151000 & 317333000 & 31930395 & -2513656975 & -714279858 & 2168782871 & 1330550628 \\
\addlinespace[1.7pt]
V0x0.3 & 1252602000 & 6523000 & 1355493000 & 70525047 & -458950669596 & 408650270 & 92419640812 & 1252814282 \\
V0x0.4 & 1342348000 & 6357000 & 568624000 & 73528383 & 235148537 & -330257931 & -58012490197 & 1340000898 \\
V0x0.5 & 1236905000 & 4284000 & 2031125000 & 60940929 & -718252174 & -44896896 & 434785442 & 1235806607 \\
V0x0.6 & 1406670000 & 3397000 & 666521000 & 27200610 & -808155092 & -1603448905 & 1404796566 & 1406657406 \\
V0x0.7 & 460869000 & 1455000 & 1174795000 & 1879201970 & 353285953 & -399714433 & 174237744 & 461080882 \\
\addlinespace[1.7pt]
V0x0.8 & 651730000 & 1654000 & -800811000 & 1833662252 & -489854158 & 746015106 & -45671408959 & 651390721 \\
V0x0.9 & 645617000 & 1173000 & 256055000 & 796478538 & -59849224980 & 355713245 & 66814270302 & 645524927 \\
V0x1.0 & 49607000 & 212000 & 82008000 & -137890261 & 4384840564 & -65781515 & -2024024183 & 49630965 \\
V0x1.0.0 & -155668000 & 1660000 & -1028241000 & -2359835803 & -2389021781 & 52605332 & -31311515804 & -155770005 \\
V0x1.0.1 & -244131000 & -4000 & -336564000 & -720339636 & -3275225584 & 945639829 & 353887527 & -243889362 \\
\addlinespace[1.7pt]
V0x1.0.2 & -243662000 & -102000 & -248980000 & -215297044 & 29103869 & 99914526517 & 65683131480 & -243666914 \\
V0x1.1 & -9002000 & 596000 & 58758000 & -180166687 & -36188581 & -65502405 & -208403020 & -8981768 \\
V0x1.10 & -168528000 & -926000 & -248244000 & -83116736 & -456998898940 & -517294627 & 137991208033 & -168390704 \\
V0x1.11 & -188394000 & -883000 & -88897000 & -51132821 & -1293459470 & 98296372687 & 5721826996 & -188358347 \\
V0x1.12 & -88044000 & -1434000 & -348943000 & 3803932 & 775742859 & 192874366 & 47646448836 & -88103746 \\
\addlinespace[1.7pt]
V0x1.13 & -126322000 & -2566000 & -564536000 & -15389105 & -186718392 & 390888129 & -11908514798 & -126440104 \\
V0x1.14 & -53478000 & 3822000 & 1172000 & 6826845 & 64455935 & -50615460648 & -2942199999 & -53469923 \\
V0x1.15 & -132915000 & -7125000 & -334067000 & -63958677 & -76349439 & 206860255 & 1051570188 & -133152035 \\
V0x1.16 & -84686000 & 3452000 & -426508000 & -6771094 & -1350503904 & -49416086504 & -29568785462 & -84739510 \\
V0x1.17 & -204943000 & -6366000 & -140694000 & -72048189 & 109269812 & 99994167315 & 19812334168 & -221651108 \\
\addlinespace[1.7pt]
V0x1.2 & -9759000 & 786000 & -842613000 & -56514144 & -649049845 & 672313816 & 687488134 & -9992613 \\
V0x1.3 & -57994000 & 500000 & -752260000 & -64015965 & -457422595874 & 1347057696 & 91630299467 & -58014608 \\
V0x1.4 & -181933000 & 459000 & -114628000 & -107087045 & 92602511 & -12153012 & -59816907950 & -181907784 \\
V0x1.5 & -175164000 & 438000 & -213642000 & -89574369 & 196667809 & 1371954670 & 37577838 & -175163517 \\
V0x1.6 & -180689000 & 380000 & -493270000 & -52214672 & 1242889061 & -873858999 & -101608351 & -180772456 \\
\addlinespace[1.7pt]
V0x1.7 & -126941000 & -396000 & 37457000 & -156751766 & 211381421 & 380846032 & -154912019 & -126882710 \\
V0x1.8 & -181521000 & -468000 & -135095000 & -153449203 & 82057917 & -191608936 & -47182514092 & -181505425 \\
V0x1.9 & -181245000 & -767000 & 43217000 & -89881695 & -59586941596 & -64280817 & 66218965076 & -181170220 \\
V0x2.0 & -29322000 & 177000 & -111032000 & 24865313 & 3232018668 & 613094761 & 18400173668 & -29369901 \\
V0x2.0.0 & -924900000 & -508000 & -1236214000 & -1482209558 & -11256487504 & -48660049 & -70950053921 & -924833047 \\
\addlinespace[1.7pt]
V0x2.0.1 & -244133000 & -5000 & -336431000 & -4320160263 & -5898498618 & -1086358349 & 353578696 & -243836847 \\
V0x2.0.2 & -243669000 & -105000 & -248943000 & -215292921 & 29105275 & 99914512517 & 65683087480 & -243649521 \\
V0x2.1 & -12840000 & 77000 & 533906000 & 71590676 & 488096657 & 55280317 & -770186312 & -12463817 \\
V0x2.10 & -9510000 & 346000 & -123102000 & -59785672 & -456023564775 & 158657341 & 137990820997 & -9419426 \\
V0x2.11 & -4827000 & 476000 & 198330000 & -33622789 & 9812293 & 99889646007 & 5024178876 & -4804830 \\
\addlinespace[1.7pt]
V0x2.12 & 473191000 & 787000 & 632883000 & -1439271 & 69350892 & 2201663052 & 47082238925 & 473264639 \\
V0x2.13 & -44328000 & 1611000 & -119997000 & 2925068 & -2176530373 & -49402400377 & -14852151727 & -44378710 \\
V0x2.14 & 163671000 & 12741000 & -56585000 & 11220117 & -377247679 & 209529075 & -903222692 & 163584116 \\
V0x2.15 & -66136000 & -12654000 & -383685000 & -51940532 & -485933297 & 98848332092 & 5788441514 & -66259664 \\
V0x2.16 & -59319000 & 7913000 & -123599000 & 15474641 & -59968319 & -139420085 & 11840594365 & -59331215 \\
\addlinespace[1.7pt]
V0x2.17 & -126760000 & -9338000 & 24079000 & -45638044 & 225375763 & 98908466549 & 17753433211 & -126678422 \\
V0x2.2 & -20106000 & -183000 & -762425000 & 1039848 & -534360048 & 2109771957 & 774801399 & -20341942 \\
V0x2.3 & -17079000 & -205000 & -313862000 & 13555493 & -457223348660 & 326841404 & 91421635592 & -17290536 \\
V0x2.4 & 5682000 & -109000 & 301639000 & 10797754 & 33481035 & -172089915 & -59953313976 & 5727184 \\
V0x2.5 & -8479000 & 75000 & 382090000 & 20846912 & 1806437606 & -245977818 & -508030024 & -8412895 \\
\addlinespace[1.7pt]
V0x2.6 & -46055000 & 129000 & -508666000 & 4493490 & 874795031 & 499983465 & 187237518 & -46228790 \\
V0x2.7 & 3680000 & -75000 & 584061000 & -117111264 & 323144230 & 210186726 & -469721336 & 3811552 \\
V0x2.8 & 510000 & 155000 & -110414000 & -136491700 & -361197085 & 145827944 & -47075648391 & 443396 \\
V0x2.9 & -2013000 & 163000 & 738894000 & -57813860 & -59523157394 & 1226691118 & 65586483018 & -1842460 \\
\end{scoretable}
\endgroup
\endgroup

\end{document}